\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\usepackage{mathrsfs}

\hypersetup{pdftitle={Positive Braid Galleries, the Crossed Half Twist and Uniform Recurrences},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Positive Braid Galleries, the Crossed Half Twist and Uniform Recurrences}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A positive braid specifies a sequence of relative positions
between a flag and its Frobenius transform.
The Hecke character of this sequence records the alternating
sum in each weight, in which adjacent degrees can cancel.
We construct a common complex for split type $A$ words and
their unitary half-twist extensions, prove uniform recurrences
in the run lengths and obtain equal normalized multiplicities
at every field size for open Coxeter words with independent
powers at up to two generators.
In rank two we prove the split type $A_2$ trace conjecture of
Digne, Michel and Rouquier and classify the positive braids
whose even and odd cohomologies have disjoint constituents.
\end{abstract}

\section{Introduction}\label{intro}

For a connected reductive group with Frobenius $F$, a point of
a Deligne--Lusztig variety is a flag in a prescribed position
with respect to its image under $F$ \cite{DL}. One can insert
intermediate flags and prescribe the position of each successive
pair. A simple reflection then requires a change in one panel.
We call this step open. Closing the step allows the two flags
to coincide. A word of open steps defines a positive braid,
and a choice of closed steps specifies a partial compactification.
Lusztig's calculations for Coxeter elements and for the longest
element \cite{LusCox,Luslongest} exhibit striking constraints on
the degrees and the Frobenius eigenvalues of the irreducible
constituents. The positive braid construction of Digne, Michel
and Rouquier \cite{DMR} places these examples in a single
framework. Their weighted character formula gives an alternating
sum in each weight. Determining where the individual copies
occur requires information about the maps in localization.
For the general linear group Orlik \cite[\S\S3, 7--8]{Orlik}
studied the complexes of restrictions to compactified
subwords. In particular \cite[Theorem~8.4]{Orlik} treats the
two lowest and the two highest Tate indices of that complex.
In the present comparison we will need the two gradings
on the actual maps, both with prescribed closed positions
and after changing the Frobenius.

The Ennola isometry of Brou\'e, Malle and Michel
\cite[Theorem~3.3 and its type $A$ proof]{BMM} relates
the split and unitary inductions on virtual characters and
preserves partition labels up to sign.
There are two relevant predictions in \cite{DMR}.
When the longest element is central, Conjecture~3.3.26
predicts a translation by its positive braid lift, with
an Ennola permutation of unipotent characters. Proposition~3.3.27
there proves the alternating version. In type $A$ of rank
at least two the longest element is noncentral. We compare
the split and unitary Frobenius maps across this lift.
For split type $A_2$, \cite[Conjecture~4.2.7]{DMR} predicts
the entire middle-character polynomial from a Hecke trace
and one shift. We prove this formula for every positive
braid, using the split and twisted starting values of
\cite[Theorems~4.2.4 and~4.2.9]{DMR}.

One setting in which the maps are strongly constrained is
the disjointness problem of Brou\'e, Malle and Michel
\cite{BMM,BM97,DMEnd,PDM}. Bonnaf\'e, Dudas and Rouquier
\cite{BDR} proved invariance under braid conjugacy and
identified the cohomological translation by a full twist.
The categorical treatment of Eteve
\cite{EteveFM,EteveGeneric,Eteve} compares traces with
equivariant kernels. For the non-extendable periodic elements
of \cite[Theorem~85.1]{BZhang}, B.~Zhang gives disjointness
and a field-independent degree calculation under the hypotheses
of part~(iii). In particular \cite[Proposition~90.1, Corollary~90.2
and \S90.2]{BZhang} constructs complexes over function fields
and uses disjointness to control their specialization.
For elliptic classes the comparison with positivity uses
Lusztig's trace polynomials \cite{LusPos}, the classification
and partition criteria in \cite{ZClass,ZPart}, and the
ordinary flag test of \cite{ZDisjoint}. The scalar action of
Frobenius and the comparison at the longest unitary word used
here are given in \cite{ZConcentration}. For successive
relative inductions the single-cycle degrees in
\cite{ZDegrees} lead to the formulas for repeated cycles
and parity overlap in \cite{ZRepeated}. In this paper
the independently varying lengths refer to consecutive
occurrences of individual simple reflections. The distinction between
an arbitrary word and a minimum-length representative matters
already for several successive changes of the same panel.
The recurrence of \cite[Proposition~3.3.17]{DMR} treats
$s^k b$ under the braid identity $bF(s)=sb$. Here the
surrounding word can be arbitrary and several lengths can
vary at the same time.

A second source of structure is the categorification of the
Hecke algebra by bimodules and the braid action by Rouquier
complexes \cite{Soergel,Rouq,EW,EKdiagrams}. The two geometric
realizations of Bezrukavnikov and Yun \cite{BY} put polynomial
degree in different cohomological gradings. We use both,
together with the tilting argument of \cite{Etevetilt}.
The twist of a trace by the grading automorphism occurs in
quantum annular homology \cite{BPW}. Gorsky, Hogancamp and
Wedrich \cite{GHW} computed derived traces and gave a reduction
of trace objects to the unit in type $A$. The half-twist
centralizer of Elias and Hogancamp \cite{EHcentral} acts
on the polynomial ring by the longest permutation. Combining
this action with the inverse transpose in the unitary
Frobenius accounts for a change of sign in the parameter.
For two individual partitions we use the path algebra
representation of the bimodule category \cite{MMV}. Its
covering by intervals allows one to test specialization on
the entire cochain complex.

Here is the comparison and the uniformity statement.
For $n$ strands consider the split group $\mathrm{GL}_n(q)$
and the unitary group $\mathrm{GU}_n(q)$, with signs $+$ and
$-$ respectively. For a word $b$ let $m_\lambda^\pm(b;i,j)$
be the multiplicity of the unipotent representation labelled by
a partition $\lambda$ of $n$ in cohomological degree $i$ and
weight $j$ of its compactly supported cohomology. We use
$F^*$ on the split side and $(F^2)^*$ on the unitary side, so
the absolute values in weight $j$ are $q^{j/2}$ and $q^j$.
Put $N=\binom n2$, write $\lambda'$ for the transposed diagram,
and set
\[
 n(\lambda)=\sum_{i\ge1}(i-1)\lambda_i,\qquad
 d_\lambda=N+n(\lambda'),\qquad k_\lambda=d_\lambda-n(\lambda).
\]
Write $\Delta$ for the positive lift of the longest permutation.
To compare the two tables, record as the coefficient of $z^hu^e$
in $P_\lambda^+(b)$ and $P_\lambda^-(b)$, respectively,
\[
 m_\lambda^+(b;h+2e,2e),\qquad
 m_\lambda^-(b\Delta;h+2e+d_\lambda,2e+k_\lambda).
\]
A run of length $k$ is the word $s^k$ for one fixed simple
reflection $s$, with length zero giving the empty word. A
Coxeter word uses each simple reflection exactly once. Its
end generators are the transpositions of positions $1,2$ and
$n-1,n$, regardless of where they occur in the word. A hook
is a partition $(n-a,1^a)$ with $0\le a<n$.

\begin{theorem}\leavevmode\label{summaryV}
The following hold with characteristic-zero coefficients.
\begin{enumerate}
\item For a fixed word with any prescribed closed steps, the two
normalized polynomials are the specializations at $q$ and $-q$
of the cohomology dimensions of a single complex of free
modules over a localization of $\mathbb Q[t]$. They exhaust
the two tables. Outside a finite set of prime powers they
coincide with the same generic polynomial.
\item Insert $m$ open runs into fixed positions of fixed words.
The same finite-exception conclusion holds simultaneously
for all their lengths. At every field size the generating
series in the lengths $k_1,\ldots,k_m$ has denominator dividing
\[
          \prod_{a=1}^m (1-x_a^\delta z^\delta)
                          (1-x_a^\delta u^\delta),
\]
where $x_a$ records $k_a$, and $\delta=1$ for open words
and $\delta=2$ in general. If the entire word consists of
at most $m$ open runs the exceptional set and recurrence
thresholds can also be taken independent of $n$.
\item For open words there are no exceptions for the partitions
$(n-1,1)$ and $(2,1^{n-2})$ for $n\ge3$, or for any
partition on at most four strands. In every rank there
are no exceptions for any partition when a Coxeter word
in any order has at most two distinct generators raised
to independent positive powers. If these generators are
the ends and $n\ge5$, each label occurs in at most one
degree at any fixed weight.
\item In split type $A_2$ the middle unipotent character satisfies
\cite[Conjecture~4.2.7]{DMR} for every positive braid. Its
entire polynomial for the unitary word with the additional
longest lift is obtained by adding four to the degree and
three to the weight.
\end{enumerate}
\end{theorem}

Section~\ref{prelim} specifies the geometric and algebraic
inputs. Sections~\ref{num:section}--\ref{rep:section} give
the closed correspondence formula, the calculation on the
full-weight diagonal and the two maps for a repeated panel.
Section~\ref{two:section} classifies positive words whose even
and odd cohomologies have disjoint constituents in irreducible
rank two and proves the fourth assertion.
Section~\ref{half:section} constructs the comparison
complex and proves the first assertion of Theorem~\ref{summaryV}.
Sections~\ref{half:terminalsection}--\ref{half:widthsection}
describe its extreme degrees, its dualities and its support.
Sections~\ref{va:section} and~\ref{runs:section} prove the second
assertion. Section~\ref{half:twosection} treats the next weights
for words with repeated letters. The signed words and path
algebras in Sections~\ref{signed:section}--\ref{half:foursec}
and the powered Coxeter words in
Sections~\ref{va:ends}--\ref{adj:section}
give the remaining specializations. For two powers the
last step is a comparison of the two outgoing ranks at
a face with two equalities. We treat hooks first, then
separated sites and finally adjacent ones. In the last
case two different inductions from $n-1$ strands account
for a four-dimensional intersection.

\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent{\small\emph{Accompanying archive.} \texttt{Positive\_galleries\_checks.zip}.\par}
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Preliminary}\label{prelim}

\subsection{Flags, words and the rational structure}
Unless specified otherwise,
\(G\) is connected reductive over
\(\overline{\mathbb F}_q\), \(F\) is the Frobenius of
an \(\mathbb F_q\)-form and \(\Gamma=G^F\).
Choose an \(F\)-stable Borel subgroup \(B\) and an \(F\)-stable
maximal torus \(T\subset B\). Write \(U\) for the unipotent
radical of \(B\), \(\mathcal B=G/B\) for the flag variety,
\(W=N_G(T)/T\), \(S\) for the set of simple reflections,
\(\ell(w)\) for the length, and \(N=\dim\mathcal B\) for the
number of positive roots. A dot over a Weyl element denotes a
representative in \(N_G(T)\). The action on \(W\) induced by
\(F\) is written \(\theta\). For two flags represented by
\(gB,hB\) the relative position is \(w\) when
\(g^{-1}h\in B\dot w B\). This is well defined by Bruhat
decomposition. We use the conventions and the elementary
structure theory in \cite{Springer,GP,Bjorner}.

The Bruhat order \(x\le w\) means that a reduced expression
for \(w\) contains a reduced expression for \(x\) as a
subword. Equivalently \(B\dot xB\subseteq\overline{B\dot wB}\).
The set of second flags in position \(w\) from a fixed first
flag is an affine space of dimension \(\ell(w)\). In a product
of positions with additive lengths the intermediate flags are
uniquely recovered from the two ends. Indeed the multiplication
of the corresponding root subgroups in the order of a reduced
expression is the affine coordinate isomorphism onto the cell.
The flags which may differ at just one step of type \(s\)
form the projective line called an \(s\)-panel.
For \(I\subseteq S\), \(W_I\) is generated by \(I\) and
\(P_I=BW_IB\) is the corresponding parabolic subgroup, with
Levi subgroup \(L_I\) containing \(T\) and unipotent radical
\(U_I\). In formulas for a Poincar\'e polynomial we write
\(P_I(z)=\sum_{x\in W_I}z^{\ell(x)}\) with its argument.

The Artin braid group has one generator \(\mathbf s\) for
each \(s\in S\) and the alternating relations of length
\({\rm ord}(st)\) for \(s\ne t\). Its positive monoid uses the
same presentation without inverses. The positive lift
\(\mathbf w\) of \(w\) uses any reduced expression, by the
word theorem. Write \(\Delta=\mathbf w_0\) for the lift of
the longest element, \(\pi=\Delta^2\), and
\(\beta\) for the projection to \(W\). They are the half
twist, full twist and underlying Weyl element in the
terminology used below. A positive word \(\mathbf b\) has
length \(L\) given by its number of letters, which need not
equal \(\ell(\beta(\mathbf b))\).
Products of kernels and lists of steps are written in
chronological order. In explicit signed permutations the
rightmost map acts first on a vector.

For \(\mathbf b=\mathbf s_1\cdots\mathbf s_L\), the gallery
\(X_F(\mathbf b)\) is the locally closed subvariety of
\(\mathcal B^{L+1}\) on which
\(B_L=F(B_0)\) and
\(\operatorname{pos}(B_{i-1},B_i)=s_i\).
A closed step, occasionally underlined, replaces its last
condition by \(\operatorname{pos}(B_{i-1},B_i)\le s_i\).
A cut is an index at which equality of the flags is allowed.
An actual equality identifies the corresponding closed
subvariety with the gallery with that letter deleted.
The empty word gives \(\mathcal B^F\).
The action of \(\Gamma\) on all flags simultaneously
preserves each condition. For open steps the reduced-cell
isomorphism gives the braid relations on galleries and
identifies \(X_F(\mathbf w)\) with
\(\{A\in\mathcal B:\operatorname{pos}(A,F(A))=w\}\).
We omit the subscript when \(F\) is clear.
These are the gallery conventions of \cite{DL,DMR,PDM}.

\subsection{Cohomology and disjointness}
All varieties in cohomology are taken over the algebraic
closure. Put \(K=\overline{\mathbb Q}_\ell\) with
\(\ell\nmid q\). We use compact supports unless indicated
otherwise. A shift \([a]\) on a complex means
\(H^i(C[a])=H^{i+a}(C)\). Take a positive integer \(f\) such
that \(F^f\) is split and fixes all step types. Put
\(Q=q^f\) and \(\Phi=(F^f)^*\). The Tate twist \(K(-1)\)
has eigenvalue \(Q\). A weight \(j\) means the absolute
value \(Q^{j/2}\) at a complex embedding of the eigenvalues.
For the standard unitary form with \(f=2\) this is \(q^j\).
Taking a further power has no effect on the weight. It does
not change the finite group acting on the variety. In a
relative calculation one may need to take a further common
power to fix the chosen lifts.

Here are the cohomological facts we use
\cite{Milne,DeligneWeilII,DeligneCycles,BBDperverse}.
For an open set and its closed complement, extension by zero
on the open set, the constant sheaf on the whole space and
the constant sheaf on the closed set form a triangle in that
order. Applying compactly supported cohomology gives the
localization sequence. A finite stratification by successive
closed unions gives the corresponding filtration and spectral
sequence. Products use the K\"unneth isomorphism, with the sign
\((-1)^{ab}\) for interchanging classes in degrees \(a,b\).
Finite universal homeomorphisms induce equivalences on the
\'etale sites. Smooth and proper base change and the
projection formula are used with their usual derived
interpretations. For a smooth variety of pure dimension \(d\),
the dualizing complex is \(K[2d](d)\).
In particular \(H_c^{2d-i}(X)\simeq H^i(X)^\vee(-d)\).
Smooth proper cohomology in degree \(j\) is pure of weight
\(j\), and on an arbitrary variety \(H_c^i\) has weights at
most \(i\). Taking a generalized eigenspace is exact on finite
dimensional spaces, so one can work one weight at a time in
all the sequences used below. Purity by itself does not
exclude a Jordan block.

For a simple \(\Gamma\)-module \(\rho\) we use
\[
 m_\rho(X;i,j)=
 \dim_K \operatorname{Hom}_\Gamma
       (\rho,\operatorname{Gr}^W_j H_c^i(X,K)),\qquad
 P_\rho(X;z,t)=\sum_{i,j}m_\rho(X;i,j)z^it^j .
\]
Here \(\operatorname{Gr}^W_j\) is the weight-graded piece,
equivalently the sum of generalized eigenspaces of weight
\(j\) over \(K\). The coefficient \(\rho\) carries trivial
Frobenius action. We call \((i,j)\) a bidegree. In some
formulas for split groups we instead use a variable for the
Tate exponent \(j/2\), stating the change explicitly.
The ordinary character pairing is denoted by
\(\langle\, ,\,\rangle_\Gamma\). The virtual character
\(R_X=\sum_i(-1)^i[H_c^i(X)]\) will be written \(R_w\)
for \(X(w)\). An irreducible is unipotent when it has
nonzero pairing with some \(R_w\). Every irreducible constituent
of the cohomology of an open gallery is unipotent
\cite[Proposition~3.3.10(i)]{DMR}. Stratifying each closed
step into equality and strict change gives the same
conclusion for galleries with closed steps. In particular, one can detect
the labels using finitely many ordinary words.

Two representations are disjoint if they have no common
simple constituent. For a gallery, degree disjointness means
disjointness of \(H_c^i\) and \(H_c^l\) for every \(i\ne l\).
Parity disjointness compares the sum over even \(i\) to the
sum over odd \(i\). Dual parity disjointness takes the linear
dual of the second sum. These definitions concern
\(\Gamma\)-modules after forgetting Frobenius.
If \(E_\rho,O_\rho\) count copies in the two parities, then
\begin{equation}\label{pre:defect}
 \dim\operatorname{End}_\Gamma(H_c^\bullet(X))
       -\langle R_X,R_X\rangle_\Gamma
                    =4\sum_\rho E_\rho O_\rho .
\end{equation}
Indeed the first term is \(\sum_\rho(E_\rho+O_\rho)^2\)
and the second is \(\sum_\rho(E_\rho-O_\rho)^2\) by
semisimplicity. For an ordinary position the second term is
\(|C_W(w\theta)|\) by Deligne--Lusztig orthogonality
\cite{DL}. Here
\(C_W(w\theta)=\{x\in W:xw=w\theta(x)\}\).

\subsection{Hecke algebras, characters and induction}

The equal-parameter algebra \(\mathcal H_v(W)\) is free with
basis \(T_w\), multiplication \(T_aT_b=T_{ab}\) in additive
length and \((T_s-v)(T_s+1)=0\). In unequal parameters the
corresponding \(v_s\) are constant on conjugacy classes of
simple reflections. We use the ordinary split semisimple
deformation of a finite Weyl group algebra and its parabolic
subalgebras at positive real parameters
\cite{GP,MathasHecke,GeckMalle}. For example the functional
taking the coefficient of \(T_1\) gives a positive definite
form \((h,k)\mapsto[T_1](h^*k)\) with
\(T_w^*=T_{w^{-1}}\) and conjugation of scalars.
The \(T_w\) are orthogonal and their squared norms are
products of positive parameters. This follows by the simple
multiplication rule. Left multiplication is a faithful
star representation, giving semisimplicity. Specht
labelling and parabolic multiplicities transport from
parameter one. At other parameters we specify the
semisimplicity test separately.

The valuation \(a_\rho\) and degree \(A_\rho\) of a unipotent
label refer to the smallest and largest exponents with
nonzero coefficients in its generic degree, the polynomial
giving \(\dim\rho\) as a function of the defining field
size \cite{LusChars,GeckMalle}. For an ordinary word the
weighted virtual character is the polynomial with
coefficient \(\sum_i(-1)^i[\operatorname{Gr}^W_j H_c^i]\)
at \(v^{j/2}\). The formula of
\cite[Corollary~3.3.8]{DMR} expresses this polynomial in
orthonormal almost characters by traces of products of
\(T_s\) for open steps, \(1+T_s\) for closed steps and the
operator for \(\theta\) at the end. The almost character for
a \(\theta\)-stable simple \(E\) with a chosen extension
\(\widetilde E\) is
\[
  R_{\widetilde E}=
      |W|^{-1}\sum_{w\in W}
         \overline{\operatorname{Tr}(w\theta\mid\widetilde E)}
                 R_w .
\]
We use real extensions for involutions. The corresponding
trace conventions in higher order are fixed by the above
pairing. The uniform projection is orthogonal projection
onto the span of the \(R_w\). 
For an \(F\)-stable parabolic the ordinary Harish--Chandra
induction of a representation of \(L_I^F\) is inflation to
\(P_I^F\) followed by group induction. Its adjoint is
\(U_I^F\)-invariants. Both are exact in our coefficients.

\subsection{Partitions and characters}

We use the following notation from \cite{JamesKerber,Macdonald,FH}.
For a partition \(\lambda=(\lambda_1,\lambda_2,\ldots)\) let
\(|\lambda|=\sum\lambda_i\), \(\ell(\lambda)\) be its number
of positive parts and \(\lambda'_j=\#\{i:\lambda_i\ge j\}\).
The diagram has boxes \((i,j)\) with \(1\le j\le\lambda_i\),
of content \(j-i\). We put \(n(\lambda)=\sum(i-1)\lambda_i\).
An empty partition has size and length zero.
A skew shape \(\lambda/\mu\) is the difference of nested
diagrams. A horizontal strip has at most one box in each
column, a vertical strip at most one in each row. A rim
hook is a connected skew shape with no square of four
boxes. Standard tableaux use each number from one to the
size once and increase along rows and columns.
Semistandard tableaux increase weakly along rows and
strictly down columns.

Let \(s_\lambda,s_{\lambda/\mu},h_i,e_i,p_i\) denote Schur,
skew Schur, complete, elementary and power-sum symmetric
functions. The Hall inner product makes the \(s_\lambda\)
orthonormal. The coefficient \(c^\lambda_{\mu_1,\ldots,\mu_l}\)
of \(s_\lambda\) in \(\prod s_{\mu_i}\) is the corresponding
Littlewood--Richardson multiplicity for induction from a
Young subgroup. In the two-factor rule it counts semistandard
fillings of \(\lambda/\mu_1\) of content \(\mu_2\) whose
reading word, right to left in successive rows from the
top, has at least as many \(j\)'s as \(j+1\)'s at every
prefix. In particular multiplication by \(h_i\) or \(e_i\)
adds respectively a horizontal or a vertical strip of
size \(i\). The Kostka number
\(K_{\lambda,\alpha}=\langle s_\lambda,\prod_i h_{\alpha_i}\rangle\)
counts semistandard tableaux of content \(\alpha\).
For a partition \(\alpha\) of the same size this is
positive exactly when
\(\sum_{i\le j}\lambda_i\ge\sum_{i\le j}\alpha_i\)
for every \(j\). The coefficients of \(p_\nu=\prod_i p_{\nu_i}\)
in the Schur basis are the ordinary character values on
cycle type \(\nu\). We denote a simple module by \(S^\lambda\)
and add the parameter as subscript for its Hecke deformation.
On \({\rm GL}_n(q)\) and \({\rm GU}_n(q)\) we use the
unipotent labels \(\lambda\vdash n\) with \((n)\) trivial
and \((1^n)\) Steinberg \cite{LSunitary,DVV}.

\subsection{Pairs of flags, scalar actions and first occurrence}

Use $\delta=f$ for the power in $\Phi$. Write $C(\mathbf s)$
for the fully closed gallery of type $\mathbf s$ and
$X(\mathbf s;J)$ when the indices in $J$ are required to be
open. A closed gallery is smooth projective of dimension the
number of steps. This follows from the iterated projective-line
correspondence and transversality to the Frobenius graph.
All equality intersections have the same description with
the indicated steps deleted. The open gallery is smooth of
the same dimension.

We recall the following results of
\cite[Theorem~5.1 and Lemmas~5.2--5.3]{ZConcentration},
including the conventions needed for intersection numbers.
For closed galleries of types $(s_1,\ldots,s_a)$ and
$(t_1,\ldots,t_b)$ read their product by first varying the
first flag, then the second, with the other flag held fixed.
The list of positions $x_0,\ldots,x_{a+b}$ is admissible if
\[
 \begin{aligned}
 x_i&\in\{x_{i-1},s_i x_{i-1}\} &&(1\le i\le a),\\
 x_{a+j}&\in\{x_{a+j-1},x_{a+j-1}t_j\} &&(1\le j\le b),\\
 x_{a+b}&=\theta(x_0).
 \end{aligned}
\]
The dimension of its stratum is the number of choices of
the longer position. The reduced closures in codimension $d$
give a basis of the diagonal $\Gamma$-invariants in degree $2d$
on the product. The odd invariant groups vanish. The proof uses
Lang's torsor \cite{Lang} and the following cancellation.
On a torsor under a split torus the ordinary cohomology is that
of the base tensored with the exterior cohomology of the torus
if the character Chern classes vanish. One obtains the formula
one coordinate at a time by the Gysin sequence. For equivariant
statements with a finite group one averages the lifts of the
exterior generators. An affine-space factor in a torsor under
a Borel subgroup does not change ordinary cohomology. The two
flag torsors in the comparison of a pair transport character
classes by simple reflections at strict steps. Imposing the
last flag kills these classes since the difference of $q$
times a diagram isometry and a Weyl group isometry is invertible.
We also use the cycle class map, compatibility with proper
pushforward and refined intersection, and the projection
formula \cite{DeligneCycles,Fulton}. For a smooth projective
variety of dimension $d$ we use hard Lefschetz
\cite{DeligneWeilII}, in particular injectivity of multiplication
by an ample class below degree $d$. For perfect complexes
on such a variety, Riemann--Roch computes the coherent Euler
characteristic as the degree of the top component of the Chern
character times the Todd class of the tangent bundle
\cite[Chapter~18]{Fulton}. The Chern character is multiplicative
for the derived tensor product. Localization for Chow groups
makes restriction to the complement of a closed set of
codimension greater than $c$ injective in codimension $c$.

Resolve the strict conditions by replacing a subset of them
by equalities and closing the rest. The differentials are
alternating restrictions, the sign for a new equality being
$(-1)$ to the number of previously imposed equalities to
its left. At a fixed degree $j$ of the closed galleries,
cohomology of this row in cochain degree $h$ is
$\operatorname{Gr}^W_j H_c^{h+j}$ of the given gallery.
Indeed purity of the closed intersections forces all differentials
after the first to vanish. A further conclusion of
\cite[Theorem~5.1]{ZConcentration} is that on a given label
$\rho$ the actual action in weight $j$ is the scalar
$\zeta_\rho Q^{j/2}$, with $\zeta_\rho$ fixed by the label
and with the weight parity fixed as well. This includes
semisimplicity.

For a unipotent label $\rho$ let $m=m_\rho$ be its smallest
length of occurrence on a strict word.
The first occurrence theorem
\cite[Proposition~3.3.21(i)--(iii)]{DMR} gives reduction,
the unique twisted class and concentration on these words.
By
\cite[Lemma~6.2 and Theorem~6.3]{ZConcentration} this is also
the first length of nonzero ordinary Euler coefficient and
is unchanged on taking the dual. The shortest words are
reduced and their positions lie in one twisted class
$\mathcal M_\rho$, where $w$ and $x^{-1}w\theta(x)$ are
twisted conjugates. On these words the label is concentrated
in degree and weight $m$, with unchanged multiplicity on
closing every step. For a strict word $\mathbf b$ of length $L$ put
\[
 D=\min_{w\in\mathcal M_\rho}
        \ell_R\bigl(\beta(\mathbf b)w^{-1}\bigr),
\]
where $\ell_R$ is minimum length in all reflections.
Any occurrence in bidegree $(i,j)$ satisfies
\[
 m\le j\le2L-m,\qquad j\equiv m\pmod 2,\qquad
 \max(L,j)\le i\le L+(j-m)/2,\qquad D\le2i-L-j .
\]
On a contributing path of strict pairs with a shortest
dual position, $2i-L-j$ counts stationary steps. If it
is zero, the two words project to the same twisted class.

We spell out a consequence of the minimum length theorem
\cite[Theorem~3.1(1)]{HN}. A strict word longer than the
minimum of its twisted class can be changed by braid moves
and twisted cyclic shifts into a word containing a square.
For a nonreduced word, take its first nonreduced prefix.
The last letter is a descent of the preceding prefix, so one
can end a reduced expression for that prefix with this same
letter. For a reduced word use the nonincreasing chain of
moves $w\mapsto sw\theta(s)$ of \cite{HN}, taking their
automorphism to be $\theta^{-1}$ in the convention
$\delta(x)wx^{-1}$. For a nonstationary move of equal length
there must be a left descent $s$ or a right descent
$\theta(s)$. Indeed if both were ascents, exchange for the
right descent of $sw$ would have to remove the initial $s$,
since deleting a letter of $w$ contradicts the right ascent.
Thus the move would be stationary. The descent permits the
required twisted cyclic shift or its inverse. At the first
strict decrease a length-additive expression $s\,v\,\theta(s)$
rotates to $v\,\theta(s)^2$. All these operations preserve
the cohomology by the braid and rotation isomorphisms of
\cite{DMR,BDR}.

\subsection{Braid comparisons and the two forms of type A}

For $b^*$ the reverse of a word, set
\[
 S_\rho=4N-2A_\rho,\quad k_\rho=2N-a_\rho-A_\rho,\qquad
 V_\rho^i(b)=\operatorname{Hom}_\Gamma(\rho,H_c^i(X_F(b),K)).
\]
Here $N=\dim\mathcal B$. We use
\cite[Theorem~7.1]{ZConcentration}, which retains the Weil
action in the full-twist and complement results of \cite{BDR}.
It gives
\[
 V_\rho^{i+S_\rho}(\pi b)\simeq V_\rho^i(b)(-k_\rho),\qquad
 V_\rho^i(c)\simeq
   \bigl(V_{\rho^\vee}^{mS_\rho-i}(b^*)\bigr)^\vee(-mk_\rho)
                       \quad(bc=\pi^m).
\]
Closed steps are permitted in the first formula. The second
uses ordinary positive braids. Twisted braid conjugacy of
positive braids preserves the $\Phi$-modules.

In the ordinary flag comparison
\cite[Theorem~3.1]{ZDisjoint}, if for all $x\in W$
\[
       xw\le w\theta(x),\qquad
       \theta(x)w^{-1}\le w^{-1}x
       \quad\Longrightarrow\quad xw=w\theta(x),
\]
then the cohomological degrees of $X_F(w)$ are disjoint.
The support test of \cite[Lemmas~3.3.6--3.3.8]{Eteve}
and the criterion of \cite[Lemma~3.1.11]{Eteve} apply in
particular to a bipartite split Coxeter element for which
$w+w^{-1}$ has a strictly dominant eigenvector in the real
reflection space. In type $A$ the diagram involution $s_i\mapsto s_{n-i}$
is conjugation by $w_0$. With the diagram involution, appending $\Delta$
to a split word gives the same comparison of positions
after cancelling the common right factor
\cite[Proposition~8.1]{ZConcentration}. In this argument
$D_x$ denotes extension by zero from the orbit of position
$x$, shifted by $\ell(x)$ for convolution without a global
shift. The corresponding direct image for $x^{-1}$ is
inverse to it up to Tate twist. This is the standard and
costandard kernel identity of \cite{BDR}.

For the two forms write $F_+$ for entrywise $q$th power,
and $F_-$ for this power followed by inverse transpose and
conjugation by the antidiagonal permutation matrix. The
operator on cohomology uses $f=1,2$, respectively. Let
$\rho_\lambda^\pm$ be the unipotent irreducibles,
$\chi_\lambda$ the ordinary symmetric group characters,
and $f^\lambda=\chi_\lambda(1)$. The character formulas
\cite{LSunitary,DVV} and \cite[Lemma~8.2]{ZConcentration} give
\[
 R_w^+=\sum_\lambda\chi_\lambda(w)\rho_\lambda^+,\qquad
 R_w^-=\sum_\lambda(-1)^{d_\lambda}
             \chi_\lambda(ww_0)\rho_\lambda^- ,
 \quad d_\lambda=N+n(\lambda').
\]
The preservation of the partition label is consistent with
the virtual Ennola isometry in \cite[Theorem~3.3]{BMM}.
The labels are self-dual. Their generic degrees have
$a_\lambda=n(\lambda)$ and $A_\lambda=N-n(\lambda')$
by the hook formula. The split empty word and the unitary
$\Delta$ contain every respective label $f^\lambda$ times,
in bidegrees $(0,0)$ and $(d_\lambda,d_\lambda-a_\lambda)$.
We also use the scalar normalizations and the rank-two
tables of \cite[Corollary~3.3.4, \S3.3.5 and \S4]{DMR}.
By \cite[Propositions~3.3.14--3.3.15]{DMR}
the trivial and Steinberg parts on a strict word occur once
in bidegrees $(2L,2L)$ and $(L,0)$. Under $bF(s)=sb$
the graded character of $s^k b$ is a sum
$z^k A+(z^2T)^k B$ with $A,B$ independent of $k$, where
$z$ records ordinary degree and $T$ half the weight
\cite[Proposition~3.3.17]{DMR}.

\subsection{Bimodules, geometry and the braid action}

We specify the results about categories used below. A graded
bimodule has commuting left and right polynomial actions and
morphisms are homogeneous bimodule maps. For a reflection
$s$ write $R^s$ for the fixed polynomials in
$R=K[x_1,\ldots,x_n]$. A Bott--Samelson bimodule is a tensor
product over $R$ of the bimodules $R\otimes_{R^s}R$. We
admit finite sums, grading shifts and idempotent images.
The grading of each $x_i$ is one. Categorification and the
character theorem \cite{Soergel,EW,EHfull},
\cite[Theorem~1.1]{EWHodge} identify the
indecomposables up to shift with Weyl group elements, with
scalar endomorphisms in degree zero. In the convention with
Hecke relation $(T_s+1)(T_s-v)=0$ the character of the
unshifted simple bimodule is $1+T_s$, and an upward shift by
one multiplies the character by $v$. Characters of reduced
top summands are the correspondingly normalized
Kazhdan--Lusztig basis. In the geometric description these
are the intersection complexes with constant open stalk
in degree zero \cite{KLgeometry}. The grading used here is
half the geometric grading. This accounts for the change of
variable from the convention of \cite{EHfull}.

A Rouquier complex for a simple positive crossing has this
bimodule in degree zero and $R$ in degree one, with differential
multiplication. The braid relations hold up to homotopy.
For the half twist, commuting past a bimodule acts on
polynomials by the longest permutation and on the simple
objects and multiplications by reversal of the nodes
\cite[Theorem~3.26 and Remark~3.27]{EHcentral}.
These commutations are natural and multiplicative.
For a parabolic block of $k$ strands let $L_k$ denote
$R\otimes_{R^{S_k}}R$. The ordinary bimodule
$L_k B_{s_k} L_k$ on $k+1$ strands, where
$B_{s_k}=R\otimes_{R^{s_k}}R$, decomposes into shifts of
$L_{k+1}$ and $L_k$. Compare \cite[Lemma~8.13]{GHW}.
For the precise grading put
$p_k=\sum_{w\in S_k}T_w$ and $P_k=\sum_{w\in S_k}v^{\ell(w)}$,
including $P_0=1$. The longest parabolic element has smooth
Schubert variety, so $p_k$ is the character of $L_k$. One has
\[
 p_k(1+T_k)p_k=P_{k-1}p_{k+1}+(P_k-P_{k-1})p_k .
\]
In fact $p_k^2=P_k p_k$. In the other term write the left
$S_k$ as shortest representatives times $S_{k-1}$.
The latter group commutes with $s_k$. Each product of a
representative, $s_k$ and a member of $S_k$ is length
additive, since after the first two factors the first $k$
values are increasing. These products run once through
$S_{k+1}\setminus S_k$. This gives
$p_k T_k p_k=P_{k-1}(p_{k+1}-p_k)$. Both coefficients
in the displayed character identity are nonnegative
polynomials, proving the decomposition by categorification.
We use the diagrammatic presentation of the category in
\cite[Theorem~1]{EKdiagrams} and its action on the algebra
of a doubled path in \cite[\S\S6.3--6.4]{MMV}.
In this action the generator at a vertex is represented
by the projective bimodule through that vertex, with dots
given by multiplication and its adjoint. The path relations,
gradings and scalar normalizations used here are given at
their application below.

For clarity about the two geometric realizations, equivariant
hypercohomology of the closed simple correspondence is
$R\otimes_{R^s}R$. It carries convolution to tensor product
and identifies the even geometric morphisms with the graded
bimodule maps on the category generated by these kernels
\cite[Propositions~3.1.6, 3.2.1, 3.2.3 and 3.2.5]{BY}.
The second realization uses the space $G/U$ over $G/B$,
where $U$ is the unipotent radical. The completed torus
monodromy algebra in characteristic zero has logarithmic
generators, and free-monodromic tiltings are objects with
both a standard and a costandard filtration in this completion.
Their convolution remains tilting. The monoidal functor of
\cite[\S\S4.3--4.6 and Theorem~5.2.1]{BY} identifies the
simple tilting generators with the same bimodules and
their Frobenius-finite morphisms with polynomial arrows.
A degree-$d$ arrow then has Frobenius weight $-2d$ in
ordinary morphism degree zero. The exactness statements
for the trace of such objects use
\cite[Lemma~3.2.2 and Theorem~3.2.4]{Etevetilt}.
We specify the initial and final shifts and the torus
actions in Section~\ref{half:reciprocitysection}. On the
combinatorial side we use Quillen's Theorem~A
\cite{QuillenA} in its poset form. An order-preserving map
induces a homotopy equivalence if every lower fibre over a
principal ideal has contractible order complex. The version
for upper fibres follows by reversing the orders.

\subsection{The algebra of simultaneous specialization}
\label{runs:algebra}

Over a field, submodules of a finite free polynomial module
admit finite Gr\"obner bases for any monomial order.
A leading monomial includes its basis index. Monomials outside
the leading submodule give a basis of the quotient. Syzygies
and presentations can be obtained by elimination
\cite{Eisenbud}. We recall why the algorithmic assertions used
below hold. An increasing chain of monomial submodules
stabilizes by the ascending chain condition. Divide leading
terms whenever possible. For two leading terms in the same
component, cancel them at their least common multiple and
adjoin the remainder if nonzero. Each adjunction enlarges
the leading submodule, so this process terminates. The final
list is a basis in the stated sense. Indeed, in an expression
for a module element minimize the largest monomial among
the summands, then the number of summands giving it. If
these leading terms cancel, a pair cancellation at a common
multiple replaces one of them by strictly smaller terms and
combines the other coefficients, contradicting minimality.
Division now gives the asserted spanning and independence.
To obtain the kernel of a map with given relation submodule
in the target, take the module generated by its graph and
the target relations in the direct sum. Eliminate the target
components first. The remaining basis in the source gives
the inverse image of the relation submodule. These arguments
also compute presentations over a quotient of a polynomial
ring by including the defining relations in every component.

\section{A formula in integers for the actual spectrum}
\label{num:section}

The terms of a restriction complex do not determine the
dimensions of its homology. Here we obtain the missing ranks
from intersections of cycles on pairs and triples of closed
galleries. The construction uses the orbits of flags, the
field size and the finite group. It applies to arbitrary
sets of closed steps.
Use the notation of Section~\ref{prelim}. Fix an embedding of
the algebraic numbers needed below into \(K\). All tests of
absolute values refer to a complex embedding. Put
\[
 P_\rho(X;z,t)=\sum_{i,j}
 \dim\operatorname{Hom}_\Gamma(\rho,\operatorname{Gr}^W_j H_c^i(X,K))
          z^i t^j .
\]
If an eigenvalue is needed as well, retain the eigenvalue in
place of its weight. In that convention the second grading takes
values in the group algebra of the multiplicative group of
algebraic numbers. In particular tensor products use multiplication
of eigenvalues. We first specify the integer data in the formula.

\subsection{Closed correspondences}
For a list of closed galleries \(C_a\) let \(n_a=\dim C_a\).
Keep copies separate even when their words agree. For \(a,b\)
make a list \(\mathcal L_{ba}\) consisting of the closures of
the admissible pair strata in \(C_a\times C_b\) of dimension
\(n_b\). Give each its reduced structure. A member \(Z\) has
codimension \(n_a\) and is directed from \(a\) to \(b\). In
particular a transpose graph of a map from \(C_b\) to \(C_a\)
is directed this way. Define
\begin{align}
 B(Z,U)&=\deg_{C_a\times C_b}([Z]\cdot[{}^t U]),
                 && U\in\mathcal L_{ab},\label{num:pair}\\
 T(Z,Y,U)&=\deg_{C_a\times C_b\times C_c}
 \left(p_{12}^*[Z]\cdot p_{23}^*[Y]\cdot p_{31}^*[U]\right),
 \quad &&Y\in\mathcal L_{cb},\quad U\in\mathcal L_{ac}.
 \label{num:triple}
\end{align}
Here \(p_{ij}\) keeps the indicated factors in the indicated
order. If the product is empty the degree is zero.
All the intersection products in these expressions have total
codimension the dimension of the ambient product.

\begin{lemma}\leavevmode\label{num:closed}
The matrices in \eqref{num:pair} are square and nonsingular.
Declare that \(YZ=\sum_{Z'\in\mathcal L_{ca}} c_{Z'}Z'\) by solving
\[
 \sum_{Z'}c_{Z'}B(Z',U)=T(Z,Y,U)\qquad(U\in\mathcal L_{ac}).
\]
With matrix composition on the list of indices this gives an
algebra \(\mathcal E\) over the rational numbers. After extension
to \(K\) it is naturally the algebra
\[
 \bigoplus_j\operatorname{End}_\Gamma
                   \left(\bigoplus_a H^j(C_a,K)\right).
\]
The choices of orientations of Tate lines do not
enter this isomorphism. The supertrace of a diagonal entry is
its pairing against the diagonal cycle. Any invariant cycle
of the required codimension, including a sum of graphs,
is expressed in the list by solving its pairing equations.
\end{lemma}

\begin{proof}
For \(Z\subset C_a\times C_b\) the map is pullback, cup product
with the cycle class of \(Z\), then integration over \(C_a\).
The Tate twist of the class cancels that of integration.
K\"unneth and duality identify
\[
 H^{2n_a}(C_a\times C_b,K(n_a))^\Gamma
      =\bigoplus_j\operatorname{Hom}_\Gamma
                         (H^j(C_a),H^j(C_b)).
\]
\cite[Theorem~5.1]{ZConcentration} supplies a basis on the left. The
projection formula gives the class of composition by the two
pullbacks, product and pushforward on the triple product.
Integration with the transpose gives the supertrace of the
composite. Indeed, choose a homogeneous basis and its Poincar\'e
dual. In closing the two legs of a matrix coefficient the two
dual factors in degree \(j\) and \(2n_a-j\) cross with sign
\((-1)^j\). Only diagonal coefficients remain. This proves both
pairing formulas, including the supertrace statement. On the
\(\rho\)-multiplicity blocks in degree \(j\) the pairing is the
ordinary rectangular matrix trace pairing times
\((-1)^j\dim\rho\), which is nondegenerate in characteristic zero.
Thus the indicated linear systems have unique solutions over
\(\mathbb Q\) for rational input cycles. Associativity follows
from the faithful realization just established.
\end{proof}

Here are details for evaluating the integers, including excess
intersections. They also give a version of the formula that uses
only polynomial ideals and finite linear algebra. One can specify
the group and the flag variety by their projective or affine
equations over a finite field. Each position orbit is the translate
of a pair of coordinate flags, so a parametrization is given by
the action map from the group. Its closure and the complementary
lower positions give equations and inequations for the orbit.
Images and closures here can be obtained by eliminating the group
coordinates, or by minors for classical flags. Intersect the
orbit conditions and the equations \(A_{\rm last}=F(A_0)\)
before taking the reduced closure. In affine charts this uses
saturation by the open conditions followed by radical. Projective
closures are taken after homogenizing and saturating. All these
operations are on finitely many polynomial ideals.

For a smooth projective ambient product \(P\) of dimension \(N'\)
and the subschemes \(Z_l\) occurring in one of the products above,
put
\begin{equation}\label{num:tor}
 \mathcal I_P(Z_1,\ldots,Z_r)=
 \sum_u(-1)^u\,
 \chi\left(P,\mathcal H^u\left(
    \mathcal O_{Z_1}\mathbin{\otimes^{\mathbf L}_{P}}\cdots
     \mathbin{\otimes^{\mathbf L}_{P}}\mathcal O_{Z_r}
                       \right)\right).
\end{equation}
The Euler characteristic here is for coherent sheaves. The
subschemes from projections are the inverse images under the
projections. Formula \eqref{num:tor} is the degree required in
\eqref{num:pair} and \eqref{num:triple}. Indeed the Chern
character of a codimension-\(c\) structure sheaf has components
zero below \(c\) and component \([Z]\) in codimension \(c\).
For this last fact one can discard the singular locus and
intersections of the distinct components, of codimension \(>c\)
in \(P\), and use Riemann--Roch for a regular immersion on
the resulting open set. Restriction on Chow groups is injective
in codimensions at most \(c\) by localization. All our factors
are reduced and pure dimensional. Applying Riemann--Roch to the
product now leaves only these leading components and the
constant \(1\) of the Todd class, since their codimensions already
sum to \(N'\). We use the standard Riemann--Roch and cycle
class formulas of \cite[Chapters 15, 19]{Fulton} and
\cite{DeligneCycles}.

For an explicit termination rule, put \(P\) in projective space by a
Segre embedding. Present each structure sheaf by its homogeneous
coordinate module over the coordinate ring of \(P\). Resolve
\(r-1\) of them successively by graded free modules, keeping
syzygies through homological degree \((r-1)N'+1\) for each.
Tensor these complexes and the last module and take homology
in degrees \(0,\ldots,(r-1)N'\). This truncation suffices because
the local rings of \(P\) are regular of dimension at most \(N'\),
so each factor has local projective dimension at most \(N'\).
Sheafification is exact, hence these homology modules give all
the required Tor sheaves. Graded syzygies in each step are
obtained by polynomial division with a Gr\"obner basis, using
the equations of \(P\) as relations. The Hilbert polynomial
of a homology module evaluated at zero is the desired coherent
Euler characteristic. For instance one may resolve it over the
ambient polynomial ring and take the alternating sum of the
binomial Hilbert polynomials of the free summands. The same rule
applies to diagonals and graphs. In particular no choice of
general representatives for a moving intersection is needed.

\subsection{The formula}

Take the closed list indexed by all \(A\subseteq J\) in the
alternating restriction resolution of \cite[Theorem~5.1]{ZConcentration}.
Write \(1_a\) for the sum of the diagonal units for \(|A|=a\).
Form \(D_a\in1_{a+1}\mathcal E1_a\) by using, at
\(A\to A\cup\{b\}\), the transpose graph of the inclusion
multiplied by \((-1)^{|\{c\in A:c<b\}|}\), with zero for all
other entries. In particular \(D_{a+1}D_a=0\).
For each diagonal block use the transpose graph of \(F^\delta\)
to obtain a single element \(\phi\). This is central by
\cite[Theorem~5.1]{ZConcentration}. Compute its minimal polynomial by taking
successive powers in \(\mathcal E\). Its roots \(\Lambda\) are
distinct, since its geometric action is semisimple. If the same
root occurs in several blocks list it just once. Define
\begin{equation}\label{num:pi}
 \pi_j=\sum_{\substack{\xi\in\Lambda\\|\xi|=Q^{j/2}}}
       \prod_{\substack{\eta\in\Lambda\\\eta\ne\xi}}
            \frac{\phi-\eta}{\xi-\eta},
 \qquad
 p_{\rho,j}=\pi_j\,\frac{\dim\rho}{|\Gamma|}
               \sum_{g\in\Gamma}\chi_\rho(g^{-1})[g] .
\end{equation}
Here \([g]\) is the diagonal collection of graphs acting by
\((g^{-1})^*\). Only the indicated central combinations, which
are invariant cycles, are put into the lists. We use the group
action on cohomology by inverse pullback. If characters are
not supplied, simultaneous diagonalization of the class sums
in the regular representation gives the central idempotents,
and the square roots of their ranks give the character degrees.
Purity separates the roots by degree. Equivalently test
\(\xi\overline\xi=Q^j\) by algebraic arithmetic.

In the following formulas all the algebra elements are those
just prescribed by \eqref{num:pair}--\eqref{num:pi}.
Use the sum of the diagonal supertraces, denoted by
\(\operatorname{str}\), and put
\[
 b_a=\frac{(-1)^j}{\dim\rho}\operatorname{str}(1_a p_{\rho,j}),
 \qquad b=\sum_a b_a.
\]
Use zero for missing indices. If \(b=0\) put \(r_a=0\) for every
\(a\). Otherwise make the matrix \(M_a\) of left multiplication
by \(D_a p_{\rho,j}\) on the \emph{entire} algebra
\(\mathcal E\otimes K\) in the lists of cycles. Put
\begin{equation}\label{num:minors}
 r_a=\frac1b\sum_{k=1}^{\dim\mathcal E}
 \left(1-\prod_{\substack{|I|=|J'|=k}}
       {\bf1}_{\det (M_a)_{I,J'}=0}\right).
\end{equation}
The product is over row and column subsets of the same size.
One can compute the expression by elimination. Its purpose in
this form is to give an explicit formula with no ranks of
geometric maps as input.

\begin{theorem}[Absolute multiplicities]\leavevmode\label{num:main}
For every connected reductive group with ordinary Frobenius,
every simple gallery word with any set of closed steps, every
irreducible label and every \(a,j\), the multiplicity in degree
\(i=j+a\) and weight \(j\) is
\begin{equation}\label{num:answer}
 \boxed{\displaystyle b_a-r_a-r_{a-1}.}
\end{equation}
It is zero for \(a\notin[0,|J|]\). Replacing the sum in
\eqref{num:pi} by a single term gives the same assertion for the
specified eigenvalue. All quantities are finite expressions in the
defining equations, finite-group data and integers. In particular
these formulas determine all actual occurrences in any specified
finite collection of words, without a bound on rank or length.
\end{theorem}

\begin{proof}
On the algebra of Lemma~\ref{num:closed} the idempotent \(p_{\rho,j}\)
selects a full matrix algebra on the sum of the \(\rho\)-multiplicity
spaces in degree \(j\). Its size is \(b\), and \(1_a\) selects
a space of dimension \(b_a\) by the supertrace pairing. Left
multiplication by \(D_a p_{\rho,j}\) is zero on the other blocks.
On this block it applies the restriction matrix to each of the
\(b\) columns independently. Its rank is therefore \(b\) times
the rank on multiplicity spaces. Nonzero minors occur in exactly
the sizes from \(1\) through the rank, proving \eqref{num:minors}.
The alternating restriction resolution has just this row of
multiplicity spaces and these consecutive differentials. Its
cohomology dimensions are \eqref{num:answer}, and it gives the
actual weight part by \cite[Theorem~5.1]{ZConcentration}. The same argument
applies after projecting onto a single root.
\end{proof}

\begin{corollary}\leavevmode\label{num:maps}
The same data give matrices, including the maps induced on
cohomology by inclusions of restriction complexes, their
quotients and connecting homomorphisms at a fixed weight.
They also give the maps for the filtration by exact equality
patterns, on every page on which those patterns are grouped
into successive closed sets.
\end{corollary}
\begin{proof}
For a fixed weight take one minimal left ideal of the full matrix
block \(p_{\rho,j}\mathcal E_K\) if nonzero, where
\(\mathcal E_K=\mathcal E\otimes K\). This can be done, for example,
by finding a block element with distinct eigenvalues in its
size-\(b\) representation. The traces of its powers divided by \(b\)
in the left regular representation give its characteristic
polynomial by Newton's identities. The nonvanishing of the
discriminant is a polynomial test and the discriminant is not
identically zero on a full matrix algebra. Testing integer linear
combinations in an expanding box terminates. A spectral idempotent
then gives the ideal by right multiplication. On this ideal
the projected cycles act by the desired matrices in compatible
bases, by uniqueness of the simple matrix module.

For the filtration assertion one may resolve all strata at once.
For the locus with exact equality set \(B\) in the monitored
positions, resolve extension by zero in \(C_B\) by the terms
\(C_A\) with \(A\supseteq B\), in degrees \(|A|-|B|\).
To see compatibility with the connecting morphisms, use the
two-term resolution of each strict condition
\([K\to K_{\rm equality}]\) and tensor the resolutions before
taking cohomology. An allowed step has the triangle from the
strict condition to the constant sheaf to the equality sheaf.
For each monitored allowed step use the complex
\[
 [K\oplus K_{\rm equality}\longrightarrow K_{\rm equality}],
       \qquad (x,y)\longmapsto \operatorname{res}(x)+y
\]
in degrees zero and one. Its strict subcomplex is
\([K\to K_{\rm equality}]\), its quotient \(K_{\rm equality}\),
and \(x\mapsto(x,-\operatorname{res}(x))\) identifies its
cohomology with \(K\). Tensor all such complexes and keep
the summands whose quotient choices belong to a downward
ideal of subsets. This is a subcomplex. At a stalk with
actual equality set \(E\), every associated summand with
quotient choices \(B\) vanishes or is acyclic unless \(B=E\).
If \(E\) belongs to the ideal all its subsets are present.
The displayed map from the constant sheaf then gives a
quasi-isomorphism on the stalk. Otherwise the subcomplex
is acyclic there. Thus extension by zero from the open union
for the ideal gives a compatible quasi-isomorphism. Tensoring
the strict resolutions for any other required positions
preserves these statements. This realizes the successive
open and closed triangles, with structural arrows given by
restrictions and identities.

For precision about passing to a row, use simultaneous cochain
complexes of the closed faces, with functorial restrictions,
and apply good truncation $\tau_{\le j}$ simultaneously
to the internal cochain complex of each face, retaining all
horizontal incidence degrees. The \(j\)-th associated object is the same diagram
of \(H^j\)'s in degree \(j\). Its total cohomology on every
filtered piece and every subquotient is pure of weight \(j\).
The successive truncation triangles therefore identify its
cohomology functorially with the weight-\(j\) part of that of
the original diagram. Indeed lower truncations have strictly
smaller weights and higher ones strictly larger weights on
every such totalization, by induction. All long exact sequences
of subquotients and hence their successive exact couples agree
on this weight. Bounded truncations suffice throughout. This
proves the assertion, including a boundary map that becomes
visible only on a later page. Explicitly a connecting map is
computed by lifting a cycle, applying the differential and
passing to the class in the subcomplex.
\end{proof}

\begin{example}
For a split group of type \(A_1\), \(C_s=\mathbb P^1\) and the
equality set is \(\mathbb P^1(\mathbb F_q)\). In degree zero
restriction sends \(1\) to the sum of the rational point classes.
On the trivial label \(b_0=b_1=r_0=1\). On the Steinberg label
\(b_0=r_0=0,\ b_1=1\). The only term in degree two is the trivial
label, with eigenvalue \(q\). Thus the open variety has one
Steinberg in degree one and one trivial in degree two. In
particular counting terms before the rank subtraction would
give two spurious trivial occurrences even in this example.
\end{example}

\begin{example}[The two orbits on rational lines]\label{ex:twolines}
For $\mathrm{GL}_2(q)$ take the empty word. The closed
gallery is the set of $q+1$ rational lines. Let $I$ be the
diagonal and $J$ its complement in the square. All cycles
are zero-dimensional and the matrices of the two operations are
\[
  B=\begin{pmatrix}q+1&0\\0&q(q+1)\end{pmatrix},
  \qquad J^2=qI+(q-1)J.
\]
Indeed for the triple product one must choose a line
different from both prescribed ends. There are $q$ choices
when they agree and $q-1$ when they differ. The idempotents
$(I+J)/(q+1)$ and $(qI-J)/(q+1)$ have traces $1$ and $q$,
respectively. Both simple multiplicity spaces have dimension
one, even though the group representations they detect
have different dimensions.
\end{example}

\begin{example}[A pair of equality divisors]\label{ex:twographs}
For the closed word $\underline{s}\,\underline{s}$ in the
same group the two free flags give
$\mathbb P^1\times\mathbb P^1$. The equality divisors are
the diagonal and the graph of the $q$-power map. They meet
transversely in the rational lines of Example~\ref{ex:twolines}.
In the basis of the two hyperplane classes the restriction in
degree two has matrix
\[
                       \begin{pmatrix}1&1\\1&q\end{pmatrix}.
\]
The second row uses the first projection to identify the graph
with a projective line. The determinant is nonzero in the
coefficient field, so nothing of weight two survives on $X(ss)$.
In weight zero the augmented sequence is the diagonal
$K\to K^2$ followed by the difference of constant functions
on the rational lines. Its last quotient is Steinberg. The
top class is unaffected. This gives the two terms
\[
 P_{\mathrm{St}}(X(ss);z,t)=z^2,\qquad
 P_{\mathbf 1}(X(ss);z,t)=z^4t^4 .
\]
\end{example}

\section{Repeated panels on the full-weight diagonal}\label{sup:section}

\subsection{Compression and the kernel of restriction}

Choose disjoint strings \(s_a^{k_a}\) in a strict word, with
\(k_a\ge 2\). Other positions are left as single steps. Write
\(R=\sum_a(k_a-1)\) and \(B\) for the fully closed gallery in
which each chosen string has been replaced by a single step.
Its dimension is \(l=L-R\). This notation does not require the
chosen letters to commute. For a flag at a position \(r\)
write \(c_r(\lambda)\) for the first Chern class of the homogeneous
line of weight \(\lambda\), choosing the convention in which
dominant weights give nef line bundles. Allow rational weights,
so all fundamental weights of the derived root system are
available by rational linearity. Tate twists in formulas for
cup products will be understood. For a compressed step of
simple root \(\alpha_a\) let
\[
 y_{a,0}=c_{\rm in}(\alpha_a)/2,\qquad
 y_{a,k_a}=c_{\rm out}(\alpha_a)/2,\qquad
 \eta_a=y_{a,k_a}-(-1)^{k_a-2}y_{a,0}.
\]
For an uncompressed step \(b\), let \(D_b\subset B\) be its
equality divisor.

\begin{theorem}\leavevmode\label{sup:diagonal}
With these conventions there is an isomorphism
\begin{equation}\label{sup:kernel}
 \operatorname{Gr}^W_j H_c^j(X(\mathbf b))\simeq
 \left\{\gamma\in H^{j-2R}(B):
  \ \gamma|_{D_b}=0\ \text{for all }b,\quad
       \eta_a\gamma=0\ \text{for all }a\right\}(-R).
\end{equation}
It respects \(\Gamma\) and \(\Phi\). In particular for a
nonempty collection of repeated strings the left side vanishes
when \(j<L+R\).
\end{theorem}

\begin{proof}
By the restriction resolution, the left side is precisely
the simultaneous kernel of restrictions to the equality
divisors on the fully closed original gallery. This gallery is
the fibre product over \(B\) of the projective lines of possible
interior flags of each string. The flags all lie in the panel
determined by the compressed step. For one string suppress \(a\)
and let \(y_r\), \(1\le r<k\), be the half-root class of the
\(r\)-th interior flag. On this fibre product cohomology is free
over \(H^*(B)\) with square-free monomial basis in the \(y_r\),
and
\[
               y_0^2=y_1^2=\cdots=y_k^2.
\]
Indeed \(2y_r\) is the relative tangent class, and \(y_r\)
has degree one on the panel. More explicitly the common
projective line bundle has a section, so the degree-one line
bundle of its section realizes it as the projectivization of a
rank-two bundle. Half the relative tangent class is then the
hyperplane class translated by half the determinant class
with the sign set by the projective-bundle convention.
The quadratic relation says its square is pulled back from
the base. This argument also proves for any two flags on the
same panel that the class of their diagonal is the sum of the
two half-root classes. In projective coordinates the diagonal
is the vanishing of the alternating determinant of the two
tautological lines.

Requiring zero restriction at \(y_1=y_0\) writes a class
uniquely as \((y_1-y_0)\) times a class independent of \(y_1\).
At the next equality write the latter class as \(A+y_2 B'\).
After setting \(y_2=y_1\) the condition is
\((y_1-y_0)(A-y_0 B')=0\), or \(A=y_0 B'\). Continuing gives
exactly
\[
             \prod_{r=1}^{k-1}(y_r-y_{r-1})\,\gamma
\]
with \(\gamma\) independent of all the interior variables.
For the induction, multiplication by the product through
\(r-1\) sends \(y_{r-1}\) to \((-1)^{r-1}y_0\) times that
product, by equality of squares. The coefficient of the
product of all the interior variables used so far is one,
so multiplication is injective on coefficients independent
of them. These observations justify each division, also over
a cohomology ring with zero divisors. Setting \(y_{k-1}=y_k\)
in the final product therefore gives exactly
\((y_k-(-1)^{k-2}y_0)\gamma=0\). Different strings use independent
interior variables. On an uncompressed equality divisor the
same square-free basis applies by base change. This proves
\eqref{sup:kernel} and its Tate factor.

We next prove that every flag line class on \(B\) lies in the
linear span of the \(\eta_a\) and \([D_b]\). Work modulo this
span in \(H^2(B,K(1))\). At a step of simple root \(\alpha\)
the two class maps agree on the reflecting hyperplane of
weights, since these lines come from the partial flag.
They agree on \(\alpha\) at a compressed step of even length.
At a compressed step of odd length they are opposite on
\(\alpha\), and the same is true at uncompressed steps since
the diagonal class is the sum of the two half-root classes.
It follows that the successive class maps are obtained by
precomposition with either the identity or the corresponding
simple reflection. The final map is at the same time the
initial map precomposed with $q\sigma$, where
$\sigma=q^{-1}F^*$ on the rational character space.
This finite-order operator normalizes $W$.
The difference of $q\sigma$ and the product of the reflections
is invertible as in \cite[Lemma~5.3]{ZConcentration}. Thus all the class
maps vanish modulo the span.

The right side of \eqref{sup:kernel} is killed by this span,
using the divisor projection formula for \(D_b\). In particular
it is killed by the sum of the pullbacks of a strictly dominant
ample flag class at every flag. This is ample on \(B\), since
the gallery is closed in the product of its flag varieties.
Hard Lefschetz \cite{DeligneWeilII} gives injectivity of cup
product by this class below degree \(l\). Thus a nonzero
\(\gamma\) requires \(j-2R\ge L-R\).
\end{proof}

\begin{corollary}\leavevmode\label{sup:bottom}
For any strict positive word, if \(L>m_\rho\), then \(\rho\)
does not occur in \(\operatorname{Gr}^W_L H_c^L\).
For margins \(L-m=1,2\) the only candidate bidegrees are,
respectively,
\[
 \begin{array}{c|ccc}
 1&(m+1,m)&(m+2,m+2)&\\
 2&(m+2,m)&(m+3,m+2)&(m+4,m+4).
 \end{array}
\]
In each slot the multiplicity is the absolute Euler coefficient
of the weight.
\end{corollary}
\begin{proof}
If the bottom full weight occurs, \cite[(6.1)]{ZConcentration} gives a
path without folds to a shortest probe. Thus the projection
of the word lies in a twisted class containing a shorter element.
The rewriting argument of Section~\ref{prelim} exposes a
repeated pair, preserving the actual Frobenius modules in every
degree. This is impossible by Theorem~\ref{sup:diagonal}.
Substitution in \cite[Theorem~6.3]{ZConcentration} gives the table.
\end{proof}

\subsection{Two possible degrees and one omitted cut}

Here are explicit versions of the rank formula for narrow
intervals. For a weight \(j\) with possible degrees \(i_0,i_0+1\)
put \(c=i_0-j\), and write \(u_j\) for the signed Euler
coefficient of \(\rho\) at that weight. Then the multiplicities in
the indicated order are
\begin{equation}\label{sup:two}
 v=b_c-r_c-r_{c-1},\qquad v-(-1)^{i_0}u_j .
\end{equation}
The first three quantities on the right of the first equation
are the integers of \eqref{num:pair}--\eqref{num:minors}.
For $L-m=3$ and $D<3$ there are two
interior weights $m+2,m+4$, with first candidate degrees
\(L,L+1\), respectively. The two outer weights have just one
degree. If \(D=L-m-2\), formula \eqref{sup:two} works at every
weight with both candidates present. Its second equality is
the alternating sum of exactly two adjacent terms.

More generally let \(Y\) have a specified step at which equality
is allowed, \(Z\) its equality divisor and \(X=Y\setminus Z\).
All other steps can be individually strict or closed. At a fixed
label, degree \(i\) and weight \(j\), let \(y_i,u_i\) denote
the actual multiplicities on \(Y,Z\). Here \(u_i\) is a dimension,
not a signed coefficient. Let \(D_Y,D_Z\) be the matrices from
Corollary~\ref{num:maps} on the simple matrix module for the
combined list of faces of \(Y\) and \(Z\), in cochain degrees
indexed by total cohomological degree. Let \(f_i\) be the
restriction of complexes, obtained by inserting the specified
equality at all faces. Define
\begin{equation}\label{sup:onehole}
 h_i=
 \operatorname{rank}
 \begin{pmatrix}D_Y^i&0\\f_i&D_Z^{i-1}\end{pmatrix}
           -\operatorname{rank}D_Y^i-\operatorname{rank}D_Z^{i-1}.
\end{equation}
These ranks can all be evaluated by the determinant sum of
\eqref{num:minors} without the division by \(b\).
The answer on \(X\) in degree \(i\) and weight \(j\) is
\[
                       y_i-h_i+u_{i-1}-h_{i-1}.
\]
Indeed eliminating the first output component of the block
matrix restricts its second one to \(f_i(\ker D_Y^i)\) plus
\(\operatorname{im}D_Z^{i-1}\). Thus \(h_i\) is exactly the rank
on cohomology, and localization proves the formula. It applies
without a hypothesis on the other cuts or their relative
positions.

\begin{example}[Two independent compressed steps]\label{ex:diagonal}
In the product of two split groups $\mathrm{GL}_2(q)$ take
the two simple reflections $s,t$ and the strict word $s^a t^b$
with $a,b\ge2$. Here $R=a+b-2$ and the compressed gallery is
a product of two projective lines. Write $x,y$ for their
hyperplane classes. The two multiplication tests in
\eqref{sup:kernel} use
\[
       \bigl(q-(-1)^a\bigr)x,\qquad
       \bigl(q-(-1)^b\bigr)y .
\]
The scalars are nonzero for either parity. In
$K[x,y]/(x^2,y^2)$ the common annihilator is $Kxy$.
Its twist by $-R$ gives one class at $j=4+2R=2(a+b)$.
The separate annihilators have dimension two. Imposing
both tests is essential even for commuting reflections.
\end{example}

\section{Repeated steps and their connecting maps}\label{rep:section}

Let \(\mathbf u\) be a strict word, possibly empty, and \(s\)
a simple reflection. Set
\[
 Y=X(\underline{s}\mathbf u),\qquad
 D=X(\mathbf u),\qquad U=X(s\mathbf u),
 \qquad i:D\hookrightarrow Y,\quad j:U\hookrightarrow Y .
\]
The underline allows equality. The divisor \(D\) is smooth,
since the closed gallery and every equality intersection are
smooth of the expected dimensions. We use the common power
\(F^\delta\) of Section~\ref{prelim}. In formulas for
geometric sheaf maps we take invariants for \(\Gamma\) and
remember the action of \(\Phi\) on the resulting Hom spaces.
We work with actual morphisms in the geometric category, not
Ext in a category of arithmetic sheaves.

\begin{lemma}\leavevmode\label{rep:trivial}
For a strict word \(\mathbf v\) of length \(l\),
\(H^*(X(\mathbf v),K)^\Gamma=K\) in degree zero only. Dually,
the compactly supported trivial label is \(K(-l)\) in degree
\(2l\).
\end{lemma}
\begin{proof}
The compactly supported assertion is
\cite[Proposition~3.3.14]{DMR}. Smooth duality gives the
ordinary assertion. The constant function is nonzero since
the top compactly supported line is nonzero.
\end{proof}

The connecting morphism in the triangle
\(j_!K_U\to K_Y\to i_*K_D\to\) is denoted by \(A\).
There is also a unique invariant
\[
       B:i_*K_D\longrightarrow j_!K_U[2](1)
\]
whose composition with the map to \(K_Y[2](1)\) is the divisor
Gysin morphism. Indeed,
\begin{equation}\label{rep:ext}
 \operatorname{Ext}^d_Y(i_*K_D,j_!K_U)^\Gamma
     =\begin{cases}
       K&d=1,\\ K(-1)&d=2,\\ 0&\text{otherwise}.
       \end{cases}
\end{equation}
Apply \(\operatorname{RHom}(i_*K_D,-)^\Gamma\) to the triangle.
The two other terms have cohomology \(K(-1)\) only in degree
two and \(K\) only in degree zero, by purity for a smooth
divisor and Lemma~\ref{rep:trivial}. This proves \eqref{rep:ext}
and the normalization of \(A,B\).

\begin{theorem}\leavevmode\label{rep:strip}
For all \(k\ge1\), form graded spaces
\begin{align*}
 \mathcal U_k^h&=\bigoplus_{s'=0}^{k-1}
                 H_c^{h-(k-1)-s'}(U)(-s'),\\
 \mathcal D_k^h&=\bigoplus_{r=1}^{k-1}
                 H_c^{h-(k-1)-r}(D)(-r).
\end{align*}
Define \(d_k^h:\mathcal D_k^h\to\mathcal U_k^{h+1}\)
by placing in column \(r\) the entries
with the indicated shifts
\begin{equation}\label{rep:bidiag}
 \begin{array}{ccl}
 s'=r     &:& A:H_c^a(D)\to H_c^{a+1}(U),\\
 s'=r-1   &:& B:H_c^a(D)\to H_c^{a+2}(U)(1).
 \end{array}
\end{equation}
There is an isomorphism of \(\Gamma\)-modules with \(\Phi\)
\[
 H_c^h(X(s^k\mathbf u))\simeq
       \operatorname{coker}d_k^{h-1}\ \oplus\ \ker d_k^h .
\]
In particular the same two maps suffice at every length.
\end{theorem}

\begin{proof}
Forget the \(k-1\) intervening flags, obtaining \(p:X(s^k\mathbf u)\to Y\).
Over either stratum the fibre is the space of \(k\) strict moves
on one projective line between fixed endpoints. Write \(V_k\)
for distinct endpoints and \(W_k\) for equal endpoints. Then
\[
 H_c^{k-1+r}(V_k)=K(-r)\quad(0\le r<k),\qquad
 H_c^{k-1+r}(W_k)=K(-r)\quad(1\le r<k)
\]
with no other terms. For \(k=1\) this is a point and the empty
set. For \(k\ge2\) the first unrestricted \(k-1\) moves from
a fixed point give an iterated affine-line fibration of dimension
\(k-1\). To obtain \(V_k\) remove the closed locus whose last
point is the prescribed second endpoint, a copy of \(V_{k-1}\).
Localization gives the induction for \(V_k\). For \(W_k\) the
first move from the fixed endpoint ranges in \(\mathbb A^1\)
and the remaining fibre is \(V_{k-1}\). Trivialize using the
translations fixing the point at infinity. These calculations
are compatible with the action of the endpoint stabilizers,
since each is connected and acts trivially on fibre cohomology.
Equivalently the panel with its one or two marked points is
locally trivial, and on overlaps the change of coordinates acts
trivially on each of the one-dimensional groups.

On \(U\) and \(D\) the cohomology sheaves of \(Rp_!K\) are
therefore the indicated constant sheaves with twists. Each
restriction splits as a direct sum of these shifted sheaves,
uniquely for fixed identifications on cohomology. Indeed the
positive Ext groups between constant sheaves on either stratum
vanish after \(\Gamma\)-invariants by Lemma~\ref{rep:trivial}.
The same argument with the truncation triangles proves uniqueness,
so that the splittings commute with \(\Phi\).
The boundary of the open and closed triangle for \(Rp_!K\)
has component from \(r\) to \(s'\) in
\[
 \operatorname{Ext}^{1+r-s'}_Y(i_*K_D,j_!K_U)^\Gamma(r-s').
\]
By \eqref{rep:ext} only the two stated components are available.

We check that all their scalar factors are nonzero. First,
\(\mathcal H^{k-1+r}(Rp_!K)\) is lisse across \(D\) for
\(1\le r<k\). To verify this resolve the \(k\) strict conditions
by the full complex of closed equalities on the \(k-1\) interior
projective lines, keeping the endpoints as base variables.
On any proper subset \(C\) of the \(k\) equalities there remain
\(k-|C|-1\) free intermediate flags in the same panel, with no
relations among them. Thus the corresponding direct images
have lisse cohomology on \(Y\) by smooth proper base change.
After quotienting out the last term, the complex also has
lisse cohomology since kernels, cokernels and extensions of lisse
sheaves are lisse. The last term before quotienting is
\(i_*K_D[-k]\). The quotient therefore induces isomorphisms
on cohomology sheaves above degree \(k\), and a surjection in
degree \(k\). In degree \(k\) the quotient has rank one on \(U\),
hence also along \(D\) since \(D\) is a divisor. The source has
one-dimensional stalks along \(D\) by the fibre calculation.
This proves the assertion there as well.

On a strict henselian neighborhood of a point of \(D\), the
degree-\((k-1+r)\) sheaf consequently has nonzero specialization
to the punctured transverse trait. This is the component of
\(i^*Rp_!K\to i^*Rj_*j^*Rp_!K\) to the ordinary degree-zero
nearby sections of its matching summand. Under the open and
closed triangle this component is the coefficient of \(A\).
Indeed the localization triangle for $Rj_*N$ identifies
\[
 \operatorname{Hom}(i_*M,j_!N[1])
     \simeq \operatorname{Hom}(M,i^*Rj_*N),
\]
because $\operatorname{Hom}(i_*M,Rj_*N[d])=0$ in every
degree by adjunction. For a constant sheaf the boundary is $A$ and
specialization is the identity. The \(B\)-component lands one
degree lower in the list of summands, and contributes to degree
one cohomology of the puncture, never to that projection.
This proves nonvanishing of all the \(A\)-coefficients.

For the \(B\)-coefficients take \(\Gamma\)-invariants with
compact supports. Write \(l=\dim U\). By Lemma~\ref{rep:trivial}
the two base spaces contribute only in degrees \(2l-2,2l\).
The \(A\)-entries are zero there, and the \(B\)-entries pair
\(r\) with \(r-1\). The total space contributes only its top
line in degree \(2(l+k-1)\), which is already the unpaired
\(s'=k-1\) line. Hence every one of the other pairs must be
cancelled by an isomorphism. The coefficient graph on the
summands is a path. Starting at \(s'=0\), rescale successive
summands to set all these nonzero coefficients to one. The
resulting long exact sequence yields the kernel and cokernel
description, with splitting by \cite[Theorem~5.1]{ZConcentration}.
\end{proof}

\begin{corollary}\leavevmode\label{rep:stable}
For a fixed tail of dimension \(\dim U=l\), the spectra for
\(0\le k\le 2l+1\) (with \(k=0\) giving \(D\)) determine
those for all \(k\) by the
following finite interval rule. They can be supplied by
Theorem~\ref{num:main}. No entries of an unspecified Gysin lift
are required.
\end{corollary}
\begin{proof}
Fix a label and work with actual eigenvalues. Set \(n=h-k+1\)
and let \(\xi\) be the eigenvalue in the map \(d_k^h\).
For \(\lambda=\xi Q^{-n}\) use the finite lines of vertices
\[
 P_a=H_c^a(D)_{\lambda Q^a},\qquad
 T_a=H_c^{a+1}(U)_{\lambda Q^a},
 \qquad P_a\longrightarrow T_a,\ T_{a+1},
\]
taking the chosen multiplicity spaces. The arrows are \(A,B\).
Use \(-1\le a\le 2l-1\) for \(T\), and \(0\le a\le 2l-2\)
for \(P\), with zero elsewhere. The map is exactly the
restriction to \(T\)-indices \([n-k+1,n]\) and \(P\)-indices
\([n-k+1,n-1]\). Thus it has the rank for the interval clipped
to \([-1,2l-1]\). The clipping discards only zero sources and
targets. Each nonempty clipped interval is realized by a length
at most \(2l+1\), taking \(n\) to be its right endpoint and
\(\xi=\lambda Q^n\). For each of these lengths, if \(t_h,p_h,v_h\)
are the multiplicities at \(\xi\) of \(\mathcal U_k^h,\mathcal D_k^h\)
and the answer in degree \(h\), respectively, the map ranks are
determined successively by
\[
     R_h=t_h+p_h-v_h-R_{h-1},\qquad R_h=0\quad(h<0).
\]
Theorem~\ref{rep:strip} proves the recursion. There are only
finitely many \(\lambda\) to use, from the displayed vertices.
A left interval with \(n\) fixed as \(k\) increases has \(h\)
increasing by one with the same eigenvalue. For a right interval
with \(n-k\) held fixed, \(h\) increases by two and \(\xi\) is
multiplied by \(Q\). The intervening full intervals use one and
the same rank. This proves the two endpoint shifts and the rule.
\end{proof}

\begin{proposition}\leavevmode\label{rep:product}
In a strict word choose several positions and replace their
letters by strings of lengths \(k_a\ge 1\). Suppose \(\rho\) is
absent from every strict subword obtained by deleting any
nonempty subset of the chosen positions and retaining all
others. Then the new polynomial is the old one multiplied by
\[
       \prod_a\left(z^{k_a-1}
                    \sum_{r_a=0}^{k_a-1}(zt^2)^{r_a}\right),
\]
with the variable \(t\) measuring weight. The analogous
formula with eigenvalues uses \(Q^{r_a}\) for the twist. In
particular the hypothesis holds at a first occurrence, and
lengthening any of the chosen positions then creates a parity
overlap if one of the lengths exceeds one.
\end{proposition}
\begin{proof}
Compress every string to an allowed step, and stratify by the
exact subset of compressed steps at equality. The fibres are
products of the \(V_k,W_k\) in the proof of Theorem~\ref{rep:strip}.
The cohomology sheaves are constant on each such base stratum
by the connected endpoint stabilizers. The bases themselves are
strict galleries, so their higher invariant Ext groups between
constant sheaves vanish by Lemma~\ref{rep:trivial}. This splits
the direct images there. Only the stratum with distinct
endpoints everywhere can contribute by the hypothesis, giving
the formula by localization. The two adjacent terms in a
nonconstant factor give the last assertion.
\end{proof}

\begin{example}
In split rank one the rational flag set \(D\) contains
the Steinberg label, so Proposition~\ref{rep:product} cannot
be used. On this label \(A:H^0(D)\to H_c^1(U)\) is an
isomorphism and \(B=0\), as follows from the projective line
and localization. The surviving summand \(s'=0\) gives exactly
\(z^k\) for the Steinberg polynomial. The trivial polynomial is
\(z^{2k}t^{2k}\). If \(\rho\) first occurs in a
word \(st\) of length two, its two positions may both be
lengthened. With lengths \(2,3\), the multiplicity polynomial
is its first multiplicity times \(z^5t^2(1+zt^2)
(1+zt^2+z^2t^4)\). This uses no commutation condition on \(s,t\).
\end{example}

In general the product of the projective-line diagrams for
distinct strings is a fibre product over the compressed base.
The resulting compact direct image is the derived tensor
product of their direct images, by base change and K\"unneth.
If this base and its marked panels themselves split as products
in the respective variables, the localization diagrams are
exterior products and K\"unneth applies to them as well. Without
independence, the actual higher boundary maps in this diagram
are supplied by Corollary~\ref{num:maps}. In particular the
single-string computation never requires a claim that a tensor
product over a common base has the tensor product of the
individual cohomology groups.

\begin{example}[The two arrows for four moves]\label{ex:strip}
For $k=4$ suppress the shifts in Theorem~\ref{rep:strip}
and index the spaces by their summation indices. The middle
two target rows each receive two arrows.
\begin{center}
\begin{tikzpicture}[x=1.6cm,y=1.47cm,>=stealth,thick]
 \foreach \x in {0,1,2,3}
  \node[draw=ink,rounded corners=2pt,fill=ink!5,inner sep=4pt]
        (u\x) at (2*\x,0) {$U_{\x}$};
 \foreach \x/\y in {1/0,2/1,3/2}{
  \node[draw=ink,rounded corners=2pt,inner sep=4pt]
        (d\x) at (2*\x-1,1) {$D_{\x}$};
  \draw[->,ink] (d\x) -- node[above right,inner sep=1pt] {$A$} (u\x);
  \draw[->,refblue] (d\x) -- node[above left,inner sep=1pt] {$B$} (u\y);
 }
\end{tikzpicture}
\end{center}
For instance the second target equation is $A v_1+B v_2=0$.
In split rank one with empty tail, on the trivial label
$A=0$ and $B$ is an isomorphism. Indeed the Gysin map adds
the coefficients on the rational points, so on constants
it has scalar $q+1$ in the point-class basis. The map from
$H_c^2(U)$ to $H^2(Y)$ is an isomorphism. Thus the only
trivial term is $U_3$, in degree $2+3+3=8$. Steinberg leaves
the opposite endpoint $U_0$, in degree $1+3=4$.
\end{example}

\section{All positive words in irreducible rank two}
\label{two:section}

Write $s,t$ for the simple generators, $\Delta$ for the alternating
positive lift of the longest element, and $\pi=\Delta^2$.  Put
$z$ for the cohomological degree variable and $T$ for half the
weight, so that a term in degree $i$ and weight $j$ is recorded by
$z^iT^{j/2}$.  Set $U=z^2T$.  For every positive word $b$, the
trivial and Steinberg terms are $U^{\ell(b)}$ and $z^{\ell(b)}$
by \cite[Propositions~3.3.14--3.3.15]{DMR}.  It suffices to
study the other labels.  We call a word disjoint in this section
if no irreducible occurs in both cohomological parities.

\subsection{An actual slope in split and unitary type A of rank two}

There is one other unipotent label, that of $(2,1)$.  Write
$H_\epsilon(b)$ for its actual multiplicity polynomial, where
$\epsilon=0$ is split and $\epsilon=1$ is unitary.  In the
unitary case use $F^2$ and its ordinary weights.  Put
\[
 C=z^4T^{3/2},\qquad P=z^8T^3=C^2,\qquad x=\Delta,\qquad y=st.
\]
The braid group has presentation
$\langle x,y\mid x^2=y^3\rangle$, with central $x^2=\pi$.
In particular $s=y^{-1}x$ and $t^{-1}=y^{-2}x$.

\begin{theorem}\leavevmode\label{two:A}
Given a positive word $b$, cyclically reduce $b\Delta^{-\epsilon}$
in the quotient by $\pi$, which is $C_2*C_3$.  Lifting to the
braid group, it is conjugate to $\pi^n w$ with $n\in\mathbb Z$,
where $w$ is one of $1,x,y,y^2$ or is a nonempty word in
$s,t^{-1}$.  For the latter case rotate the reduced string so
every pair is $y^{-1}x$ or $y^{-2}x$.  The exponent $n$ is
fixed by the exponent sum of the original braid.

Then
\begin{equation}\label{two:Aformula}
 H_\epsilon(b)=C^\epsilon P^n\,J(w),\qquad
 J(1)=2,\quad J(x)=0,\quad J(y)=z^3T,\quad J(y^2)=z^5T^2.
\end{equation}
For a word $w$ in $s,t^{-1}$, put $e(w)=\#s-\#t^{-1}$.  Its
polynomial is
\begin{equation}\label{two:signed}
 J(w)=(-z)^{e(w)}\operatorname{tr}(R_{-zT}(w)),\qquad
 R_u(s)=\begin{pmatrix}-1&0\\\sqrt{u}&u\end{pmatrix},\quad
 R_u(t)=\begin{pmatrix}u&\sqrt{u}\\0&-1\end{pmatrix}.
\end{equation}
In particular the four short cases in \eqref{two:Aformula} are
disjoint.  The other cases are disjoint precisely when $w$ uses
only one of $s,t^{-1}$ and has even length.
\end{theorem}

We establish degree support before using any weighted trace.
Say that a polynomial has slope $a$ if every monomial $z^iT^j$
in it has $i-j=a$.  The zero polynomial is allowed at every
slope.  For a long exact sequence from a triangle
$A\to B\to D\to$, the possible terms of $A$ are bounded by
those of $B$ and $zD$, and those of $D$ by $B$ and $z^{-1}A$.
This statement is about actual subquotients at each weight.

\begin{proof}[Proof of Theorem~\ref{two:A}]
We give some details of the use of signed words.  On pairs of
flags write $A_s$ for the constant sheaf on the strict simple
orbit extended by zero and $B_s$ for the constant sheaf on its
closure, both without shifts.  Write $1$ for the diagonal
kernel.  Use unshifted convolution, integrating over the
intermediate flags with compact support, and take the trace by
pullback to the graph of $F$ and global sections.  Thus positive
words and closed letters have their original geometric meanings.
For signed words the inverse kernel is
$A_s^{-1}=Rj_*K[2](1)$, where $j$ is the strict simple orbit
inside its closure, followed by the closed inclusion.  Indeed
the convolution with $A_s$ on the diagonal integrates a single
affine line, whose shift cancels.  At distinct endpoints the
calculation is $R\Gamma_c(\mathbb A^1,Rj_*K_{\mathbb G_m})=0$,
by duality and the restriction isomorphism from the affine line
to the origin in ordinary cohomology.  The same argument works
in the other order.  The diagonal identification is the fibre
trace isomorphism.  We have the triangles
\begin{equation}\label{two:triangles}
    A_s\longrightarrow B_s\longrightarrow 1\longrightarrow,
    \qquad
    1\longrightarrow B_s[2](1)\longrightarrow A_s^{-1}
        \longrightarrow .
\end{equation}
The latter also follows from the first by convolution with the
inverse, since $A_s B_s=B_s A_s=B_s[-2](-1)$ by the affine-line
bundle formula.  The braid relation for strict reduced words
is the usual identification by their endpoints.  These
identities hold also with $s,t$ exchanged.

Trace is cyclic with the Frobenius permutation on the rotated
letters, by changing the initial flag of the gallery.  For
the sheaf formulation this uses the same cyclic correspondence
as \cite[Proposition~3.1.6]{DMR}, proper base change and the
equivalence of \'etale sites under Frobenius.  The inverse
kernel is carried to the corresponding inverse under that
equivalence.  The relation
$A_\Delta B_s=B_t A_\Delta$ holds as well.  For example
$A_s A_t B_s=B_t A_s A_t$ identifies two descriptions of
the locus where the initial line is outside the final plane,
with unique intermediate choices.  Multiplying by the
appropriate adjacent simple step gives the claimed relation.

In traces projected onto the middle label arbitrary additional
kernels preserve the two relations
\begin{equation}\label{two:TL}
     B_s B_t B_s\ \rightsquigarrow\ U B_s,\qquad
     B_s A_t A_s\ \rightsquigarrow\ z B_s B_t .
\end{equation}
Here monomials denote cohomological and Tate shifts.  For the first
identity, the map to the endpoints has fibre a point unless the
two planes agree, and then the fibre is a projective line.
The cone of the map from the constant kernel on all pairs of
flags is $B_s[-2](-1)$ by proper base change and the projective
bundle formula on this closed locus.  For the second identity,
the image is the locus where the final line is outside the
initial plane.  The intermediate line is the intersection of
the two planes.  The complement is exactly the correspondence
$B_s B_t$, again with unique intermediate flags.  In both
arguments the constant kernel on all pairs gives only trivial
representations in trace.  Indeed it removes the endpoint
constraint, leaving the cohomology of a chain with its connected
algebraic group action.  For an equivariant complex this action
on cohomology is trivial, as follows by comparing pullbacks along
the group action and projection over the connected group.
This proves \eqref{two:TL}, also for inverse letters among the
additional kernels.

To work entirely with positive full-twist shifts, choose a single
integer $N$ large enough for all signed words used below and
define
\[
 \mathcal F(w)=C^{-\epsilon} P^{-N}
                   H_\epsilon(w\Delta^\epsilon\pi^N).
\]
For example $N$ can be larger than the number of inverse letters
in the given word and larger than $n$.  Every strict signed word
in the induction then has a positive completion.  We can take
ordinary cyclic permutations within $\mathcal F$ because
$\Delta^\epsilon$ compensates the action on the letters.  We
write a strict letter in the argument simply as $s$ or $t$.
For the middle label the full twist in \cite[Theorem~7.1]{ZConcentration}
has multiplier $P$.  The positive short cases in
\cite[Theorems~4.2.4 and 4.2.9]{DMR} give the four values in
\eqref{two:Aformula} for $\mathcal F$.  In the unitary case
$x\Delta=\pi$, $y\Delta=sstss$ by a braid relation, and
$y^2\Delta=s\pi$.

The starting values for the induction, valid for $a\ge0$, are
\begin{align}
  \mathcal F(s^a)&=z^a+U^a,&
  \mathcal F(t^{-a})&=z^{-a}+U^{-a},\label{two:powers}\\
  \mathcal F(B_s B_t)&=U,&
  \mathcal F(B_t s)&=z,&
  \mathcal F(B_s t^{-1})&=zT .\label{two:caps}
\end{align}
For the first power formula apply \cite[Proposition~3.3.17]{DMR}
to the remaining word $\Delta^\epsilon$.  It satisfies
$\Delta^\epsilon F(s)=s\Delta^\epsilon$, so the two coefficients
of $z^a$ and $U^a$ are fixed by $a=0,1$ in the cited short
tables.  For the negative one use \cite[Theorem~7.1]{ZConcentration}
on the positive complementary words $\Delta^\epsilon t^a$
and $t^{-a}\Delta^\epsilon\pi^N$, whose product is
$\pi^{N+\epsilon}$.  Reversal gives $t^a\Delta^\epsilon$
for the first word, as required.

For clarity, in the split case the first two cap values are
the compact and partially compact entries in
\cite[Theorem~4.2.4]{DMR}.  For the last value cancel one
$t$ against the first half twist.  The residual word with
its cap is $B_s s t s t s$.  By stripping a neighboring
$s$, applying \eqref{two:TL} and then stripping $t$ and $s$
at the two ends, its split polynomial is
$z U^3 H_0(B_s B_t)=zU^4$.  Dividing by $P$ gives $zT$.
For the unitary case the short table gives
$H_1(B_s)=zT^{1/2}$ and $H_1(B_s B_t s)=z^2T^{1/2}$.
Before division by $C$, the three expressions with the final
$\Delta$ are, in the order of \eqref{two:caps},
\[
 \begin{aligned}
 H_1(B_s B_t\Delta)&=U z H_1(B_s B_t B_s)
                          =U^2 z H_1(B_s),\\
 H_1(B_t s\Delta)&=z U H_1(B_t B_s t),\\
 H_1(B_s t^{-1}\Delta)&=U H_1(B_s t)=U^2 H_1(B_t).
 \end{aligned}
\]
These equalities use \eqref{two:TL}, interchange of the two
letters, and unitary cyclic rotation in the last equality.
They prove \eqref{two:caps}.

For a word $w$ on $s,t^{-1}$ put $e=e(w)$.  We prove the four
slope assertions in the table simultaneously by induction on its
length.
\[
\begin{array}{c|c|l}
\text{polynomial}&\text{slope}&\text{condition}\\ \hline
\mathcal F(w)&e&\text{always}\\
\mathcal F(B_s w)&e+1& t^{-1}\text{ occurs in }w\\
\mathcal F(B_t w)&e& s\text{ occurs in }w\\
\mathcal F(B_s B_t w),\ \mathcal F(B_t B_s w)&e+1&\text{always}.
\end{array}
\]
The empty and single-letter bases follow from
\eqref{two:powers}--\eqref{two:caps} and stripping an
adjacent letter against its cap.  Such stripping multiplies by
$U$ for $s$ and by $U^{-1}$ for $t^{-1}$.

For the first line use the power formula when only one sort
of letter occurs.  Otherwise rotate to $w=su$.  The first
triangle in \eqref{two:triangles} uses $\mathcal F(B_s u)$
and $z\mathcal F(u)$, both of slope $e$.
For the second line strip an $s$ at either end if possible.
Otherwise both ends are $t^{-1}$, and outside the base case
write $w=t^{-1}u$ with $u$ still containing $t^{-1}$.
The inverse triangle uses
$U^{-1}\mathcal F(B_s B_t u)$ and
$z^{-1}\mathcal F(B_s u)$, both of slope $e+1$.
For the third line strip a $t^{-1}$ at either end or write
$w=su$ with $u$ still containing $s$.  The two bounds are
$\mathcal F(B_t B_s u)$ and $z\mathcal F(B_t u)$,
both of slope $e$.

Finally for $B_s B_t w$ strip an initial $t^{-1}$ or a final
$s$ whenever possible.  Otherwise $w=su$ with $u$ containing
$t^{-1}$.  Resolving $s$ and applying \eqref{two:TL} gives the
two bounds $U\mathcal F(B_s u)$ and
$z\mathcal F(B_s B_t u)$, both of slope $e+1$.
For $B_t B_s w$ the unresolved case is $w=t^{-1}u$ with
$u$ containing $s$.  The inverse triangle gives
$\mathcal F(B_t u)$ and $z^{-1}\mathcal F(B_t B_s u)$
after \eqref{two:TL}, again of slope $e+1$.  This completes
the induction.

The normalized weighted Euler polynomial of $\mathcal F(w)$
is $\operatorname{tr}(R_T(w))$ in both forms.  Indeed use
\cite[Corollary~3.3.8(i)]{DMR} on the positive completion.
The split reflection matrix has
$R_T(\pi)=T^3 I$ and $R_T(\Delta)=-T^{3/2}J_0$ with $J_0$
the exchange matrix.  In the unitary case the graph action
is $J_0$ and the middle almost character has sign $-1$,
also fixed by the value at $\Delta$.  Thus the normalizing
monomials remove exactly the two extra factors.
The slope just proved uniquely recovers the actual polynomial
as \eqref{two:signed}.  For the original positive word $b$,
$b\pi^{N-n}$ is twisted conjugate to
$w\Delta^\epsilon\pi^N$.  \cite[Theorem~7.1]{ZConcentration} gives
\eqref{two:Aformula}.

To read the parity, conjugate the two matrices at $u=-v$ by
$\operatorname{diag}(1,-\sqrt u)$ and remove a common minus
sign per letter.  They become
\[
        \begin{pmatrix}1&0\\1&v\end{pmatrix},
        \qquad
        \begin{pmatrix}v^{-1}&1\\0&1\end{pmatrix}.
\]
For a pure word of length $a$ the trace is $1+v^{\pm a}$.
For a mixed word with $a$ occurrences of $s$, the constant
second-state path gives $v^a$.  At a cyclically adjacent
$s,t^{-1}$ one may instead use the two off-diagonal entries,
giving $v^{a-1}$.  The entries are nonnegative Laurent
polynomials, so both terms occur.  The actual slope converts
these into opposite cohomological parities.
\end{proof}

\begin{corollary}\leavevmode\label{two:DMR}
Conjecture~4.2.7 of \cite{DMR} holds.  Moreover the simultaneous
shift $H_1(b\Delta)=C H_0(b)$ holds for every positive $b$
in type $A_2$.
\end{corollary}

\begin{proof}
For the split normal forms of \cite[Proposition~4.2.5]{DMR},
the slope is $\ell(b)-\varphi(b)$.  To check the nonperiodic
cases, write $s=y^{-1}x$ and $t=xy^{-1}$.  In a cyclic product
of $2k$ alternating runs of lengths at least two beginning
with $s$, each $s$-to-$t$ junction gives $xx=\pi$.
The remaining pairs are $y^{-1}x$ or $y^{-2}x$ since the run
lengths are at least two.  With an initial $\Delta$ and $2k-1$
runs beginning and ending in $s$, the closing $s$ pairs with
the initial $x$, giving the same $k$ central factors.  Each
central factor contributes five to the slope and six to the
length, giving the asserted value of $\varphi$.  For a single
power it is zero, and the short cases and multiplication by
$\pi$ follow directly from \eqref{two:Aformula}.  The trace
formula is consequently
\[
       H_0(b)=(-z)^{\ell(b)-\varphi(b)}
                     \operatorname{tr}(R_{-zT}(b)).
\]
The crossing assertion follows by applying
\eqref{two:Aformula} to $b$ and $b\Delta$.
\end{proof}

For instance with $j,k\ge1$, $X=zT$ and
$S_j(X)=1+\cdots+X^{j-1}$, direct multiplication gives
\[
 H_0(s^jt^k)=
 z^{j+k-1}\bigl(X S_j(X)S_k(X)-X^j-X^k\bigr)
 \quad\text{if }(j,k)\ne(1,1).
\]
For $(1,1)$ the value is $z^3T$.  If just one exponent is
one, the cyclic reduction $s^j t\sim\Delta s^{j-2}$ for
$j\ge2$ explains the same slope, including the zero case.

\subsection{Even dihedral braid length}

Here $m=4$ in type $B_2$ and $m=6$ in type $G_2$.  Then $\Delta$
is central.  The following reduction uses only the braid relation
and cyclic rotations.  Whenever an alternating string of length
$m$ occurs after a rotation, remove it and record a factor
$\Delta$.  Continue on the residual word.  Thus the original
word is carried to $\Delta^h v$ with $L=\ell(v)$, and no rotation
of $v$ exposes another such string.  The factor already extracted
does not obstruct a rotation of the residual word, by centrality.

\begin{theorem}\leavevmode\label{two:BG}
In the split case the complete list of disjoint residual words,
up to cyclic rotation and interchange of $s,t$, is
\[
\begin{array}{c|c|c|c}
 &\text{one letter or empty}&\text{short alternating}
 &\text{other mixed}\\ \hline
 B_2 &s^{2a}&st&(st^2)^{2a'}\\
 G_2 &s^{2a}&st,\ (st)^2&(stst^2)^{2a'}
\end{array}
\qquad (a\ge0,\ a'\ge1).
\]
This criterion is independent of $h$ and of choices during the
reduction.
\end{theorem}

We also give a separate statement for the exceptional endomorphisms.
Here $F^2$ is split with parameter $Q=2^{2a+1}$ or $3^{2a+1}$
respectively, $a\ge0$, and the induced permutation $\theta$ exchanges
$s,t$. Set $\Gamma=G^F$, $\Phi=(F^2)^*$ and $q=\sqrt Q$
in the conventions of \cite[\S\S2.2.8, 3.3.5]{DMR}. A term
$T^i$ records weight $2i$ and an eigenvalue of absolute
value $Q^i$ for $\Phi$. In this case $A_\rho$ is the degree
of the generic degree in $q$. Replace rotation of $uv$ to $vu$
by rotation to $v\theta(u)$ throughout the reduction.  This
works since $\theta(\Delta)=\Delta$.

\begin{theorem}\leavevmode\label{two:exceptional}
For $ {}^2B_2$ and $ {}^2G_2$ under the exceptional Frobenius
hypothesis just stated, the disjoint residual words are exactly the
empty word and the alternating words of odd length less than $m$.
In particular the parameter $\varepsilon_n$ in
\cite[Theorem~4.4.4]{DMR} is $-1$ for all $n\ge0$.
\end{theorem}

\subsubsection{An obstruction using all the character rows}

We prove necessity in both theorems, putting $\epsilon=0$ for
the split case and $1$ for the exceptional case.  Take
$D=\{2\}$ for $B_2$ and $D=\{1,3\}$ for $G_2$.
For $d\in D$ use the two-dimensional Hecke representation
\[
 S_d(u)=\begin{pmatrix}-1&0\\\sqrt{du}&u\end{pmatrix},\qquad
 T_d(u)=\begin{pmatrix}u&\sqrt{du}\\0&-1\end{pmatrix},\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Write $R_{d,u}(b)$ for the product of these matrices along $b$.
The quadratic relation is immediate.  The product $S_dT_d$ has
determinant $u^2$ and trace $(d-2)u$, so its $(m/2)$-th power
is $\pm u^{m/2}I$ and agrees with the same power of $T_dS_d$.
This proves the braid relation.  The specializations at $u=1$
give all the irreducible two-dimensional dihedral representations,
as seen from the rotation eigenvalues.  The matrix $J$ implements
the permutation of the generators.

For a positive word $b$ let $c_i(b)$ be the real vector indexed by $D$
given by
\[
 c_{i,d}(b)=[u^i]\operatorname{tr}\bigl(R_{d,u}(b)J^\epsilon\bigr),
 \qquad i\in\tfrac12\mathbb Z.
\]
Let $V_i(b)$ be the virtual character obtained by taking the
alternating sum of the actual cohomology in weight $2i$.
Then for $i\ne j$ one has
\begin{equation}\label{two:Gram}
 \langle V_i(b),V_j(b)\rangle=c_i(b)\cdot c_j(b).
\end{equation}
Indeed \cite[Corollary~3.3.8(i)]{DMR} expands the weighted Euler
character in almost characters with the extended Hecke traces as
coefficients.  The matrices above use the extensions of
\cite[Lemmas~4.3.2 and 4.4.2]{DMR}.  Changing an extension by a
sign has no effect on \eqref{two:Gram}.  The almost characters
of the stable irreducibles are orthonormal.  To recall the
normalization, Deligne--Lusztig torus orthogonality gives
$\langle R_x,R_y\rangle=\#\{a\in W:ax=y\theta(a)\}$.
Taking the two weighted averages over $x,y$ with the extended
characters yields the ordinary scalar product of the coset
characters on $W\theta$.  It is the identity matrix by Schur
orthogonality on $W$, since each extension acts by a unitary
operator in a suitable invariant metric.  Every stable
one-dimensional Hecke representation has a monomial trace and
contributes zero to this off-diagonal formula.  This argument
incorporates every unipotent label, without requiring a separate
Fourier row formula for the cuspidal labels.

If $b$ is disjoint, for each irreducible the coefficients in the
$V_i(b)$ are either all nonnegative or all nonpositive.  In particular
\begin{equation}\label{two:necessary}
 c_i(b)\cdot c_j(b)\ge0\qquad(i\ne j).
\end{equation}
Rotations with $\theta$ preserve the trace, and $\Delta^h$ shifts
every exponent by $hm/2$ and multiplies each component by a fixed
sign.  Thus \eqref{two:necessary} must hold for $v$.  We use this
only as a necessary condition.

In the split case the pure power $s^L$, $L>0$, gives
$(-1)^L+u^L$ for each $d$.  Hence $L$ must be even.
For the remaining nonempty cases, read $v$ on the infinite line
by the rule $v_{i+L}=\theta(v_i)$, where $\theta$ is the identity
in the split case.  Count the transitions between distinct letters
in one period.  Their number $r$ is positive, even in the split case
and odd in the exceptional case.  Start at a transition and record
the $r$ run lengths $a_i$.  If $r=L$ the word is alternating and
$L<m$, giving the short cases in the two statements.  We may
therefore assume $0<r<L$.

\begin{lemma}\leavevmode\label{two:endpoints}
Let $G$ be the subgraph on singleton runs of the cycle of $r$
runs, using a single edge for $r=2$.  For $r=1$ put $G=\varnothing$.
Write $I_G(X)=\sum_A X^{|A|}$ over independent subsets of vertices.
Then the traces have no exponents below $r/2$ and
\[
 |c_{r/2,d}(v)|=d^{r/2}|I_G(-1/d)|,\qquad
 c_{L-i,d}(v)=(-1)^{L+\epsilon}c_{i,d}(v).
\]
\end{lemma}

\begin{proof}
Substitute $u=-X$, write $c=\sqrt{-dX}$, and
$S_a=1+X+\cdots+X^{a-1}$.  After extracting a sign per letter
and conjugating by $\operatorname{diag}(1,-1)$ the run matrices
are
\[
 L_a=\begin{pmatrix}1&0\\ c S_a&X^a\end{pmatrix},
 \qquad
 R_a=\begin{pmatrix}X^a&c S_a\\0&1\end{pmatrix}.
\]
Conjugation changes $J$ only by a sign.  In the trace expansion
the path switching at every run uses state $1$ just after each
$L_a$ and state $2$ just after each $R_a$.  At the seam the
states are exchanged if $\epsilon=1$, precisely as required by
the rule extending $v$.  Call a bond defective when the path
there uses the other state.  Two consecutive defective bonds
are forbidden by the zero entry of their common run.  A defect
just after run $i$ replaces the two switches on runs $i,i+1$
by a diagonal of cost $X^{a_i}$ and a diagonal of cost $1$.
Conversely every set of nonadjacent defects gives exactly this
path.  In the case $r=1$ the twisted trace is directly $cS_{a_1}$
up to sign.  Thus the lowest possible power is $X^{r/2}$ and
each singleton defect multiplies its coefficient by $-1/d$.
This proves the first formula including the effect of the
substitution on absolute values.

For reciprocity put
\[
 M=\begin{pmatrix}\sqrt{du}&1+u\\-1-u&-\sqrt{du}\end{pmatrix}.
\]
This matrix is invertible over the rational function field in
$\sqrt u$, anticommutes with $J$ and satisfies
$S_d(u)M=M(-uS_d(u^{-1}))$.  Conjugating by $J$ gives the
same identity for $T_d$.  Taking the trace gives the second
formula.
\end{proof}

Write $l$ for the number of runs of length at least two and
$n_j$ for the number of connected paths of $j$ singleton runs
in $G$.  Each such path, extended by one letter at each end,
is an alternating string of length $j+2$.  These letters are
distinct positions in one period, even when there is just
one long run.  Thus $j\le m-3$ and
$l\ge\sum_j n_j$.  The endpoint formulas specialize as follows.
\[
\begin{array}{c|c|c}
 m& d & |c_{r/2,d}|\\ \hline
 4&2&2^{(l-n_1)/2}\\
 6&3&2^{n_1}3^{(l-n_1-n_3)/2}
\end{array}
\]
Indeed the independence polynomials of paths of lengths $1,2,3$
at $-1/3$ are $2/3,1/3,1/9$, and the single vertex at $-1/2$
gives $1/2$.  In particular the endpoint vector is nonzero.

The endpoints $r/2,L-r/2$ are distinct.  By reciprocity,
condition \eqref{two:necessary} forces $L+\epsilon$ even,
so their vectors are equal.  The same condition now gives
\begin{equation}\label{two:norm}
 4\|c_{r/2}(v)\|^2
 \ \le\ \Big\|\sum_i c_i(v)\Big\|^2
 \ \le\ 4|D|.
\end{equation}
The upper bound is the trace bound in dimension two at $u=1$
for the finite group extended by the diagram permutation.
For odd $r$ the exponent of $2$ in the first row or of $3$
in the second row of the table is a nonnegative half-integer
outside $\mathbb Z$.  Its contribution to the squared norm is
at least $2$ or $3$ respectively, contradicting \eqref{two:norm}.
This finishes necessity for Theorem~\ref{two:exceptional}.

In the split case the trace polynomials have integral coefficients
because switches occur in pairs, and for $m=6$ the coefficients
for $d=1,3$ are congruent modulo $2$ for the same reason.
Consequently for $m=4$ the endpoint has absolute value one,
and for $m=6$ both components have absolute value one.  Indeed
the nonzero $d=3$ component must be $\pm1$ by the norm bound,
forcing the other component odd.  Equality throughout
\eqref{two:norm} leaves no other coefficients, since every
additional squared norm would increase the middle member.
For $m=4$ we obtain $l=n_1$.  For $m=6$ we obtain
$n_1=n_2=0$ and $l=n_3$.  Up to rotation and letter interchange,
the respective words therefore have the forms
\[
 \prod_{i=1}^k st^{a_i},\qquad
 \prod_{i=1}^k stst^{a_i},\qquad a_i\ge2,
\]
where $a_i$ now enumerate only the long runs.

We give the next-coefficient check since equality at the two
endpoints alone would allow excess length in these long runs.
Conjugate $X^{-1}L_1R_a$ by $\operatorname{diag}(c/X,1)$,
with the inverse on the left.  This gives
\[
 C_a=\begin{pmatrix}X^{a-1}&S_a\\-dX^{a-1}&1-dS_a\end{pmatrix}.
\]
After removing $X^{r/2}$ the trace is, up to sign, the trace of
the product of the following matrices $M_a$.
\[
 \begin{aligned}
  m=4,\ d=2:\quad & M_a=C_a,\\
  m=6,\ d=3:\quad & M_a=C_1C_a=
               \begin{pmatrix}-2X^{a-1}&1-2S_a\\3X^{a-1}&3S_a-2\end{pmatrix}.
 \end{aligned}
\]
At $X=0$ the matrices for all $a\ge2$ are
$M_0=\left(\begin{smallmatrix}0&1\\0&-1\end{smallmatrix}\right)$
in the first case and $-M_0$ in the second.  For $k\ge2$, the
coefficient of $X$ in the product trace is respectively
\[
  2(-1)^{k-2}\#\{i:a_i>2\}
  \qquad\text{or}\qquad
  3\#\{i:a_i>2\}.
\]
Indeed cyclicity places each differentiated matrix first and
$M_0^2=-M_0$.  The first column of the derivative contributes
exactly the cancellation when $a_i=2$.  For $k=1$ and $a_1>2$
the derivative of the trace is $-2$ or $3$.  If any $a_i>2$,
then $L-r=\sum_i(a_i-1)\ge2$.  This nonzero coefficient is
strictly between the two endpoints, which was excluded above.
All $a_i$ are therefore two, and $L$ even makes $k$ even.
This proves necessity for Theorem~\ref{two:BG}.

\subsubsection{Actual degree arguments for sufficiency}

First suppose $F$ split.  For any rotation $w$ of the dihedral
group, each $x\in W$ commutes with $w$ or inverts it.  In the
latter case the two inequalities of \cite[Theorem~3.1]{ZDisjoint}
are opposite inequalities on the same pair.  Thus the positive
reduced lift of $w$ has disjoint degrees, including $w=w_0$.
These lifts include the empty word and the short alternating
words of even length.  For such a short word $v=(st)^j$ the
positive complement of $\Delta v$ to $\pi$ is $(st)^{m/2-j}$.
Reversal is again a reduced rotation word.  \cite[Theorem~7.1]{ZConcentration}
therefore proves disjointness for $\Delta^h v$ for all $h$.

For $s^{2a}\Delta^h$, the proof of
\cite[Proposition~3.3.17]{DMR} gives actual nonnegative
polynomials $H_s,H_i$ with
\[
 H(s^j\Delta^h)=z^j H_s+U^j H_i
\]
in the representation ring with degrees and weights.  Here use
centrality and take $H$ on all labels.  At $j=0$ the sum is
disjoint by the preceding paragraph, so both shifts for even
$j$ preserve disjointness.  Finally the special mixed power with
$k$ factors is cyclically $(tst)^k$ or $(tstst)^k$.  In each
case this is $(\Delta s^{-1})^k$.  Including the extracted
factor, a positive complement to $\pi^N$ is
$s^k\Delta^{2N-h-k}$ for $N=\lceil(h+k)/2\rceil$.  When $k$
is even this complement and its reversal are covered by the
pure-power case.  \cite[Theorem~7.1]{ZConcentration} proves the claimed
sufficiency for both split types.

For the exceptional cases we verify the geometric inputs
independently of any mixed full-twist assertion for ordinary
Frobenius.  The proof of \cite[Theorem~3.1]{ZDisjoint} uses just
the permutation of the cells and the finite \'{e}tale Lang cover.
These hold for the exceptional $F$.  Indeed $dF$ on the Lie
algebra has square zero, and $1-dF$ is invertible.  More generally
the differential of $\operatorname{Ad}(g)F$ is nilpotent
since its square is the differential of an inner twist of
$F^2$.  Thus the Lang--Steinberg torsor is \'{e}tale.
Realize $\theta$ geometrically as reflection in the bisector
of the fundamental dihedral chamber.  For an odd alternating
word $w$ of length less than $m$, $g=w\theta$ is a rotation.
Give $W\theta$ the Bruhat order transported from $W$ by right
multiplication by $\theta$, equivalently by left multiplication
since $\theta$ preserves the order.  The inequalities become
\[
 xg\le gx,\qquad xg^{-1}\le g^{-1}x .
\]
Again $x$ commutes with $g$ or inverts it, so the criterion
gives disjoint degrees.

For clarity the unweighted complement argument also works
for these endomorphisms.  In \cite[Theorem~4.2]{BDR}, where
some power of $F$ need only be a Frobenius, the isomorphism
in the proof before taking dimensions is obtained by translating
the right-adjoint image of a label by the inverse full twist.
It applies with any source kernel.  For the inverse of the
standard kernel of a positive word $a$, the source is the
costandard of the reversed word $a^*$, suppressing Tate twists.
By \cite[Proposition~3.1(ii)]{BDR} its induction is
$R\Gamma(X(a^*),K)[N+\ell(a)]$, $N=\dim\mathcal B$.
The base change used here can also be checked after pulling
back from flags to $G$ by $g\mapsto gB_0$ for an $F$-stable
$B_0$.  Translating the endpoints by $g^{-1}$ gives
$(B_0,g^{-1}F(g)B_0)$, a smooth change of the second endpoint
by the \'{e}tale Lang cover.  Equivariance trivializes the
first endpoint locally. Hence smooth base change applies.
For a positive complement $c$ with $ca=\pi^n$, the shift
by the inverse twist in the cell with invariant
$N-A_\rho$ gives the ordinary cohomology degree
\[
        i-\ell(c)+\ell(a)-2n(N-A_\rho)
\]
on $X(a^*)$. Since $\ell(c)+\ell(a)=2nN$,
Poincar\'e duality for the smooth variety of dimension $\ell(a)$
then identifies the multiplicity of $\rho$ at degree $i$ for
$c$ with that of the
dual label at degree $n(4N-2A_\rho)-i$ for $a^*$.
In particular each label undergoes a degree reflection and shift.

Thus all even powers $\Delta^h$ times one of the odd short
words are covered by full-twist translation.  For odd $h$
complete the odd word to $\Delta$ by the alternating suffix,
itself of odd length less than $m$.  Its reversal is of the
same kind.  This gives the required complement to
$\pi^{(h+1)/2}$.  For the empty residual word,
\cite[Theorems~4.3.5 and 4.4.4, row $y=1$]{DMR} gives only
trivial and Steinberg for $\Delta^h$.  This proves sufficiency
in Theorem~\ref{two:exceptional}.  In the row $sts,tst$ of
the latter table, let $\zeta_{12}$ be the primitive twelfth
root used there. The two sums denoted by $A,B$ in that table
have common part
$D=\rho_{\zeta_{12}^5}+\rho_{\zeta_{12}^7}$. Their other terms
are the two labels of phases $\pm\sqrt{-1}$ and the two primed
labels of the same phases, respectively. Up to the common
shift the coefficient of each simple in $D$ is
$(1+\varepsilon_n)(z^3+z^4)T^{3/2}$.
Disjointness therefore forces $\varepsilon_n=-1$.

\begin{example}[Three different middle degrees]\label{ex:signedrank}
In split type $A_2$ use the positive word
$b=s^2t\Delta=st^{-1}\pi$, where $t^{-1}\Delta=st$.
Multiplying the two matrices in \eqref{two:signed} gives
\[
       \operatorname{tr}(R_u(st^{-1}))=1-u-u^{-1}.
\]
Since $e(st^{-1})=0$, the actual middle polynomial is
\[
           H_0(b)=z^7T^2+z^8T^3+z^9T^4.
\]
For the unitary gallery $b\Delta$ all three degrees increase
by four and all three weights by three. In either form a
weight fixes the degree of the middle label, yet this label
occurs in both parities.
\end{example}

\begin{example}[The effect of an extra run]\label{ex:dihedral}
For the split groups let $v=st^2$ in type $B_2$ and
$v=stst^2$ in type $G_2$. No cyclic shift of $v^a$, $a>0$,
contains the alternating string of full length. The longest
alternating strings have lengths three and five respectively,
because of the two consecutive letters $t$ in each copy.
Theorem~\ref{two:BG} gives
\[
\begin{array}{c|ccc}
  &\Delta^h v&\Delta^h v^2&\Delta^h v^3\\ \hline
 B_2&\text{overlap}&\text{disjoint}&\text{overlap}\\
 G_2&\text{overlap}&\text{disjoint}&\text{overlap}
\end{array}
\quad (h\ge0).
\]
Indeed the copies can be counted by the double occurrences
of $t$ on the circle. A cyclic relabelling cannot turn an
odd number of copies into an even one.
\end{example}

\section{One parameter for the two forms of type A}
\label{half:section}

In this section $G=\mathrm{GL}_n$,
$F_+(g)=g^{(q)}$ and $F_-(g)=J(g^{(q)})^{-{\rm t}}J^{-1}$, where $J$
is the anti-diagonal permutation matrix. We use $F_+^*$ on the split
side and $(F_-^2)^*$ on the unitary side. For a word $b$ in simple
generators, some of which may allow equality, put
\[
 m_\lambda^\pm(b;i,j)=
 \dim\operatorname{Hom}_{G^{F_\pm}}\!
 \left(\rho_\lambda^\pm,
   \operatorname{Gr}^W_j H_c^i(X_{F_\pm}(b),K)\right).
\]
We use the ordinary partition labelling, with $(n)$ trivial.
Write $\lambda'$ for transpose, $N=\binom n2$,
$n(\lambda)=\sum_{i\ge1}(i-1)\lambda_i$, and
\[
 a_\lambda=n(\lambda),\quad A_\lambda=N-n(\lambda'),\quad
 d_\lambda=2N-A_\lambda,\quad k_\lambda=d_\lambda-a_\lambda .
\]
These $a,A$ are the valuation and degree on both sides by the
type $A$ hook degree formula. Let $P_I(z)=\sum_{w\in W_I}z^{\ell(w)}$
for a standard parabolic $W_I\subset S_n$, let $S$ be the full set
of simple reflections, and put
\[
 \mathcal A=\mathbb Q[t,t^{-1},P_S(t)^{-1}] .
\]
In particular specialization at either $q$ or $-q$ is defined.

\begin{theorem}\leavevmode\label{half:complex}
For each $b,\lambda$ one can construct finite complexes
$C_{\lambda,e}(b)$ of finite free $\mathcal A$-modules, nonzero for
only finitely many integers $e$, satisfying for every prime power $q$
\begin{align*}
 m_\lambda^+(b;h+2e,2e)
   &=\dim H^h(C_{\lambda,e}(b)|_{t=q}),\\
 m_\lambda^-(b\Delta;h+2e+d_\lambda,2e+k_\lambda)
   &=\dim H^h(C_{\lambda,e}(b)|_{t=-q}).
\end{align*}
All omitted weights for the respective labels vanish.
On the first line Frobenius acts by $q^e$, on the second by
$(-q)^{2e+k_\lambda}$, with no nontrivial Jordan blocks.
The second line also computes the spectrum for an arbitrary unitary
word $c$ by using the complex construction for $b=c\Delta^{-1}$.
\end{theorem}

\begin{corollary}\leavevmode\label{half:generic}
For every fixed partially closed word $b$ the formula
\[
 m_\lambda^+(b;i,j)=
 m_\lambda^-(b\Delta;i+d_\lambda,j+k_\lambda)
\]
holds simultaneously in all bidegrees and for all labels outside a
finite effectively computable set of $q$. For either form separately,
the entire table for a fixed word $c$ is independent of $q$ outside
a finite effectively computable set, with no restriction on the
position of the closed steps.
\end{corollary}

The exceptional set and the values on it will be given by elementary
divisors at the end of the proof. We first construct the comparison.
The action of a half twist on polynomials is essential to the sign in
$t=-q$.

\subsection{Bimodules and a twisted trace}

Work first over a characteristic zero field $k$.
Set $R=k[x_1,\ldots,x_n]$ with $\deg x_i=1$ and
\[
 B_I=R\otimes_{R^{W_I}}R,\qquad B_s=B_{\{s\}},\qquad
 \mathbf1=R.
\]
Let $\mathcal S$ consist of tensor products over $R$ of the $B_s$,
finite sums and homogeneous degree-zero direct summands.
Use all homogeneous bimodule maps, with the sum of the homogeneous
spaces as the morphism space. There are no grading signs in this tensor
category. A copy placed $a$ degrees higher is denoted by $\langle a\rangle$.
We may instead record this shift by an inclusion of degree $a$ and
a projection of degree $-a$. We use the latter convention for
decompositions. The $B_I$ belong to $\mathcal S$, as is also recalled
below.

For $t\in k^\times$ let $D_t$ be the strict monoidal automorphism fixing
objects and sending a degree-$a$ map to $t^a$ times that map. Define
$\mathcal T_t$ with the same objects as $\mathcal S$. A morphism
$A\to B$ is a sum of symbols
\[
  [X,f],\qquad f:A X\longrightarrow D_t X\, B ,
\]
where juxtaposition denotes tensor product. Impose linearity in $f$ and
the relation
\begin{equation}\label{half:slide}
 [X,f(1_A\otimes u)]=[Y,(D_t u\otimes 1_B)f]
 \quad (u:X\to Y,\ f:A Y\to D_t X\,B).
\end{equation}
The degree is that of $f$. Composition is
\[
 [Y,g]\circ[X,f]=
 [X Y,(1_{D_t X}\otimes g)(f\otimes 1_Y)] .
\]
Tensor interchange proves that the relation is respected in each
variable and that composition is associative. The usual arrows
$f$ give arrows $[\mathbf1,f]$. We spell out the elementary trace
facts we use, in order to keep track of the twist.

\begin{lemma}\leavevmode\label{half:trace}
In $\mathcal T_t$ the rotation
$r_{A,X}=[X,1_{X A X}]:X A\to A X$ is invertible. Suppose a $k$-linear
additive functor $T$ on $\mathcal S$ has natural isomorphisms
\[
 \sigma_{A,X}:T(A X)\longrightarrow T(D_t X\, A)
\]
which are the identity for $X=\mathbf1$ and for a product $X Y$ agree
with moving $Y$ first and $X$ second. Then $T$ acts on
$\mathcal T_t$, extending its action on the usual arrows. These
statements respect morphism degrees, with the evident rescaling if
$T$ doubles degrees.
\end{lemma}
\begin{proof}
We first specify the role of the grading. Objects may be enlarged by
formal shifts and images of degree-zero idempotents. For a degree-$d$
map $X\to Y$ its underlying arrow $X\langle a\rangle\to Y\langle b\rangle$
has degree $d+b-a$. In particular a degree-zero arrow between the
shifted objects can have nonzero degree before shifting. Both in the
original and the enlarged category the slide relation is imposed for
\emph{every} homogeneous arrow. The automorphism $D_t$ uses its
degree with the actual source and target.

This enlargement gives exactly the same trace Hom spaces between
original objects. Indeed, for an enlarged auxiliary object $X$ take
homogeneous arrows $j_i:X_i\to X$, $p_i:X\to X_i$ with $X_i$ original,
$\deg j_i=a_i$, $\deg p_i=-a_i$, and $\sum_i j_i p_i=1_X$.
Such arrows are obtained by composing the degree-zero maps for a
retract of a sum of shifts with the homogeneous identifications of
the shifted copies. Sliding $p_i$ gives the reduction
\begin{equation}\label{half:auxreduce}
 [X,f]=\sum_i t^{-a_i}
       [X_i,(p_i\otimes1_B)f(1_A\otimes j_i)] .
\end{equation}
For a single auxiliary shift by $a$ the extra factor is $t^{-a}$.
To see that the reduction gives an inverse on Hom, compare both
sides of \eqref{half:slide} for $u:X\to Y$ of degree $d$, using
degrees $a_i$ at $X$ and $b_j$ at $Y$. The component
$p_j^Y u j_i^X$ has degree $d+a_i-b_j$. Its slide in the original
category changes the coefficient from $t^{-a_i}$ to
$t^{-a_i}t^{d+a_i-b_j}=t^d t^{-b_j}$, exactly the coefficient
on the other side. This also proves independence of the splittings
by applying the comparison to an identity with two splittings.
For a shift or retract at a source or target, ordinary inclusion
and projection arrows give the same shift or idempotent corner
on trace Hom. Thus the only extra factor in \eqref{half:auxreduce}
comes from an auxiliary shift.

Every generator has left and right duals in this enlarged category.
In fact the divided difference $\partial_I=\partial_{w_I}:R\to R^{W_I}$
for the longest parabolic element gives a perfect Frobenius pairing
$(x,y)\mapsto\partial_I(xy)$ of degree $-\ell(w_I)$.
For example this follows by successively adjoining an ordered root
of a monic polynomial whose coefficients are the elementary symmetric
functions in the remaining variables. At each step the powers below
the degree of the monic polynomial are a free basis and extraction
of the highest coefficient is a perfect pairing by triangularity.
The composite functional is $\partial_I$ up to sign, since the
staircase monomial of top degree has alternating sum equal to the
Vandermonde determinant up to sign, and all lower basis monomials
are killed by degree. Apply this block by block.
For dual bases $x_i',y_i'$ of $R$ over $R^{W_I}$ one has evaluation
and coevaluation
\[
 B_I B_I\to\mathbf1,\quad r\otimes s\otimes z\mapsto r\partial_I(s)z,
 \qquad
 \mathbf1\to B_I B_I,\quad
 1\mapsto\sum_i x_i'\otimes1\otimes y_i'.
\]
The latter tensor is central for the outer $R$-actions by perfect
duality. The two triangle identities are the dual basis formulas.
With $B_I^\vee=B_I\langle-\ell(w_I)\rangle$ both arrows have
degree zero. Tensor products use the reversed product of duals,
shifts use the opposite shift on the dual, and sums use the direct
sum of the duals. For an image of a degree-zero idempotent take
the image of its dual idempotent. Inserting these projectors in
the two triangles gives the identity on the images.

Given $\eta:\mathbf1\to Y X$ and $\epsilon:X Y\to\mathbf1$
satisfying those identities, the inverse rotation is
\[
 [Y,(D_t\eta\otimes 1_A)(1_A\otimes\epsilon)] .
\]
In one composite slide $\epsilon$ by \eqref{half:slide}, in the other
slide $\eta$. The remaining ordinary arrows are the two triangle
identities, one acted on by $D_t$.

For the functor assertion one may likewise adjoin shifts and split
idempotents in the target, which is fully faithful on the original
Hom spaces. Extend $T$ by the corresponding shifts and corners.
On shifting the rotating block $X$ by $a$, the rotation $\sigma$
is multiplied by $t^a$ under the homogeneous identifications,
as required by naturality for $X\to X\langle a\rangle$. This
preserves the product identity since shift degrees add.
Take duality maps in the other order,
$\eta_X:\mathbf1\to X X^\vee$ and
$\epsilon_X:X^\vee X\to\mathbf1$. Define the action of $[X,f]$ by
\[
\begin{split}
 T(A)&\xrightarrow{\,T(1\otimes\eta_X)\,}T(A X X^\vee)
 \xrightarrow{\,T(f\otimes1)\,}T(D_t X\, B X^\vee)\\
 &\xrightarrow{\,\sigma\,}T(D_t X^\vee D_t X\, B)
 \xrightarrow{\,T(D_t\epsilon_X\otimes1)\,}T(B).
\end{split}
\]
For $u:X\to Y$, the identity
$(u\otimes1)\eta_X=(1\otimes u^\vee)\eta_Y$ moves $u$ to the dual
factor. Naturality of $\sigma$ changes it there to $D_t(u^\vee)$,
and the identity
$\epsilon_X(u^\vee\otimes1)=\epsilon_Y(1\otimes u)$ gives precisely
\eqref{half:slide}. For a product use
$\eta_{XY}=(1_X\otimes\eta_Y\otimes1_{X^\vee})\eta_X$
and the reverse formula for evaluation. Moving the two dual factors
successively and using naturality gives the composite of the two
displayed maps. The unit case gives the ordinary functor.
\end{proof}

\begin{lemma}\leavevmode\label{half:endunit}
If $t$ has infinite order, $\operatorname{End}_{\mathcal T_t}(\mathbf1)$
is concentrated in degree zero. There is an isomorphism
\[
  \operatorname{End}_{\mathcal T_t}(\mathbf1)\simeq
  \mathcal H_{t^{-1}}(S_n),\qquad
  [B_s,1]\longmapsto1+T_s,\quad
  [B_I,1]\longmapsto p_I=\sum_{w\in W_I}T_w ,
\]
where $(T_s+1)(T_s-t^{-1})=0$.
\end{lemma}
\begin{proof}
We recall the form of the Soergel categorification theorem used here
(\cite{EHfull}, or the geometric realization in \cite[\S3]{BY}).
The indecomposables up to shifts are $U_w$, one for each $w\in S_n$,
normalized to occur with shift zero in a reduced word for $w$.
They have $\operatorname{End}^0(U_w)=k$. Before halving polynomial
degrees the conventional bimodule is $B_s(1)$, with $(1)$ lowering
degrees by one. The corresponding Kazhdan--Lusztig generator is
$v(1+T_s)$, with parameter $v^{-2}$. Thus in our grading raising
degrees by one corresponds to $z=v^{-2}$, and the unshifted $B_s$
corresponds to $1+T_s$ in $\mathcal H_z$. The unshifted $B_I$ is
$U_{w_I}$ with character $\sum_{w\in W_I}T_w$ because the parabolic
flag correspondence is smooth. These descriptions also follow by
equivariant cohomology of intersection complexes normalized to have
constant open stalk in degree zero. Only even shifts occur before
halving degrees, by parity of the stalks and the decomposition of
Bott--Samelson objects.

Relation \eqref{half:slide} with one arrow the identity kills
$[X,f]$ for $\deg f\ne0$, since it equals $t^{\deg f}[X,f]$.
For $\deg f=0$, choose a decomposition with inclusions
$j_i:U_{w_i}\to X$ of degrees $a_i$ and projections $p_i'$ of
opposite degrees. Sliding each projection gives
\[
  [X,f]=\sum_i t^{-a_i}[U_{w_i},p_i'f j_i].
\]
These scalar coefficients, summed separately for each $w$, define
functionals on the quotient. Indeed in a relation with $\deg u=d$,
$\deg f=-d$, compare the two orders of composition on every pair of
indecomposable summands. A nonzero scalar return implies an isomorphism
up to shift, since a split inclusion between indecomposables is an
isomorphism. The two summands then have the same label and their
degrees satisfy $b_j=a_i+d$ in $Y,X$ respectively. The scalar returns
are equal and $t^{-a_i}=t^d t^{-b_j}$. If both are zero there is no
contribution. This also proves independence of the decomposition.
Hence the $[U_w,1]$ form a basis. Multiplication uses the split
Grothendieck ring with a shift by $a$ valued at $t^{-a}$. The order
of the tensor factors in composition gives the opposite ring, which
we identify with the Hecke algebra by $T_w\mapsto T_{w^{-1}}$.
\end{proof}

\begin{lemma}\leavevmode\label{half:retract}
Let $t$ have infinite order. In the idempotent completion of
$\mathcal T_t$, with $e_I=p_I/P_I(t^{-1})$, we have
\[
 B_I\simeq\bigoplus_{w\in W_I}
       (\mathbf1,e_I)\langle\ell(w)\rangle .
\]
Every object of $\mathcal T_t$ is a homogeneous retract of a finite
sum of shifted copies of $\mathbf1$.
\end{lemma}
\begin{proof}
We adapt the untwisted trace splitting of
\cite[Lemma~8.7]{GHW}. Put $C=B_I$, $P=P_I(t^{-1})$.
Take homogeneous dual bases as in Lemma~\ref{half:trace}, with
$a_i=\deg x_i'$. The multiset of the $a_i$ is that of the parabolic
lengths, as follows also from the successive monic bases above.
Define
\[
\begin{array}{ll}
 L_i:C\to C C,& r\otimes z\mapsto r\otimes x_i'\otimes z,\\
 P_i:C C\to C,& r\otimes s\otimes z\mapsto r\partial_I(y_i's)\otimes z .
\end{array}
\]
Then $\sum_i L_i P_i=1_{CC}$ and $P_i L_j=\delta_{ij}1_C$.
In the trace let $u_i=[C,L_i]:\mathbf1\to C$ and
$v_i=[C,P_i]:C\to\mathbf1$. Direct composition gives
\begin{align*}
 v_i u_j&=[CC,L_jP_i]=\delta_{ij}t^{-a_j}p_I,\\
 u_j v_i&=P[C,L_j P_i]\qquad\text{as endomorphisms of }C .
\end{align*}
For the first line use \eqref{half:slide} on $L_j$. For the second,
the arrow with auxiliary object $CC$ is
$f=(1_C\otimes L_j)(P_i\otimes1_C)$. Decompose the auxiliary object
using $L_k,P_k$. Each term after sliding $P_k$ has coefficient
$t^{-a_k}$ and arrow
$(P_k\otimes1_C)f(1_C\otimes L_k)=L_jP_i$.
This gives the second line. Consequently
$\sum_i u_i v_i=P r_{\mathbf1,C}$. One further slide of $L_i$ gives
$r_{\mathbf1,C}u_i=t^{-a_i}u_i$. Since the rotation is invertible,
\[
   \sum_i t^{a_i}u_i v_i/P=1_C .
\]
Together with the first line this gives the claimed splitting with
maps $u_i$ and $t^{a_i}v_i/P$. In particular $u_i e_I=u_i$ and
$e_I v_i=v_i$.

For the generation argument we give the reduction, since only ordinary
homogeneous splittings and rotations are needed from the reasoning
of \cite[Lemmas~8.11--8.15]{GHW}. Denote $B_{s_i}$ by $B_i$.
Each Bott--Samelson word is a summand in a sum of words in which
$B_{n-1}$ occurs at most once. Indeed decompose into indecomposables
and take a reduced expression for each permutation by inserting $n$
in a permutation of $1,\ldots,n-1$. Write any word with one occurrence
as $X B_{n-1}Y$ and rotate to $Y X B_{n-1}$. Apply the same reduction
to $Y X$ using $n-1$ letters. If the new block is $X' B_{n-2}Y'$,
then $Y'$ commutes with $B_{n-1}$ and we can rotate to
$Y'X'B_{n-2}B_{n-1}$. More generally at each stage the remaining
suffix has strictly increasing indices greater than the index under
consideration. All lower indices to its left following the chosen
occurrence commute with the suffix, so the reduction repeats.
This leaves subwords of $B_1\cdots B_{n-1}$.

On one consecutive block of $m$ strands put
$L_k'=B_{\{s_1,\ldots,s_{k-1}\}}$ for its first $k$ strands, using
indices local to the block. Consider $L_k' B_k\cdots B_{m-1}$,
starting with $k=1$. It is a summand of
$L_k'L_k' B_k\cdots B_{m-1}$ by the ordinary splitting of
$L_k'L_k'$. Rotate the first factor to the end and commute it back
to obtain $L_k'B_k L_k' B_{k+1}\cdots B_{m-1}$. By the ordinary
bimodule decomposition in Section~\ref{prelim},
$L_k'B_k L_k'$ is a sum of shifted $L_{k+1}'$ and $L_k'$.
In the first case $k$ increases. In the second there remains a disjoint
strictly smaller block starting after the first $k$ strands.
Other disjoint blocks commute with these operations. This terminates
in products of longest parabolic bimodules on disjoint blocks,
which are the corresponding $B_I$. The preceding splitting applies.
\end{proof}

In particular for a functor as in Lemma~\ref{half:trace}, evaluation
is a natural isomorphism
\begin{equation}\label{half:eval}
 \operatorname{Hom}_{\mathcal T_t}(\mathbf1,A)
  \otimes_{\mathcal H_{t^{-1}}} T(\mathbf1)
       \xrightarrow{\ \sim\ } T(A).
\end{equation}
It is the identity isomorphism for the unit, hence an isomorphism for
sums and retracts, with the recorded degrees.

\subsection{Geometric trace functors and the crossed rotation}

For this construction use $k=K$. We work with unshifted kernels and
unshifted convolution, removing the common shift $[N]$ in the
normalization used in \cite[Theorem~7.1]{ZConcentration}.
The bimodule $B_s$ is realized by the constant sheaf on the closed
simple correspondence in $\mathcal B^2$, extended by zero. The unit
is the constant sheaf on the diagonal, extended by zero. The
multiplication $\mu_s:B_s\to R$ is realized by restriction to the
diagonal. Likewise $B_I$ is realized on pairs of flags in the same
$I$-parabolic. We recall why this realization applies to \emph{all}
homogeneous maps. Equivariant hypercohomology identifies the rings
on one flag and on a closed simple correspondence with $R$ and
$R\otimes_{R^s} R$, in twice the displayed degrees, by the flag
bundle formula. Convolution of the kernels is carried to tensor
product. The equivariant full faithfulness theorem
\cite[Propositions~3.1.6, 3.2.1, 3.2.3 and 3.2.5]{BY}
identifies geometric $\operatorname{Ext}^{2a}$ between these
convolutions with degree-$a$ bimodule maps, compatibly with
composition. Indeed in the equivalent $B$-equivariant model on
$G/B$ the simple kernels, after shift and twist, are the simple
intersection complexes, and their convolutions are very pure as
required there. Undoing the shifts gives the asserted grading.
One may split idempotents on both sides.

Let $\omega$ be the monoidal involution on bimodules given by the
substitution $x_i\mapsto x_{n+1-i}$, so
$\omega(B_i)=B_{n-i}$. The two Frobenius pullbacks on this category
on the simultaneous group and variety nerve of
\cite[\S7]{ZConcentration} are respectively
\begin{equation}\label{half:frobtwist}
     D_q,\qquad D_{-q}\omega .
\end{equation}
To check this on maps it suffices by full faithfulness to compute the
pullback on equivariant hypercohomology. For a flag the $x_i$ are the
first Chern classes of the successive line quotients. Pullback gives
$q x_i$ and $-q x_{n+1-i}$ respectively. For a closed gallery kernel
the ring is a tensor product of the flag rings over the indicated
invariant rings, so pullback on elements of degree $r$ is $q^r$ and
$(-q)^r\omega$ respectively. Conjugating a degree-$a$ map by these
pullbacks gives \eqref{half:frobtwist}. This check is on the
Bott--Samelson objects, and carries over to the corresponding
summands.

Write $T_F(A)$ for cohomology of the kernel $A$ restricted to the
graph of $F$, with the action of $G^F$. In particular on a closed word
this is ordinary cohomology of its closed gallery, by proper base
change. A map of degree $a$ raises cohomological degree by $2a$.
There are natural rotations
\[
 T_F(A X)\longrightarrow T_F(F^*X\, A).
\]
Indeed in the integral over two flags, where $A$ is evaluated at
$(B_1,B_2)$ and $X$ at $(B_2,F(B_1))$, pull back by
$(C_1,C_2)\mapsto (C_2,F(C_1))$. This is a universal homeomorphism,
giving the asserted isomorphism by proper base change as in
\cite[Proposition~2.4]{BDR}. Pullback of kernels and interchange of
their exterior factors are natural also for the even shifted arrows
used here. Moving two successive factors gives the same substitution
on the space of three flags as moving their product, by functoriality
of pullback and proper base change. The rotations therefore have the
compatibility of Lemma~\ref{half:trace}. In particular, after
using the canonical identification of the pullback of the
diagonal unit with itself, rotation by the unit is invertible
and equal to its own square, hence is the identity.

For an open step use the two-term complex
\[
       \mathcal R_s=(B_s\xrightarrow{\ \mu_s\ }\mathbf1)
       \quad\text{in cochain degrees }0,1 .
\]
For a closed step use $B_s$ in degree zero. Let $\mathcal R_b$ be
their tensor product with the usual cochain signs. Apply $T_F$
termwise. Use $j$ for the ordinary cohomological degree of a closed
term and $h$ for the cochain degree. The resulting complex is exactly
the $E_1$ complex of \cite[Theorem~5.1]{ZConcentration}. Consequently
\begin{equation}\label{half:closedresolution}
 H^h(T_F(\mathcal R_b)^j)
  \simeq\operatorname{Gr}^W_j H_c^{h+j}(X_F(b),K).
\end{equation}
This step uses the actual face restrictions. In particular one need
not choose a realization of arbitrary complexes of geometric
$\operatorname{Ext}$ classes in a derived category.

\begin{lemma}\leavevmode\label{half:crossrotate}
The two additive functors, with both gradings retained,
\[
 T^+(A)=T_{F_+}(A),\qquad
 T^-(A)=H^*(T_{F_-}(A\mathcal R_\Delta))
\]
act on $\mathcal T_q$ and $\mathcal T_{-q}$ respectively. In the first
functor $h=0$. A trace morphism of degree $e$ preserves cochain
cohomology degree $h$ and raises $j$ by $2e$.
\end{lemma}
\begin{proof}
For the first functor this follows from \eqref{half:frobtwist}.
For the second, the half-twist centrality theorem
\cite[Theorem~3.26 and Remark~3.27]{EHcentral} gives natural
multiplicative isomorphisms in the homotopy category
\[
      X\mathcal R_\Delta\simeq\mathcal R_\Delta\,\omega(X).
\]
In detail, the theorem gives the commutation past the half twist
with the monoidal automorphism acting on polynomials by $w_0$,
on $B_s$ by diagram reversal, and on the multiplication by the
corresponding multiplication. Substitution by $w_0$ has precisely
these properties, so the uniqueness up to monoidal isomorphism in
that theorem identifies the automorphism with $\omega$. Use its
involutivity to write the commutation in the displayed direction.
The customary positive Rouquier generator has both terms shifted
down by one before polynomial degrees are halved. Removing that
common internal shift for each letter of $\Delta$ preserves the
commutation maps. Their cochain and internal degrees are zero and
naturality applies to graded maps.

In $T_{F_-}(A X\mathcal R_\Delta)$ commute $X$ past
$\mathcal R_\Delta$ and rotate the resulting last factor $\omega(X)$
to the front. The resulting twist is
$F_-^*\omega=D_{-q}$. The termwise additive functor carries
homotopies to homotopies. Passing to cochain cohomology gives actual
natural isomorphisms. The product condition follows by commuting
and rotating the factors one at a time, using naturality of rotation
in the other factors and multiplicativity of the half-twist
commutation. All arrows in this argument preserve the finite group
action. The degree assertion follows from the realization of the
graded maps and the cancellation of the degrees of the duality
arrows in Lemma~\ref{half:trace}.
\end{proof}

\subsection{The value at the unit}

Write $\chi_\lambda$ for the ordinary Specht character of $S_n$,
$f^\lambda=\chi_\lambda(1)$, and $S^\lambda_z$ for the corresponding
Hecke module of parameter $z$. The partition convention and the two starting galleries
are recalled in Section~\ref{prelim}.
\begin{lemma}\leavevmode\label{half:anchor}
Under the action in Lemma~\ref{half:crossrotate}, the multiplicity
space of $\rho_\lambda^\pm$ in $T^\pm(\mathbf1)$ is
$S^\lambda_{t^{-1}}$, for $t=q,-q$ respectively. Its only bidegree
$(h,j)$ is $(0,0)$ on the split side and $(a_\lambda,k_\lambda)$
on the unitary side.
\end{lemma}
\begin{proof}
On the split side the unit gives the finite set of rational
flags. On the unitary side it gives the cohomology of
$X_{F_-}(\Delta)$ by \eqref{half:closedresolution}.
By \cite[Lemma~8.2]{ZConcentration}, the respective bidegrees
in ordinary degree and weight are $(0,0)$ and $(d_\lambda,k_\lambda)$,
with total multiplicity $f^\lambda$. Subtracting the weight
from the degree gives the claimed cochain indices.
It remains to identify the module structure on the multiplicity
space $M_\lambda^\pm$. For each $I$, let
$b_{\lambda I}=\dim (S^\lambda_1)^{W_I}$. Insert $B_I$ ahead of the
unit or of $\Delta$, respectively. Stratifying the parabolic step by
$w\in W_I$ and taking the ordinary Euler character gives the
$\lambda$ coefficient
\[
   |W_I| b_{\lambda I}\quad\text{or}\quad
   (-1)^{d_\lambda}|W_I| b_{\lambda I}.
\]
Indeed the unweighted specialization in
\cite[Corollary~3.3.8(i)]{DMR} multiplies the Weyl group elements
in the prescribed order, including the final diagram operator.
The closed parabolic correspondence is smooth projective over each
flag. Consequently the resolution \eqref{half:closedresolution}
still applies to the remaining open letters, with that
correspondence fixed. Equivalently one can impose the endpoint on
the iterated smooth parabolic and simple correspondences exactly as
in \cite[Theorem~5.1]{ZConcentration}.

On the other hand, by Lemma~\ref{half:retract} the terms in
$T^\pm(B_I)$ for this label are $|W_I|$ copies of $e_I M_\lambda^\pm$
with even changes in $j$ and no change in $h$. Hence in both cases
$\dim e_I M_\lambda^\pm=b_{\lambda I}$.
For a parameter of infinite order the type $A$ Hecke algebra is
split semisimple with simple modules $S^\mu_z$ obtained by
specialization of free Laurent polynomial Specht modules
\cite{MathasHecke}. Moreover $\dim e_I S^\mu_z=b_{\mu I}$.
Indeed $e_I$ is idempotent over the Laurent polynomial ring with
$P_I(z)$ inverted, so its rank on a free Specht module is constant
there and can be evaluated at $z=1$. For the Young subgroups indexed
by partitions, $(b_{\mu I})$ is the unitriangular Kostka matrix by
Young's rule. These ranks therefore identify $M_\lambda^\pm$ uniquely
as $S^\lambda_{t^{-1}}$.
\end{proof}

\subsection{Complexes over the parameter ring}

\begin{proof}[Proof of Theorem~\ref{half:complex}]
At a parameter of infinite order take $\mathcal R_b$ term by
term and define the complex in internal degree $e$ by
\begin{equation}\label{half:complexdef}
 C_{\lambda,e}(b;t)=
 \operatorname{Hom}_{\mathcal T_t}^e(\mathbf1,\mathcal R_b)
         \otimes_{\mathcal H_{t^{-1}}} S^\lambda_{t^{-1}} .
\end{equation}
Its cochain grading comes from $\mathcal R_b$. By
\eqref{half:eval} and Lemma~\ref{half:anchor}, at $t=q$ this is
the $\rho_\lambda^+$ multiplicity complex in the closed resolution
in degree $j=2e$. This gives the first formula.

For $t=-q$ resolve both $b$ and $\Delta$. At fixed $j$, take
cohomology first in the $\Delta$ direction of this finite double
complex, after applying $\operatorname{Hom}_{G^{F_-}}(\rho_\lambda^-,-)$.
By \eqref{half:eval} and the two preceding lemmas only the row of
$\Delta$ cochain degree $a_\lambda$ survives. For
$j=2e+k_\lambda$ this row, with its differential in the $b$ direction,
is exactly \eqref{half:complexdef}, by naturality of evaluation.
No higher differential is possible and there is one term for each
total degree. The total ordinary cohomological degree is
$h+a_\lambda+2e+k_\lambda=h+2e+d_\lambda$ by
\eqref{half:closedresolution}. This proves the second formula.

To handle $c$ without the final $\Delta$, use the inverse word in
reverse order with
\[
  \mathcal R_s^{-1}=
   (\mathbf1\longrightarrow B_s\langle-1\rangle),\qquad
 1\longmapsto x_i\otimes1-1\otimes x_{i+1},\quad s=s_i ,
\]
in degrees $-1,0$. The displayed element is central for the two
$R$-actions by the elementary symmetric relations on $x_i,x_{i+1}$.
This is an inverse on both sides up to homotopy. Indeed
$B_s B_s$ splits with middle basis $1,x_i$. In either tensor product
the degree $-1$ term maps isomorphically to the degree-zero summand
corresponding to $x_i$, and the summand corresponding to $1$ maps
isomorphically to the degree-one term, up to signs. Cancelling those
pairs leaves $\mathbf1$ in degree zero. In using internal shifts
$\langle a\rangle$ shift $j$ by $2a$, retaining the same cochain
grading. The two-term cancellations are homogeneous for this convention.
It follows that
$T_{F_-}(\mathcal R_c\mathcal R_\Delta^{-1}\mathcal R_\Delta)$
and $T_{F_-}(\mathcal R_c)$ are homotopy equivalent at each $j$.
The same single-row proof applies. This use of inverse complexes
requires no geometric interpretation of a negative letter.

On the split anchor Frobenius is the identity. On the unitary anchor
\cite[Corollary~5.4.3]{DMR} gives $(F_-^2)^*$ eigenvalues $(-q)^j$
in weight $j$. All labels occur on the respective anchors.
\cite[Theorem~5.1]{ZConcentration} therefore gives the asserted scalars and
semisimplicity throughout.

We finish by verifying explicitly that \eqref{half:complexdef}
has one finite matrix construction over $\mathcal A$. First all
ordinary homogeneous bimodule decompositions used in the proof can
be made over $\mathbb Q$. Homogeneous maps of any fixed degree are
solutions of finite linear systems over $\mathbb Q$, using left
polynomial bases and requiring commutation with each right $x_i$.
The same holds on specified summands. These systems commute with
extension of scalars. Induct on length to realize $U_w$ over
$\mathbb Q$. In a reduced word for $w$ the top summand occurs once
and all others have lower labels with specified shifts. Given any
known lower summand, the pairing of inclusion and projection spaces
in opposite degrees takes values in its scalar degree-zero endomorphisms.
If a copy occurs over an extension, this pairing is nonzero, so a
rational pair with nonzero composition exists. Scale and split off
that copy. Repeating leaves the top summand over $\mathbb Q$.
The same argument splits arbitrary words. The list of summands and
shifts is computed by the Kazhdan--Lusztig basis multiplication.

Now use the actual retractions of Lemma~\ref{half:retract} on every
term. Inclusions and projections in the ordinary category are rational,
rotations and their inverses require only integral powers of $t$,
and the parabolic splittings additionally require $P_I(t^{-1})^{-1}$.
These belong to $\mathcal A$ by parabolic factorization of $P_S$.
Conjugating an ordinary map by the chosen retractions gives a matrix
of trace endomorphisms of $\mathbf1$. Compute each entry by the
projection formula in Lemma~\ref{half:endunit}, decomposing the
auxiliary object by the preceding ordinary linear algebra. Only
degree zero on the unit contributes. The corresponding Hecke
elements have coefficients in $\mathcal A$ and the procedure
specializes to the same retractions at each parameter of infinite
order. Tensor now with the Laurent polynomial Specht form. The
term idempotents and the maps between their images are matrices over
$\mathcal A$. The identities for these matrices, including square
zero of the differential, hold over $\mathbb Q(t)$ by the trace
construction and hence over $\mathcal A$. Images of the idempotents
are direct summands and commute with specialization. Since
$\mathcal A$ is a localization of a principal ideal domain, these
summands are finite free, with computable bases by ordinary polynomial
matrix reduction. Only the finitely many shifts of unit summands
can contribute to \eqref{half:complexdef}. This constructs
$C_{\lambda,e}(b)$ and concludes the proof.
\end{proof}

\begin{proposition}\leavevmode\label{half:smith}
Fix $b,\lambda,e$. Let $\beta_h$ be the dimension of the degree-$h$
cohomology over $\mathbb Q(t)$ of the complex in
Theorem~\ref{half:complex}. For each $h$ let $J_h(u)$ be the number
of nonzero invariant factors of its differential from $h$ to $h+1$
that vanish at $u$, counted with their occurrences in Smith form.
For $u=q$ or $-q$ the corresponding cohomology dimension is exactly
\[
       \beta_h+J_{h-1}(u)+J_h(u).
\]
In particular the crossed formula of Corollary~\ref{half:generic}
for fixed $b,q$ in all labels and degrees holds if and only if
$J_h(q)=J_h(-q)$ for all $\lambda,e,h$. For either specialization
separately, independence of the table from $q$ holds if and only if
all its $J_h$ vanish at all the relevant prime-power specializations.
\end{proposition}
\begin{proof}
The rank of a matrix after specialization is its generic rank less
the number of nonzero invariant factors killed by specialization.
Subtract the two adjacent ranks from the constant term dimension.
Equality in all degrees of the sums of adjacent corrections is
equivalent to equality of each correction, starting below the
smallest degree. The last assertion follows from nonnegativity
and the fact that the generic value is attained at infinitely many
prime powers.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{half:generic}]
Clear unit denominators in the finitely many nonzero invariant
factors, and retain integer roots of absolute value a prime power.
These form a finite computable list. Proposition~\ref{half:smith}
both proves the generic formula and decides each candidate on this
list, so the exact set of failures for a given word is computable.
\end{proof}

\begin{example}[The starting weights on three strands]\label{ex:anchor}
For the empty split word the multiplicity of a label is the
degree of its symmetric group character. To get the unitary
table of $\Delta$ one translates a separate copy of the origin
for each label.
\[
\begin{array}{c|ccc|cc}
 \lambda&f^\lambda&n(\lambda)&n(\lambda')&
     \text{split }(i,j)&\text{unitary }(i,j)\\ \hline
 (3)&1&0&3&(0,0)&(6,6)\\
 (2,1)&2&1&1&(0,0)&(4,3)\\
 (1,1,1)&1&3&0&(0,0)&(3,0)
\end{array}
\]
For $b=s_1s_2$ the normalized polynomials, in the same order,
are $u^2,zu,z^2$, by the trivial, middle and Steinberg formulas
of Section~\ref{two:section}. The middle entry $zu$ means
$(i,j)=(3,2)$ for $b$ and $(7,5)$ for $b\Delta$. Its unitary
eigenvalue is $-q^5$.
\end{example}

\section{The terminal term and the first two weights in type A}
\label{half:terminalsection}

Here all letters of $b=s_{\sigma_1}\cdots s_{\sigma_L}$ are open.
Use the conventions of Theorem~\ref{half:complex}. Put
\[
 m_{\lambda,e}^+(h)=m_\lambda^+(b;h+2e,2e),\qquad
 m_{\lambda,e}^-(h)=
 m_\lambda^-(b\Delta;h+2e+d_\lambda,2e+k_\lambda).
\]
Let $I$ be the support of $b$. For each connected component $C$ of
$I$ write $r_C$ for the number of letters in that component, including
repetitions. Thus $W_C=S_{|C|+1}$. Define an ordinary $W_C$-module
valued polynomial $P_{b,C}$ by
\[
 P_{b,C}(X)=
 \begin{cases}
 \displaystyle\sum_{j=0}^{r_C} S_1^{(j+1,1^{r_C-j})}X^j,
       &r_C=|C|,\\[4pt]
 \operatorname{sgn}_{W_C}+\mathbf1_{W_C}X^{r_C},
       &r_C>|C|.
 \end{cases}
\]
Use exterior tensor products in multiplying polynomials on distinct
components.

\begin{theorem}\leavevmode\label{half:terminal}
For every prime power $q$, both tables vanish outside
\[
           0\le e\le L,\qquad L-2e\le h\le L-e .
\]
Their entire terminal term is given by
\[
 \sum_e m_{\lambda,e}^\pm(L-e)X^e
   =\left\langle
          \operatorname{Res}^{S_n}_{W_I} S_1^\lambda,\,
          \prod_C P_{b,C}(X)
     \right\rangle_{W_I}.
\]
In particular the crossed formula holds for all $q$ and every label
in the full weights $e=0,1$. More explicitly, the only additional
slot in those weights is
\[
 m_{\lambda,1}^\pm(L-2)
    =m_{\lambda,1}^\pm(L-1)
     +(-1)^{L-2}\sum_h(-1)^h
                    \operatorname{rank}_{\mathcal A} C_{\lambda,1}^h(b).
\]
\end{theorem}

\subsection{The lower bound from a comparison with the longest element}

\begin{lemma}\leavevmode\label{half:lower}
Let $a$ be empty in the split case and $\Delta$ in the unitary case.
For a label $\lambda$ its first possible cohomological degree on
$X_F(ba)$ is at least $L$ plus its degree on $X_F(a)$.
\end{lemma}
\begin{proof}
In the split case the assertion follows from
\cite[Theorem~6.3]{ZConcentration}. In the unitary case it is
the first inequality of \cite[Corollary~8.3]{ZConcentration}.
\end{proof}

For the upper bound, a degree-$h$ term in the complex
\eqref{half:complexdef} comes from a closed word with $L-h$ steps.
In the split geometry it has $0\le e\le L-h$ by dimension.
The same holds throughout the parameter construction because every
term is finite free over $\mathcal A$. This proves both bounds in
Theorem~\ref{half:terminal}, including $e\le L$ since $h\ge0$.

\subsection{Duality and the degree-one tests}

Write $H(t)=\mathcal H_{t^{-1}}(S_n)$, and in that algebra write
$p_s=1+T_s$, $e_s=p_s/(1+t^{-1})$. Use $e_I$ as in
Lemma~\ref{half:retract}. For any left $H(t)$-module $V$ put
\[
  M_t^j(A;V)=
      \operatorname{Hom}^j_{\mathcal T_t}(\mathbf1,A)
             \otimes_{H(t)} V .
\]
For a word with retained positions $U$ let $B_U$ denote the tensor
of its closed letters in order, and $I(U)$ its support. Thus $B_U$
for a set of positions is a word, whereas $B_I$ for a parabolic
subgroup is the single parabolic bimodule.

\begin{lemma}\leavevmode\label{half:duality}
Suppose $t$ has infinite order. Reversing a closed word identifies
its spaces $M_t^j$ with those at $t^{-1}$, preserving the Specht
label and carrying the deletion maps $\mu_s$ to the corresponding
deletions. Moreover for a word $B_U$ the linear dual of
$M_t^j(B_U;S_{t^{-1}}^\lambda)$ identifies with
\[
 M_{t^{-1}}^{|U|-j}(B_{U}^{\rm rev};S_t^\lambda).
\]
Under this duality a deletion $\mu_s$ becomes insertion of
$\eta_s:\mathbf1\to B_s$ of degree one, where
$\eta_s(1)=x_i\otimes1-1\otimes x_{i+1}$ for $s=s_i$.
\end{lemma}
\begin{proof}
Allow formal shifts in $\mathcal S$. This does not change Hom between
the original trace objects, because an auxiliary shifted object in
\eqref{half:slide} can be replaced by its unshifted version via the
homogeneous shift isomorphism, with the resulting power of $t$.
Choose duals $B_I^\vee=B_I\langle-\ell(w_I)\rangle$ so evaluation and
coevaluation have degree zero.

For the first assertion let $A^{\rm op}$ be the bimodule with left
and right actions interchanged. This operation is covariant and
reverses tensor products. The functor $A\mapsto A^{\rm op}$ with
values in $\mathcal T_{t^{-1}}$ has the rotations required for
Lemma~\ref{half:trace}, given by
$r_{A^{\rm op},X^{\rm op}}$. Indeed in $\mathcal T_z$ a map $u:X\to Y$
of degree $d$ satisfies
\[
 r_{A,Y}(u\otimes1_A)
       =z^{-d}(1_A\otimes u) r_{A,X}
\]
by \eqref{half:slide}, and here $z^{-1}=t$.
The block rotation follows from the composition rule.
Thus there is a functor $\mathcal T_t\to\mathcal T_{t^{-1}}$.
The formula in Lemma~\ref{half:trace} sends $[X,1]$ at the unit to
$[(X^\vee)^{\rm op},1]$ by a triangle identity. In particular
$p_s$ goes to $t^{-1}p_s'$ and $e_I$ to $e_I'$, where primes denote
the algebra at $t^{-1}$. This is an algebra isomorphism since the
reverse substitution is its inverse on generators. The functor is
therefore fully faithful by Lemma~\ref{half:retract} and identifies
Specht labels by the parabolic ranks of Lemma~\ref{half:anchor}.
Ordinary multiplication is unchanged by the reversal.

For the second assertion the contravariant duality of bimodules gives
a contravariant equivalence of trace categories by sending
$[X,f]$ to $[X^\vee,f^\vee]$ at $t^{-1}$. Indeed
$f^\vee:B^\vee X^\vee\to X^\vee A^\vee$ for $f:A X\to X B$.
The relation for $u$ becomes the relation for $D_t(u^\vee)$
in the reverse direction. Products are reversed by the tensor dual,
and the other duality gives an inverse. Again the induced algebra
anti-isomorphism carries each $e_I$ to the corresponding $e_I'$.
The right $H(t)$-module $\operatorname{Hom}(\mathbf1,A)$ is graded
projective of finite type, with module dual
$\operatorname{Hom}(A,\mathbf1)$ via composition by
Lemma~\ref{half:retract}. Therefore the $K$-dual of the tensor with
$V$ is
\[
    V^\vee\otimes_{H(t)}\operatorname{Hom}(A,\mathbf1)
\]
in opposite degrees. Transport by the anti-isomorphism identifies it
with the stated tensor for $A^\vee$. The dual Specht module so
transported has the same partition by the same parabolic ranks.
For a word $A=B_U$ the shift of $A^\vee$ is $-|U|$.
The formula for $\eta_s$ follows by dualizing multiplication with
the divided-difference pairing with basis $1,x_i$ and dual basis
$-x_{i+1},1$.
\end{proof}

\begin{lemma}\leavevmode\label{half:lowchecks}
Take $t\in\{q,-q,q^{-1},-q^{-1}\}$ and $V=S^\lambda_{t^{-1}}$.
The following hold.
\begin{enumerate}
\item Multiplication of all the factors gives the identification
\[
 M_t^0(B_U;V)\simeq e_{I(U)}V=\bigcap_{s\in I(U)} e_s V
       \quad\text{inside }V.
\]
In these coordinates deletion in degree zero is inclusion.
\item Multiplication by $x_i$ on the left identifies
$M_t^0(B_{s_i};V)$ with $M_t^1(B_{s_i};V)$.
In these coordinates $\eta_{s_i}$ acts from $V$ by $(1+t)e_{s_i}$.
Multiplication by $x_j-x_{j+1}$ on the left from degree zero to
degree one acts by the Cartan integer
$c_{ji}=2{\bf1}_{j=i}-{\bf1}_{|j-i|=1}$, and on the right by $t c_{ji}$.
\item For every nonempty $U$ the restrictions to the individual
letters together give an injection
\[
 M_t^1(B_U;V)\longrightarrow\bigoplus_{r\in U} M_t^1(B_{s_{\sigma_r}};V),
\]
where the single letter at a position $r$ is $s_{\sigma_r}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion, the map $B_{I(U)}\to B_U$ sending
$r\otimes z$ to $r\otimes1\otimes\cdots\otimes1\otimes z$ realizes
the whole claimed image. In fact the map $[B_I,L_0]$ of
Lemma~\ref{half:retract} for the basis element $1$, followed by
multiplication $B_I\to\mathbf1$, is $p_I$. The dimensions agree because
the degree-zero dimension is independent of the parameter and at
$t=q$ is $b_{\lambda I(U)}$. This follows from the closed-word
formula \cite[Corollary~3.3.8(ii)]{DMR} by taking the constant term.
Here is a verification of the constant term. At generic parameter
$z$ choose a free $\mathbb Q[z]$-lattice in the Specht module stable
under all $T_s$, by taking the span under the integral Hecke algebra
of a basis over $\mathbb Q(z)$. This is finite and torsion-free.
At $z=0$ the generators $p_s=1+T_s$ are idempotent and satisfy the
braid relations, by direct substitution. Their reduced products
$p_w^0$ form a basis by triangularity, and left multiplication by
$p_s$ sends $p_w^0$ to $p_w^0$ or $p_{sw}^0$ according as $s$ is
a left descent or ascent. This triangular regular action implies that
all simple modules are one-dimensional. Hence the trace of any
product of $p_s$ at zero depends only on its support. The reduced
product for the longest element on that support is precisely
$\sum_{w\in W_I}T_w$ at zero, since it is fixed on the left by each $p_s$
for $s\in I$, which forces equal coefficients on each pair $w,sw$,
and its highest coefficient is one. Its trace at zero is
$P_I(0)b_{\lambda I}=b_{\lambda I}$.

For the second assertion use the two basis elements $1,x_i$ in
Lemma~\ref{half:retract}. The second inclusion there is the first
followed by left multiplication by $x_i$. In the trace, right
multiplication by any $x_j$ equals $t$ times left multiplication by
$x_j$, by \eqref{half:slide} on the unit. A linear form invariant
under $s_i$ acts identically on the two sides of $B_{s_i}$, so acts
by zero. This proves the Cartan formulas. The composite
$\eta_{s_i}\mu_{s_i}$ on $B_{s_i}$ is multiplication by
$x_i\otimes1-1\otimes x_{i+1}$, hence acts by $(1+t)x_i$ on the left.
By the first assertion $e_{s_i}\mu_{s_i}=\mu_{s_i}$ on the trace,
also in positive degrees since the unit has degree zero only.
Dualizing this identity at the inverse parameter gives
$\eta_{s_i}e_{s_i}=\eta_{s_i}$ and completes the calculation.

For the injection, first consider two letters $a,b$.
The dimension on the left, independent of the parameter, is
\[
 \begin{cases}
  2\dim e_a V & a=b,\\
  2\dim e_{\{a,b\}} V & ab=ba,\ a\ne b,\\
  \dim e_b V+\dim e_{\{a,b\}} V& ab\ne ba .
 \end{cases}
\]
Take the coefficient of $z$ in \cite[Corollary~3.3.8(ii)]{DMR}
for the closed word. For adjacent generators put
$p_i=1+T_i$ at parameter $z$. Taking traces in
$p_b p_a p_b=p_{\{a,b\}}+z p_b$ and using
$p_b^2=(1+z)p_b$ gives the last line. The other two follow from
the quadratic and commuting relations.

For a repeated letter, multiply the degree-zero classes by $x_i$
at the initial and at the intermediate flag. The two restriction
pairs are given by $(1,1)$ and $(t,1)$, in one order, so they span.
For commuting distinct letters, left multiplication by the two
respective variables gives independent copies of
$e_{\{a,b\}}V$ supported at the respective letters. For adjacent
letters insert $\eta_a$ to the left of $B_b$. Restriction back to
$B_b$ is multiplication by the simple root for $a$, with coefficient
$-1$ by the second assertion, so it reaches all of $e_b V$.
A further $\dim e_{\{a,b\}}V$ independent classes come from
degree zero by multiplying by the variable in the pair for $a$
that is outside the pair for $b$. Its restriction at $b$ vanishes
and its coefficient at $a$ is $1$ or $-1$. The dimensions thus
prove joint injectivity for length two.

For a word of length $k>2$ the common kernel of the single deletions
in degree one is $H^0$ of \eqref{half:complexdef} at $e=1$ for
that fully open word. It vanishes by Lemma~\ref{half:lower} and
Theorem~\ref{half:complex} for $q,-q$ and by reversal in
Lemma~\ref{half:duality} for their inverses. Inducting down to the
length-two assertion proves the joint injection.
\end{proof}

\subsection{The exterior algebra of the positions}

\begin{proof}[Proof of Theorem~\ref{half:terminal}]
The bounds have been proved. Fix a specialization $t_0=q$ or $-q$.
By Lemma~\ref{half:duality} the dual of the last possible cohomology,
at $h=L-e$, is the kernel of the first map
\begin{equation}\label{half:dualfirst}
 \bigoplus_{|U|=e} M_t^0(B_U;V)
       \longrightarrow
 \bigoplus_{|T|=e+1} M_t^1(B_T;V),
 \qquad t=t_0^{-1},\qquad V=S^\lambda_{t^{-1}} .
\end{equation}
Use positions $1,\ldots,L$ in the reversed word, now writing $s_{\sigma_r}$
for the letter at position $r$. The components are signed insertions
of $\eta_{s_{\sigma_r}}$. We may take the sign for inserting $r$ into $U$
to be $(-1)^{|\{i\in U:i<r\}|}$. Indeed the reversed dual of the
deletion sign counts the complementary positions after $r$, so the
two conventions differ by rescaling each position by $(-1)^{L-r}$
and an overall sign in a given degree.

Let $P$ have basis $v_1,\ldots,v_L$ and let $\iota_r$ denote contraction
by the dual basis element $v_r^*$. Define the $L$ by $L$ matrix $A$
and the resulting operators $F_r$ on exterior powers by
\[
 A_{ir}=
 \begin{cases}
    1+t&i=r,\\
    c_{\sigma_i,\sigma_r}&i<r,\\
    t c_{\sigma_i,\sigma_r}&i>r ,
 \end{cases}
 \qquad F_r=(A v_r)\wedge\iota_r .
\]
Write $v_U$ for the increasing wedge and
$a=\sum_{|U|=e} a_U\otimes v_U\in V\otimes\bigwedge^e P$.
We claim that the kernel in \eqref{half:dualfirst} consists exactly of
the solutions of
\begin{equation}\label{half:intertwine}
  ((1+t)e_{s_{\sigma_r}}\otimes 1)a=(1\otimes F_r)a
           \qquad(1\le r\le L).
\end{equation}
For $r\in U$ the coefficient at $v_U$ says that
$e_{s_{\sigma_r}}a_U=a_U$, precisely the membership condition on the source
in Lemma~\ref{half:lowchecks}. For $r\notin U$ test the target at
$T=U\cup\{r\}$ by restriction to letter $r$. Insertion at $r$ gives
$(1+t)e_{s_{\sigma_r}}a_U$. Insertion at any other $i$ followed by its
deletion gives the corresponding simple root. After deleting all
other positions except $r$ this root acts on the left if $i<r$ and
on the right if $i>r$. Its coefficient is therefore $A_{ir}$.
Divide by the sign of inserting $r$. The relative sign of insertion
at $i$ is the negative of the coefficient of $v_U$ in
$v_i\wedge\iota_r v_{T-\{i\}}$, by interchanging the two positions.
This gives exactly \eqref{half:intertwine} for $r\notin U$.
The tests suffice by joint injectivity.

We analyze the system over characteristic zero. The matrix $A$ is
invertible, and the same is true of every principal submatrix.
Indeed let $Z$ have columns the simple roots at the positions, in
the standard Euclidean realization in $K^n$, and let $D$ be upper
unitriangular with entries above the diagonal from $Z^{\rm t}Z$.
Then
\[
 Z^{\rm t}Z=D+D^{\rm t},\qquad
 A=D+tD^{\rm t},\qquad
 w=\prod_{r=1}^L s_{\sigma_r}=1-ZD^{-1}Z^{\rm t}.
\]
For the last equality expand the product of the reflections
$1-z_r z_r^{\rm t}$, with $z_r$ the $r$-th column of $Z$.
The terms indexed by strictly increasing sequences of positions
are exactly those in the finite geometric series for $D^{-1}$.
Factoring $(1-t)D$ in $A=(1-t)D+tZ^{\rm t}Z$ and interchanging
the two factors in a determinant gives
\[
       \det A=(1-t)^{L-n}\det(1-tw).
\]
This is nonzero since $w$ has finite order. Apply the same argument
to any subword.

Decompose $P=\bigoplus_C P_C$ into the position spaces of the
components of $I$. On $P_C$ the rank-one operators
$X_r=(A v_r)v_r^*$ generate the full Lie algebra
$\mathfrak{gl}(P_C)$. To verify this put $E_{ij}=(A v_i)v_j^*$
within the component. Then $X_i=E_{ii}$ and
$E_{ij}E_{kl}=A_{jk}E_{il}$. For a pair with $A_{ij}\ne0$,
\[
\begin{split}
 [X_i,X_j]&=A_{ij}E_{ij}-A_{ji}E_{ji},\\
 [X_i,[X_i,X_j]]
   &=(1+t)(A_{ij}E_{ij}+A_{ji}E_{ji})-2A_{ij}A_{ji}X_i .
\end{split}
\]
Both $E_{ij},E_{ji}$ follow, since $A_{ji}\ne0$ and $1+t\ne0$.
The graph of such pairs is connected in each component, including
edges between equal letters. The identity
$[E_{ij},E_{jk}]=(1+t)E_{ik}-A_{ki}E_{jj}$ supplies all remaining
matrix units in these two bases. They span every endomorphism by
invertibility of $A$.

The induced Lie action on $\bigwedge^e P$ is precisely $X_r\mapsto F_r$.
Decompose the exterior power into products
$\bigotimes_C\bigwedge^{d_C}P_C$ with $\sum_C d_C=e$.
Each product is irreducible under the product Lie algebra. This also
follows directly by using diagonal projections to isolate individual
wedges and elementary matrices to replace one position at a time.
View a solution of \eqref{half:intertwine} as a map
$V^\vee\to\bigwedge^e P$. Its image in any product is stable under
all $F_r$, hence either zero or the entire product. If two positions
$r,s$ have the same letter, \eqref{half:intertwine} requires
$F_r=F_s$ on that image. For $0<d_C<r_C$ this is impossible.
Indeed the Lie representation on a nontrivial proper exterior power
is faithful since one can test off-diagonal entries by one-position
replacements, and vanishing sums of diagonal entries over all
$d_C$-subsets force all diagonal entries equal and then zero.
But $X_r\ne X_s$. Thus a repeated component contributes only
$d_C=0$ or $d_C=r_C$.

On each remaining product the operators $t^{-1}F_r-1$ define a
representation of the parabolic Hecke algebra with parameter $t^{-1}$,
indexed by the letters. On a repeated component they act by $-1$
or $t^{-1}$ as just proved. On a component without repetitions we
verify the relations. The identity $F_i^2=(1+t)F_i$ gives the
quadratic relation and nonadjacent letters commute. For adjacent
positions in the diagram, $A_{ij}A_{ji}=t$ and the principal
two-by-two submatrix is invertible. Split $P_C$ into
$\langle A v_i,A v_j\rangle$ and
$\ker v_i^*\cap\ker v_j^*$. In exterior degrees zero and two on the
first summand the two operators agree. In degree one
$F_i F_j F_i=t F_i$ and $F_j F_i F_j=t F_j$. Expanding the two
length-three braid words now gives equality.

At $t=1$ on a component without repetitions the matrix $A$ is the
ordinary Cartan matrix in the order of the letters. Identify
$A v_i$ with the corresponding simple root. Then $1-X_i$ is the
simple reflection. On the exterior power its action is $1-F_i$,
by the rank-one exterior expansion. Thus $F_i-1$ gives the sign
twist of the exterior power of the reflection representation,
namely $S_1^{(d_C+1,1^{r_C-d_C})}$. The standard exterior-power
description of hooks is recalled in \cite{JamesKerber}. The labels at
$t$ are unchanged, since the parabolic idempotents are defined
throughout the localization at $P_S(t)$, including at $1$, and
their ranks on these explicit free modules are constant.
For the repeated components the two scalar actions give the sign
and trivial representations. Finally, \eqref{half:intertwine} is
exactly the condition for the map from $V^\vee$ to intertwine the
parabolic actions, with $V^\vee$ using the anti-involution fixing
each $T_s$. This dual has the same label, by the parabolic ranks.
Applying the parabolic rank argument to the restriction of $V$
and using semisimplicity identifies the dimension of that Hom
with the ordinary restriction multiplicity. Summing over the products gives the stated
formula. The two-slot formula at $e=1$ now follows by the Euler
identity of the finite free complex.
\end{proof}

\begin{corollary}\leavevmode\label{half:terminalregular}
With $f^\lambda=\dim S^\lambda_1$,
\[
 \sum_{\lambda,e} f^\lambda m_{\lambda,e}^\pm(L-e)X^e
  =[S_n:W_I]\!
     \prod_{r_C=|C|}(1+X)^{r_C}
     \prod_{r_C>|C|}(1+X^{r_C}).
\]
\end{corollary}
\begin{proof}
Restricting the regular representation gives $[S_n:W_I]$
copies of the parabolic regular representation. Use the dimensions
of the exterior powers in the preceding proof.
\end{proof}

\begin{corollary}\leavevmode\label{half:partialterminal}
Allow arbitrary closed positions in $b$. Keep the definition of
$r_C$ counting all letters. In the formula of
Theorem~\ref{half:terminal} for $m_{\lambda,e}^\pm(L-e)$ use
\[
                         P_{b,C}(X)=\mathbf1_{W_C}X^{r_C}
\]
on each component $C$ containing a closed position, leaving the
other factors unchanged. The resulting formula holds for every
prime power $q$. In particular for $e=L,L-1$ the full tables of
Theorem~\ref{half:complex} agree with their generic dimensions.
\end{corollary}
\begin{proof}
Let $M$ be the set of closed positions and $O$ its complement in the
reversed word. If $e<|M|$ both sides vanish. Otherwise apply
\eqref{half:dualfirst} with $U,T$ required to contain $M$ and
insertions at open positions only. Take the insertion signs in
the order on $O$. Identify the source with the corresponding
subspace of $V\otimes\bigwedge^{e-|M|}P_O$, where $P_O$ has basis
the open positions. Membership at the closed positions requires
all coefficients to belong to $e_{I(M)}V$.
Testing at an open singleton gives \eqref{half:intertwine} for
the open subword with its principal submatrix of $A$. Testing at a
closed singleton $r$ gives
\[
             \left(\sum_{i\in O} A_{ir} v_i\right)\wedge a=0.
\]
Indeed each possible insertion at $i$ contributes its simple root
on the appropriate side of $r$, with the wedge sign.

As in the theorem, the image of the map from $V^\vee$ is stable
under the product of the full general linear Lie algebras of the
components of the open support. It is the direct sum of those
exterior products to which its projection is nonzero. To see the
direct sum assertion, the identity matrix of each component acts
by its exterior degree, so the simultaneous degree projections
preserve the image. On each such product the displayed wedge
conditions force top exterior degree in every component containing
a colour equal or adjacent to a closed colour. In fact a nonzero
vector in one component has nonzero exterior multiplication on
every proper exterior degree of that component, and contributions
from different components land in different multidegrees.
Conversely top exterior degree in all these components suffices.

The corresponding open generators act by the trivial Hecke
character, and the coefficient condition on $I(M)$ imposes the
same character on the closed generators. Together these are all
generators in the components of the total support containing a
closed position. The remaining components are independent and
give the original factors. This proves the formula. In all cases
$0\le h\le L-e$ by the term dimensions. The last assertion follows
from the formula and the Euler characteristic since there are at
most two possible degrees for either of the specified weights.
\end{proof}

\begin{example}\label{half:obstruction}
Graded functoriality and semisimplicity alone do not rule out
exceptional prime powers for maps of closed kernels. Consider
$n=2$, $B=B_{s_1}$, $\lambda=(2)$ and the integral bimodule map
\[
       B\longrightarrow B,\qquad
       f\longmapsto f x_1-2 x_1 f.
\]
By Lemma~\ref{half:lowchecks} the two spaces $M_t^0,M_t^1$ are lines
and this map multiplies by $(t-2)x_1$. Thus it has rank zero
at $t=2$ and rank one at $t=-2$. Geometrically on the split closed
panel $\mathbb P^1$ this map cups with the first Chern class at the
final flag minus twice that at the initial flag. The example uses a
map of degree one, whereas the deletion differentials
in \eqref{half:complexdef} preserve the internal degree.
\end{example}

\begin{example}[Two components with unequal run lengths]\label{ex:terminal}
Take $n=4$, $b=s_1^2s_3$ and $\lambda=(3,1)$. Restricting the
three-dimensional reflection representation to
$S_2\times S_2$ gives the trivial character and the two
characters that are sign on just one factor. The first block
contributes sign in exponent zero and the trivial character
in exponent two. The second contributes the same two labels
in exponents zero and one. Hence the terminal polynomial in
Theorem~\ref{half:terminal} is $X+X^2+X^3$. The corresponding
normalized monomials are $z^2u,zu^2,u^3$. In particular the
choice of sign on both factors contributes nothing to this
label.
\end{example}

\section{The first two weights with arbitrary closed steps}
\label{half:firstsection}

\begin{theorem}\leavevmode\label{half:firstweights}
For $e=0,1$, every partially closed word $b$, and every partition
$\lambda$, both specializations in Theorem~\ref{half:complex} give
the generic dimensions in all degrees, for every prime power $q$.
\end{theorem}

Take $t=q$ or $-q$ and extend the scalar field to contain $u$ with
$u^2=t$. Put $z=-u$. In this section $V$ is the regular left module
of $H(t)$, $V_i=e_{s_i}V$, and $V_I=\bigcap_{i\in I}V_i$, identifying
a set of indices with the corresponding set of simple reflections.
By semisimplicity this module contains each $S_{t^{-1}}^\lambda$
with multiplicity $f^\lambda>0$ independent of the parameter.
It suffices to prove independence for $V$. Indeed by
Proposition~\ref{half:smith} every label contributes a nonnegative
excess over its generic dimension, and all excesses vanish
simultaneously at infinitely many specializations.

Let $C$ denote the closed positions and $O$ the open positions in the
ordered set $\{1,\ldots,L\}$ of the word. For $C\subseteq U$ the
space $M_t^e(B_U;V)$ occurs in degree $h=L-|U|$, and the differential
deletes one retained open position. We use the ordinary simplicial
signs on the retained open positions. This convention is isomorphic
to that of \eqref{half:complexdef} by multiplying each $U$ by the
product over its open positions of $(-1)$ to the number of preceding
open positions of the original word. In particular we may reorder
the open positions for signs, using the corresponding change of
orientations.

\subsection{Restrictions to one and two positions}

Use the normalized Kazhdan--Lusztig basis $b_w$ of $V$ with
$b_{s_i}=u(1+T_{s_i})$. Write $D(w)=\{i:\ell(s_iw)<\ell(w)\}$.
The subspace $V_i$ has basis the $b_w$ with $i\in D(w)$ by
the multiplication rule. Thus $V_I$ has the corresponding
intersection basis. At $e=0$, Lemma~\ref{half:lowchecks} gives
one summand for each $w$ with $I(C)\subseteq D(w)$, allowing an
arbitrary subset of the open positions whose letters lie in $D(w)$.
This summand is contractible if even one such open position exists,
by the two-term identity factor for that position. Otherwise it
gives a single line at $h=|O|$. This proves the assertion for $e=0$.

For adjacent indices $i,j$ multiplication by $b_{s_j}$ gives
\[
 V_i/V_{\{i,j\}}\longrightarrow V_j/V_{\{i,j\}}
\]
with inverse multiplication by $b_{s_i}$. Indeed
$b_{s_i}b_{s_j}b_{s_i}=b_{s_is_js_i}+b_{s_i}$ and the first term
has image in $V_{\{i,j\}}$. In the indicated bases both matrices
have nonnegative integer entries by the Kazhdan--Lusztig
multiplication rule and positivity \cite{KLgeometry}. For a basis
element of the source the multiplying letter is an ascent.
Consequently the two matrices are inverse permutations.
The partner $w'$ of $w$ is the unique one of $s_iw,s_jw$ having
$j\in D(w')$, $i\notin D(w')$. For example if $j=i+1$ put
$a_k=w^{-1}(k)$. Then $a_i>a_{i+1}<a_{i+2}$. If $a_i<a_{i+2}$,
$s_jw$ has the required descents and occurs as the leading term of
$b_{s_j}b_w$. If $a_i>a_{i+2}$ use the leading term of
$b_{s_i}b_{s_iw}$ in the inverse matrix. Reversal of the Dynkin
diagram gives the case $j=i-1$.

By Lemma~\ref{half:lowchecks}, in degree one the singleton
restrictions embed our space into tuples $(v_p)_{p\in U}$ with
$v_p\in V_{\sigma_p}$. For two positions $p<r$ of colours
$i=\sigma_p,j=\sigma_r$ the conditions are as follows.
\begin{enumerate}
\item Equal colours impose no condition.
\item Distinct commuting colours require
$v_p,v_r\in V_{\{i,j\}}$.
\item Adjacent colours require
$v_p+t(1+T_{s_i})v_r\in V_{\{i,j\}}$.
\end{enumerate}
These are precisely the two-position images. For the third one the
insertion at $p$ applied to $x\in V_j$ gives
$(t(1+T_{s_i})x,-x)$ by Lemma~\ref{half:lowchecks}, and
$(V_{\{i,j\}},0)$ is obtained by the variable used in its proof.
The dimensions there give equality in each case. In the third
condition the scalar coefficients at paired basis elements satisfy
\begin{equation}\label{half:edgegain}
                   v_{p,w}=z\,v_{r,w'}.
\end{equation}

Consider the graph of these conditions, with vertices $(p,w)$ for
$p\in U$, $\sigma_p\in D(w)$. A commuting test can set a vertex
to zero. The paired tests are edges with relation
\eqref{half:edgegain}. Each component has solution space of dimension
at most one. The isolated vertices that can be nonzero are just
$(p,w)$ with $I(U)\subseteq D(w)$.

We describe all other components that can be nonzero. Index each
by a permutation $w$ and $i\in D(w)$, and put
\begin{equation}\label{half:parts}
 v=s_iw,\qquad J=D(v)\setminus D(w),\qquad
 P=\{p:\sigma_p=i\},\qquad R=\{p:\sigma_p\in J\}.
\end{equation}
Here $P,R$ are sets in the original word. We have
$D(v)=(D(w)\setminus\{i\})\cup J$,
$J\subseteq\{i-1,i+1\}$, by swapping the inversion of
$w^{-1}(i),w^{-1}(i+1)$. The conditions on the index are
\begin{equation}\label{half:allowed}
 P\cap U\ne\varnothing,\qquad R\cap U\ne\varnothing,\qquad
                         I(U)\subseteq D(w)\cup J .
\end{equation}
The vertices are $(p,w)$ for $p\in P\cap U$ and $(r,v)$ for
$r\in R\cap U$, with every edge between the two parts. To verify
this description start with an edge, choose its longer permutation
$w$ and let $i$ be the colour there. Its shorter permutation and
opposite colour are then $v$ and an element of $J$. A retained
colour outside $D(w)\cup J$ either commutes with $i$ or is the
other neighbour of $i$ and commutes with the opposite colour.
In the first case it kills the longer vertex, in the second the
shorter. Conversely under \eqref{half:allowed} the only missing
colours at the longer vertices are in $J$, and the only missing
colour at the shorter vertices is $i$. This gives exactly the
asserted component and the index is unique. A component with
inconsistent scalar relations still gives zero.

\begin{lemma}\leavevmode\label{half:pairsuffice}
The two-position conditions suffice to describe
$M_t^1(B_U;V)$ for every $U$.
\end{lemma}
\begin{proof}
An isolated vertex lifts by multiplying the degree-zero class $b_w$
on $B_U$ by the difference of $x_{\sigma_p}$ immediately after and
before $p$. Its only nonzero singleton restriction is at $p$, with
coefficient $t-1$.

For $|U|\le3$ consider a component \eqref{half:parts}--\eqref{half:allowed}.
Choose a side with one position $p$ such that its colour commutes
with all colours outside the component among the retained positions.
Such a choice is possible. If the component uses all retained
positions, one side is a singleton. If it uses just two of three,
the third colour differs from both endpoint colours and commutes
with at least one of them. On $U\setminus\{p\}$ take the degree-zero
class indexed by the permutation on the opposite side, which has
all these retained descents. Insert $\eta_{s_{\sigma_p}}$ at $p$.
At each other singleton this restricts to the chosen class times
the appropriate Cartan entry or $t$ times that entry. Thus it is
zero outside the component and a nonzero multiple of the required
coordinate on each opposite vertex. Any extra nonzero coordinates
at $p$ must be isolated, since a nontrivial edge determines its
other endpoint. Subtracting isolated classes gives the desired line.
This proves the assertion up to size three, including the empty set.

For $|U|\ge4$ a compatible tuple gives by induction a unique class
on each single deletion. These classes agree on overlaps by
joint injectivity, so, with the signs of the first differential,
they give a degree-one cocycle of the fully open deletion complex
on the subword $U$ at $e=1$. That cohomology vanishes by the
lower bound in Theorem~\ref{half:terminal}, since $1+2<|U|$.
The cocycle therefore lifts to the full word. Its singleton
restrictions are the required tuple.
\end{proof}

\subsection{The quotient by isolated coordinates}

The isolated lines form a subcomplex $S$ since deletion preserves
isolation whenever the position survives. In its quotient $T$ each
index $(w,i)$ of \eqref{half:parts} gives an independent summand.
Indeed a deletion preserving both sides of a nonzero component
restricts it to the same component on the remaining positions.
If a side disappears, all surviving coordinates are isolated.

For a fixed vertex $(p,w)$ of $S$, all optional open positions of
colours in $D(w)$ other than $p$ give contractible factors. Thus
the cohomology of $S$ has the following basis, always requiring
$I(C)\subseteq D(w)$.
\begin{enumerate}
\item[(A)] If no open colour is in $D(w)$, each closed $p$ gives
a class at $U=C$, in degree $|O|$.
\item[(B)] If exactly one open position $p$ has colour in $D(w)$,
that position gives a class at $U=C\cup\{p\}$, in degree $|O|-1$.
\end{enumerate}
Projection to these individual coordinates computes the projection
on cohomology for cocycles of $S$.

In a summand of $T$ first require $I(C)\subseteq D(w)\cup J$.
Any open position outside $P\cup R$ with colour in $D(w)\cup J$
gives a contractible factor, and all open positions of disallowed
colours must be omitted. We may thus limit attention to the choices
inside $P,R$. Mark the positions at $\theta_p=p/(L+1)$ on
$\mathbb R/\mathbb Z$. For nonempty selected sides $P',R'$ the
component line exists precisely when there are lifts
$x_p=\theta_p+n_p$ with $n_p\in\mathbb Z$ satisfying
\begin{equation}\label{half:lift}
               x_p<x_r<x_p+1\quad(p\in P',\ r\in R').
\end{equation}
Indeed assign coefficients $z^{2n_p}$ on $P'$ and $z^{2n_r-1}$
on $R'$. Relation \eqref{half:edgegain} is exactly
$n_r-n_p=0$ for $p<r$ and $1$ for $r<p$. Conversely one may
normalize a first coefficient to one on $P'$ and propagate along
edges, with consistency forcing the integer equalities because
$z$ has infinite order. The lifts are unique up to simultaneous
translation, and translation by one multiplies the vector by $t$.
If any position in the two sides is closed, normalize its coefficient
to one throughout. The quotient differential then has fixed signed
incidence entries independent of $t$.

Suppose neither side contains a closed position, and both are
available. Take the locally finite cell complex $\widetilde X$ with
cells the products of the simplices on two nonempty sets of lifted
marks satisfying \eqref{half:lift}. Faces delete marks while retaining
both sides. There can be no two lifts of the same mark in a cell.
Translation acts freely and properly discontinuously. The chain
complex on the quotient with the one-dimensional local coefficients
given by translation by one acting by $t$ or $t^{-1}$ computes this
summand of $T$, up to reversal and shift of degrees. Indeed a cell
has dimension $|P'|+|R'|-2$, and orienting by the two ordered
simplex factors gives precisely the deletion signs up to the
orientation choice on each cell. The ambiguity in the exponent
sign just reflects the convention for deck actions on chains.

Every component upstairs is contractible. To see this, let $Y$
be the simplicial complex whose nonempty simplices are sets of
lifted $P$-marks in some $(x_r-1,x_r)$ for a lifted $R$-mark.
Project the face poset of $\widetilde X$ to that of $Y$ by
$(A,B)\mapsto A$. Over the upper set of a given $A_0$ the map
$(A,B)\mapsto(A_0,B)$ is order preserving and bounded above by the
identity. Its image has a maximum by taking all permissible
$R$-marks. The upper-set fibres are therefore contractible, so
Quillen's Theorem~A \cite{QuillenA}, applied to the opposite
posets, gives a homotopy equivalence on barycentric subdivisions.
Each simplex of $Y$ is contained in the simplex on all consecutive
marks between its extremes. Number the lifted $P$-marks in order
by the integers. Retraction by barycentric average of these numbers,
interpolated on successive vertices, is a deformation retraction
onto a union of vertices and successive intervals. Straight-line
homotopy stays in the simplex on the consecutive marks. This proves
the claim.

Consequently each quotient component is contractible if its lifted
component has trivial stabilizer. Otherwise it is a classifying
space of $d\mathbb Z$ for some $d>0$. Its local system has zero
homology since the two-term circle differential is
$t^{\pm d}-1\ne0$. This proves independence of the cohomology
dimensions of $T$ in every case.

\subsection{Ranks of the two connecting maps}

It remains to compute the ranks of the maps $H^h(T)\to H^{h+1}(S)$.
We use the following elementary observation. A system of equations
on scalar variables in which each equation sets one variable to
zero or identifies two variables up to a factor $\pm z^a$,
$a\in\mathbb Z$, has rank independent of $z$ of infinite order in
characteristic zero. In each connected component propagate from
one variable. A line survives precisely if there is no forced zero
and each cycle has total sign plus and exponent zero.

First consider targets (A). A contributing generator of $T$ has
exactly one retained open position $y$, and deleting it empties a
side. Every such generator is individually a cocycle in $T$, and
the other generators in that degree contribute no isolated coordinate.
Their images thus span the image of the connecting map. Normalize
the coefficient at $y$ to one. The column is supported at a single
permutation $w_0$ on the remaining side, at all closed occurrences
of one colour or of two colours. It has entries $z$ for $p<y$
and $z^{-1}$ for $p>y$ up to a common sign.

For a fixed $w_0$ use dual variables $a_p$ on the closed positions.
For each colour $k$ occurring there put
\[
 f_k(y)=z\!\!\sum_{\substack{p\in C,\ \sigma_p=k\\p<y}}\!\! a_p
       + z^{-1}\!\!\sum_{\substack{p\in C,\ \sigma_p=k\\p>y}}\!\! a_p.
\]
Use its constant values on the intervals before the first and
between successive marks of this colour as new variables, allowing
intervals with no open marks. The last value is $t$ times the first.
The change of coordinates is invertible since crossing a mark
changes the value by $(z-z^{-1})a_p$. The equations for annihilating
the columns are $f_k(y)=0$ or $f_k(y)+f_l(y)=0$. The observation
above proves the rank assertion in case (A).

For targets (B) fix one summand of $T$ capable of contributing
to $(p,w_0)$. Call the side containing $p$ the side $X$, the other
$Y$, in either order. All marks in the two sides are now considered
before selection. The colour set of $X$ is in $D(w_0)$, and that of
$Y$ is disjoint from $D(w_0)$. Thus $X$ has exactly one open mark
$p$, its other marks $X_0$ being closed, and $Y$ has only open
marks. No free open mark outside the two sides is possible because
every such allowed colour belongs to $D(w_0)$. The source degree
requires exactly two retained open marks.

If $X_0$ is empty, $p$ is required for the summand. Every nonempty
subset of $Y$ is allowed, with coefficient at $p$ normalized to one.
This is the ordinary simplex chain complex on $Y$ with degree
reversed and shifted. Its only class is represented by $p,y$ for
any one $y\in Y$. Its image at $p$ is nonzero. Deleting $p$ can
give a second surviving target at $y$ only if $Y$ is a singleton,
since otherwise the permutation there has at least two open
descents among the positions. In the two-target case the ratio
of the entries is a signed power of $z$.

Suppose $X_0$ is nonempty. Normalize at a fixed mark of $X_0$.
With $p$ omitted, the admissible nonempty subsets of $Y$ are those
in a single cyclic gap between successive marks of $X_0$, by
\eqref{half:lift}. With $p$ retained, one gap is split in two by
$p$. Hence this complex is the cone of the inclusion from the
refined union of simplices to the old union, with degrees reversed
and shifted. Indeed deletion of $p$ is that inclusion, and the
other maps are the ordinary simplex boundaries, taking $p$ first
for signs. In the source degree the cohomology is the kernel on
$H_0$ of this inclusion. It is zero unless both new gaps contain
marks of $Y$. In that case it is one-dimensional, represented by
the difference of $p,y$ and $p,y'$ for a mark in each new gap.
Along with the fixed closed positions, each pair carries the
normalization just specified. The two coefficients at $p$ have
ratio $t$ or $t^{-1}$. Indeed relative to any fixed mark of $X_0$
the exponent at $p$ changes by two in absolute value in
\eqref{half:edgegain} when the opposite mark crosses $p$ but no
mark of $X_0$. Equivalently, in \eqref{half:lift} the relative
integer lift of $p$ changes by one. The two deletions of the
opposite marks have the same orientation sign. The difference thus
has nonzero image at $p$, which is the only possible target since
$X_0$ is nonempty.

Every contributing column for (B) has therefore one nonzero
entry or two entries in a ratio which is a signed power of $z$.
All choices of supports and exponents were independent of the
parameter. Applying the observation to the dual equations again
gives constant rank. The long exact sequence of $S$ and $T$ now
proves Theorem~\ref{half:firstweights}.

\begin{example}[One closed step]\label{ex:closed}
On two strands choose $b=\underline{s}\,s$. For the trivial
label the map on closed terms is restriction from
$\mathbb P^1\times\mathbb P^1$ to the graph of Frobenius.
In weight zero it is an isomorphism. In weight two it sends
$(x,y)$ to $x+qy$, and the weight-four class restricts to zero.
The closed terms are entirely trivial as group representations.
Thus $P^+_{(2)}(b)=u+u^2$ and $P^+_{(1,1)}(b)=0$. For $b\Delta$
the unitary entries agree after normalization. In the first
two weights this follows from Theorem~\ref{half:firstweights},
and in the top weight from the one-dimensional source with
zero target in the common free complex.
\end{example}

\section{Reciprocity of the two degree bounds}
\label{half:reciprocitysection}

Write $m^\pm_{\lambda,e}(b;h)$ for the tables of
Section~\ref{half:terminalsection}, showing the word explicitly.
In the minus table the final $\Delta$ is still understood.

\begin{theorem}\leavevmode\label{half:reciprocity}
For a fully open word $b$ of length $L$, its reversed word
$b^{\rm rev}$, and every prime power $q$, one has
\[
 m^\pm_{\lambda,e}(b;h)
   =m^\pm_{\lambda',L-e}(b^{\rm rev};h+2e-L).
\]
Thus the difference from the bound $h\ge0$ and the difference
from the bound $h\ge L-2e$ are interchanged, and $L-e-h$ is
preserved.
\end{theorem}

We use a second geometric realization of the same complexes. Under
Koszul duality the polynomial variables become logarithms of
monodromy. This reverses the direction of their action on weights.
We give the trace and degree calculations explicitly.

\subsection{The trace on enhanced flags}

Write $B=HU$ with $H$ the diagonal torus, $r=\dim H$, and put
$Y=G/U$. Use the unipotent free-monodromic category of
\cite[Sections~4.1--4.3 and Appendix~A]{BY}. Let $\mathcal L$ be
the free unipotent local system on $H$, with the natural augmentation
to $K$. In the model on $U\backslash G/U$ denote the standard
and costandard objects by $\widetilde D_w,\widetilde E_w$,
normalized on the stratum of $w$ as the pullback of
\[
                 \mathcal L[r+\ell(w)](r+\ell(w)/2)
\]
by the torus coordinate in the Bruhat decomposition. Use a fixed
square root for the Tate half twists. Write $\widetilde\delta$ for
the unit. As in \cite[Section~4.3]{BY}, convolution has shift
$[r]$ on each multiplication over $U$. Equivalently pass from
$M$ to the kernel $\mathcal K(M)$ on $Y^2$ by evaluating on
$g_1^{-1}g_2$ for $(g_1U,g_2U)$ and adding $[r]$.
Convolution of these kernels is ordinary integration with compact
supports over the intermediate enhanced flag. Put
\[
 \mathcal P_F^i(M)
   =H_c^i\bigl(Y,(\operatorname{id},F)^*\mathcal K(M)\bigr).
\]
For pro-objects take cohomology levelwise as a pro-vector space.
This gives a cohomological functor since the distinguished triangles
in the completion are represented by systems of distinguished
triangles \cite[Appendix~A.2 and Theorem~A.3.2]{BY}. All pro-cohomology groups below
are constant up to isomorphism, as will follow from the standard
filtrations. In particular no interchange of a derived inverse
limit with compact supports is required. In constructing a
convolution \cite[Section~4.3.1]{BY} uses an ordered iterated
pro-system. After applying compact cohomology in the pro-category
of vector spaces this is canonically the system indexed by the
product of the truncation indices, by the universal property of
cofiltered limits. Thus the cyclic changes of variables below
can reorder these indices with the associativities inherited
levelwise. This argument requires no interchange of completions
in the free-monodromic category. We retain the $G^F$-action and
the action of the appropriate split power of Frobenius.

\begin{lemma}\leavevmode\label{half:enhanced}
For the two choices $F=F_+,F_-$ the following hold.
\begin{enumerate}
\item For any open word of length $l$,
\[
 \mathcal P_F^i\left(
    \widetilde D_{s_1}(1/2)\cdots\widetilde D_{s_l}(1/2)\right)
        \simeq H_c^{i+l}(X_F(s_1\cdots s_l),K)(l).
\]
The empty product is $\widetilde\delta$.
\item On a free-monodromic tilting sheaf $\mathcal P_F^i$ vanishes
for $i\ne0$.
\item There are natural, multiplicative rotations
$\mathcal P_F^*(A X)\simeq\mathcal P_F^*(F^*X\,A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
First consider an open word with $l>0$. The integral uses a
torus frame at each of its $l$ flags, including the initial flag,
with the final frame determined by $F$. The result before frame
integration is the pullback of $\mathcal L^{\boxtimes l}$ by the
$l$ Bruhat torus coordinates, with normalization
$[2rl+l](rl+l)$. On each fibre $H^l$ the coordinate map is a
translate of an isogeny. In fact, changing the frames by $h_i$
multiplies the coordinates, up to the choice of side for the
torus in each Bruhat cell, by
\[
       h_i^{-1}s_i(h_{i+1}),\qquad h_{l+1}=F(h_1).
\]
The kernel is finite since on the cocharacters the resulting
condition on $h_1$ uses $1-qw$ for a finite-order operator $w$.

For a torus of dimension $a$, compact-support integration of the
free unipotent local system pulled back by an isogeny and a
translation gives just $K[-2a](-a)$ by augmentation and the top
trace. Here are details of the pro calculation. For a single
$\mathbb G_m$ use the truncations of the regular monodromy module
$K[[x]]$ modulo $x^d$, where $x$ is the logarithm of a tame
generator. The compact cohomology in degrees one and two is given
by invariants and coinvariants, respectively, with top twist $(-1)$.
The invariants $x^{d-1}K$ form a pro-zero system and the
coinvariants map isomorphically by augmentation. Products use
the cofinal rectangular truncations and K\"unneth. An isogeny
changes the logarithms by a matrix invertible over $K$, giving
the same completed regular module with its augmentation. Translation
does not affect this assertion. In families the top isomorphism
is canonical. For the other degrees one can trivialize the frame
torsors locally and pull back along the finite surjection extracting
a lift of the translating element under the isogeny. There a
change of frame reduces the calculation to the constant one.
Equivalently on the base the finite-level fibre cohomology sheaves
are locally constant, by the multiplicativity of the free system
and the torus torsor charts. The uniform pro-zero transitions
therefore vanish on the base. Thus integration gives the asserted
first formula, including its twist. The unit is the same calculation
with one step of relative position $1$ and no extra shift or twist
for the length.

For clarity the single-stratum calculation also gives, up to Tate
twists,
\[
 \mathcal P_F^*(\widetilde D_w)=H_c^{*+\ell(w)}(X_F(w),K),
 \qquad
 \mathcal P_F^*(\widetilde E_w)=H^{*+\ell(w)}(X_F(w),K).
\]
For the second equality the map $Y\to U\backslash G/U$ induced by
$g\mapsto g^{-1}F(g)$ is smooth, as is seen after pullback to $G$
using the \'etale Lang map. Hence it commutes by smooth base
change with the costandard extension. For the projection
$Y\to\mathcal B$ the exchange map from compact integration after
the star extension to the star extension after compact integration
is an isomorphism here. Indeed locally this projection is a product
with $H$. At each finite level the pulled back unipotent system
has a filtration by constant sheaves. For a constant sheaf the
assertion follows from smooth base change for the product and
K\"unneth, so it holds by the filtration. Finally $\mathcal B$
is proper. This proves the two single-stratum calculations.

The first group is in degrees $\ge0$ by the vanishing theorem for
ordinary Deligne--Lusztig varieties
\cite[Lemma~3.2.2]{Etevetilt}. Equivalently one can
take a reduced gallery for $w$ and apply
\cite[Theorem~6.3]{ZConcentration}. The second is in degrees $\le0$
by smooth duality. Applying the standard and costandard filtrations
of a free-monodromic tilting sheaf proves the concentration.
This is the enhanced-flag version of the argument in
\cite[Theorem~3.2.4]{Etevetilt}.

For rotation pull back on pairs of enhanced flags by
$(y_1,y_2)\mapsto(y_2,F(y_1))$. This finite universal
homeomorphism gives the required isomorphism with compact supports,
and the product identity is the same substitution on a longer
chain. Use the monoidal identification of the pullback of
the unit with itself. Pullback by $F$ respects convolution by
base change and invariance under a finite universal
homeomorphism. The unit constraints are those of
\cite[Lemmas~4.3.3 and A.3.6]{BY}, defined over the ground
field and equivariant under the pinned diagram automorphism.
Thus the unit identification agrees with the Weil identification.
By naturality for the unit constraint and the product identity
for two copies of the unit, rotation by the unit is equal to
its own square. It is invertible and hence is the identity.
\end{proof}

\subsection{Tiltings and the inverse parameter}

In the mixed equivariant--monodromic duality of
\cite[Theorem~5.2.1 and Corollary~5.2.2]{BY} for the self-dual
root datum of $\mathrm{GL}_n$, the unshifted closed simple kernel
corresponds to
\[
             \widehat B_s=\widetilde T_s(1/2),
 \qquad \widetilde T_s=\Phi(\mathrm{IC}_s).
\]
Indeed the closed kernel is $\mathrm{IC}_s[-1](-1/2)$ and
$\Phi$ carries $[-1](-1/2)$ to $(1/2)$. Applying $\Phi$ to
the open--closed triangle gives the triangle
\begin{equation}\label{half:tilttriangle}
 \widetilde D_s(1/2)\longrightarrow\widehat B_s
       \xrightarrow{\widehat\mu_s}\widetilde\delta\longrightarrow .
\end{equation}
In the bimodule model the arrow is $\mu_s$.
Indeed the monoidal functor $\mathbb V$ on the
free-monodromic side identifies $\widehat B_s$ with $B_s$,
the unit with $R$, and Frobenius-finite geometric Hom between
tiltings with all polynomial bimodule maps
\cite[Propositions~4.5.7, 4.6.4 and Theorem~5.2.1(2)]{BY}.
The arrow is nonzero by the standard triangle and full
faithfulness. A degree-zero bimodule map $B_s\to R$ is a
scalar multiple of multiplication since $1\otimes1$ generates
$B_s$. Rescale the identification of $B_s$ so that this scalar
is one. A degree-zero automorphism preserving the map is then
the identity, which also fixes the identification under a
diagram automorphism. Compare the rank-one calculation in
\cite[(C.2) and Lemma~C.2]{BY}. Tensor products of the
$\widehat B_s$ are tilting by \cite[Proposition~4.3.4]{BY}.

These identifications give a realization of $\mathcal S$ by the
tiltings just described, carrying a map of degree $d$ to an
ordinary geometric morphism of Frobenius weight $-2d$.
In particular it preserves the ordinary cohomology degree of
$\mathcal P_F^*$. The Frobenius substitutions in this realization
are
\begin{equation}\label{half:fminverse}
                   D_{q^{-1}},\qquad D_{-q^{-1}}\omega .
\end{equation}
For the split substitution the polynomial generator is in the
Tate module of the torus, so has eigenvalue $q^{-1}$, as also
follows from the regrading in \cite[(5.1)--(5.4)]{BY}.
For the second substitution the diagram map acts on the logarithms
by $x_i\mapsto-x_{n+1-i}$. We explain the compatibility on maps.
Choose a pinning for which the diagram map permutes the pinned
simple root subgroups. For our matrix convention the pinning
correction is
$D=\operatorname{diag}(1,-1,\dots,(-1)^{n-1})$.
Indeed inverse transpose and reflection in the anti-diagonal
introduce a minus sign on each simple coordinate. The map
$\operatorname{Ad}(D)F_-$ has the same square as $F_-$ since
$D F_-(D)$ is scalar. Lang's theorem on the diagonal torus
identifies the two actions by conjugation, compatibly with
this square. On the sum of the pinned negative simple coordinates
take the Whittaker character in $\mathbb V$ defined over
$\mathbb F_q$ by a nontrivial additive character $\psi_0$.
Over $\mathbb F_{q^2}$ this gives
$\psi_0\circ\operatorname{Tr}_{\mathbb F_{q^2}/\mathbb F_q}$.
The character sheaf is thus compatible with the field
Frobenius and the diagram map separately. Averaging
and restriction to the unit in \cite[Section~4.5]{BY} are
equivariant with this choice. The monoidal structure is preserved
as well, since the representing object and its comultiplication in
\cite[Lemma~4.6.3 and Proposition~4.6.4]{BY} are normalized by
the counit, and the comultiplication is unique with this
normalization. On each $B_s$ identify the transformed bimodule
by the indicated substitution on the two factors, preserving
$1\otimes1$. Thus on polynomial arrows the operation is precisely
the second one in \eqref{half:fminverse}. For the mixed calculation
in this case use the split field of size $q^2$ throughout. The
square of the substitution is $D_{q^{-2}}$.

Let $\widehat{\mathcal R}$ denote the termwise realization by
tiltings of the deletion complex. For an open word $c$ of length
$l$ we have
\begin{equation}\label{half:tiltresolution}
 H^a\bigl(\mathcal P_F^0(\widehat{\mathcal R}_c)\bigr)
              \simeq H_c^{a+l}(X_F(c),K)(l).
\end{equation}
To make the filtration explicit, the three objects of
\eqref{half:tilttriangle} are in the completed perverse heart.
Using perverse truncations as in the proof of
\cite[Lemmas~A.2.1 and A.6.2]{BY}, represent the middle arrow by a
levelwise map of systems of perverse sheaves after reindexing.
Its kernel represents the twisted standard on
the left, with the normalization of \eqref{half:tilttriangle},
and its cokernel is pro-zero. Indeed these assertions are the
perverse cohomology sequence of the triangle. Kernels and
images of level maps compute the corresponding pro-objects.
Replacing the target by the system of images thus gives
levelwise short exact sequences without changing any of the
three pro-objects. Exterior product is exact on the perverse hearts.
Tensoring the resulting two-term resolutions and using the
convolution correspondence therefore gives the filtration by
the number of unit terms.
Its first differential after trace consists of the signed maps
$\widehat\mu_s$. This is the usual finite filtration of a product
of two-term cones, also obtained by applying the convolution
correspondence to their exterior product. By
Lemma~\ref{half:enhanced} all its terms after trace have cohomology
only in degree zero, and the trace of the product of fibres is the
right hand side. In particular the identification uses actual
cohomology and is compatible with Frobenius.

\begin{proof}[Proof of Theorem~\ref{half:reciprocity}]
Apply Lemma~\ref{half:trace} to the two additive functors
\[
 A\longmapsto \mathcal P_{F_+}^0(\widehat A),
 \qquad
 A\longmapsto H^*\bigl(
       \mathcal P_{F_-}^0(\widehat A\widehat{\mathcal R}_\Delta)\bigr).
\]
The second uses the same half-twist commutation and termwise
rotation as Lemma~\ref{half:crossrotate}. By
\eqref{half:fminverse} the parameters are respectively
$t=q^{-1},-q^{-1}$. A map of degree $e$ preserves cochain
cohomology degree and decreases weight by $2e$.
Set $d_\lambda^+=k_\lambda^+=0$, $d_\lambda^-=d_\lambda$,
$k_\lambda^-=k_\lambda$. Let $V_\lambda$ be the multiplicity
module at the unit for either functor. By
\eqref{half:tiltresolution} and Lemma~\ref{half:anchor} it has
dimension $f^\lambda$. Its cochain degree and weight are
$(0,0)$ for the first functor and
$(d_\lambda-N,k_\lambda-2N)$ for the second.

Apply the two functors to $\mathcal R_b$ termwise and use
\eqref{half:eval}. The same single-row calculation as in
Theorem~\ref{half:complex}, now using
\eqref{half:tiltresolution}, gives
\begin{align*}
 &\dim H^a\bigl(M_t^e(\mathcal R_b;V_\lambda)\bigr)\\
 &\qquad=
 m_\lambda^\pm\bigl(b\,c_\pm;\
        a+L+d_\lambda^\pm,\ 2L-2e+k_\lambda^\pm\bigr),
 \qquad c_+=1,\quad c_-=\Delta .
\end{align*}
For example on the unitary side the total cochain degree before
removing the twist and shift of \eqref{half:tiltresolution} is
$a+d_\lambda-N$, and the weight is $k_\lambda-2N-2e$.

To identify $V_\lambda$, take $e=0,a=L$. The left side is the
dimension of $V_\lambda/\sum_{s\in I(b)}e_s V_\lambda$ by
Lemma~\ref{half:lowchecks}, applied to simple summands. This is
the multiplicity of sign upon restriction to the parabolic
Hecke algebra. The right side is the multiplicity of the trivial
character in the restriction of $S_1^\lambda$ to $W_{I(b)}$
by Theorem~\ref{half:terminal} at its top power $X^L$.
Each support can be used. The parabolic ranks and Young's rule,
as in Lemma~\ref{half:anchor}, now give
$V_\lambda\simeq S_{t^{-1}}^{\lambda'}$, since tensoring by
sign transposes the partition.

Finally Lemma~\ref{half:duality} replaces $t$ by $t^{-1}$ and
reverses $b$, preserving the deletion complex up to the usual
orientation signs. The left side is therefore
$m^\pm_{\lambda',e}(b^{\rm rev};a)$ and the right side is
$m^\pm_{\lambda,L-e}(b;a+2e-L)$. Reindexing gives the theorem.
\end{proof}

\begin{corollary}\leavevmode\label{half:physicalreciprocity}
For either form, any fully open word $c$ of length $l$, with
no prescribed final factor, and every prime power $q$,
\[
   m_\lambda^\pm(c;i,j)
          =m_{\lambda'}^\pm(c^{\rm rev};i+l-j,2l-j).
\]
\end{corollary}
\begin{proof}
For the split case this is the preceding theorem. For the unitary
case take $b=c\Delta$ so that $L=l+N$. \cite[Theorem~7.1]{ZConcentration}
gives
\[
 m^-_{\lambda,e}(c\Delta;h)
          =m_\lambda^-(c;h+2e-d_\lambda,2e-k_\lambda).
\]
For the reversed word use
$\Delta c^{\rm rev}\Delta=\omega(c^{\rm rev})\pi$. The diagram
automorphism preserves the cohomology multiplicities since it
commutes with the unitary Frobenius and fixes the labels. For
the latter assertion its action on the uniform characters is
$R_w^-\mapsto R_{\omega(w)}^-$, and $ww_0,\omega(w)w_0$ are
conjugate by $w_0$. Use the invertible character table in
Lemma~\ref{half:anchor}. Now put $2e=j+k_\lambda$ and
$h=i-j+a_\lambda$ in Theorem~\ref{half:reciprocity}. The identities
$d_{\lambda'}=N+a_\lambda$ and $k_\lambda+k_{\lambda'}=2N$
give the stated result. When $j+k_\lambda$ is odd both sides
vanish by Theorem~\ref{half:complex} applied after adding a
full twist.
\end{proof}

\section{Row and column bounds with multiplicities of letters}
\label{half:widthsection}

For a word $b$ on $n$ strands let $I=I(b)$ be the support,
$c=n-|I|$ the number of components including isolated strands,
and $r_s$ the number of occurrences of $s\in I$. A fully open
word has the following bound. For an integer $D$ put
\[
 R_b(D)=
 \begin{cases}
 -1 & D<0,\\
 \displaystyle\min\left(L,D+
   \max_{\substack{J\subseteq I\\\sum_{s\in J}(r_s-1)\le D}} |J|
            \right) & D\ge0 .
 \end{cases}
\]
The maximum only requires sorting the multiplicities.
Write $\ell(\lambda)$ for the number of nonzero parts.

\begin{theorem}\leavevmode\label{half:width}
For a fully open word $b$ a nonzero entry in either normalized
table $m^\pm_{\lambda,e}(b;h)$ requires
\begin{align*}
  \lambda_1&\le e+c,& \ell(\lambda)&\le L-e+c,\\
  0\le h+2e-L&\le R_b(e+c-\lambda_1),&
  0\le h&\le R_b(L-e+c-\ell(\lambda)).
\end{align*}
For a partially closed word the second column of bounds remains
valid with the maximum restricted to sets $J$ of colours occurring
only at open positions, and the outer cap $L$ replaced by the
number of open positions.
\end{theorem}

\begin{lemma}\leavevmode\label{half:closedwidth}
For any closed word $U$ of length $m$ and support $I(U)$, nonzero
$M_t^d(B_U;S^\mu_{t^{-1}})$ requires some $J\subseteq I(U)$ with
\[
     |I(U)\setminus J|\le\min(d,m-d),
     \qquad (S_1^\mu)^{W_J}\ne0 .
\]
In particular $\ell(\mu)\le n-|I(U)|+\min(d,m-d)$.
Here $t$ may be any parameter of infinite order in characteristic
zero.
\end{lemma}
\begin{proof}
The dimensions are independent of the parameter by the retractions
and finite free construction of Theorem~\ref{half:complex}.
At $t=q$ they are the coefficients of $z^d$ in the traces of the
product $p_U$ of $p_s=1+T_s$ at Hecke parameter $z$, by
\cite[Corollary~3.3.8(ii)]{DMR}. They are symmetric in $d,m-d$
by smooth projective duality for the closed word and self-duality
of the labels. It suffices to prove the condition with $d$ alone.

Encode the vector of traces by the sum of the corresponding Schur
functions with those coefficients, using ordinary symmetric
functions as in \cite{Macdonald}. Products on disjoint blocks
of strands correspond to multiplication by the restriction rule.
Indeed restriction multiplicities are constant under the generic
Hecke deformation by the parabolic ranks used in
Lemma~\ref{half:anchor}. We claim that the coefficient of $z^d$
for $p_U$ lies in the span of
\[
             h_{\alpha_1}\cdots h_{\alpha_a},
\]
where $\alpha=(\alpha_1,\ldots,\alpha_a)$ lists the block sizes
on the strands for such a $J$, with $|I(U)\setminus J|\le d$,
and the $h_i$ are complete symmetric functions. Young's rule
then gives the required invariant condition, and the last bound
follows because a semistandard tableau on $a=n-|J|$ symbols has
at most $a$ rows.

First suppose each letter occurs just once on a single connected
block of $m$ strands, temporarily using $m$ for this block size.
For the product of the $T_s$ on this block the trace vector is
\[
          Q_m=\sum_{j=0}^{m-1}
                   (-1)^{m-1-j}z^j s_{(j+1,1^{m-1-j})}.
\]
Here is a direct verification. Test the trace on the permutation
module induced from the trivial representation of a Young subgroup
of positive block sizes $\gamma_1,\ldots,\gamma_a$. In the basis of
words of this content the generator at two equal symbols acts by
$z$. At unequal symbols the unchanged term has coefficient $z-1$
for a descent and $0$ for an ascent, by the usual minimal coset
representative basis and the Hecke quadratic relation. A swap
of unequal symbols cannot contribute to a diagonal entry because
no other move across that cut is made. Thus only the decreasing
word in the weak sense contributes, giving
$z^{m-a}(z-1)^{a-1}$. This is the pairing of $Q_m$ with
$h_{\gamma_1}\cdots h_{\gamma_a}$ since the hook Kostka number
is $\binom{a-1}{m-1-j}$, given by choosing its strictly lower
first-column entries. These tests determine the trace vector.

Expanding the $p_s$ now sums over all compositions of the block
size into consecutive subblocks, using $Q_i$ for each subblock.
Put $H(y)=\sum_{i\ge0}h_i y^i$. The generating series including
the empty block is
\begin{align*}
 \frac{1}{1-\sum_{m\ge1} Q_m y^m}
 &=\frac{(1-z)H(y)}{H(zy)-zH(y)}\\
 &=H(y)\left(1-\sum_{m\ge2}(z+\cdots+z^{m-1})h_m y^m\right)^{-1}.
\end{align*}
For the first identity, expand
$H(zy)/H(y)=H(zy)\sum_{i\ge0}(-1)^i e_i y^i$, where here $e_i$
is the elementary symmetric function, and use the Pieri rule
to obtain $1+(z-1)\sum_{m\ge1} Q_m y^m$. At $z^d$ the final
series has at most $d+1$ nonconstant $h$-factors in each monomial,
as required. Multiplication handles arbitrary disjoint blocks.

To pass to arbitrary words the trace is unchanged under cyclic
shifts and commuting moves. For adjacent distinct letters use
\[
       p_s p_t p_s-p_t p_s p_t=z(p_s-p_t),
       \qquad p_s^2=(1+z)p_s .
\]
Thus a braid move changes the trace only by terms from shorter
words with an extra $z$ and at most one lost support colour.
These terms satisfy the claim by induction on length, as does
the removal of one consecutive repeat. To see termination, use
the exchange condition and the word theorem on a nonreduced
word to expose a consecutive repeat. For a reduced word use
the Red-Min theorem \cite[Theorem~3.1(1)]{HN}. Equal-length
simple conjugations are stationary or implemented by cyclic
shifts and braid moves. Indeed with a left or right descent one
can rotate that letter, and with both sides ascents the equality
forces $w\alpha_s=\alpha_s$. A shortening conjugation allows a
reduced expression $s\,v\,s$, so rotation exposes a repeat.
At minimum length a permutation with $a$ cycles has length
$n-a$, achieved by consecutive cycles on disjoint intervals.
Every letter in a reduced expression must merge two cycles
of the partial product. A repeated letter is impossible since
the first use already joined its two strands to the same cycle.
The distinct-letter case therefore completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{half:width}]
Choose a contributing term of \eqref{half:complexdef} in degree $h$.
Delete the corresponding
$h$ positions to obtain $U$, and let $E=I\setminus I(U)$.
By Lemma~\ref{half:closedwidth} with $m=L-h$ and $d=e$,
\[
  \ell(\lambda)\le c+|E|+L-h-e .
\]
In particular with $D=L-e+c-\ell(\lambda)$ one has
\[
   D\ge h-|E|\ge\sum_{s\in E}(r_s-1)\ge0 .
\]
This proves the second column, also with closed positions since
only open positions can be deleted. For the first column apply the
same assertion to the other side of Theorem~\ref{half:reciprocity}.
\end{proof}

\begin{corollary}\leavevmode\label{half:widthsaturated}
If every colour of the support occurs at least twice, for every
fully open $b$ both tables have their generic dimensions for every
prime power and every weight satisfying either
\[
               e=\lambda_1-c
     \qquad\text{or}\qquad L-e=\ell(\lambda)-c .
\]
Only $h=L-2e$ in the first case and $h=0$ in the second are
possible. In general the same independence holds in any weight
where the bounds of Theorems~\ref{half:terminal}
and~\ref{half:width} leave at most one slot other than $h=L-e$.
\end{corollary}
\begin{proof}
Under the repetition assumption $R_b(0)=0$. In each case the
remaining dimension is fixed by the Euler characteristic and,
where applicable, the terminal formula.
\end{proof}

\begin{example}[A reciprocal pair]\label{ex:reciprocal}
For $b=s_1^2s_2^2$ on three strands and $\lambda=(2,1)$,
the two-run formula in Section~\ref{two:section} gives
$z^4T+z^6T^3$ in ordinary degree and half-weight. Here
$c=1$ and both letter counts are two. The two entries in
normalized coordinates are
\[
     (h,e)=(2,1),\ (0,3),\qquad
     P_\lambda^+(b)=z^2u+u^3 .
\]
The first has $e=\lambda_1-c$ and the second has
$L-e=\ell(\lambda)-c$. Theorem~\ref{half:reciprocity}
interchanges them, since reversing this word amounts to a
cyclic shift and the label is self-transpose.
\end{example}

\begin{example}[A vanishing coefficient at the width bound]\label{ex:width}
For $b=s_1^2s_2^2s_3^2$ and $\lambda=(3,1)$ the weight $e=2$
allows only $h=2$. Write $v$ for the parameter in the weighted
Euler character. The trace of $T_i$ on this shape is $2v-1$.
For a pair of distinct nodes in increasing order the trace
is $v^2-v$ at distance one and $v^2-2v$ at distance two,
by restriction to three strands or two pairs. The trace of
$T_1T_2T_3$ is $-v^2$ by the Coxeter formula. Expanding
$T_i^2=(v-1)T_i+v$ therefore gives
\[
  3v^3+3(2v-1)v^2(v-1)+(3v^2-4v)v(v-1)^2-v^2(v-1)^3.
\]
Its coefficient at $v^2$ is $3-4+1=0$. The bound now proves
vanishing in the entire weight on both sides.
\end{example}

\section{The effect of adding crossings on one pair of strands}
\label{va:section}

Fix a simple reflection $s=s_i$, a word $v$ and a partition $\lambda$.
All the added copies of $s$ are open. Initially take $v$ fully open,
allowing positive and inverse letters. Write $l_+,l_-$ for their
respective counts and $l=l_++l_-$. Inverse letters use the
complexes in the proof of Theorem~\ref{half:complex}.
Let $t$ be any parameter of infinite order in characteristic zero, and
write $T$ for the functor
\[
 T(A)=\operatorname{Hom}_{\mathcal T_t}^\bullet(\mathbf1,A)
           \otimes_{\mathcal H_{t^{-1}}} S^\lambda_{t^{-1}} .
\]
Apply this functor termwise on complexes. Put
\[
 S_k=T(\mathcal R_s^k\mathcal R_v),\qquad
 C_k=T(B_s\mathcal R_s^k\mathcal R_v),\qquad
 m_k:C_k\longrightarrow S_k
\]
for deletion of the leading closed step. Let $z$ record cochain
degree $h$ and $u$ record internal degree $e$. Write
\begin{gather*}
 P_k=\sum_{h,e}\dim H^h(S_k)^e\,z^hu^e,\qquad
 Q=\sum_{h,e}\dim H^h(C_0)^e\,z^hu^e,\\
 A_k=\sum_{h,d}\operatorname{rank} H^h(m_k)^{d+k}\,z^hu^d .
\end{gather*}
Thus $P_k$ gives either normalized table in
Theorem~\ref{half:complex} at its respective parameter.

\begin{theorem}\leavevmode\label{va:convex}
For every $k\ge0$ the Laurent polynomial $A_k-A_{k+1}$ has
nonnegative coefficients and is supported in $z$-degrees at least
$k-l_-$. One has
\begin{align}
 P_{k+1}&=zP_k+u^k\bigl(Q-(1+z)A_k\bigr),\label{va:first}\\
 P_{k+2}-(z+u)P_{k+1}+zuP_k
   &=(1+z)u^{k+1}(A_k-A_{k+1}).\label{va:second}
\end{align}
In particular the total multiplicities $P_k(1,1)$ form a convex
sequence. Moreover
\[
 P_{k+2}=(z+u)P_{k+1}-zuP_k\qquad(k\ge l+1).
\]
Consequently it suffices to check independence of the parameter on
$s^k v$ for $0\le k\le l+2$ to obtain it for the entire family.
\end{theorem}

The proof uses the actual multiplication and start-dot maps.
In particular the assertion about coefficient signs does not follow
from the quadratic relation for the Euler characteristics.

\subsection{A lift of the start dot}

Write $B=B_s$, $\alpha=x_i-x_{i+1}$, $m=\mu_s$ and
$a=\eta_s$. Use $L_x,R_x$ for polynomial actions on the left
and right of $B$. Put
\[
 D=(L_\alpha-R_\alpha)/2,\qquad
 E=(L_\alpha+R_\alpha)/2.
\]
Then $mD=0$, $DE=ED=0$, $am=E$ and $ma=\alpha$.

For a signed open word $b$ let $w$ be its permutation with the convention
that $L_x$ on $\mathcal R_b$ slides to $R_{w^{-1}x}$. For any linear
form $x$ there is a homotopy $H_b(x)$ of cochain degree $-1$ and
internal degree one satisfying
\[
 \partial H_b(x)+H_b(x)\partial=L_x-R_{w^{-1}x}.
\]
Indeed, on a positive factor $r$ use
$\langle x,\alpha_r\rangle\eta_r$ from the unit to $B_r$,
using the orthonormal coordinates $x_i$. On an inverse factor
use $\langle x,\alpha_r\rangle\mu_r$ from
$B_r\langle-1\rangle$ to the unit, also of internal degree one.
The identities above,
with $s$ replaced by $r$, give the formula on both terms.
On a word sum these homotopies with the tensor signs, transporting
the linear form by the inverse of the preceding permutation.
The intermediate polynomial actions cancel in pairs.

Set
\[
 x=(1-tw^{-1})^{-1}\alpha,\qquad
 c=\langle x,\alpha\rangle,\qquad \xi=c-1 .
\]
All denominators are nonzero, and so is $\xi$. In fact, if
$i,i+1$ lie on different cycles of $w$ of lengths $p,r$, or on
the same cycle of length $p$ at cyclic distance $r$, respectively,
then
\begin{equation}\label{va:scalar}
 \xi=
 \frac{1-t^{p+r}}{(1-t^p)(1-t^r)}
 \quad\text{or}\quad
 \xi=\frac{(1-t^r)(1-t^{p-r})}{1-t^p}.
\end{equation}
To obtain these identities use the finite geometric series for the
resolvent on each permutation cycle.

Write $U=T(\mathcal R_b)$, $C=T(B\mathcal R_b)$, and use $m,a$
also for the induced maps. On these two complexes let $H_U,H_C$
be the images of $H_b(x)$ with the first factor $\mathbf1,B$,
respectively. The equality of right multiplication at the end of
the word with $t$ times left multiplication at the start follows by
sliding the polynomial around the trace. It gives
\begin{align*}
 \partial H_U+H_U\partial&=L_\alpha,\\
 \partial H_C+H_C\partial
   &=R_x-tL_{w^{-1}x}=L_\alpha-cD=E-\xi D,\qquad
 mH_C=H_U m .
\end{align*}
In the second line the two polynomial actions are taken at the
ends of the leading $B$. In particular the middle equality uses
$L_x-R_x=cD$ on that factor.

Identify $T(\mathcal R_s\mathcal R_b)$ with the fibre of $m$,
with differential $(y,u')\mapsto(\partial y,my-\partial u')$
on $C^h\oplus U^{h-1}$. There is a chain map
\[
 j:U\langle1\rangle\longrightarrow
      T(\mathcal R_s\mathcal R_b),\qquad
 j(u')=(a u',H_U u').
\]
The equation for $H_U$ verifies the chain condition.

\begin{lemma}\leavevmode\label{va:factor}
There is a homotopy equivalence
$C_k\langle1\rangle\to C_{k+1}$ under which
\[
       \xi\,m_{k+1}\simeq j\, m_k\langle1\rangle ,
\]
where the displayed scalar and lift are taken for $b=s^k v$.
\end{lemma}
\begin{proof}
Before applying $T$ the leading inclusion
$B\langle1\rangle\to B\mathcal R_s$ is given by
\[
 r\otimes y\longmapsto
 r\otimes x_i\otimes y-r\otimes1\otimes x_i y .
\]
It identifies the source with the kernel of deleting the second
factor of $BB$. The middle basis $1,x_i$ gives a split
complement mapping isomorphically onto $B$. Thus this is a homotopy
equivalence, preserved after tensoring with $\mathcal R_b$ and
applying $T$. Deleting the first factor instead gives $D$.
Consequently $m_{k+1}$ under this identification has components
$(D,0)$ in the fibre of $m_k$. The difference between
$j\,m_k\langle1\rangle$ and $\xi(D,0)$ is
$(E-\xi D,H_Um_k)$. It is the boundary of the homotopy $(H_C,0)$
by the preceding identities.
\end{proof}

\subsection{Stabilization in each cochain degree}

\begin{proof}[Proof of Theorem~\ref{va:convex}]
The factorization and invertibility of $\xi$ give the coefficient
inequalities for $A_k$. Iterating the equivalence in
Lemma~\ref{va:factor} identifies $C_k$ up to homotopy with
$C_0\langle k\rangle$. Taking cohomology of the fibre of $m_k$
now gives \eqref{va:first}, and subtracting two consecutive
equations gives \eqref{va:second}.

For the stabilization, put $V_j=D$ for $j$ odd and $V_j=E$ for
$j$ even. For $k\ge1$ a model for $\mathcal R_s^k$ in degrees
$0,\ldots,k$ is
\[
 B\langle k-1\rangle\xrightarrow{V_{k-1}}
 B\langle k-2\rangle\longrightarrow\cdots
 \xrightarrow{V_1} B\xrightarrow{m}\mathbf1 .
\]
For $k=1$ this means just the last two terms. Under this model
and the identification of $B\mathcal R_s^k$ with $B\langle k\rangle$,
the leading deletion into $\mathcal R_s^k$ is $V_k$ into the
first term, up to a common sign.

Here is an induction checking both claims. Tensor the displayed
model on the left with $B$. Use the middle variable $X=\alpha/2$
and the right variable $Y=\alpha/2$, so that every $BB$ is free
in the middle basis $1,X$ over the outer $B$, with $X^2=Y^2$.
The last map evaluates $X$ at $Y$, and successive maps multiply
alternately by $X-Y$ and $X+Y$. The kernel of either multiplication
is the free summand generated by the other factor, and the kernel
of evaluation is generated by $X-Y$. All these splittings are
homogeneous. Thus the complex reduces to its first kernel,
$B\langle k\rangle$, with inclusion given by the middle-right
form of $V_k$. Deleting the new leftmost factor transforms this
inclusion into $V_k$ on the outer variables. Taking the fibre
gives the model at $k+1$, after adjusting signs of its terms.

Tensor now with $\mathcal R_v$ and apply $T$. For fixed $h\ge-l_-$
and $k\ge h+l_-+1$, the first $h+l_-+1$ columns of the model at $k+2$
are those at $k$ raised by two internal degrees. This identification
respects the leading deletion. Its rank on cohomology in degree $h$
is the dimension of the image of the cycles of $C_k^h$ modulo
the intersection with the boundaries in $S_k^h$. Only columns
$0,\ldots,h+l_-$ enter because $\mathcal R_v$ has cochain degrees
at least $-l_-$. Hence the coefficient of $z^h$ in $A_{k+2}$
equals that in $A_k$ for $k\ge h+l_-+1$. The intervening inequalities
give equality also for $A_{k+1}$. This proves the support assertion.
Since $C_0$ is supported in cochain degrees $-l_-,\ldots,l_+$, the
asserted recurrence follows.
\end{proof}

\begin{corollary}\leavevmode\label{va:gap}
Fix $(h,d)$ and suppose
$H^h(S_j)^{d+j}=0$ for some $j\ge0$. Then
$H^h(m_k)^{d+k}=0$ for every $k\ge j$.
More generally, in a family of parameters, suppose that
$Q,P_0,\ldots,P_r$ are constant, where $r\ge1$.
For every $h\ge r-1-l_-$ and every $d$ with $[z^hu^d]Q>0$
assume there is a $j\le r-1$ with $[z^hu^{d+j}]P_j=0$.
Then every $P_k$ is constant.
\end{corollary}
\begin{proof}
Use the monotonicity of the ranks for the first assertion.
For the second, \eqref{va:first} determines $A_0,\ldots,A_{r-1}$.
For $k\ge r-1$ all the remaining ranks in $h\ge r-1-l_-$ vanish by
hypothesis, and those in lower degrees have already stabilized.
Apply \eqref{va:first} again.
\end{proof}

\begin{remark}\label{va:mixed}
One can allow closed positions in $v$. Compute $w$ and all prefix
permutations by omitting the closed positions. Suppose that
$x=(1-tw^{-1})^{-1}\alpha$ transported by the inverse of each
prefix immediately before a closed position is invariant under
the corresponding simple reflection. Then the entire proof
applies, with $l$ the number of open positions when bounding
cochain degrees. Indeed the slide through a closed letter is an
equality on the invariant linear forms. The same condition holds
after prepending any number of copies of $s$. For an even number
there is no change, and for an odd number one has
\[
 s(1-tw^{-1}s)^{-1}\alpha=-\xi^{-1}x .
\]
This follows from $(s-tw^{-1})x=-\xi\alpha$.
In particular the condition holds identically if the two transported
strand indices of every closed pair avoid the $w$-cycles of $i,i+1$.
For arbitrary closed positions the two-step periodicity of the
ranks in a fixed $h$ once $k\ge h+l_-+1$ still holds by the same
column argument.
\end{remark}

\begin{example}[The onset of the recurrence]\label{ex:panel}
Take $s=s_1$, $v=s_2$ and $\lambda=(2,1)$ on three strands.
The single letter restricts to the two characters on two
strands. For $k\ge2$ use the two-run formula in
Section~\ref{two:section} with second exponent one. The
result, in normalized gradings, is
\[
 P_0=z+u,\quad P_1=zu,\qquad
 P_k=\sum_{a=2}^{k-1} z^{k-a}u^a \quad(k\ge2).
\]
Here we take $t=q$ or $-q$. These identities hold at the
generic point as well, by the infinitely many split values.
At $k=1$ the left side of \eqref{va:second} is
$(1+z)zu^2$, so $A_1-A_2=z$. The recurrence holds from
$k=2=l+1$ and this starting point cannot be lowered.
\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.48cm,>=stealth]
 \draw[->,ink] (-.35,0)--(7.8,0) node[right] {$k$};
 \draw[->,ink] (0,-.35)--(0,5.95) node[above] {$P_k(1,1)$};
 \foreach \y in {1,2,3,4,5}{
  \draw[ink!18] (0,\y)--(7.15,\y);
  \node[left,font=\small] at (0,\y) {$\y$};}
 \draw[ink,line width=.95pt] (0,2)--(2,0)--(7,5);
 \foreach \x/\y in {0/2,1/1,2/0,3/1,4/2,5/3,6/4,7/5}{
  \fill[refblue] (\x,\y) circle (2.1pt);
  \node[below,font=\small] at (\x,-.13) {$\x$};}
\end{tikzpicture}
\end{center}
\end{example}

\section{Simultaneous variation of the lengths of several runs}
\label{runs:section}

Fix words $b_0,\ldots,b_m$ and simple reflections $r_1,\ldots,r_m$.
The $r_i$ need not be distinct. We study the family
\begin{equation}\label{runs:shape}
 b(\mathbf k)=b_0r_1^{k_1}b_1\cdots r_m^{k_m}b_m,\qquad
 \mathbf k\in\mathbb N^m,\qquad \mathbb N=\{0,1,\ldots\}.
\end{equation}
The powers are open. The fixed words may contain closed letters,
and at the level of complexes they may also contain inverse letters.
For the complex in \eqref{half:complexdef} write
\[
 P_\lambda(b;\tau)=
 \sum_{h,e}\dim H^h(C_{\lambda,e}(b;\tau))\,z^hu^e .
\]
Thus $z$ records the cochain degree and $u$ the internal degree.
At the generic point take the coefficient field
$\mathbb Q(t)$. At a specialization $t=\tau$ of infinite order
take any characteristic-zero coefficient field containing $\tau$.
Write
\[
 \mathscr P_{\lambda,\tau}(\mathbf x)
   =\sum_{\mathbf k\in\mathbb N^m}
       P_\lambda(b(\mathbf k);\tau)\,\mathbf x^{\mathbf k}.
\]
Symbols involving the generic point have subscript $\mathrm{gen}$.

\begin{theorem}\leavevmode\label{runs:uniform}
There is an effectively computable finite set of exceptional
parameters, common to \emph{all} the exponent vectors and partitions,
outside which $\mathscr P_{\lambda,\tau}=\mathscr P_{\lambda,\mathrm{gen}}$.
At every parameter of infinite order, including the exceptions,
\begin{equation}\label{runs:hilb}
 \mathscr P_{\lambda,\tau}=
 \frac{N_{\lambda,\tau}(\mathbf x,z,u)}
 {\displaystyle\prod_{j=1}^m(1-x_j^\delta z^\delta)
                             (1-x_j^\delta u^\delta)} ,
 \qquad
 N_{\lambda,\tau}\in\mathbb Z[z^{\pm1},u^{\pm1}][\mathbf x],
\end{equation}
where $\delta=1$ if there are no closed letters, and $\delta=2$
is always sufficient. There are only finitely many numerators.
In particular, there are integers $K_j$ independent of the parameter,
the partition and all other lengths such that for $k_j\ge K_j$,
writing $P(\mathbf k)=P_\lambda(b(\mathbf k);\tau)$, one has
\begin{equation}\label{runs:rec}
 P(\mathbf k+2\delta\epsilon_j)
  -(z^\delta+u^\delta)P(\mathbf k+\delta\epsilon_j)
  +(zu)^\delta P(\mathbf k)=0,
\end{equation}
where $\epsilon_j$ is the $j$th coordinate vector.
\end{theorem}

The quantifier on the other lengths is important. A bound on
one run in terms of the sum of the others need not give any finite
range from which to recover a family with two runs.

\subsection{Two commuting translations}

Use the minimal complex of the proof of Theorem~\ref{va:convex}.
Index its terms by $i+j=k$, with cochain degree $j$. The term at
$(i,j)$ is $M_i$, where
\[
 M_0=\mathbf1,\qquad M_i=B_s\langle i-1\rangle\quad(i\ge1).
\]
Its differential goes from $(i,j)$ to $(i-1,j+1)$ and is
$m$ for $i=1$, $D$ for even positive $i$ and $E$ for odd $i\ge3$.
We take the signs of the terms so that these equalities hold.
There are maps from the complex for $k$ to the complex for $k+2$,
homogeneous of the indicated bidegrees,
\[
 \begin{array}{c|c|c|c}
      &\text{destination}&\text{underlying map}&(h,e)\text{ change}\\ \hline
 X &(i,j+2)&1&(2,0)\\
 Y &(i+2,j)&1\ (i>0),\quad a\ (i=0)&(0,2).
 \end{array}
\]
Here $a(1)=x_d\otimes1-1\otimes x_{d+1}$ for $s=s_d$.
In the last entry its ordinary degree is one and the target
shift contributes one more. Both translations commute with the
differential. For $Y$ the only checks at the end of the complex
are $Da=0$ and $E=am$. They also commute with each other.

Tensor the minimal complexes at the variable positions with the
fixed complexes at the other positions. All translations commute
with the tensor differential and with each other, since their
cochain degrees are even. Apply the functor in
\eqref{half:complexdef}. For a fixed $\lambda$ form the direct sum
$\mathscr C$ of the resulting complexes over all $\mathbf k$ and
all internal degrees. Its total differential $\partial$ is linear
over the multigraded ring
\[
 \mathscr B=\mathcal A[X_1,Y_1,\ldots,X_m,Y_m],\qquad
 \deg X_j=(2\epsilon_j,2,0),\qquad
 \deg Y_j=(2\epsilon_j,0,2)
\]
and has degree $(0,1,0)$. Indeed the construction over $\mathcal A$
in Theorem~\ref{half:complex} can use the same splittings for all
copies of a given unshifted tensor. The underlying arrows for the
translations and the differentials are taken from a finite list.
The commutation relations over $\mathbb Q(t)$ therefore hold
over $\mathcal A$ itself.

\begin{lemma}\leavevmode\label{runs:finite}
The module $\mathscr C$ has an effective finite homogeneous
presentation over $\mathscr B$. Its formation commutes with
specialization of $\mathcal A$.
\end{lemma}
\begin{proof}
Take term bases with $i\in\{0,1,2\}$ and $j\in\{0,1\}$ at
each variable position. There are only finitely many such terms
and each is finite free over $\mathcal A$. From $i=1,2$ all larger
positive indices of the same parity are obtained by identities,
and the same holds for both choices of $j$. Thus these bases
generate. For each basis element at index $i=0$ in position $d$,
impose the relation expressing its $Y_d$-multiple in the basis
at $i=2$, by the matrix of $a$. These relations suffice. Reduce
a monomial by using every $Y_d$ acting on an index zero once,
whenever it occurs. The operations at distinct positions commute.
Every remaining monomial times a basis element maps to an actual
basis element of a term, with a unique choice of starting indices
and powers. In particular the remaining monomials are independent.
This proof works verbatim after specialization. The same bases
express the differential on the generators by finite matrices.
\end{proof}

\subsection{Specialization and removal of the parity factors}

\begin{proof}[Proof of Theorem~\ref{runs:uniform}]
Put $Z=\ker\partial$, $L=\operatorname{im}\partial$ and $H=Z/L$.
These are finite modules over $\mathscr B$, since this ring is
Noetherian. We recall the effective specialization argument to
specify which modules must be treated simultaneously.

Present each of $L$ and $H$ by finitely many generators and
relations. For each relation module take a monic Gr\"obner basis
over $\mathbb Q(t)$, retaining expressions in the original generators.
Invert in $\mathcal A$ a common nonzero polynomial $f$ clearing
the denominators of the bases, these expressions and the reductions
of the original generators. Division then gives a free
$\mathcal A[1/f]$-basis of each quotient consisting of the
monomials outside the leading submodule. Indeed division gives
spanning, and independence already holds over $\mathbb Q(t)$.
This procedure is effective. Presentations of the subquotients
can be found by module elimination, writing the localization
$\mathcal A$ as a polynomial algebra with the extra relation
$v tP_S(t)=1$ and lifting the relations to that algebra.
The needed division and elimination facts are recalled in
Section~\ref{runs:algebra}.

After this localization both sequences
\[
 0\longrightarrow Z\longrightarrow\mathscr C\longrightarrow L
       \longrightarrow0,\qquad
 0\longrightarrow L\longrightarrow Z\longrightarrow H
       \longrightarrow0
\]
remain exact on taking fibres. The induced injection of $L$
into $\mathscr C$ remains injective as well. Thus $H$ specializes
to the required cohomology. Each homogeneous piece is finite free
over $\mathcal A[1/f]$, being a finite direct summand over this
principal ideal domain. Taking the product of the finitely many
$f$ for all partitions proves the simultaneous generic assertion.

At any single parameter work directly with the specialized finite
presentation and differential. Its cohomology is again a finite
multigraded module over the polynomial ring in the $X_j,Y_j$,
now over a field. Its Hilbert series has denominator dividing
the product in \eqref{runs:hilb} for $\delta=2$. For example,
take a homogeneous presentation, replace the relations by their
leading monomials and count the complement of the resulting
finite union of monomial cones by inclusion and exclusion.
An intersection in a given component is the cone of the least
common multiple. The positive exponent degree of each variable
makes every coefficient finite. This argument computes the
numerator even if the original complex had inverse letters.

Suppose now that there are no closed letters. Rotate a chosen
run to the beginning, using Lemma~\ref{half:trace} and the
tensor signs for complexes. The rotations commute with the
degree-zero differentials, with the shifts included in their
degrees. At fixed values of the other exponents,
Theorem~\ref{va:convex} gives an eventual recurrence with
$\delta=1$. Thus after multiplication by $(1-x_jz)(1-x_ju)$
each coefficient in the other variables is a polynomial in $x_j$.
Multiplication by all the other factors of the denominator for
$\delta=2$ preserves this property. Consequently each coefficient
of the numerator for $\delta=2$, viewed in the other variables,
is divisible by $(1+x_jz)(1+x_ju)$. The factors for distinct
$j$ are relatively prime in the Laurent polynomial ring, so all
of them cancel at once. This proves \eqref{runs:hilb} with
$\delta=1$.

There are only the generic numerator and those at the finitely
many roots of $f$. In the coefficient of $x_j^{k_j+2\delta}$
after multiplication by the two $j$th factors, the numerator
contributes zero once $k_j+2\delta$ exceeds its $x_j$-degree,
even after division by the other factors. Taking the largest
such degree over the finite list gives \eqref{runs:rec}.
\end{proof}

\begin{corollary}\leavevmode\label{runs:box}
For the family \eqref{runs:shape} with positive or closed letters,
the exact set of prime powers at which the crossed equality of
Corollary~\ref{half:generic} fails for at least one word is finite
and computable. The same holds for deviation from the generic
table of either form separately, including the ordinary unitary
family without the final half twist. For each of these comparisons,
equality on a single finite box of exponent vectors implies equality
on the whole orthant.
\end{corollary}
\begin{proof}
For the crossed comparison take $\tau=q,-q$ and compare the
numerators after clearing the common denominator. For the last
unitary family append the fixed complex of $\Delta^{-1}$ as in
Theorem~\ref{half:complex}. In either comparison, integer roots
of the exceptional polynomials with absolute value a prime power
give all candidates. Use \eqref{runs:rec} successively in the
coordinates, starting from $0\le k_j<K_j+2\delta$, to see that
no discrepancy can occur first outside this box.
\end{proof}

\begin{example}\label{runs:two}
For $n=2$ and $b=s^k$ the two normalized series are
\[
 \mathscr P_{(2)}=\frac{1}{1-xu},\qquad
 \mathscr P_{(1,1)}=\frac{1}{1-xz}.
\]
Indeed the sign label vanishes on $B_s$ by
Lemma~\ref{half:retract}, so only the last term contributes.
For the trivial label choose $1,\alpha$ for the middle basis
in that lemma. The two inclusions $u_0,u_1$ satisfy
$m u_0=p_{\{s\}}$ and $L_\alpha u_0=u_1$. Moreover
$R_\alpha=tL_\alpha$ after taking the trace. Thus $m$ is an
isomorphism in degree zero, and $D,E$ carry the lower degree
to the higher one by the nonzero scalars $(1-t)/2,(1+t)/2$.
The minimal complex leaves exactly the top internal degree
at the initial term when $k>0$. For $k=0$ both answers are one.
For $n=4$ the family
$s_1^a s_3^b$ instead has a pair of independent lengths. Before
induction from $S_2\times S_2$ the four series are
$((1-xv)(1-yw))^{-1}$ for $v,w\in\{u,z\}$, the two choices
in each position labelling the trivial and sign representations,
respectively. The next result describes the induction on these
four entries.
\end{example}

\subsection{A bound independent of the number of strands}

\begin{proposition}\leavevmode\label{runs:blocks}
Suppose the words use only generators of a fixed standard
parabolic subgroup $S_{n_1}\times\cdots\times S_{n_c}$ of $S_n$.
Write $b^{(a)}$ for the word obtained by retaining the letters
in block $a$, with the induced statuses. For every $\tau$ of
infinite order,
\[
 P_\lambda(b;\tau)=
 \sum_{\mu_a\vdash n_a}
   \left\langle s_\lambda,\prod_a s_{\mu_a}\right\rangle
          \prod_a P_{\mu_a}(b^{(a)};\tau).
\]
Here $s_\nu$ is a Schur function and the Schur functions are an
orthonormal basis for the scalar product.
\end{proposition}
\begin{proof}
The polynomial ring for all strands is the tensor product of
the polynomial rings on the blocks. Taking external products of
bimodules is monoidal, with the ordinary interchange on disjoint
blocks. It respects the degree twist, since degrees add. Thus
external products of the trace symbols satisfy
\eqref{half:slide} in each variable and preserve composition.
On endomorphisms of the unit this gives precisely the standard
parabolic inclusion, by the elements $1+T_s$ of
Lemma~\ref{half:endunit}. In each block realize every term by
the retractions of Lemma~\ref{half:retract}. Taking external
products gives retractions in the full category, and the
matrices of the maps between them are external products over the
parabolic algebra followed by its inclusion. This checks all
the differentials, with the tensor signs when grouping the
blocks. Restrict the simple Hecke module in
\eqref{half:complexdef} to the parabolic algebra. The branching
multiplicities are the ordinary ones by semisimple deformation.
The formula follows by the tensor product formula for cohomology
over a field.
\end{proof}

\begin{corollary}\leavevmode\label{runs:rankfree}
Fix $m$. There is an effective finite set of prime powers outside
which the crossed formula holds for every number of strands,
every partition and every word consisting of at most $m$ runs
of open letters. The normalized recurrences with $\delta=1$
also have a common threshold in this range, valid even at the
exceptional prime powers.
\end{corollary}
\begin{proof}
Use all the run generators, whether their current exponents are
zero or positive, to define the blocks. The non-singleton blocks
have total size at most $2m$. After removing singleton blocks
and keeping the other blocks separate, there are only finitely
many patterns of at most $m$ runs. Apply Theorem~\ref{runs:uniform}
to each pattern, then Proposition~\ref{runs:blocks}. Equivalently
one may retain all the non-singleton blocks as a single word
on at most $2m$ strands and induce with the deleted trivial
factors. The shifts in the crossed formula are those of the
final partition of $n$.
\end{proof}

\begin{example}\label{runs:induced}
The coefficient of $s_{(2,2)}$ in each of $s_{(2)}^2$ and
$s_{(1,1)}^2$ is one and in $s_{(2)}s_{(1,1)}$ it is zero.
Thus Example~\ref{runs:two} gives
$P_{(2,2)}(s_1^a s_3^b;\tau)=u^{a+b}+z^{a+b}$.
For $(3,1)$ the answer is $u^{a+b}+u^a z^b+z^a u^b$.
In particular the repeated terms when a length vanishes
must be counted with their multiplicities.
\end{example}

\section{Two more weights when every letter is repeated}
\label{half:twosection}

\begin{theorem}\leavevmode\label{half:weighttwo}
Suppose $b$ is fully open and each letter of its support occurs
at least twice. For $e=2,L-2$ both tables in
Theorem~\ref{half:complex} have the generic dimensions for every
prime power and every label. The same holds if such a representative
is obtained by cyclic shifts and braid moves.
\end{theorem}

We will test the differential into a space of internal degree two
on all pairs of positions. We first justify the tests, then compute
the equations on two-row modules.

\subsection{Reduction to pairs}

Throughout this section $t\in\{q,-q,q^{-1},-q^{-1}\}$.
The parabolic rule of Proposition~\ref{runs:blocks} applies
to every term and every polynomial, insertion or deletion map.
In particular, cyclic rotation and braid moves
preserve the dimensions on open words. For the braid moves use
the Rouquier homotopy equivalences, and for rotation move the
whole factor by the trace rotation, with the cochain signs.
The differentials have internal degree zero.

\begin{lemma}\leavevmode\label{half:pairtest}
For every word $U$ the restrictions to the two-position subwords
jointly embed $M_t^2(B_U;V)$ into the direct sum of the corresponding
degree-two spaces, for any coefficient module $V$.
\end{lemma}
\begin{proof}
It suffices to exclude $H^0$ at $e=2$ on a fully open word of
length $m>2$ and induct on $m$. The assertion follows for $m>4$
from the lower bound in Theorem~\ref{half:terminal}, using also
Lemma~\ref{half:duality} at inverse parameters.

We recall why a word of distinct letters has cohomology only on
the terminal diagonal, for either specialization. By the block
rule one may take a Coxeter word on $n$ strands. Its letters can
be put in bipartite order by cyclic shifts and commuting moves.
Indeed the order on adjacent letters orients a path, and a source
or a sink can be moved to the opposite end of a linear extension.
Such reversals connect all orientations of a tree. Induct after
removing a leaf, reversing the leaf first whenever necessary to
allow a move at its neighbour, and set its edge last.
For the bipartite element $w$ with cycle
$(1,3,5,\ldots,\ldots,6,4,2)$, listing odds increasingly then
evens decreasingly, $w+w^{-1}$ has a strictly dominant eigenvector.
Assign the values $\cos(2\pi k/n+\varepsilon)$ in cycle order
for $k=0,\ldots,n-1$ and sufficiently small $\varepsilon>0$.
Their decreasing order is given by $k=0,-1,1,-2,2,\ldots$
modulo $n$, precisely the strand order. Thus
\cite[Lemma~3.1.11]{Eteve} gives the test
\cite[(3.1)]{ZDisjoint} for the split word. For the other form use
the proof of \cite[Theorem~3.1]{ZDisjoint} on $w\Delta$, cancelling
the last $D_\Delta$ on both sides of every test as in
\cite[Proposition~8.1]{ZConcentration}. The same tests result. Consequently
each label occurs in at most one ordinary degree. The Euler
coefficients at every weight are those for a Coxeter word
in the proof of Lemma~\ref{half:closedwidth}, by
Theorem~\ref{half:complex} and the split weighted trace formula.
Together with Theorem~\ref{half:terminal} this leaves just the
terminal diagonal. The empty block is immediate.

In length three, besides products of smaller blocks and the
distinct case one needs only $s^3$ and $s^2t'$ with adjacent
letters $s,t'$. For a single colour $H^0$ at $e=2$ vanishes
by the quadratic Hecke relation and the terminal formula.
For $s^2t'$ the coefficient at $z^2$ of the Hecke trace vector
is zero, by $(z-1)Q_3+zQ_2 h_1$ in the notation of
Lemma~\ref{half:closedwidth}. The terminal term at $e=2$ is
also zero. Since there are only two possible slots this suffices.
Products of smaller blocks use the same single-colour calculation
or the distinct case.

In length four the remaining words can be put in the form
$ssu$ by the word and Red-Min arguments of
Lemma~\ref{half:closedwidth}. In cochain degree zero opening
the first position just adds a kernel condition. With this
position closed, $B_s\mathcal R_s$ is homotopy equivalent to
$B_s\langle1\rangle$ by the middle basis $1,x_i$ for $s=s_i$.
It therefore suffices to test degree one on $B_s\mathcal R_u$.
The joint kernel of the two open deletions is zero, because their
targets together test every singleton and
Lemma~\ref{half:lowchecks} applies.
\end{proof}

Choose $z$ with $z^2=t$ and put $D=1+t$. For distinct positions
$j,p$ define
\[
  g_{jp}=\begin{cases}z&j<p,\\z^{-1}&j>p,\end{cases}
  \qquad m_{jp}=z g_{jp},\qquad
  A_{jp}=m_{jp} c_{\sigma_j,\sigma_p},\qquad A_{jj}=D .
\]
This $A$ has the order reversed from the matrix in the proof of
Theorem~\ref{half:terminal}. In particular $A$ is invertible.
Write $\Pi_{jk}=e_{\{\sigma_j,\sigma_k\}}$.

Dualizing the complex in internal degree $L-2$ by
Lemma~\ref{half:duality}, we must study the three spaces
\begin{equation}\label{half:three}
 \bigoplus_{p<r} M_t^0(B_{[L]\setminus\{p,r\}};V)
 \longrightarrow
 \bigoplus_p M_t^1(B_{[L]\setminus\{p\}};V)
 \xrightarrow{\ d\ } M_t^2(B_{[L]};V)
\end{equation}
in the reversed word, with the inverse parameter now denoted by
$t$. We have put $[L]=\{1,\ldots,L\}$. Absorb the signs of the
last differential in the middle summands so that $d$ is a sum
of insertions $\eta$. For the middle summand indexed by $p$ use
the singleton coordinates $v_{p,j}\in V_{\sigma_j}$ for $j\ne p$
of Lemma~\ref{half:pairsuffice}. We use that lemma at inverse
parameters as well, by its proof and Lemma~\ref{half:duality}.
Put
\[
                         F_{jk}=\sum_{p\ne k} A_{jp}v_{p,k}.
\]

\begin{lemma}\leavevmode\label{half:pairformula}
The kernel of $d$ is given by the equations for every $j\ne k$
\begin{equation}\label{half:eqpair}
 \Pi_{jk}\left(
     F_{jk}+F_{kj}-\frac{A_{jk}}D F_{kk}
                  -\frac{A_{kj}}D F_{jj}\right)=0 .
\end{equation}
\end{lemma}
\begin{proof}
On a retained subword introduce the operators $a_j$ given by
the difference of $x_{\sigma_j}$ after and before position $j$,
divided by $t-1$. The only other variable changing there is
$x_{\sigma_j+1}$, with the opposite change. The total change
of each variable is $t-1$ times its value at the initial flag
by the trace relation. Thus for a missing position $p$ its
simple root at that cut is $\sum_j A_{jp}a_j$. For a retained
position $\eta_p\mu_p$ is multiplication by
$\sum_j A_{jp}a_j$, now including $D a_p$. Indeed the latter
operator is the simple root immediately before $p$ plus the
change of $x_{\sigma_p}$ there. The quadratic relation of the
panel gives $a_p\sum_j A_{jp}a_j=0$. On the singleton $j$ the
operator $a_j$ is the coordinate $x_{\sigma_j}$ on the left.

After restriction to $j,k$, the degree-two target uses only
the parabolic trivial summand of the coefficients, by the block
rule and Lemmas~\ref{half:duality} and~\ref{half:lowchecks}.
Project the calculation to it by $\Pi_{jk}$. There the degree-one
coordinates are multiplication by $a_j,a_k$ on the degree-zero
classes, as is checked on the two singletons. The degree-two
coordinate is multiplication by $a_j a_k$. Indeed the two
successive insertions into the empty word are dual to the two
deletions in degree zero, and their product is
$(D^2-A_{jk}A_{kj})a_j a_k$ by the quadratic relations. The
scalar is nonzero by the two-position determinant.

For $p$ different from both positions, its insertion followed
by deletion multiplies by $A_{jp}a_j+A_{kp}a_k$.
Use $a_j^2=-A_{kj}a_j a_k/D$ and
$a_k^2=-A_{jk}a_j a_k/D$. For $p=j$ use the same multiplication
on the $a_k$ term alone, since the projected class at $k$ lifts
from degree zero on the pair times $a_k$ and we can use
$\eta_j\mu_j$ on this lift. The case $p=k$ is symmetric.
The sum of the resulting coefficients is
\eqref{half:eqpair}. The tests suffice by Lemma~\ref{half:pairtest}.
\end{proof}

We record two useful conventions for \eqref{half:eqpair}.
Moving an initial group of marks to the end multiplies
$m_{jp},g_{jp},A_{jp}$ by $h_j/h_p$, with $h_j=t^{-1}$ on
the moved marks and $1$ elsewhere. The change
$v_{p,j}\mapsto h_p h_j v_{p,j}$ preserves the equations, since
$F_{jk}$ is multiplied by $h_j h_k$. Thus one can choose a
convenient start of the cyclic order in a local calculation.
Also if a contribution to the middle space has the form
\[
 v_{p,j}=x_p d_j Y_j\quad(p\ne j),\qquad C=A x ,
\]
for fixed vectors $Y_j$ and scalar coefficients $d_j$, allow
$d_j=0$ off its support. Its contribution before projection in
\eqref{half:eqpair} is
\begin{equation}\label{half:simplepair}
 \left(C_j-\frac{A_{jk}}D C_k\right)d_k Y_k+
 \left(C_k-\frac{A_{kj}}D C_j\right)d_j Y_j .
\end{equation}
 
The artificially included terms with $p=k$ or $p=j$ cancel.

\subsection{Two-row modules and the individual rows}

By the block rule and the weights already covered, we may assume
full connected support on $n$ strands, each colour occurring at
least twice. By Theorem~\ref{half:reciprocity} it suffices to study
$e=L-2$. Write $\mu$ for the label there. Theorem~\ref{half:width}
and Corollary~\ref{half:widthsaturated} leave only labels with
at most two rows. The trivial label contributes only at $e=L$,
by reciprocity and the fact that the sign label is zero on
nonempty closed words. The latter follows, for instance, by the
closed-word trace formula, since $1+T_s$ acts by zero. We can
therefore take
\[
                         \mu=(n-k,k),\qquad 1\le k\le n/2 .
\]
When using $k$ as the second row length we use other letters
for position indices. It suffices to prove constancy of
$\dim\ker d$ in \eqref{half:three}, since the terms have constant
dimension and the kernel at the first term is known by
Theorem~\ref{half:terminal}.

Here is an explicit model for the coefficient module. Put
$u=-z$, $\kappa=u+u^{-1}=-D/z$, and $b_i=u(1+T_{s_i})$.
Use planar diagrams on $n$ points in a line, with $k$ disjoint
noncrossing arcs joining pairs of points above the line and
$n-2k$ unpaired rays going upwards to infinity. Thus no ray
is inside an arc. An arc from $i$ to $i+1$ is called a peak at $i$.
On the vector space with basis these diagrams define $f_i$ as
follows.
\begin{itemize}
\item At a peak at $i$, multiply by $\kappa$.
\item If $i,i+1$ are both rays, give zero.
\item Otherwise join $i,i+1$, reconnect their former two ends,
and give the resulting diagram coefficient $-1$.
\end{itemize}
The rejoining is planar and a free end gives a ray. The operators
satisfy $f_i^2=\kappa f_i$, commute at distance greater than one,
and satisfy $f_i f_j f_i=f_i$ for $|i-j|=1$. For commutation,
one can perform the two local reconnections simultaneously,
getting a factor $\kappa$ for a pre-existing peak and zero for
any joined pair of rays. If the two pairs were joined to one
another, the first reconnection creates the other peak in either
order. For the length-three identity start at the peak created by
the rightmost operator. The next two reconnections restore that
peak and the neighbouring end with two minus signs. On the dual
basis put
\[
                    b_i=\kappa-f_i^{\rm t}.
\]
Expanding the relations gives $b_i^2=\kappa b_i$ and
$b_i b_j b_i-b_i=b_j b_i b_j-b_j$ at adjacent colours, as
required for the Hecke action. The image $V_i$ of $b_i$ is
spanned by the dual diagrams without a peak at $i$, since those
are exactly the basis of the kernel of $f_i^{\rm t}$.

To verify the label, write the left ends and the rays in the
first row of a tableau and the right ends in the second, in
increasing order. The prefix inequality gives a standard tableau
of shape $\mu$. Conversely match each second-row entry to the
latest unmatched first-row entry preceding it. This is the inverse
bijection and peaks are the descents. Thus $\dim V_J$ counts
standard tableaux with no descents in $J$. This is the Kostka
number for content given by the consecutive block lengths of
$J$. Indeed collapse the entries of each block to its block
index. No two such entries are in a column, and standardization
recovers them by filling lower rows first within equal entries.
The parabolic ranks identify the module by Young's rule, as in
Lemma~\ref{half:anchor}.

Every middle row, indexed by the omitted position $p$, still
has full support. The singleton conditions of
Lemma~\ref{half:pairsuffice} hold in this module by taking a
summand of the regular representation. For adjacent colours
the condition pairs the coordinates in the two respective
quotients by the common space. The maps $b_i,b_j$ there are inverse
permutations as before, since a dual diagram with a peak at $i$
is carried by $b_i$ to the sum of the other preimages of that
diagram under reconnection. The common spaces and the two
quotients have coordinate bases. In particular the scalar
relation between paired positions $j,r$, in either order, is
that the first coefficient is $g_{jr}$ times the second.

For the coordinate of a mark of colour $a$, commuting tests
allow peaks only in $\{a-1,a+1\}$. At least one peak is necessary.
A single peak at $i$ determines a unique diagram $W_i$ of $k$
nested arcs centred at that peak, with $k\le i\le n-k$.
Two peaks at $i-1,i+1$ determine a unique diagram $H_i$ for
$k\ge2$ and the same range of $i$, with $k-2$ arcs surrounding
both. Indeed no endpoint fits between the two peaks. We use the
same notation for dual basis vectors, and set nonexistent vectors
equal to zero. For $k\ge2$ the reconnection rule gives
\begin{equation}\label{half:turn}
       b_i W_i=H_i,\qquad b_{i\pm1}H_i=W_i+U_{i,\pm}.
\end{equation}
The first equality follows since the innermost surrounding arc
is the only arc one can split. In the second the only preimage
joining the two peaks to one another is $W_i$. Every term of
$U_{i,\pm}$ has a peak at $i\mp1$, and none at $i,i\pm1$
with that same choice of sign. These terms are distinct with
coefficient one. For $k=1$ one has
\begin{equation}\label{half:turnone}
                          b_i W_i=W_{i-1}+W_{i+1}.
\end{equation}

We have proved the following decomposition of the middle space.
In a row $p$ use all marks except $p$. Use one group of
coordinates for each of the indices specified below. In each
group the two sides are denoted by $P,R$ and the basis vector at
a mark $j$ by $Y_j$.
\begin{itemize}
\item For $k\ge2$, one group for each $k\le i\le n-k$ has
side $P$ at colour $i$ with vector $H_i$, and side $R$ at the
two colours $i-1,i+1$ with vector $W_i$.
\item For $k=1$, one group for each edge $(a,b)$ with $b=a+1$
has side $P$ at $a$ with vector $W_b$, and side $R$ at $b$
with vector $W_a$.
\end{itemize}
There is one scalar per retained mark of a group. For $j,r$
on opposite sides the scalar at $j$ is $g_{jr}$ times the one
at $r$. These are all the conditions within a row, by
\eqref{half:turn} and \eqref{half:turnone}. In particular there
is no coupling between groups here. If $n=2$ the list is empty,
which is allowed.

\subsection{Equations between marks of the same colour}

For a group, call its two sides separated if the cyclic order
restricted to them has just two runs, one for each side.
Both sides have at least two marks before omission of $p$.
In a row $p$ a nonzero solution exists exactly when the remaining
sides are separated. Indeed alternating four marks give an
inconsistent product $t^{\pm1}$ of gains. When separated, start
the order with all $P$ before all $R$. Then the coefficients
\[
                    d_j=1\ (j\in P),\qquad
                    d_r=z^{-1}\ (r\in R)
\]
solve all the equations, and the line is unique by the relations
between the sides. The change of start multiplies $d_j$ by $h_j$
and any row multiplier $x_p$ by $h_p$, as above.

We first impose \eqref{half:eqpair} just at marks of the same
colour. The groups remain independent because at a given colour
the listed vectors are distinct basis vectors in $V_i$, for
that colour $i$. For a separated group we have
\[
      v_{p,j}=x_p d_jY_j,\qquad C=A x,
\]
where the $x_p$ are arbitrary until the pair tests are made,
and $d_j=0$ away from the group. By \eqref{half:simplepair}
the tests impose precisely that $C_j/d_j$ is constant at each
colour in the group. Indeed in the chosen order the two $d$'s
at that colour coincide and the coefficients of the two $C$'s
are opposite, with factor $(t-1)/D$ up to sign. All $C$'s were
independent since $A$ is invertible.

For a group whose sides are not separated, there can be nonzero
rows only if there are four runs, and then exactly the marks
that are singleton runs give possible rows. To impose the
same-colour tests we give explicit vectors in their solution space.

First suppose a side has just two marks $r,r'$ and they have
colour $b$. This last condition is automatic, since a side with
two colours has at least four marks. Consider the boundary from
$W_b$ on omission of both marks of $b$ in \eqref{half:three}.
This basis vector lies in the required common space. Choose the
sign and divide by $u$ so that its projection to the group is
given as follows.
\begin{itemize}
\item Row $r$ has coefficient $1$ at $r'$ and $g_{jr'}$ at
each opposite mark $j$.
\item Row $r'$ has coefficient $-1$ at $r$ and $-g_{jr}$ at
each opposite mark $j$.
\end{itemize}
All other entries vanish. Indeed the insertion on its own mark
uses $u b_b$ and at the other retained singletons one uses the
Cartan coefficients of Lemma~\ref{half:lowchecks}. For $k\ge2$
this is the entire boundary. For $k=1$ the boundary consists of
these projections on all edges incident with $b$. Each projection
satisfies the same-colour tests by independence. We will call
these vectors the projected boundaries.

There is one further vector when there is a singleton run on
each side. Choose any one such mark $p_0\in P$ and $r_0\in R$.
In a suitable cyclic order one has
\[
              P_0\,r_0\,p_0\,R_0
              \qquad\text{or}\qquad
              R_0\,p_0\,r_0\,P_0 ,
\]
where $P_0,R_0$ contain all other marks of the respective sides.
In the first order take $d_P=1,d_R=z^{-1}$ and in the second
take $d_R=1,d_P=z^{-1}$. Set $x_{p_0}=x_{r_0}=1$, all other
$x_p=0$, and use $v_{p,j}=x_p d_j Y_j$ as above. The only conflict
between the gains and the $d$'s is between $p_0,r_0$, which are
never retained together in a nonzero row. The values of $C=A x$
are
\[
\begin{array}{c|ccc}
 &P& R\text{ of colour }\sigma_{r_0}& R\text{ of other colour}\\ \hline
 P_0\,r_0\,p_0\,R_0 &t&1&-1\\
 R_0\,p_0\,r_0\,P_0 &1&t&-t .
\end{array}
\]
Thus this extra vector satisfies the same-colour tests too.

These vectors form a basis for the nonseparated group after
the same-colour tests. In fact if there is a possible row, at
least one of the tests is nonzero. Test its omitted mark and
another mark of the same colour. The coefficient on that row
is $D-4t/D\ne0$ times its coordinate at the other mark. So the
dimension is at most the number of possible rows minus one.
On each side there are zero, one or two singleton runs, with
two exactly when a projected boundary is available. The vectors
listed attain the bound. The projected boundaries occupy disjoint
pairs of rows, and the extra vector uses one row on each side,
so they are independent. If there are no possible rows the group
is zero.

Apart from projected boundaries, every group now contributes
at most one expression $x_p d_jY_j$ of the form used in
\eqref{half:simplepair}, with either variable $x$ in the separated
case or a multiple of the extra vector. Hereafter in either case
write
\[
     C_j=d_j\alpha\quad(j\in P),\qquad
     C_r=d_r\beta\quad(r\in R),
\]
using a separate $\beta$ for each colour on $R$.
For opposite marks $j\in P,r\in R$ put
$s=m_{jr}d_r/(z d_j)$. It equals one except at the conflicting
pair of the extra vector. There $s=t^{-1}$ and
$\beta=z^{-1}\alpha$ in the first order, while $s=t$ and
$\beta=z\alpha$ in the second order. Formula~\eqref{half:simplepair}
for this contribution becomes
\begin{equation}\label{half:opp}
  d_j d_r\big((\alpha-s\beta/\kappa)Y_r+
              (\beta-s^{-1}\alpha/\kappa)Y_j\big).
\end{equation}

\subsection{A second row of length at least two}

The projected boundaries are already in the kernel in this case,
so omit their independent lines. In a group indexed by $i$, any
mark $r$ outside the group commutes with colour $i$. Its test
with a mark $j$ at $i$ forces $C_r=0$ by the coefficient of
$H_i$ in \eqref{half:simplepair}. Indeed for commuting marks
the projection fixes all coordinates present, by the individual
row conditions, and $H_i$ occurs only at colour $i$. For the
two commuting colours on $R$ the coefficient of $W_i$ requires
their two $\beta$'s to be opposite. These are all the commuting
tests. In the separated case one $\alpha$ and one $\beta$ remain
free. For the extra vector the two $\beta$'s are already opposite.
Every outside $C_r$ in that vector is either zero or a signed
power of $z$ times its scalar, since outside the group only the
mark $r_0$ can contribute to it. Hence the resulting vanishing
tests are independent of the parameter.

For the adjacent pair of colours $i,i\pm1$ write $\Pi$ for the
common-space projection. By \eqref{half:turn},
\[
  \Pi H_i=\kappa\Pi W_i,\qquad
  \Pi W_i=\frac{U_{i,\pm}}{\kappa^2-1}.
\]
Indeed $\Pi b_i=\Pi b_{i\pm1}=\kappa\Pi$ and $U_{i,\pm}$
already lies in the common space. Applying this to
\eqref{half:opp} for marks $j$ at $i$ and $r$ at $i\pm1$ gives
\begin{equation}\label{half:oneU}
                       -\frac{m_{rj}d_j^2}D\,\beta U_{i,\pm}.
\end{equation}
For clarity the coefficient before $d_j d_r/(\kappa^2-1)$ is
$(1-s^{-1})\alpha+(\kappa-s/\kappa)\beta$.
This equals $(\kappa^2-1)\beta/(s\kappa)$ for $s=1$, and
in both exceptional cases by the stated relation of $\alpha$
and $\beta$. For an adjacent pair $j,r$ with $j$ on $R$ and $r$
outside, $W_i$ is fixed by the projection. Its contribution is
$m_{rj}d_j^2\beta W_i/D$, using $C_r=0$.

At colours $a,a+1$ the only possible vectors in the resulting
equation are therefore
\[
                     U_{a,+},\quad U_{a+1,-},\quad
                     W_{a-1},\quad W_{a+2} .
\]
Omit terms from nonexistent groups. Each basis vector occurs
in at most two of these sums. Indeed the first sum has a peak
at $a-1$, the second at $a+2$, and the last two vectors have
only one peak each. All coefficients, after multiplication
by $D$, are signed powers of $z$ times their variables.
Consequently each equation either sets one variable equal to
zero or identifies two up to a signed power of $z$. As in
Section~\ref{half:firstsection}, the ranks are constant since
$z$ has infinite order. This proves the required assertion
for $k\ge2$.

\subsection{A second row of length one}

In this case $W_b$ exists for each colour $b$, and a mark at
colour $a$ has only the possible vectors $W_{a-1},W_{a+1}$.
For an edge $(a,b)$ with $b=a+1$ the common-space projection
satisfies
\[
  \Pi W_a=\frac{\kappa W_{a-1}+W_{b+1}}{\kappa^2-1},
  \qquad
  \Pi W_b=\frac{W_{a-1}+\kappa W_{b+1}}{\kappa^2-1},
\]
by applying $\Pi$ to \eqref{half:turnone}. Thus at opposite
marks $j$ of colour $a$, $r$ of colour $b$, equation
\eqref{half:opp} contributes
\begin{equation}\label{half:twoW}
              -\frac{m_{jr}d_r^2\alpha W_{a-1}
                         +m_{rj}d_j^2\beta W_{b+1}}D .
\end{equation}
For the $W_{b+1}$ coefficient this is exactly the simplification
in \eqref{half:oneU}, and the other coefficient follows by
interchanging the sides.

For an edge $E=(a,b)$ write $C^E$ for its vector $C$. A mark
outside $E$ not adjacent to either end forces the corresponding
$C^E$ entry to be zero by the commuting tests. Here and below
statements in terms of $C^E$ refer to the expressions
$v_{p,j}=x_p d_jY_j$. For the extra vectors these distant
entries already vanish. For the separated edges the entries
are independent variables. All remaining tests between different
colours are arranged around triples $a,b,c$ of successive colours,
with edges $E=(a,b)$ and $E'=(b,c)$. For marks $j,r,l$ at
$a,b,c$, respectively, the tests at this triple are exactly
\begin{enumerate}
\item the $W_b$ coordinate at $j,l$,
\item the $W_c$ coordinate at $j,r$,
\item the $W_a$ coordinate at $r,l$.
\end{enumerate}
Indeed a commuting pair can share a basis vector only at distance
two. At adjacent colours $a,b$ the projection leaves only
$W_{a-1}$ and $W_{b+1}$, with the first treated at the preceding
triple. Nonexistent vectors at the ends give no test.

We first dispose of the projected boundaries for the edges
which are not separated. For each colour $b$ occurring twice
and incident with such an edge, subtract a multiple of the
whole boundary at $b$ to set its projected-boundary coefficient
on one such edge equal to zero. This eliminates one free
kernel dimension for each such $b$. The normalizations are
independent by the basis already proved. A projection to a
separated edge is included in its arbitrary row parameters.
Each projection of the boundary at $b$ can affect only the
tests of the triple centred at $b$. In fact the entire boundary
is killed by $d$, and these are the only tests where contributions
of the two incident edges can meet. At an endpoint the single
projection is killed by $d$.

Suppose both incident edges at $b$ are not separated and $b$
has just two marks $r,r'$. Start the order with $r$.
The marks of colour $a$ occupy both gaps between $r,r'$,
as do those of $c$. If $E$ has an extra vector choose its
conflict to involve $r'$, and if $E'$ has one choose its
conflict to involve $r$. Such choices can be made at once for
all the triples. Both singleton marks at a doubled end are
available, and the choice at the other end is independent.
In the commuting test at $j,l$, the extra vector from $E$
contributes a multiple of $g_{lr'}$ independent of $j$.
Indeed $C_l^E=-m_{lr'}x_{r'}$ and $d_j$ is proportional
to $g_{jr}$, constant for every $j$. The extra vector from
$E'$ also contributes a multiple of $g_{lr'}$ independent of
$j$, since now $C_j^{E'}=-m_{jr}x_r$ and the factor at $l$
is proportional to $g_{lr'}$. The residual projected boundary
on one edge contributes, up to sign, its coefficient times
$g_{jr'}-g_{lr'}$. This follows by substituting its two
explicit rows, using $g_{jr}=g_{lr}=z^{-1}$. Varying $j$
between the two gaps forces the residual coefficient to vanish.
This eliminates all separately listed projected boundaries.

We finish with the expressions of the form $x_p d_jY_j$. Say
that an edge is present if it is separated or has an extra
vector. Use $d$ and $\alpha,\beta$ for a present $E$, $d'$
and $\alpha',\beta'$ for a present $E'$. If only $E$ is present
in a triple, the commuting equations force $C_l^E=0$ on all
marks of colour $c$ and the $W_c$ tests force $\beta=0$
by \eqref{half:twoW}. The case with only $E'$ is symmetric.
If both are present, the commuting equations are
\[
                 C_l^E d_j+C_j^{E'}d'_l=0\qquad(j,l).
\]
They are equivalent to the existence of a unique scalar $G$
with
\[
                     C_l^E=G d'_l,\qquad C_j^{E'}=-G d_j .
\]
For a separated edge this fixes the indicated entries of $C$,
which have no other use. For an extra vector they were already
prescribed. For example at colour $c$ only the special mark
of colour $b$ in that extra vector can contribute. Its value
is $-m_{lp}x_p$ for that mark $p$. Thus the prescriptions on
$G$ have the form of signed powers of $z$ times $\beta$ or
$\alpha'$.

The $W_c$ equation at $j,r$ is
\[
       -m_{rj}d_j^2\beta+
          d'_r\big(-D G d_j+m_{jr}d'_r\alpha'\big)=0,
\]
by \eqref{half:twoW} and \eqref{half:simplepair}. The $W_a$
equation at $r,l$ is
\[
       -m_{rl}(d'_l)^2\alpha'+
          d_r\big(D G d'_l+m_{lr}d_r\beta\big)=0 .
\]
Together these impose
\begin{equation}\label{half:ratios}
   v\alpha'-v^{-1}\beta=(z+z^{-1})G,\qquad
   v\in
   \left\{\frac{m_{jr}d'_r}{z d_j},\
           \frac{m_{rl}d'_l}{z d_r}\right\}_{j,r,l}.
\end{equation}
The ratios are powers of $z$ with exponents fixed by the cyclic
order and the chosen normalizations. If an extra vector occurs
on either side, the set includes two ratios with quotient
$t$ or $t^{-1}$. In fact the two expressions for $v$ are
$d'_r/d_r$ times the gains $s$ of the two opposite pairs in
\eqref{half:opp}. Fix $r$ at a conflict and vary the other
mark of that pair.

If there is just one ratio, both edges are separated and $G$
is determined without further conditions. Two distinct ratios
$v_1,v_2$ give
\[
         \beta=-v_1v_2\alpha',\qquad
         G=\frac{v_1+v_2}{z+z^{-1}}\alpha' .
\]
If $G$ was prescribed by an extra vector, the quotient
$v_1/v_2=t^{\pm1}$ makes the displayed coefficient of $\alpha'$
in $G$ a power of $z$. Otherwise $G$ can simply be eliminated.
Three or more ratios force $\alpha'=\beta=G=0$, by multiplying
\eqref{half:ratios} by $v$ and using the degree-two polynomial.
Thus the remaining equations everywhere merely force zeroes
or identify two parameters up to signed powers of $z$, also
including the internal proportionalities in each extra vector.
All counts and ranks are independent of the parameter by the
same propagation argument. This proves the assertion for $k=1$
and completes the proof of Theorem~\ref{half:weighttwo}.

\section{Alternating signs and the sign twist of the reflection representation}
\label{signed:section}

Continue in type $A$, on $n\ge2$ strands.  Use the two forms,
labels and shifts of Theorem~\ref{half:complex}, and the signed
kernel convention of Theorem~\ref{two:A}.  We give an all-parameter
formula for one label on a family of signed words with no length
bound.  The result applies to positive braids after central
translation, including families with many nonconsecutive
repetitions.  Let
\[
  \lambda=(2,1^{n-2}),\qquad
  C=z^{d_\lambda}T^{k_\lambda/2},\qquad P=C^2,\qquad U=z^2T .
\]
Here $z$ records degree and $T$ records half the weight.  For this
label $d_\lambda=\binom n2+1$ and $k_\lambda=n$.  Let
$H_\epsilon(b)$ denote the multiplicity polynomial at $\lambda$,
with $\epsilon=0$ in the split form and $\epsilon=1$ in the unitary
form.

Choose signs $\sigma_i=\pm1$ on the simple generators $s_i$
so that $\sigma_{i+1}=-\sigma_i$.  Define $W_i(X)$ on $n-1$
coordinates to be the identity matrix except for row $i$, which
has diagonal entry $X^{\sigma_i}$, entries $1$ in adjacent
columns and zero elsewhere.

\begin{theorem}\leavevmode\label{signed:main}
Let $w=s_{i_1}^{\sigma_{i_1}}\cdots s_{i_l}^{\sigma_{i_l}}$,
$E=\sum_j\sigma_{i_j}$.  Suppose the positive braid $b$
satisfies $b\Delta^{-\epsilon}\sim\pi^k w$ by ordinary braid
conjugacy, with $k\in\mathbb Z$.  Then for every prime power
\[
  H_\epsilon(b)=C^\epsilon P^k z^E
       \operatorname{tr}\bigl(W_{i_1}(zT)\cdots W_{i_l}(zT)\bigr).
\]
In particular for fixed $k,w$ the normalized split and unitary
answers agree.  This label occurs in both parities whenever two
neighboring generator indices occur.  If there is no such pair,
its occurrences are in one parity precisely when the counts of
the indices $1,\ldots,n-1$ all have the same parity, counting
missing indices as zero.
\end{theorem}

\begin{proof}
Write $A_i$ for the strict kernel and $B_i$ for the closed one.
Choose $M\ge l+1$ and then $N$ so large that $N-k\ge0$ and
every strict signed word with at most $(n-1)M$ negative letters
becomes positive after right multiplication by $\pi^N$.
This is possible since $\pi$ is central and left divisible by each
simple generator.  Write
\[
   \mathcal F(L)=C^{-\epsilon} P^{-N}\,
                  H_\epsilon(L\Delta^\epsilon\pi^N)
\]
for the normalized trace of a product of kernels.  For signed
strict words we use letters instead of the corresponding kernels.
As in Theorem~\ref{two:A}, cyclicity inside $\mathcal F$ is ordinary.
For closed letters this uses $\Delta B_i=B_{n-i}\Delta$.
One can see the latter by writing $\Delta=s_{n-i}u=u s_i$
with $u$ the reduced complement.  The correspondence
$B_{n-i}A_u=A_u B_i$ is the extension from the union of the two
positions $u,w_0$, by length-additivity and unique intermediate
flags.  More explicitly each side is constant there, since the
intermediate flag is the distinguished shorter-position point
in the panel.  Stripping a neighboring strict step now gives
the claimed commutation.

For any product of closed letters $B_{j_1}\cdots B_{j_r}$ we have
\begin{equation}\label{signed:closed}
     \mathcal F(B_{j_1}\cdots B_{j_r})
      =\operatorname{tr}\bigl(p_{j_1}(U)\cdots p_{j_r}(U)\bigr).
\end{equation}
Here $p_i(u)$ has just row $i$ nonzero, with diagonal entry
$1+u$ and adjacent entries $\sqrt u$.  The matrices
$R_u(s_i)=p_i(u)-1$ give the sign twist of the reflection
representation in Hecke normalization.  Indeed the rank-one
relations are
\[
  p_i^2=(1+u)p_i,\qquad p_i p_j=0\ (|i-j|>1),\qquad
  p_i p_j p_i=u p_i\ (|i-j|=1).
\]
These imply the quadratic and braid relations, and at $u=1$
the matrices are negatives of the simple reflections on the
simple-root basis with alternating changes of sign.  The
claim \eqref{signed:closed} follows in the split case from
\cite[Corollary~3.3.8(ii)]{DMR} after full-twist translation.
For closed words Theorem~\ref{half:complex} gives the same
normalized answer on the unitary side, since the complex has
a single cochain term which is free over the parameter ring.

We will use the replacements
\begin{align}
 B_i B_j&\rightsquigarrow0 &&(|i-j|>1),\label{signed:remote}\\
 B_i B_j B_i&\rightsquigarrow U B_i &&(|i-j|=1),\label{signed:back}\\
 B_i A_j A_i&\rightsquigarrow z B_i B_j &&(|i-j|=1),\label{signed:forward}\\
 B_i A_j^{-1} A_i^{-1}&\rightsquigarrow
           z^{-1}U^{-1} B_i B_j &&(|i-j|=1).\label{signed:inverse}
\end{align}
They apply to these consecutive factors with arbitrary surrounding
letters.  For \eqref{signed:remote} the closed trace vanishes by
\eqref{signed:closed}, and resolving the additional signed letters
by \eqref{two:triangles} proves the same vanishing for them.
For adjacent $i,j$ work on the three-dimensional subquotient
of flags belonging to that pair of indices.  The endpoint
projection for $B_i B_j B_i$ is proper and birational onto the
closed correspondence $B_{\{i,j\}}$ of the full rank-two
parabolic.  Both spaces are smooth of the same dimension, so
pullback of the constant kernel splits by the proper trace.
The complementary summand is $U B_i$ by the fibre computation
in \eqref{two:TL}.  Formula \eqref{signed:closed} and
$p_i p_j p_i=U p_i$ now show that $B_{\{i,j\}}$ contributes zero
with any other closed letters, and hence also with signed
letters.  This proves \eqref{signed:back}.  The open and closed
decomposition on the three-dimensional subquotient used for
\eqref{two:TL} gives \eqref{signed:forward}.
For \eqref{signed:inverse} dualize that same decomposition,
using duality relative to the first flag, that is, Verdier
duality with the common dualizing shift and twist of the flag
variety removed.  This duality preserves convolution in its
given order, by properness of the middle projection and the
independent flag coordinates on the two sides of the middle
flag.  It sends $B_i$ to $U^{-1}B_i$ and $A_i$ to $A_i^{-1}$.
The dual parabolic still contributes zero, which gives exactly
the stated shift.

In particular, by cyclicity and $B_i A_i^{\pm1}=U^{\pm1}B_i$,
we get
\begin{equation}\label{signed:neighbor}
 \mathcal F(B_i A_j)=z,\qquad
 \mathcal F(B_i A_j^{-1})=z^{-1}U\qquad (|i-j|=1).
\end{equation}
For example insert the last $A_i$ of \eqref{signed:forward},
rotate it, and strip it against $B_i$, using
$\mathcal F(B_iB_j)=U$.  The inverse computation is identical
with \eqref{signed:inverse}.

For a word $w$ on a set $I$ of pairwise nonadjacent indices, we
record explicitly the actual starting formula
\begin{equation}\label{signed:independent}
 \mathcal F\Bigl(\prod_{i\in I}s_i^{a_i}\Bigr)
    =z^{\sum_i a_i}\Bigl(n-1-|I|+\sum_{i\in I}(zT)^{a_i}\Bigr)
     \qquad (-M\le a_i\le M).
\end{equation}
First let each $a_i$ be zero or one.  In the closed resolution
for this positive word, the terms with two or more letters
retained vanish by \eqref{signed:remote}.  Thus only the
normalized weights $0,2$ can occur on either side of
Theorem~\ref{half:complex}.  In the split case \eqref{signed:independent}
is rank-one Harish--Chandra induction on these commuting
generators.  On this parabolic the sign twist of the reflection
representation has $n-1-|I|$ all-sign summands and one summand
for each $i\in I$ trivial there and sign at the other generators.
This follows by the independent simple-root lines and their
orthogonal complement.  The two rank-one contributions are
$z^{a_i}$ and $U^{a_i}$ by \cite[Proposition~3.3.16]{DMR}.
Theorem~\ref{half:terminal} gives the identical normalized
answer in these two weights for the unitary form.

To extend to all displayed exponents, vary one $a_i$ at a time,
keeping the other exponents in the displayed range.  Start this
exponent at $-M$, so the completed remaining braid
\[
   b_0=s_i^{-M}\prod_{j\ne i}s_j^{a_j}\Delta^\epsilon\pi^N
\]
is positive and satisfies $b_0F(s_i)=s_i b_0$.  By
\cite[Proposition~3.3.17]{DMR} the multiplicity polynomial at
exponent $a_i$ is a linear combination of $z^{a_i}$ and $U^{a_i}$
with fixed coefficients in the rational function field.  The
right side of \eqref{signed:independent} has the same property.
The values at $0,1$ determine such a combination.  Applying this
argument successively in all coordinates proves the formula.

For a path of consecutive indices from $a$ to $b$ let $B[a,b]$
be the product of their closed letters, endpoints included, in
the indicated direction.  Put $\delta_i=(1+\sigma_i)/2$ and
$p[a,b]=\sum_{i=\min(a,b)}^{\max(a,b)}\delta_i$.  For the
signed word $w$ let $e(w)$ denote its exponent sum.  We claim
simultaneously that
\[
\begin{array}{c|c|l}
  \text{polynomial}&\text{slope }i-j\text{ of } z^i T^j
        &\text{condition}\\ \hline
  \mathcal F(w)& e(w)&\text{always}\\
  \mathcal F(B[a,b]w)& e(w)+p[a,b]&
     a\ne b\ \text{or a neighbor of }a\text{ occurs in }w .
\end{array}
\]
We allow the zero polynomial at every slope.  For $w$ empty,
the path with distinct endpoints contributes $U$ if they
are adjacent and zero otherwise by \eqref{signed:closed}.
The single-cap, one-letter case is \eqref{signed:neighbor}.

Induct on the length of $w$.  For the first line, use
\eqref{signed:independent} when possible, and otherwise rotate
a letter $s_i^{\sigma_i}$ to the start with a neighbor still
present.  Resolving by \eqref{two:triangles} gives the required
slope by the second line on the shorter word.  More generally
resolving any such letter gives bounds of two kinds.  The term
deleting it is multiplied by $z^{\sigma_i}$.  The term replacing
it by a closed letter is multiplied by $1$ if $\sigma_i=1$
and $U^{-1}$ if $\sigma_i=-1$.  Thus in the latter term one
needs the new closed letter to add $\delta_i$ to the path
slope.  These are bounds from the long exact sequences in
actual weight spaces.

For the second line consider the first letter after $B[a,b]$,
of index $i$, and write $w=s_i^{\sigma_i}w'$.  If $i=b$, strip
it against $B_b$.  If $|i-b|>1$, the closed term is zero by
\eqref{signed:remote}.  In either case the induction hypothesis
applies to the shortened word.  For $|i-b|=1$ the closed term
extends the path, or backtracks once.  In the latter case
\eqref{signed:back} removes the last two steps at the cost of
$U$, precisely the sum $\delta_i+\delta_b=1$ in slope.
This gives the desired bounds whenever the shortened paths
meet the conditions in the table.

There are just two exceptions to this direct use of the table.
If $a=b$ and $w'$ has no neighbor of $a$, use the last letter
of $w'$ against the first cap by rotation.  Its index equals
$a$ or is distant, so the stripping or vanishing argument
applies, leaving the required neighbor in place.  If $w'$ is
empty use \eqref{signed:neighbor}.  In the other exception
backtracking leaves only $B_a$, so $i=a$ and $w'$ has no
neighbor of $a$.  Commute $s_a^{\sigma_a}$ through $w'$, rotate
it and strip it against the first $B_a$.  The original path
has distinct endpoints.  This finishes the induction.

Finally apply \cite[Corollary~3.3.8(i)]{DMR} to the positive
completion.  The normalization removes the full twists and,
in the unitary case, the half twist and the diagram operator
as in Lemma~\ref{half:anchor}.  The weighted Euler polynomial
is $\operatorname{tr} R_T(w)$.  The first line of the table
therefore gives the actual answer
$(-z)^E\operatorname{tr} R_{-zT}(w)$.  To see the row matrices
in the theorem, put $u=-X$ and conjugate by the diagonal with
entries $1$ for positive indices and $-1/\sqrt u$ for negative
indices, using the inverse on the left.  Each
$-R_u(s_i^{\sigma_i})$ then becomes $W_i(X)$.  Twisted
conjugacy between $b\pi^{N-k}$ and
$w\Delta^\epsilon\pi^N$ and \cite[Theorem~7.1]{ZConcentration} give the
assertion for $b$.

Every path contribution in the displayed trace is nonnegative.
The constant path at $i$ contributes $X^{\sigma_i c_i}$,
where $c_i$ counts its occurrences.  If $j$ is an occurring
neighbor of an occurring $i$, take cyclically consecutive
occurrences $i,j$ in the subword on those two indices.
Switch from state $i$ to $j$ and back at those letters.
This gives $X^{\sigma_i(c_i-1)}$ and proves the parity assertion.
For independent indices it follows from
\eqref{signed:independent}.
\end{proof}

\begin{example}[Three adjacent sites]\label{ex:alternating}
On four strands give the outside generators the positive sign.
Take $w=s_1s_2^{-1}s_3$ and $b=\pi w$. This is positive since
$\pi$ is central and $s_2$ is a left divisor of $\Delta$.
Here $\lambda=(2,1,1)$, $E=1$, $d_\lambda=7$ and
$k_\lambda=4$. With $X=zT$ the three diagonal entries of
$W_1W_2W_3$ are $X+1$, $1+X^{-1}$ and $X$. Hence
\[
        H_0(b)=z^{14}T^3+2z^{15}T^4+2z^{16}T^5 .
\]
All five copies are read off from three rows of matrices.
Removing the middle generator leaves $W_1W_3$ of trace
$2X+1$, since the missing generator now contributes an
unchanged row. Its count zero has different parity from
the other two counts.
\end{example}

\section{The hook with second column of size one}
\label{half:zigsection}

Fix $n\ge3$ and $\kappa=(2,1^{n-2})$. We describe a complex with
a basis of walks on the path $1,\ldots,n-1$. A closed letter in
the input will give full independence of the parameter in this
case. We keep the grading conventions of Theorem~\ref{half:complex}.

Write $b=s_{b_1}\cdots s_{b_L}$, indicating separately which
positions are closed. For a subset $U$ of the positions containing
all closed ones, let $h=L-|U|$. If $U$ is nonempty, list the
colours in $U$ as $i_1,\ldots,i_k$ in order and put $i_{k+1}=i_1$.
Choose a length $d_a$ for each successive pair $i_a,i_{a+1}$
by the following rules.
\begin{center}
\begin{tabular}{c|c}
Distance of the colours&Allowed lengths\\ \hline
$0$&$0,2$\\
$1$&$1$\\
$\ge 2$&none
\end{tabular}
\end{center}
Keep the choices with $\sum d_a=2e$. For $U=\varnothing$ use
one vector for each of the $n-1$ colours in degree $e=0$ only.
These prescriptions give the basis in cochain degree $h$.

Put $z^2=t$. The differential deletes one open position in $U$,
with sign $(-1)^u$ for $u$ the number of positions to its left
outside $U$. For $k>1$ merge the lengths on the two sides by
addition. Use the resulting vector if the new length is allowed,
and zero otherwise. There is a factor $z^{d_{k-1}}$ when the deleted
position was the last one of $U$, and no factor for the other
deletions. For $k=1$ the length-zero vector maps to the empty-set
vector of its colour with the specified sign. The length-two
vector maps to zero.

\begin{theorem}\leavevmode\label{half:zig}
Over a field of characteristic zero with $t$ of infinite order,
the walk complex computes $C_{\kappa,e}(b)|_t$ up to isomorphism
of complexes after adjoining $z$. If at least one position is
closed, every normalized multiplicity for $\kappa$ has its
generic value at every prime power on both sides of
Theorem~\ref{half:complex}.
\end{theorem}

\begin{proof}
Use the zigzag algebra $Z$ of the doubled path on $1,\ldots,n-1$,
with vertex idempotents $f_i$. Arrows have degree $1/2$. All
paths of length three vanish, as do length-two paths with different
ends. The length-two paths at vertex $i$ all coincide in a single
loop $\theta_i$. We write a path from $i$ to $j$ as an element of
$f_i Z f_j$, with products in travel order. We use the finite type
graded monoidal action of Soergel bimodules in
\cite[\S\S6.3--6.4, (151)--(155)]{MMV}. Under this action
\[
 R\longmapsto Z,\qquad B_i\longmapsto Z f_i\otimes f_i Z,\qquad
 \mu_i\longmapsto\text{multiplication}.
\]
We read the symbol $i|j$ in \cite{MMV} as a path from $i$
to $j$, keeping its corner $f_iZf_j$. The formulas for this
action are rational, so the diagram relations extend to our
characteristic-zero field. We halve the path and polynomial
degrees and undo the
shift of the simple generator, so the multiplication has degree
zero. If one uses the reflection representation in the Soergel
presentation one first sets $\sum_i x_i=0$, a monoidal base
change since this element acts equally from both sides.

For a graded $Z$-bimodule $M$ take the quotient
\[
 T(M)=M/\langle ma-t^{\deg a}am\rangle
\]
over all homogeneous $a,m$, using $z$ for the half power.
On a product the rule
\[
 [m\otimes x]\longmapsto t^{\deg x}[x\otimes m]
\]
gives the rotations of Lemma~\ref{half:trace}. The balancing
relation becomes precisely the displayed quotient relation
and conversely. The inverse exchanges the factors with the
reciprocal scalar, and degrees add under successive rotations.
The functor therefore acts on $\mathcal T_t$. Its value on $Z$
has basis $[f_i]$ in degree zero. Off-diagonal paths die by
the idempotents and the loops die by $t\ne1$.

On this basis the endomorphism $[B_i,1]$ sends $[f_j]$ to
\[
   \left(\sum_{a\in\mathcal P_{ji}} t^{-\deg a}\right)[f_i],
   \qquad
   \mathcal P_{ji}=\text{the path basis of } f_jZf_i .
\]
In fact the formula for the action in Lemma~\ref{half:trace}
takes the trace of the identity on the right projective
$f_j(Zf_i\otimes f_iZ)$. With the indicated basis its summands
are copies of $f_iZ$ raised by $\deg a$. The coevaluation uses
their inclusions and dual projections, and rotation of the dual
factor multiplies its summand by $t^{-\deg a}$ before evaluation.
Thus the matrix has one possibly nonzero row with entries
$1+t^{-1}$ on the diagonal and $z^{-1}$ at neighbours. At $z=1$
the matrices of $[B_i,1]-1$ are the sign twist of the reflection
representation in the basis of simple roots with alternating signs.
They therefore deform the simple module of shape $\kappa$. This
identification holds at all parameters here. For example the
parabolic idempotent ranks are unchanged from $z=1$ by
specialization of their idempotent matrices over the connected
localization inverting $zP_S(z^2)$. They determine the simple
multiplicities by Young's rule as in the proof of
Lemma~\ref{half:anchor}. Formula~\eqref{half:eval} now identifies
the degree-$e$ part of $T$ with the functor defining the desired
complex.

For a nonempty $U$ the outer factors of its bimodule product
are $Zf_{i_1}$ and $f_{i_k}Z$. The intervening factors have the
path bases for the consecutive colours. Taking $T$ on the outer
factors amounts to the isomorphism
\[
 T(Zf_{i_1}\otimes f_{i_k}Z)\longrightarrow f_{i_k}Zf_{i_1},
 \qquad [x\otimes y]\longmapsto t^{\deg y}yx .
\]
The inverse takes $p$ to $t^{-\deg p}[f_{i_1}\otimes p]$.
This follows by moving the outer right factor to the left
and then using the idempotents. For a fixed inner path tensor
the same computation applies without a degree sign. Deleting
any position except the last composes two paths without a scalar.
Deleting the last appends the final inner path to the outer
factor on its left, introducing $z^{d_{k-1}}$. Path products
are exactly the length rules above. The multiplication to the
unit gives the stated singleton rule.

Finally, one can rotate the input to put a closed letter at the
last position. Indeed the rotations of $T$ on the terms commute
with every $\mu_i$ as these maps have degree zero, and permutation
of the cochain factors uses the usual signs. The last selected
position is now fixed, so every matrix is independent of $z$.
\end{proof}

\begin{example}[Deleting a vertex of a closed walk]\label{ex:walk}
For $n=4$, consider the four closed colours $1,2,3,2$.
The chosen lengths are forced to be $1,1,1,1$, giving one
basis vector in $(h,e)=(0,2)$. Its walk is
\begin{center}
\begin{tikzpicture}[x=2.05cm,>=stealth,thick]
 \foreach \x in {1,2,3}
   \node[circle,draw=ink,fill=ink!6,inner sep=4pt] (v\x) at (\x,0) {$\x$};
 \foreach \a/\b in {1/2,2/3}{
  \draw[->,ink] (v\a) to[bend left=32] (v\b);
  \draw[->,refblue] (v\b) to[bend left=32] (v\a);
 }
\end{tikzpicture}
\end{center}
Now make just the first occurrence of colour $2$ open.
Deleting it would leave the forbidden edge from $1$ to $3$.
The single vector survives. If instead only colour $3$ is
open, its deletion yields a loop of length two at $2$.
The retained colours $1,2,2$ have two choices for the loop,
of lengths zero and two. In internal degree two the deletion
is an isomorphism. The only surviving class uses the loop
of length zero and has $(h,e)=(1,1)$.
\end{example}

\section{All open words for two hooks}
\label{half:hooksection}

\begin{theorem}\leavevmode\label{half:hook}
Let $b$ be any positive braid on $n\ge3$ strands, with all its
letters open. For
\[
               \lambda=(2,1^{n-2})\quad\text{or}\quad (n-1,1)
\]
all entries in both normalized tables of Theorem~\ref{half:complex}
have their generic values at every prime power. In particular
\[
 m_\lambda^+(b;i,j)=
 m_\lambda^-(b\Delta;i+d_\lambda,j+k_\lambda)
\]
without exceptional parameters, and the two ordinary tables for
any given positive braid are each independent of the field size.
\end{theorem}

Here we will use the entire positive braid complex, including the
term for the empty subset. The main step is to deform the zigzag
algebra to one with monomial relations. Its grading by a free group
gives a covering category. We calculate the part of the trace
with nontrivial stabilizers by elementary interval modules in a
linear order. This avoids any identification with a fixed-point
Floer theory.

\subsection{Trace conventions}

We give some details on derived traces used in the proof. Work
over a characteristic zero field $k$. All complexes use cochain
degrees, so a bar with $r$ entries has the extra degree $-r$.
For a small differential graded category $\mathcal D$, write
$\operatorname{HH}(\mathcal D,M)$ for the trace complex with
coefficients in a bimodule $M(x,y)$, contravariant in $x$
and covariant in $y$. We identify trace complexes up to
quasi-isomorphism. In particular for a functor $U$ we use
$M(x,y)=\operatorname{Hom}(x,Uy)$ and write
$\operatorname{HH}(\mathcal D,U)$. The bar terms use strings
\[
       x_0\xrightarrow{a_1}x_1\longrightarrow\cdots
       \xrightarrow{a_r}x_r,\qquad m\in M(x_r,x_0).
\]
The boundary composes first $m,a_1$, then consecutive arrows,
and lastly $a_r,m$, with alternating signs and the signs for
complexes. A twist by an automorphism $\sigma$ on the first
variable applies $\sigma$ to the final arrow in that last face.
For an algebra in degree zero this realizes the derived quotient
by $ma-\sigma(a)m$. We will use the subscript $t$ for
$\sigma(a)=t^{\deg a}a$ on homogeneous paths, specifying the path
grading separately. For algebras with vertex idempotents we take
the vertices as objects. Thus the bars are relative to the
diagonal idempotents.

We record the elementary bar arguments we need. Derived tensor
products of bimodules can be computed by inserting strings of
arrows of their common category. The bar with a representable
module at one end contracts onto evaluation by inserting the
identity at that end. This proves the same assertion for finite
complexes of representables by taking cones. For two bimodules
between $\mathcal D$ and $\mathcal E$ in opposite directions
one has
\begin{equation}\label{half:cyclicbar}
\operatorname{HH}(\mathcal D,U\otimes_{\mathcal E}^{\mathbf L}V)
\simeq
\operatorname{HH}(\mathcal E,V\otimes_{\mathcal D}^{\mathbf L}U).
\end{equation}
Indeed the same double bar occurs on both sides, rotated with
the signs for interchange of complexes. These formulas also
apply to a full subcategory of generators in a category of
perfect complexes. The two bimodules of maps to and from the
generators compose to the diagonal on both sides by the
representable contraction, followed by taking shifts, cones
and summands. Inserting a functor in one of those bimodules
gives the same comparison with graph coefficients. Replacing
a category by one with the same objects and quasi-isomorphic
morphism complexes by a functor gives the same traces and
derived tensor products, by the filtration by bar length.
Here and below one may use finite stages of the increasing bar
filtration and then their union.

We use this last observation also for a category of generators
whose derived maps are concentrated in degree zero. Its
differential graded endomorphism category is connected to its
ordinary degree-zero cohomology category by quasi-isomorphisms,
using nonpositive truncation with cycles in degree zero.
An action with images in such a collection of target generators
is determined, as a bimodule, by the induced maps in degree
zero on these generators, provided the source also has its
maps concentrated in degree zero. In fact, restricting the
graph bimodule to the target generators gives just complexes
of maps among them. One can truncate the two endomorphism
categories as above and then truncate these bimodule complexes
as well. Evaluation on the target generators detects and
recovers the bimodule by the preceding bar argument.
This applies equally after shifting the whole target collection.
For actions given by derived tensor products one can use
projective bar resolutions for their images before applying
the argument.

\subsection{Removing a central parameter}

Put $m=n-1$. Use $n$ colours, one for each strand, to define
an algebra $A$ with the same vertices $1,\ldots,m$ as $Z$.
For $2\le j\le n-1$ the two opposite arrows between $j-1$ and $j$
have colour $j$. There is one additional loop at vertex $1$ of
colour $1$ and one at vertex $m$ of colour $n$. The relations
kill precisely the paths containing two successive arrows of
different colours. Write $x_{i,c}$ for the shortest positive
cycle at $i$ of colour $c\in\{i,i+1\}$, using the loop at an
end when appropriate. Then
\[
          s=\sum_{i=1}^m(x_{i,i}+x_{i,i+1})
\]
is central. In $f_iAf_i$ the two cycles multiply to zero and
add to $sf_i$. Thus $A$ is free over $k[s]$. Each diagonal
corner has basis $f_i,x_{i,i}$, each neighbouring corner has
the single arrow as basis and all other corners vanish.
At $s=0$ this is $Z$ after rescaling arrows. Indeed assign
opposite signs to successive colours, multiplying one arrow
of each colour, or its single loop, by the corresponding sign.
The images of the two shortest cycles at each vertex then agree
in the zigzag presentation.

Use path degrees $0$ for rightward arrows and $1$ for leftward
arrows and outer loops. In particular $\deg s=1$. At $s=0$
this differs from the half-length grading by a difference of
vertex weights. The scaling automorphisms then differ by an
inner diagonal automorphism, after adjoining $t^{1/2}$ if needed.
Such a change has no effect on the trace, since twisting one
action by an inner automorphism gives an isomorphic bimodule by
multiplication by the implementing unit.

For each simple letter take
\[
 M_i=\big[Af_i\otimes_{k[s]} f_iA
                    \xrightarrow{\ \mu\ } A\big]
\]
in degrees $-1,0$. Let $M_b$ be their ordered tensor product
over $A$. All terms are projective on both sides separately
and free over $k[s]$. The two actions of $s$ coincide.

\begin{lemma}\leavevmode\label{half:deform}
Suppose $t$ has infinite order. The trace
$\operatorname{HH}_t(A,M_b)$ and the walk complex of
Theorem~\ref{half:zig} have the same total cohomology dimension.
\end{lemma}
\begin{proof}
Write $D$ for the twisted diagonal right module over $A^e$,
using the convention that its derived tensor with $M_b$
is the indicated trace. In the quotient
$A^e\to A\otimes_{k[s]}A^{\rm op}$ the single central relation
$s_L-s_R$ is regular by freeness. On $D$ it acts, up to sign,
as $(1-t)s$, also regular. Consequently the derived base
change of $D$ through this quotient is concentrated in degree
zero and is the twisted diagonal for $A/(s)$. Now base change
$M_b$ through $s=0$ in $A\otimes_{k[s]}A^{\rm op}$. Here too
ordinary reduction suffices by freeness. Associativity of
derived tensor gives
\[
       \operatorname{HH}_t(A,M_b)
       \simeq \operatorname{HH}_t(Z,M_b/sM_b).
\]
For each nonempty selected subset in the reduced complex the
bimodule is projective over $Z^e$. For the empty subset one
needs that $\operatorname{HH}_t(Z,Z)$ has no higher bar homology.
On the twisted bar of the diagonal the simultaneous automorphism
$\sigma$ on all entries is homotopic to the identity. Explicitly,
on a bar $(a_0,\ldots,a_r)$ let
\[
 R_r(a_0,\ldots,a_r)=(-1)^r(\sigma(a_r),a_0,\ldots,a_{r-1}).
\]
If $b'$ omits the last face and $s'$ inserts the identity in
front, then $b's'+s'b'=1$. The formulas
$b(1-R)=(1-R)b'$ and
$b'(1+R+\cdots+R^r)=(1+R+\cdots+R^{r-1})b$
follow by shifting the faces. Thus
$(1-R)s'(1+R+\cdots+R^r)$ gives the homotopy for $1-R_r^{r+1}$.
Use the half-length grading here. Every positive total degree
is killed in homology since $t$ has infinite order, and the
degree-zero bar is that of the vertex idempotents.
Taking bar homology first therefore leaves exactly the quotient
in Theorem~\ref{half:zig}, with a common cochain shift from our
degrees $-1,0$.
\end{proof}

\subsection{A free group grading on the braid action}

Let $G_*=\langle g_1,\ldots,g_n\rangle$ be the free group.
Use multiplicative path degrees $\delta(a)$ given by $1$ on
rightward arrows, by $g_j$ on the leftward arrow of colour $j$,
and by $g_1,g_n$ on the outer loops. Each $x_{i,c}$ has degree
$g_c$. Write $w:G_*\to\mathbb Z$ for the homomorphism sending
every generator to $1$, recovering the preceding path degrees.
Define an automorphism
\begin{equation}\label{half:artin}
 \phi_i(g_i)=g_i^{-1}g_{i+1}g_i,\qquad
 \phi_i(g_{i+1})=g_i
\end{equation}
fixing every other generator. It preserves $w$.
For a bimodule with a grading of type $\phi$ we require
\[
               \delta(a u b)=\delta(a)\delta(u)\phi(\delta(b)).
\]
This condition is imposed when the product is nonzero and all
entries are homogeneous. A differential must preserve degrees.
The element $s$ is not homogeneous for this grading, so the
existence of a graded lift of $M_i$ needs some care.

Use the following free differential graded resolution $B$ of
$A$. For every path $a_1\cdots a_r$ of arrows with each adjacent
pair of different colours take a generator $[a_1|\cdots|a_r]$
of cochain degree $1-r$, with the path's endpoints and group
degree. The differential is
\[
 \sum_{j=1}^{r-1}(-1)^{j-1}
       [a_1|\cdots|a_j][a_{j+1}|\cdots|a_r] .
\]
The two orders of inserting two cuts cancel. Mapping the
degree-zero arrows to the original arrows and the other
generators to zero gives a quasi-isomorphism $B\to A$.
Indeed for a fixed underlying path the cuts at equal colours
are mandatory and the other cuts are optional, giving an
acyclic cube whenever there is an optional cut. We use path
multiplication in travel order throughout. For the category
of a graded path algebra, $b\circ a=(-1)^{|a||b|}ab$ in this
notation, with $|a|$ denoting the cochain degree.

\begin{lemma}\leavevmode\label{half:gradedlift}
As a bimodule over $A$ on the left and $B$ on the right,
$M_i$ is derived isomorphic to one with a grading of type
$\phi_i$. This construction and the quasi-isomorphisms are
defined over the integers.
\end{lemma}
\begin{proof}
Write $P_j=Af_j$. On each $P_j$ minimize $M_i f_j$ as a
complex of left modules. The resulting columns $N_j$ are
\[
\begin{array}{c|c}
 j=i& P_i\text{ in degree }-1\\
 |j-i|=1&[P_i\xrightarrow{b}P_j],\quad b:i\to j\\
 |j-i|>1&P_j\text{ in degree }0 .
\end{array}
\]
Only at $i$ is there a cancellation. Put $x=x_{i,i}$,
$y=x_{i,i+1}$. The inclusion $J$ of the surviving column
uses the cycle $\zeta=f_i\otimes x-x\otimes f_i$, the
projection $p$ takes the coefficient of $x$ in the right
factor in degree $-1$, and the homotopy $H$ sends
$u\in P_i$ in degree zero to $u\otimes f_i$. Elsewhere use
identity maps and zero homotopy. Thus $pJ=1$ and
$1-Jp=dH+Hd$.

Write $R_a$ for right multiplication by $a$ on the original
columns. On $N=\bigoplus N_j$ use the right maps
\[
 G_a=pR_a J,\qquad
 G_{[a|b]}=-pR_b H R_a J,\qquad G_{[a_1|\cdots|a_r]}=0
                       \quad(r\ge3).
\]
The degree $-1$ maps are supported on source degree zero.
For clarity, these formulas do give a lift of the original
module. On the cone $M_i\oplus N[1]$ of $J$ take the arrow maps
and the degree $-1$ maps in block form
\[
 \begin{pmatrix}R_a&H R_aJ\\0&G_a\end{pmatrix},
 \qquad
 \begin{pmatrix}0&0\\0&-G_{[a|b]}\end{pmatrix}
\]
in the convention of homogeneous maps of complexes, with the
sign for the shifted source in the lower block. More explicitly
the homogeneous operator for right action by a degree-$d$
generator on an element of degree $u$ is $(-1)^{ud}$ times
the right product. Thus on a shifted complex a degree-$d$
operator changes by $(-1)^d$.
The arrow maps commute with the cone differential by
$1-Jp=dH+Hd$. For $ab=0$ the differential of the second
matrix equals the composite of the two arrow maps. In the
lower block this uses $R_bR_a=0$, and in the upper right
block it uses
\[
 R_b H R_a J+H R_b Jp R_aJ=Jp R_b H R_aJ,
\]
which follows by substitution and $H R_b H=0$.
For three successive arrows with $ab=bc=0$ the two required
products agree. In the lower block this follows by inserting
$Jp=1-dH-Hd$ in
$p R_c H R_b Jp R_a J$ and $p R_c Jp R_b H R_a J$.
Both reduce to $-pR_c H R_b d H R_a J$.
The off-diagonal product vanishes by degree, as do products
of two degree $-1$ maps. This verifies the relations for all
generators of $B$ and leaves the cone acyclic. The short
exact sequence with submodule $M_i$ and quotient $N[1]$
proves the asserted derived identification.

For the grading give each degree-zero $P_j$ its usual generator
of group degree $1$. In degree $-1$, give the generator of the
column at $i$ degree $g_i$, and that of the column at $j$
neighbouring $i$ degree $\delta(b)$ for $b:i\to j$. The
differential is homogeneous. Here are the right maps explicitly.
For $a:j\to i$ and $b:i\to j$ of colour $c$, put
$\epsilon_c=1$ if $c=i$ and $\epsilon_c=-1$ if $c=i+1$.
Then $G_a$ in degree $-1$ is $\epsilon_c$ times the identity
and $G_b$ is multiplication by $\epsilon_c x_{i,c'}$, where
$c'$ is the other colour at $i$. This uses
$x+y=sf_i$ and $xy=0$ in the formula for $\zeta$. An outer
loop at $i$ acts by the opposite cycle, again by that formula.
For the remaining arrows only their original degree-zero
action can occur. These maps have the required degrees by
\eqref{half:artin}. The only possible nonzero map for a
forbidden pair goes through $i$, beginning with an arrow
$a:j\to i$ from a neighbour. It sends the degree-zero generator
at $j$ to $\pm a$ times the degree-$-1$ generator at the
endpoint. For a left neighbour the required product of
degrees is $1$ if the endpoint is a right neighbour and
$g_i$ if the second arrow is a loop. For a right neighbour
it is $g_{i+1}g_i$ in both cases. These are precisely the
images under $\phi_i$ of the respective path degrees.
\end{proof}

\subsection{Decomposing the trace by lifts}

For a group-graded category $A$ the covering category
$\widetilde A$ has objects $(h,i)$ with $h\in G_*$ and arrows
lifting a path $a:i\to j$ to
\[
                   (h,i)\longrightarrow(h\delta(a),j).
\]
Use the same convention for $B$. The cube proof above applies
on the cover, giving $\widetilde B\to\widetilde A$.
The group acts by left translation of the first coordinate.
Write $P_{h,i}$ for the representable of the cover. For a graded
bimodule of type $\phi$ the lift of its tensor functor $U$
satisfies
\[
                U(hX)=\phi(h)U(X).
\]
Indeed at input $(l,j)$ and test object $(h,i)$ the lifted
bimodule consists of the elements $u\in f_i M f_j$ with
\begin{equation}\label{half:degreecover}
                     h\delta(u)=\phi(l).
\end{equation}
In particular a summand $P_k$ with generator of group degree
$v$ at input $(l,j)$ lifts to $P_{\phi(l)v^{-1},k}$.
Such lifts compose. In a tensor over the intermediate category
each homogeneous tensor has a unique intermediate index once
one end is fixed, by \eqref{half:degreecover}. This applies
term by term in the bar construction, with the degrees
multiplied using $\delta(u\otimes v)=\delta(u)\phi(\delta(v))$
if the first bimodule has type $\phi$.

Apply the construction to Lemma~\ref{half:gradedlift}, using
$B$ on both sides by restriction. Write $U$ for the composite
lift for $b$ and $\phi$ for the corresponding composite free
group automorphism. All columns of $U$ are perfect. For
$\gamma\in G_*$ put
\[
 \Pi_\gamma=\{\alpha\in G_*:
                    \alpha\gamma\phi(\alpha)^{-1}=\gamma\}.
\]
This group acts on the trace of $\gamma U$ upstairs. We denote
the one-dimensional right module with character
$\alpha\mapsto t^{-w(\alpha)}$ by $k_t$.

\begin{lemma}\leavevmode\label{half:coinvariants}
There is a decomposition
\[
 \operatorname{HH}_t(A,M_b)
 \simeq\bigoplus_{[\gamma]}
 k_t\otimes_{k[\Pi_\gamma]}^{\mathbf L}
           \operatorname{HH}(\widetilde B,\gamma U),
\]
where the sum runs over the orbits for
$\gamma\mapsto\alpha\gamma\phi(\alpha)^{-1}$.
\end{lemma}
\begin{proof}
Use the bar convention above, including bars for composition of
the lifted functors. In the outer bar a homogeneous string
$a_1,\ldots,a_r$ can be lifted from any chosen starting index
$h_0$, giving successive group indices $h_j$. The coefficient
$u$ specifies the unique $\gamma$ by
$h_r\delta(u)=\gamma\phi(h_0)$. Changing the lift by $\alpha$
has exactly the indicated effect on $\gamma$. Forget the lift
and multiply by $t^{-w(h_r)}$. This intertwines the untwisted
differential upstairs with the twisted one downstairs. In
particular the last face changes $h_r$ to $h_{r-1}$ and
$t^{-w(h_{r-1})}=t^{-w(h_r)}t^{w(\delta(a_r))}$. The other
faces preserve the terminal index. These identifications give
the ordinary coinvariants with the specified character. They
give derived coinvariants as well, since the action on the
lifted strings is free and the complexes are bounded above
complexes of free group modules. Finally $B\to A$ is a
quasi-isomorphism compatible with scaling, and the cone
comparison of Lemma~\ref{half:gradedlift} identifies the
underlying bimodule after taking the derived tensor products.
This proves the formula.
\end{proof}

\subsection{The covering category as intervals}

Here is a convenient realization of the order needed in the
calculation. Double a regular hyperbolic ideal $(n+1)$-gon
along its sides, obtaining an oriented sphere punctured at
$p_0,p_1,\ldots,p_n$. Its hyperbolic metric is complete, since
each deleted vertex has a cusp neighbourhood obtained by gluing
the two sectors along the sides. Use the hyperbolic disk as its
universal cover and fix a lift of the polygon. Use the same
symbols $p_j$ for the chosen ideal vertices, numbered clockwise.
The positive translations at the cusps $p_j$ for $1\le j\le n$
give a free basis $g_j$ of the deck group. In fact their loops
use disjoint access paths in the polygon from a common base
point, and cutting the punctured sphere gives the single
peripheral relation, which eliminates the loop at $p_0$.
Choose the common orientation of the translations so the
incident lifts of edges at an ideal vertex occur in increasing
order of the translates, as specified below. In particular
a nontrivial parabolic deck element has $w\ne 0$. It is a
power of a conjugate of a peripheral loop, and the remaining
loop at $p_0$ has weight $-n$. To recall why these are all
parabolic elements, their displacement tends to zero along
a ray to their fixed point. The projection must escape every
compact part by the positive lower bound on the injectivity
radius there, hence eventually lies in one cusp. Its lift
then goes to the centre at infinity of a lifted cusp. The
stabilizer there is its cyclic covering group.

Let $P$ be the set of all translates of $p_1,\ldots,p_n$,
cyclically ordered counterclockwise on the ideal circle. It
is dense. Indeed a ray to a point other than a vertex crosses
infinitely many lifted polygons. The crossed sides escape
every compact set by local finiteness, so their endpoints
tend to the endpoint of the ray. At least one of each pair
belongs to $P$. The omitted vertex directions follow by
density of the other directions. The edges
\[
     hE_i=(h p_i,h p_{i+1}),\qquad 1\le i\le m,\quad h\in G_* ,
\]
form a noncrossing tree with vertices $P$. Algebraically
these vertices are $h\langle g_i\rangle$ with the index $i$
remembered. Each translate of the initial chain is connected
to the next one when $h$ is multiplied by a generator, so
the graph is connected. A simple circuit would have to change
translates at some vertices. The successive changes would give
a product of nonzero powers of generators with consecutive
indices different, since the portions within an initial chain
are nonempty simple paths. This contradicts freeness.
At $h p_j$ the edges appear in linear order starting just
after this vertex on the circle as
\begin{equation}\label{half:edgeorder}
       \ldots,\quad h g_j^r E_{j-1},\ h g_j^r E_j,
                  \quad h g_j^{r+1} E_{j-1},\ h g_j^{r+1} E_j,
                      \quad\ldots .
\end{equation}
At an end omit the missing index. This follows from the two
consecutive sides of the initial polygon and the successive
translations around that cusp. The cover of $A$ has precisely
these edges as objects, arrows between consecutive members of
each such list, and products along a single list. Moving from
one list to another makes a product zero. This is just the
definition of the degrees $\delta$.

Cut the circular order at any point of the circle, putting
that point first if it belongs to $P$. Let $\mathcal L$ be the
linear incidence category of this order. Its representables
$Q_x$, $x\in P$, have one canonical map from $Q_x$ to $Q_y$
for $x\le y$, with the evident compositions and no maps for
$x>y$. For $x<y$ write
\[
     I_{xy}=[Q_x\to Q_y]\quad\text{in degrees }-1,0.
\]
Use $I_{\{x,y\}}$ for this object when the pair is unordered,
and $\mathcal I$ for the category of perfect complexes generated
under shifts, cones and summands by these intervals.

\begin{lemma}\leavevmode\label{half:tree}
The perfect category of $\widetilde A$ identifies with
$\mathcal I$ by assigning to every tree edge the interval of
its endpoints with a suitable shift. The lift of $M_i$ acts
on interval endpoints by the circular order automorphism
\[
 \psi_i(hp_j)=\phi_i(h)
 \begin{cases}
        g_i^{-1}p_{i+1}&j=i,\\
        p_i&j=i+1,\\
        p_j&\text{otherwise}.
 \end{cases}
\]
Both the lifted functor and deck translations are equivalences.
All these assertions hold integrally.
\end{lemma}
\begin{proof}
For $a<b$, $c<d$, applying the two representables in $I_{ab}$
to the interval module of $I_{cd}$ gives the following entire
list of nonzero maps in cohomology. They are free of rank one
in the indicated degrees.
\[
\begin{array}{c|c}
 0&a\le c<b\le d\\
 1&c<a\le d<b .
\end{array}
\]
In fact the two groups in the Hom calculation are the values
at $b,a$ of the indicator module on $(c,d]$, and the map is
the identity when both are present. Thus for two noncrossing
edges the only maps apart from identities come from sharing
an endpoint $p$, in the direction of the linear order starting
after $p$. Composing consecutive such maps along the same list
gives a generator. To see the signs and primitivity, for
intervals with a common left or a common right endpoint use
the commuting square with identity at that endpoint. When
the common endpoint changes from left to right the degree-one
map uses just the identity from the source's left term to the
target's right term. The same representatives show that the
cone of a generating map between two edges sharing one endpoint
is the interval on the other two endpoints up to shift. In
the degree-one case this is the two-step extension of adjacent
intervals.

The undirected graph on tree edges given by consecutive
members of the lists \eqref{half:edgeorder} is again a tree.
Indeed at each original vertex its incident edges are joined
in a path, and the paths for different vertices meet only at
the objects corresponding to the original connecting edges.
One may verify connectedness and absence of circuits on finite
subtrees enlarged to include the intervening members of any
list used. Hence shifts can be chosen successively to put
each consecutive map in degree zero. This gives the required
endomorphism category by the calculation above and the
truncation argument preceding Lemma~\ref{half:deform}.
Generation follows by taking cones along the finite tree
path between any two vertices.

The stated permutation of $P$ is well-defined and bijective
by \eqref{half:artin}, since the corresponding cyclic
stabilizers are sent onto one another. We detail its order
property. Forgetting the common $\phi_i(h)$ on the left, the
edges of index $i$ go to $g_i^{-1}E_i$. The two neighbouring
edges have new endpoints
\[
          (p_{i-1},g_i^{-1}p_{i+1}),\qquad (p_i,p_{i+2}),
\]
omitting a pair at the end of the chain. All other pairs are
unchanged. As a set of chords, this operation slides each
edge of neighbouring index across the immediately
preceding edge of index $i$ in its list at their common vertex.
For the edge $hE_{i-1}$ that preceding edge is
$hg_i^{-1}E_i$, and for $hE_{i+1}$ it is $hE_i$.
Such a slide is noncrossing. The two old sides are consecutive
at their common vertex, so the sector between them contains
no other branch there. The new chord can be drawn just along
those sides in the sector. Slides at opposite ends of the
same edge use opposite sides, and the other sectors are
disjoint. Equivalently these checks can be made for any
finite set of slides and edges. At the new endpoint each
slid edge is inserted immediately before the edge it crossed.
In particular, at the image of $h p_i$ the image of
$h g_i^r E_{i-1}$ immediately precedes the image of
$h g_i^r E_i$. At the image of $h p_{i+1}$ the image of
$h g_{i+1}^r E_{i+1}$ is between the images of
$h g_{i+1}^r E_i$ and $h g_{i+1}^{r+1} E_i$.
At the other vertices the order is unchanged. Thus all
linear lists are respected. This determines the circular
order on the vertices of a noncrossing tree. For any triple
use the finite path or tripod joining it. Its order is read
at the middle vertex of the path or the branch vertex of
the tripod, since disjoint branches cannot interlace.
It follows that $\psi_i$ preserves the order. In particular
it extends to a circle homeomorphism by density.

Now use the columns and generator degrees in
Lemma~\ref{half:gradedlift}. At the initial edge $E_i$ the
image is the shift of $g_i^{-1}E_i$, and at $E_{i-1},E_{i+1}$
the columns are cones for the two slides just described.
Indeed the first column uses the arrow
$g_i^{-1}E_i\to E_{i-1}$, and the second uses $E_i\to E_{i+1}$.
Thus the formula for endpoints holds on objects of the tree.
Each arrow goes to a primitive generator of the maps in the
new list. Here is a direct check. For an arrow acting on
degree-zero terms no homotopy can change its coefficient.
Indeed any nonzero correction to that component would factor
through the arrow of the target cone. Such a factorization
passes through $i$ and has length at least two, since the
source is different from $i$.
For $j\to i$ the component in degree $-1$ is a signed
identity, whereas any homotopy term there contains a positive
path. For $i\to j$, or a loop at $i$, the indicated cycle in
degree $-1$ admits no homotopy correction, since the source
has just this degree and there is no target in degree $-2$.
In each check the coefficient of the specified path is
$\pm1$. All maps between different edges in an incident
list now follow by composition. Distinct edges with no shared
vertex have no maps on either side. This proves full
faithfulness and generation follows from the new tree.
Taking cones once more proves the action on arbitrary
interval endpoints. The deck action follows directly by
translation. The computations of maps and the cone operations
use only free groups of morphisms and primitive generators
over $\mathbb Z$, giving the integral assertion.
\end{proof}

\subsection{The trace for a lift with a fixed direction}

Fix $\gamma$ and write $\Pi=\Pi_\gamma$. If $\Pi$ is trivial,
the summand of Lemma~\ref{half:coinvariants} is independent of
$t$ already. Otherwise let $\psi$ be the circle homeomorphism
of $\gamma U$ from Lemma~\ref{half:tree}. It commutes with
every $\alpha\in\Pi$ by the equivariance of the endpoint action.
It has a fixed point $c$ on the ideal circle. In fact it fixes
the attracting point of any nonidentity $\alpha\in\Pi$, by
commutation and the forward limits of its iterates. Use this
point as the cut in the previous construction.

Consider the simplicial complex on the ordered set $P$ with
nonempty simplices
\begin{equation}\label{half:adv}
       x_0<\cdots<x_r\le\psi(x_0).
\end{equation}
Denote its set of components by $\mathcal O$. Each marked point
fixed by $\psi$ is a singleton component. The other components
consist of the points in $P$ in the open intervals of the
complement of the fixed set where $\psi(x)>x$. Indeed between
two points of such an interval a finite number of steps by
$\psi$ and then one shorter step suffice. Conversely a simplex
cannot pass a fixed point. This also shows that the components
are intrinsic to the circular order with its orientation and
are permuted by $\Pi$, even when the cut moves.

\begin{lemma}\leavevmode\label{half:orbits}
The trace $\operatorname{HH}(\widetilde B,\gamma U)$ has
cohomology in at most one degree. As a $\Pi$-module, the only
possibly nonzero cohomology is, up to a sign character,
\[
 \begin{cases}
 \ker(k[\mathcal O]\longrightarrow k),&\mathcal O\ne\varnothing,\\
 k,&\mathcal O=\varnothing ,
 \end{cases}
\]
where the map in the first line is augmentation of the
permutation module with finite supports.
\end{lemma}
\begin{proof}
On the linear category $\mathcal L$ there is the strict order
functor $\Psi Q_x=Q_{\psi x}$. The functor $\gamma U$ in the
interval description is its restriction up to one common
shift. Indeed the two images of each tree edge have the same
endpoints. Their shifts relative to one another are constant
along a generating arrow, since the map between the images is
in precisely one degree and is nonzero on both sides.
Connectedness gives a common shift. We may adjust the
identifications by signs along the tree of generating arrows
to identify the two actions there, since all arrows are
primitive. The truncation argument in the trace conventions
then identifies their graph bimodules. We suppress the common
shift until considering the group action.

For this order functor we claim a triangle
\begin{equation}\label{half:linetrace}
 \operatorname{HH}(\mathcal I,\Psi)
 \longrightarrow\operatorname{HH}(\mathcal L,\Psi)
 \longrightarrow\operatorname{HH}(\mathcal L,\mathbf k)
 \longrightarrow ,
\end{equation}
where $\mathbf k(x,y)=k$ with all order maps acting as
identities, and the second map sends each canonical generator
of $\operatorname{Hom}(Q_x,Q_{\psi y})$ to $1$. To verify
this, use the bimodules
\[
  \operatorname{Hom}(Q_x,\Psi E),\qquad
  \operatorname{Hom}(E,Q_y),\qquad E\in\mathcal I
\]
in \eqref{half:cyclicbar}. Composing over $\mathcal L$ gives
the graph on $\mathcal I$ by representable evaluation.
Composing over $\mathcal I$ gives the homotopy fibre of the
displayed augmentation of bimodules on $\mathcal L$. Here is
the verification at $x,y$. In the module category let $Q$
be the constant module, which is the filtered union of the
$Q_z$ as $z$ increases. Every interval has acyclic maps into
$Q$, since this holds on its two-term presentation. Thus
$Q_y$ in $\operatorname{Hom}(E,Q_y)$ can be replaced by
the fibre of $Q_y\to Q$. The fibre is the filtered colimit
of $I_{yz}[-1]$ for $z>y$ with the zero object at $z=y$.
If $y$ is greatest it is just zero. Each such interval gives
evaluation over $\mathcal I$ and $\Psi$ sends the directed
system to the corresponding one at $\psi y$. Hom from a
perfect complex and the direct-sum bars commute with this
filtered colimit. This proves the fibre assertion and hence
the triangle. Its first arrow agrees with inclusion into the
category of complexes of representables followed by the bar
comparison with $\mathcal L$. Indeed the composition of the
two bimodules over $\mathcal I$ maps to their composition
over all perfect complexes by inclusion of bar strings, and
the latter composition evaluates to the graph on
$\mathcal L$. This is exactly the fibre-to-graph map above.

The middle bar in \eqref{half:linetrace}, normalized by
discarding identity entries, is the simplicial chain complex
of \eqref{half:adv}. Its boundary is the ordinary simplicial
boundary since $\Psi$ preserves order maps. The last bar is
the simplicial chain complex of the entire linear order,
which has the homology of a point. Each component of
\eqref{half:adv} also has the homology of a point. On a
finite ordered subset, the first vertex having a neighbour
to its right in its component can be removed by retracting
it to the next vertex. Any simplex containing that first
vertex can be enlarged by the next one, including the
singleton by the neighbour condition. Continue in each
component and take the filtered union. This proves the
cohomology assertion and the vector space formula.

For the group action, assume first there are at least two
components. For points $x<y$ in different components of
\eqref{half:adv} one has
$x\le\psi x<y\le\psi y$. The commuting square of canonical
maps of representables gives a generator
\[
                      I_{xy}\longrightarrow I_{\psi x,\psi y}.
\]
Its trace class maps to $[y]-[x]$ in $k[\mathcal O]$ in the
triangle. To check this directly, on complexes of finite sums
of representables take the supertrace of a degree-zero
map to the image complex by summing the diagonal coefficients
at $Q_v\to Q_{\psi v}$ with the cochain signs and values
$[v]\in k[\mathcal O]$. Use zero on bars of positive length.
This kills graded commutators, since terms exchanged by a
slide use $v\le u\le\psi v$ and hence $[v]=[u]$. It also
kills internal boundaries by the same argument with the
differential. On representables it is the identity in the
component description of the middle bar. On the commuting
square the two diagonal coefficients give precisely the
difference asserted above. This description is
unaffected, up to the common shift signs, by transport back
to the cover. In general a map to a shifted functor represents
the class in the shifted degree.

Deck translations act by equivalences sending an interval
to the interval on the translated endpoints with a possible
shift. They commute with $\gamma U$ for elements of $\Pi$.
Hence each such difference class goes to a sign times the
difference of the permuted components. In this assertion
one may reorder the endpoints after moving the cut. The
map between the corresponding intervals is a primitive
generator by the integral construction. Its class changes by
a sign under shifting the interval. Explicitly the two
opposite-degree identifications of a shifted object with the
original one slide around the bar with the grading sign.
For three distinct components, the relation expressing one
difference as the sum of the other two forces the three
signs to coincide. For two components there is just one
sign. Thus for each group element the sign is common and
these signs form a character.

If there is only one component the group is acting on zero.
When there are no components, the triangle gives rank one
integrally, so every translation acts by a sign here too.
For this last use of integral coefficients one may run the
same bar argument over $\mathbb Z$. The incidence complexes
and the free path resolution use bounded above complexes of
free groups. Truncation preserves freeness since subgroups
of free abelian groups are free. The finite bar filtration
comparisons therefore apply integrally, and the simplicial
calculations give free homology. This finishes the proof.
\end{proof}

\subsection{Stabilizers and specialization}

\begin{lemma}\leavevmode\label{half:stabilizers}
Every summand in Lemma~\ref{half:coinvariants} has constant
cohomology dimensions for $t$ of infinite order.
\end{lemma}
\begin{proof}
Suppose $w$ is nonzero on $\Pi$, the only case with a parameter
to consider. By Lemma~\ref{half:orbits} and truncation, it
suffices to compute group homology of the indicated modules
with the additional one-dimensional character $\chi$ obtained
from $t^{-w}$ and the sign character. We may equivalently
convert the right module to a left one by inversion, which
only inverts the scalar character in the computation. In
particular $\chi$ is nontrivial, and the subgroups on which
it is trivial do not change with $t$.

The group $\Pi$ is free. For instance its action on the
universal covering tree of the bouquet of $n$ circles is
free and the quotient graph has fundamental group $\Pi$.
Thus homology stops at degree one and the dimensions for
the single character are constant, by the cellular complex
of a bouquet for a free basis. This disposes of the empty
case in Lemma~\ref{half:orbits}.

For the other case use the augmentation sequence for
$k[\mathcal O]$ tensored by $k_\chi$. Its middle group's
homology is the sum over orbit representatives $O$ of
$H_*(\Pi_O,k_\chi)$, with $\Pi_O$ the stabilizer. This
follows by writing each orbit module as an induced module
and restricting a free resolution for $\Pi$ to $\Pi_O$.
The maps to $H_*(\Pi,k_\chi)$ are induced by inclusion.
The dimensions of these source groups are constant by the
same free group calculation.

We show that the map
\begin{equation}\label{half:incl}
       \bigoplus_O H_1(\Pi_O,k_\chi)\longrightarrow H_1(\Pi,k_\chi)
\end{equation}
is injective. If $\Pi$ is cyclic, every nontrivial subgroup
still has nontrivial character, so the source vanishes.
For a singleton marked component, its stabilizer is a subgroup
of a conjugate of a puncture group, and this also gives zero.
For a moving interval the stabilizer preserves the endpoints
individually. A discrete group of orientation-preserving
hyperbolic disk isometries fixing two distinct ideal points
is cyclic or trivial, by translation distance along the
connecting geodesic. The interval cannot be the circle
minus one point in the noncyclic case. In that event its
complement is fixed by $\Pi$, whereas a discrete torsion-free
group fixing an ideal point is cyclic or trivial. For the
latter assertion conjugate the point to infinity. The group
then consists of real affine maps of positive slope. A
nonzero translation and a nonunit slope would contradict
discreteness by conjugation. Thus either all maps are
translations or all commute and share the second fixed point.

For each nonzero source summand in \eqref{half:incl} draw
the geodesic joining the endpoints of its open interval,
together with all its $\Pi$-translates. Different intervals
are disjoint and their open hyperbolic half-planes towards
these intervals are disjoint. They form a locally finite
family in the disk. A half-plane meeting a fixed compact
disk has ideal arc of angular length bounded below by
a positive constant. No two distinct intervals in
this collection have the same geodesic. Otherwise there would
be two complementary intervals permuted by $\Pi$, forcing
the group to preserve a pair of points. An isometry
interchanging them has order two, so this is again impossible
for a noncyclic torsion-free group.

It follows that in the surface $\Pi\backslash\mathbb H^2$
each chosen geodesic descends to an embedded circle and bounds
on the indicated side a half-cylinder, the quotient of its
closed half-plane by the cyclic stabilizer. These cylinders
are disjoint. For any finite selection remove their interiors.
The remaining surface $S$ is a deformation retract of the
original surface by retracting the half-cylinders onto their
boundary. In particular it is connected and the character on
it is nontrivial. The map from its boundary circles on first
homology with the corresponding local coefficients is
injective because
\[
                        H_2(S,\partial S;k_\chi)=0.
\]
Indeed in an oriented triangulation any relative two-cycle
has locally constant compatible top coefficients, forcing a
global invariant for the character, which is zero. The
surface has contractible universal cover up to homotopy,
and the boundary circle maps represent the inclusions of
the stabilizers. This proves \eqref{half:incl} on every
finite selection and hence on the whole direct sum.

Finally $H_0(\Pi,k_\chi)=0$. The augmentation sequence now
gives zero first homology for the reduced module and a short
exact sequence with outer terms the cokernel of
\eqref{half:incl} and $\bigoplus_O H_0(\Pi_O,k_\chi)$ for
its zeroth homology. These are finite-dimensional. In fact
the middle term is a summand of the finite trace by
Lemmas~\ref{half:deform} and~\ref{half:coinvariants}.
Each nonzero first homology of a stabilizer in
\eqref{half:incl} comes from a cyclic group with trivial
character and hence also contributes one dimension in degree
zero. The source of \eqref{half:incl} is therefore finite,
as is its target. The dimension of its cokernel is the
difference of two constant dimensions. This completes the
proof without a finiteness theorem for fixed subgroups.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{half:hook}]
The three trace lemmas
\ref{half:deform}, \ref{half:coinvariants} and
\ref{half:stabilizers} give constancy of the total dimension
for $(2,1^{n-2})$. Each individual bidegree dimension is at
least its generic value by the finite matrices in
Theorem~\ref{half:complex}, and the sum is finite. Thus they
all have their generic values. Applying
Theorem~\ref{half:reciprocity} to the reversed braid gives
the second hook. The crossed equality follows. To obtain the
ordinary unitary assertion without the terminal $\Delta$,
use the crossed equality with $b$ replaced by $b\Delta$ and
remove the full twist by \cite[Theorem~7.1]{ZConcentration}.
\end{proof}

\section{The remaining four-strand shape}
\label{half:foursec}

\begin{theorem}\leavevmode\label{half:four}
For all positive braids on at most four strands with all letters
open, the crossed equality of Corollary~\ref{half:generic} holds
at every prime power. Each of the two ordinary tables is also
independent of the field size.
\end{theorem}

The extra shape is $(2,2)$. A simple identification of the first
and third generators in a three-strand complex would lose
information on the individual face maps. We will use the algebra
on two vertices from Section~\ref{half:hooksection}, taking a
different central quotient and distinguishing those two generators
by a sign in the deformation.

\subsection{An action for the square partition}

Use $A$ of Section~\ref{half:hooksection} with three colours.
Write $f,g$ for its two vertex idempotents,
$a:f\to g$, $b:g\to f$ for the inner arrows, $c_f=ab$,
$c_g=ba$, and $d,e$ for the loops at $f,g$, respectively.
For the moment use degrees $1/2$ on $a,b$ and $1$ on $d,e$.
Set
\[
D=\tfrac14(d^2+c_f^2+c_g^2+e^2),\qquad
 x=\tfrac12(c_f+d),\quad y=\tfrac12(c_f-d),\qquad
\]
\[
 u=\tfrac12(c_g+e),\quad v=\tfrac12(c_g-e).
\]
Thus $D$ is central, $x^2=y^2=Df$, $u^2=v^2=Dg$, and
\[
 fAf=k[x,y]/(x^2-y^2),\qquad
 gAg=k[u,v]/(u^2-v^2).
\]
Here the unit in each corner is its idempotent. The corner
$fAg$ is free on $a$ over $k[x]$ and
$xa=ya=au=av$. The reversed relations hold for $b$.
These formulas follow from the monomial basis, and in particular
$A$ is free of rank twelve over $k[D]$.

Use the following data with $p_i,r_i$ in the indicated corner.
\[
\begin{array}{c|ccc}
       i& h_i & p_i&r_i\\ \hline
       1& f & y & x\\
       2& g & u & -v\\
       3& f & x & y
\end{array}
\qquad
          L_i=A h_i\otimes_{k[p_i]} h_i A .
\]
Each tensor product is central over $k[D]$. All tensor words
in these bimodules are projective separately on the two
sides and free over $k[D]$, by the corner descriptions.

\begin{lemma}\leavevmode\label{half:squareaction}
The assignment $B_i\mapsto L_i$, $\mu_i\mapsto$ multiplication,
extends to a graded monoidal action of $\mathcal S$ for four
strands. It descends to the same action with $D=0$.
\end{lemma}
\begin{proof}
We first describe the action after extending the central base
to $k(z)$ by $D=z^2$, with $z$ transcendental. The four
polynomial variables act by central elements with values
\[
       (x,-x,y,-y)\text{ at }f,\qquad
       (u,-v,v,-u)\text{ at }g .
\]
They are central by the relations with $a,b$. The resulting
algebra over $k(z)$ is split semisimple with six simples,
indexed by the sequences with two $z$'s and two $-z$'s.
In the $f$ corner use $x,y\in\{z,-z\}$ and in the $g$
corner use $u,v\in\{z,-z\}$. When $x=y=u=v$ the two
corresponding idempotents are equivalent by $a,b$, since
their products are the same nonzero scalar $2x$ at both
vertices. There is no other identification. This gives
two matrix blocks of size two and four scalar blocks,
accounting for rank twelve.

For a sequence with equal entries at $i,i+1$, $L_i$ acts
by zero. For unequal entries it gives the original sequence
and the sequence with that pair exchanged, each once.
Indeed the sequences containing the corner $h_i$ are exactly
the unequal ones, and fixing $p_i$ at that corner fixes the
entries outside the pair. The two choices differ by the
value of $r_i$, the entry at $i$.

We justify that this generic rule, with the maps below, is
an actual action of the bimodule category. Let
$R=k[X_1,\ldots,X_4]$ act on the left, and localize on the
right at the kernel of evaluation at $(z,z,-z,-z)$,
writing $R_{\mathfrak p}$ for the resulting local ring.
Put $J=\{1,3\}$. For each binary sequence choose the unique
permutation $w$ taking the initial sequence to it and preserving
order within both sets of equal entries. Consider the additive
category of sums of
\[
         {}_w B_I\otimes_R R_{\mathfrak p},\qquad I\subset J ,
\]
where the left action of $X$ is changed to that of $w^{-1}X$.
We allow all bimodule maps and temporarily forget the grading.
This category is preserved by left tensor with the $B_i$.
For unequal entries the left difference $X_i-X_{i+1}$ is
invertible on the localized summand. In fact its norm under
$W_I$, after the relabelling, is nonzero at the initial
sequence and is an invariant, so acts invertibly from the
right. The elementary splitting of $R\otimes_{R^{s_i}}R$
by evaluation on the two graphs now gives the summands
indexed by $w,s_iw$ with the same $I$. Both permutations
preserve the specified orders. For equal entries
$w^{-1}s_iw=s_j$ with $j\in J$, and tensoring adds $j$
to $I$, giving two copies if it was present.

Kill the summands with $I\ne\varnothing$, and reduce right
scalars modulo $\mathfrak p$. These operations define a
quotient action since the killed summands are stable and
all left tensor functors are right linear. Between the
remaining summands there are no maps for distinct $w$, by
their distinct graph actions. On each the endomorphisms
are $R_{\mathfrak p}$ before quotient and $k(z)$ afterwards.
To see that the identity survives, a factorization through
a nonempty $I$ must use the same shuffle $w$, by tensoring
on the right with the fraction field and using right
freeness. Undo the shuffle. The image of $1$ in $B_I$
has equal left and right polynomial actions. For $j\in I$
the tensor factor of this image in
$R\otimes_{R^{s_j}}R$ is therefore divisible by
$X_j\otimes1-1\otimes X_{j+1}$. More precisely the annihilator
of $X_j\otimes1-1\otimes X_j$ in the two-root presentation
is the ideal generated by that displayed factor, also with
the independent commuting pair adjoined and after localization.
Mapping back to the identity gives a multiple of
$X_j-X_{j+1}$ in $\mathfrak p$. This proves the assertion.

Identify this quotient with the six simple labels above.
For each $i$ use the graph evaluation bases, normalized by
the value $1$ of $1\otimes1$ on each allowed graph. For
$L_i$ these are the corner bases of the two choices of
$r_i$ for each fixed $p_i$. Equivalently, in the matrix
blocks choose basis vectors at $f,g$ once and use their
dual vectors in the opposite tensor factors. Thus contractions
on repeated occurrences of the same corner have coefficient
one. This identifies the generic tensor functors. We check
that all generating arrows have maps over $k[D]$. We use
the generating list of the diagrammatic theorem
\cite[Theorem~1 and \S3]{EKdiagrams}, with simple shifts undone
and degrees halved.

\begin{itemize}
\item Polynomial maps were given above. The end dot $\mu_i$
is multiplication, the projection to an unchanged sequence.
The start dot is the diagonal entry $X_i-X_{i+1}$ on that
sequence, since it is $X_i\otimes1-1\otimes X_{i+1}$.
On $h_i$ its integral formula is
$r_i\otimes h_i+h_i\otimes r_i$. On the other vertex take
$\epsilon_i$ times the tensor of the arrow to $h_i$ with
the arrow back, where $\epsilon_1=\epsilon_3=1$ and
$\epsilon_2=-1$. Indeed on the common matrix blocks this
has unchanged-sequence value $\epsilon_i c_f$ or
$\epsilon_i c_g$ as appropriate, and it vanishes on the
other blocks of that vertex. This verifies the generic
formula and hence bimodule linearity.
\item Splitting inserts $h_i$ in the middle of $L_i L_i$.
Merging applies $A_0+A_1r_i\mapsto A_1$ on that middle
corner, where $A_0,A_1\in k[p_i]$. This is the divided
difference on the two choices of $r_i$, as their difference
is $2r_i$ on the chosen graph. Thus both are the ordinary
trivalent maps over the generic field.
\item For the distant interchange, both $L_1 L_3$ and
$L_3 L_1$ identify with $Af\otimes_{k[D]} fA$ since
$fAf=k[y]\otimes_{k[D]}k[x]$. The identity under these
identifications is the generic exchange, as it preserves
the unique intermediate sequence for fixed end sequences
under the exchange of the two pairs.
\item For adjacent colours the map with six incident edges
factors through $B_{\{i,i+1\}}$ by the ordinary rank-two
decomposition. For example the two triple words split off
this common summand, with the remaining shifted simple
summands of distinct colours. The degree-zero map in the
usual shifted conventions lies on the common summand by
the degree-zero Hom formula for normalized indecomposables.
The parabolic acts by zero on the binary sequences. Tensoring
it on the right with either adjacent generator gives two
copies after forgetting shifts. Thus it kills a sequence
with one of the two pairs equal. If the three entries
alternate, exchanging the first pair makes the last pair
equal. The same two-copy identity would now give only one
copy, so the result is zero in this case as well.
\end{itemize}
In each case checking a formula generically suffices for
identities of maps of the stated free $k[D]$-modules.
The formulas are homogeneous, and all relations consequently
hold before specialization. Passing to sums and retracts
and then to $D=0$ proves the lemma.
\end{proof}

\subsection{The trace and the signed lifts}

Write $Z_\square=A/(D)$ and use bars for the reductions of
the $L_i$. Apply the ordinary twisted quotient of
Theorem~\ref{half:zig} with $Z_\square$ in place of $Z$.
Its value on the unit has basis $[f],[g]$ in degree zero.
The trace calculation with the right projectives in that
proof applies unchanged. At $h_i$, the diagonal corner has
basis $1,r_i$ over $k[p_i]/(p_i^2)$, and at the other vertex
the corner has the arrow as basis. Thus $1+T_i$ has a single
nonzero row at $h_i$, with $1+t^{-1}$ on the diagonal and
$t^{-1/2}$ off it. At $t=1$ this is the simple representation
of dimension two, of shape $(2,2)$. The same parabolic ranks
argument as in Theorem~\ref{half:zig} gives this label for every
$t$ of infinite order. In particular the ordinary twisted
quotients on the word compute $C_{(2,2),e}$ by
\eqref{half:eval}.

For a word $b$ put
\[
 M^\square_b=\bigotimes_{s_i\text{ in }b}
          [L_i\xrightarrow{\ \mu_i\ } A]
\]
in the given order, over $A$, with degrees $-1,0$.
We verify the analogue of Lemma~\ref{half:deform}. The
central parameter $D$ has degree two, so the base change
argument applies with $1-t^2$ in place of $1-t$.
It remains to show that for every tensor product of
$\overline L_i$ the twisted quotient at $D=0$ has no
higher bar homology.

For the empty product the homotopy in
Lemma~\ref{half:deform} applies. For a nonempty product
let $C=k[p]/(p^2)$, using $p\mapsto p_i$ at the respective
positions. The middle factor between successive positions
$i,j$ is $h_i Z_\square h_j$. As a $C$-bimodule it is a
sum of shifted diagonal copies for $i=j$, a single shifted
diagonal copy on an arrow for $|i-j|=1$, and the free
bimodule $C\otimes_k C$ for $\{i,j\}=\{1,3\}$.
All these identifications follow from the corner relations
above. If a free middle factor occurs, the tensor product
is a sum of projective bimodules. Otherwise it is a sum
of shifts of
$Z_\square h_i\otimes_C h_j Z_\square$ for the extreme
indices $i,j$. Its trace is the twisted trace over $C$
of $h_j Z_\square h_i$ by the double bar
\eqref{half:cyclicbar}. Here the twist transports to $C$
because the embeddings are graded. Concretely one moves
the scaling across the graded outer factor by multiplying
each homogeneous element there by its degree scalar.
Ordinary tensor over $C$ suffices on the displayed bimodule
since its factors are free on the $C$ sides.
The same middle-factor list, now with $j,i$, gives either
a free bimodule or diagonal copies, so higher bar homology
vanishes by projectivity or the twisted diagonal homotopy.
This proves that the total trace dimension upstairs is the
total dimension sought for the square partition.

\begin{proof}[Proof of Theorem~\ref{half:four}]
For $(2,2)$ return to the grading with the rightward arrow
of degree zero and the leftward one of degree one. As before
this is an inner change of the scaling. Of the three
two-term complexes before reduction, those for $3$ and $2$
are precisely the two twists of Section~\ref{half:hooksection}
at vertices $f$ and $g$. Indeed in those corners the
subalgebras generated by $p_i$ are generated by the sum
of the two cycles. For $1$ the subalgebra is generated by
$c_f-d$. Its complex is obtained from the twist at $f$ by
conjugating with the algebra automorphism sending $d$ to
$-d$ and fixing all the other arrows. This automorphism
preserves the free group grading and lifts to the cover
fixing every object, changing signs only on arrows. It also
acts on the free path resolution by the product of the signs
in each generator. Consequently the signed twist has the same
graded lift property, acts on the very same interval endpoints
as the twist at $f$, and preserves primitivity of all maps
in the tree computation. The proofs of
Lemmas~\ref{half:coinvariants}, \ref{half:orbits} and
\ref{half:stabilizers} therefore apply verbatim to this product.
In particular the possible sign character was already allowed
in those proofs. Total dimension is constant, and individual
entries follow by specialization as in
Theorem~\ref{half:hook}.

For the two one-dimensional labels the normalized tables
are also constant. For sign every nonempty closed tensor
has zero multiplicity by the closed trace formula, since
each $1+T_i$ is zero on sign. The empty subset alone contributes.
For the trivial label use Theorem~\ref{half:reciprocity}.
The two hooks are covered by Theorem~\ref{half:hook}, so
this exhausts the partitions through four strands, including
the immediate one-strand case. Removing the terminal half
twist on the unitary side uses the full twist as before.
\end{proof}

\begin{example}[A four-strand coefficient]
\label{ex:four}
Take $b=s_1^2s_2s_3$ and $\lambda=(2,2)$. Put $v$ for
the Euler parameter and work first on the split side. The Coxeter trace on this label is
zero, since $(2,2)$ is not a hook. On the last three strands
restriction gives just $(2,1)$. Hence
\[
 \operatorname{tr}_{(2,2)}(T_1^2T_2T_3)
    =(v-1)\operatorname{tr}_{(2,2)}(T_1T_2T_3)
       +v\operatorname{tr}_{(2,1)}(T_2T_3)=-v^2 .
\]
The support is connected and has a repeated letter, so there
is no terminal term on $(2,2)$. At $e=2$ this leaves $h=0,1$.
Theorem~\ref{sup:diagonal} with $R=1$ excludes cohomology
in degree equal to weight four, since $4<L+R=5$.
Thus $h=1$ contributes once. At $e=0,1$ the terminal
bound and the Euler coefficients give zero. Reciprocity
gives zero at $e=3,4$ as well, using the same argument on
the reversed word. Consequently the normalized polynomial
is $zu^2$. By Theorem~\ref{half:four} this polynomial also
applies after the unitary half twist.
\end{example}

\section{Arbitrary powers at the ends of a Coxeter word}
\label{va:ends}

Take a positive word using every simple reflection of $S_n$
exactly once, in any order. Replace the occurrences of $s_1$ and
$s_{n-1}$ by $k$ and $l$ copies, respectively, with $k,l\ge1$.
All steps are open. Write $b$ for the resulting word of length
$L=n-3+k+l$. In the statement below an end is a vertex of the
Dynkin diagram, independently of its position in the chosen order.

\begin{theorem}\leavevmode\label{va:endthm}
For this family on any $n\ge3$ strands all entries in both normalized
tables of Theorem~\ref{half:complex} have their generic values at
every prime power. The same is true if instead one arbitrary
generator in a Coxeter word is replaced by a positive power.
Thus the split table of $b$ and the unitary table of $b\Delta$
are each independent of the defining field.
\end{theorem}

Here are explicit formulas for the extra multiplicities in the
two-end case. Write $\nu=\lambda'$ and call $L-e-h$ the defect
of an entry. Only defects $0,1,2$ can occur. The terminal theorem
determines defect zero. Computing defect two therefore gives the
entire table by the weighted Euler character.

For $n\ge5$, $k,l\ge2$, put
\[
 I_j=\{(r,s):1\le r<k,\ 1\le s<l,\ r+s=j\},\qquad
 f_j={\bf1}_{1\le j<k}+{\bf1}_{1\le j<l}.
\]
One may transpose $\nu$ and replace $e$ by $L-e$ simultaneously,
using Theorem~\ref{half:reciprocity} on the reversed word. The
defect is unchanged. The multiplicity at defect two is as follows.
\begin{enumerate}
\item For a hook $\nu=(n-H,1^H)$ arrange $H\le n-3$.
For $H=0,1$ the multiplicity is zero. For $2\le H\le n-3$ it is
\[
           \#\{(r,s)\in I_{e-H+2}:r,s\ge2\}.
\]
\item For $\nu=(a,2,1^b)$ arrange $a\ge3$. Put $H=b+1$,
$M=e-H$ and $\epsilon=1+{\bf1}_{b\ge1}$. The multiplicity is
\[
           \epsilon |I_{M+1}|- f_M+(2-\epsilon){\bf1}_{M=1}.
\]
\item For every other diagram it is
\[
 \sum_{d=0}^{n-3}|I_{e-d}|\,
    \dim\operatorname{Hom}_{S_{n-2}}
       \bigl(S_1^{(n-2-d,1^d)},\operatorname{Res}^{S_n}_{S_{n-2}}
                                             S_1^\nu\bigr).
\]
\end{enumerate}

\begin{corollary}\leavevmode\label{va:singleweight}
For $n\ge5$ in the two-end family, each label occurs in at most
one cochain degree at each internal degree. For $k,l\ge2$, in
the same conventions as the formulas above, the only possible
defect-one entries are
\[
\begin{array}{c|c}
 \nu & \text{multiplicity at defect one}\\ \hline
 (n-1,1)& f_e-{\bf1}_{e=1}\\
 (n-2,2)& {\bf1}_{e=2}.
\end{array}
\]
Thus the absolute value of the weighted Euler coefficient gives
the total multiplicity at each internal degree.
\end{corollary}

\subsection{A filtration by the equalities at powered positions}

We work directly in the twisted trace, at $t=q$ or $t=-q$,
and retain its internal grading. Write $T$ as in
Section~\ref{va:section}. We recall two consequences of the preceding
arguments. For an open word using distinct simple reflections, the
cohomology has only defect zero. On a connected block of $a$ strands
it gives the transposed label
\[
                    \tau_a(d)=(a-d,1^d)
       \qquad (0\le d<a)
\]
once at $e=d$. This is the distinct-letter calculation in the proof
of Lemma~\ref{half:pairtest}. On a disconnected support one restricts
the coefficient module to the parabolic algebra and takes the
exterior tensor product of the complexes on its blocks, as in
Section~\ref{half:twosection}. This parabolic rule is natural also
for polynomial maps at the cuts. The polynomial ring on the strands
is the tensor product of the rings on the blocks, so every such
polynomial is a sum of tensor products of block polynomials.

Consider one powered simple reflection $s_i$ of exponent $p$.
We give a filtered model of $\mathcal R_{s_i}^p$. Use the notation
$B,m,\alpha,V_r$ of Section~\ref{va:section}. Take columns
$r=p-1,p-2,\ldots,0$ starting in cochain degree $p-1-r$, and
raise each column by $r$ internal degrees. In column zero take
$\mathcal R_{s_i}$. In column $r>0$ take the two-term complex
\[
      B\oplus\mathbf1\longrightarrow\mathbf1,\qquad
                   (b,y)\longmapsto mb-y .
\]
For the horizontal map from $r$ to $r-1$ use $V_r$ on the $B$
terms and zero or multiplication by $\alpha$ on the unit terms
according as $r$ is odd or even. For $r=1$ the extra unit in the
source goes to zero. These maps commute with the column differentials
since $mD=0$ and $mE=\alpha m$. Consecutive horizontal maps compose
to zero. Use the column differential with sign $(-1)^{p-1-r}$
in the total complex. Projection of every positive column to $B$
and the identity on column zero give the model in the proof of
Theorem~\ref{va:convex}, up to changes of sign. This projection
is a homotopy equivalence since its kernel consists of contractible
columns and the filtration by columns is finite and split on terms.
Equivalently, cancel the unit pairs one column at a time.

Let $X_i(p)$ be the subcomplex obtained by omitting the extra unit
$y$ in each column, and $Y_i(p)$ its quotient. Thus a column of $X$
is the open letter, and a column of $Y$ is the unit. The respective
ranges of $r$ are $0\le r<p$ and $1\le r<p$.
Passing from $Y$ to $X$ in the boundary map uses the extra unit
mapping into the last term of the open letter, with the indicated
sign. In particular no column index increases.

We can do this at every powered site of a word with distinct
generators before powering. For a set $C$ of these sites use $Y$
there and $X$ at the remaining sites. Call this the face at $C$.
The number of $Y$ factors filters the total complex by subcomplexes,
with these faces as associated graded. Apply $T$ and retain one
internal degree $e$.

\begin{lemma}\leavevmode\label{va:face}
Cohomology of the face at $C$ has defect $|C|$. For each list of
column indices $(r_i)$ in the indicated ranges it has the summand
from the distinct-letter word with the sites in $C$ omitted, at
internal degree $e-\sum_i r_i$. These summands can be identified
simultaneously so that a boundary map removing a site from $C$
does not increase any $r_i$. The resulting first differential on
faces computes the cohomology of the whole complex.
\end{lemma}
\begin{proof}
Filter each face first by the column indices, using any total order
refining coordinatewise order. At fixed indices the remaining open
word uses distinct letters. If the original skeleton had $m$ letters
and the powers are $p_i$, its cohomology satisfies
\[
       h+e=(m-|C|)+\sum_i(p_i-1)=L-|C|.
\]
Thus at fixed $e$ every column quotient has cohomology concentrated
in the same degree. This holds also for any union of columns forming
an order ideal and for the quotient by such a union. Its inclusion
therefore induces an injection on cohomology.

The simultaneous identifications use the parabolic with omitted
simple reflections at $C$. In a fixed choice of its irreducible
labels, cohomology of the distinct-letter word is either zero or
supported at exactly one internal degree, by the product of the
hook calculations. Thus the nonzero lists for these labels have
a fixed sum and are pairwise incomparable. For any one list the
order ideal below it, including the list, gives precisely its
column cohomology by projection to the maximal column.
These subspaces form a direct sum giving the whole cohomology,
by adjoining the columns in an order refining the partial order.
This description is natural in the coefficient module of the
parabolic. Any order ideal gives the sum over its own lists, so
the boundary maps have the stated triangularity. Here the
boundary is induced by the off-diagonal term of the filtered
differential, which preserves the order ideals on the two faces.

Finally a differential of the filtration by $|C|$ raises $h$ by
one and preserves $e$. Thus it can only lower $|C|$ by one.
Only the first differential is possible and there is a single
filtration index in each total degree.
\end{proof}

In particular a single powered position gives only defects zero
and one. This proves the normalized assertion of
Theorem~\ref{va:endthm} for that case by the terminal formula
and the Euler character of Theorem~\ref{half:complex}. It proves
the two-defect bound for the two ends as well.

\subsection{The two local maps needed at an end}

When removing an end cut between a singleton block and a block
of $m$ strands, the hook on the $m$ strands has label
$\tau_m(d)$, and the new block has label $\tau_{m+1}(c)$.
We still use transposed labels. Let the column index at the removed
site be $r$.

\begin{lemma}\leavevmode\label{va:local}
The only possible new indices are $c=d,d+1$. In the first case
every column index is unchanged. In the second case precisely one
column index decreases by one. The maps for $c=d$ with all indices
unchanged, and for $c=d+1$ taking $r=1$ to zero with the others
unchanged, are nonzero on the indicated branching lines.
With other cuts fixed, on multiplicity spaces these components
are the branching projections through the specified intermediate
hook, up to nonzero scalars.
\end{lemma}
\begin{proof}
Work first inside the parabolic keeping all other cuts. The
naturality in Lemma~\ref{va:face} allows this before taking the
ambient multiplicity. Ordinary branching for the semisimple Hecke
algebra gives $c=d,d+1$, each with multiplicity one. Other
unaffected blocks retain their labels. The assertions on the
indices follow from the internal degree and triangularity.

Pass to the associated graded for each unchanged index. The
complex there has just ordinary open letters or units in those
positions, with common shifts. For the unchanged index at the
removed site as well, the boundary uses the inclusion of the
extra unit into the final term of the open letter. This is the
same at every positive column up to sign. It can therefore be
tested in the case of exponent two. For the component $1$ to
zero at this site, take the order ideal consisting of these two
columns, which is also the model of exponent two up to shifts and
signs. The identifications with these graded maps follow directly
by taking the indicated subquotients of the column filtrations.
For fixed labels there are no other nonzero comparable columns
on either face.

For exponent two on $m+1$ strands, take $e=d+1$. The face with
the end cut has one line for the chosen branch. The face with no
cut has one line for $\tau_{m+1}(d)$ at column one, or one line
for $\tau_{m+1}(d+1)$ at column zero, according to the chosen
target label. Its defect is zero. The word is connected with a
repetition and has length $m+1$. Since $1\le e\le m$, the
terminal theorem makes the boundary onto this line surjective.
This proves both nonvanishings. Taking multiplicity in the ambient
Hecke module now gives the stated branching projections by the
parabolic rule.
\end{proof}

We also record the relation between the two branching projections.
Write $H_M$ for the algebra on strands $2,\ldots,n-1$, and $H_L,H_R$
for those on $1,\ldots,n-1$ and $2,\ldots,n$ respectively.
For any diagram $\nu$ and any diagram $\eta$ obtained by removing
two boxes, the multiplicity space for $\eta$ on restriction to
$H_M$ has dimension one or two. When it has dimension two, choose
one intermediate diagram $\theta$.

\begin{lemma}\leavevmode\label{va:two}
The projection through $\theta$ using $H_L$ and the projection
through the same $\theta$ using $H_R$ are independent on that
two-dimensional space.
\end{lemma}
\begin{proof}
One may use the untransposed labels for this computation, since
the intermediate diagrams and both branching paths are transposed
together. Put $y=t^{-1}$. Write $T_i$ for the Hecke generators at
parameter $y$. Transport the standard subalgebra on $1,\ldots,n-2$
to $H_M$ by conjugation with $T_1\cdots T_{n-2}$. This product lies
in $H_L$. The product $T_1\cdots T_{n-1}$ transports the same
subalgebra in the same way and takes $H_L$ to $H_R$. Both statements
follow from the braid relations. Thus on the standard multiplicity
space the two path decompositions differ by $T_{n-1}$, which
commutes with the standard algebra on $n-2$ strands.

Neither path line can be invariant under $T_{n-1}$. To see this,
let $Z_j$ be the square of the positive longest lift on $j$ strands,
$Z_1=1$, and $J_j=y^{1-j}Z_j Z_{j-1}^{-1}$. Splitting the
longest element into the longest element on $j-1$ strands and
the insertion of the last strand gives
\[
 Z_j Z_{j-1}^{-1}=T_{j-1}\cdots T_2 T_1^2 T_2\cdots T_{j-1},
 \qquad J_n=y^{-1}T_{n-1}J_{n-1}T_{n-1}.
\]
By the full-twist scalar used in Lemma~\ref{half:anchor}, $J_j$
on a branching line has eigenvalue $y$ to the content of the added
box. On an invariant path line $T_{n-1}$ would act by $y$ or $-1$,
so the last two contents would differ by one, since $y$ has
infinite order. The two boxes in the two-path case are distinct
removable corners and their contents differ by at least two.
Thus the two projections have different kernels.
\end{proof}

\subsection{The kernel at two cuts}

\begin{proof}[Proof of Theorem~\ref{va:endthm} and the formulas]
For $n\le4$ use Theorem~\ref{half:four}. Assume $n\ge5$ and
$k,l\ge2$. In Lemma~\ref{va:face} the two-cut face is the only
face at defect two and has no incoming differential. Its kernel
under the two outgoing maps gives exactly the desired multiplicity
at that defect.

For brevity call the hook index on the middle $n-2$ strands $d$
and the hook index after either merge $c$. At the two-cut face
the summands for $d$ correspond to the points of $I_{e-d}$,
with the branching multiplicity of $\tau_{n-2}(d)$ in $\nu$.
For index $c$ the two single-cut faces have coordinates
\[
 \begin{array}{lll}
 0\le r<k,&1\le s<l,& r+s=e-c,\\
 1\le r<k,&0\le s<l,& r+s=e-c ,
 \end{array}
\]
respectively, whenever $\tau_{n-1}(c)$ occurs on restriction.
Call the coordinates with $r,s>0$ interior coordinates and the
others axis coordinates. There are $f_{e-c}$ axis coordinates.
These descriptions include the multiplicity-one branching
from $n$ to $n-1$. If there is no hook at $n-1$, both targets
vanish. This proves the third formula, since adding one box to
a hook gives only a hook or a diagram in the second case.

Suppose first $\nu=(a,2,1^b)$, where $a\ge3$ after possible
transposition. The only intermediate hook is
$\tau_{n-1}(H)$ for $H=b+1$. The only source indices are $H$ and
$H-1$. For $d=H$ the two removed boxes are $(2,2)$ and $(1,a)$.
There are two orders of removal. By Lemmas~\ref{va:local}
and~\ref{va:two}, the map on this source is an isomorphism onto
all interior coordinates of the two targets, point by point.
For $d=H-1$ the two removals are $(2,2)$ and the bottom box of
the first column of the intermediate hook. There are $\epsilon$
possible orders. It remains to project these sources to the axes.
The first axis point $(0,M)$ can be reached only from $(1,M)$,
and the second $(M,0)$ only from $(M,1)$, by
Lemma~\ref{va:local}. Every available projection is nonzero.
If $M\ne1$ these are distinct sources whenever present. If $M=1$
both projections come from $(1,1)$ and have joint rank $\epsilon$
by Lemma~\ref{va:two} in the two-path case. Subtracting these
ranks gives the second formula.

Now suppose $\nu=\tau_n(H)$ with $H\le n-3$. The intermediate
indices are $H$ and, when $H\ge1$, $H-1$. The source indices are
$H,H-1,H-2$, discarding negative ones. The $d=H$ source has one
line per point, and maps injectively to the two $c=H$ targets at
the same point. In fact its image is the entire kernel from
these two targets to the no-cut face, when the differential is
restricted to $c=H$. Indeed each available target at a point
maps nontrivially to the unique no-cut line there by
Lemma~\ref{va:local}. The kernel therefore has dimension one per
interior point and zero on the axes. The composite from two cuts
is zero, proving the image assertion.

If $H\ge1$, the $d=H-1$ source has two paths at each point.
Its projection onto the interior $c=H-1$ coordinates is an
isomorphism by Lemmas~\ref{va:local} and~\ref{va:two}, and it
has zero projection onto the corresponding axes. These facts
give zero kernel for $H=0,1$. For $H\ge2$ the $d=H-2$ source
has one path per point and can map only to $c=H-1$. Its
projection to the axes detects exactly the points where $r=1$
or $s=1$, by the same argument as in the second case.
For any vector vanishing at these points there is a unique
correction from $d=H-1$ that cancels all the interior $c=H-1$
coordinates. The remaining image lies in $c=H$ and is killed
by the next differential. By the kernel description for $c=H$,
a unique correction from $d=H$ cancels this remaining image.
Conversely every vector in the two-cut kernel arises in this
way. This proves the first formula.

The terminal calculation and the fixed Euler characteristic now
give all remaining multiplicities, as required.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{va:singleweight}]
If one exponent is one, only defects zero and one can occur.
For a connected word with a repetition the terminal term is
supported at $e=0,L$, where the two degree bounds force defect
zero. With no repetitions there is only defect zero throughout.

Suppose $k,l\ge2$. For a nonhook there is no no-cut term.
In the case $(a,2,1^b)$ the preceding computation of the ranks
leaves only $(2-\epsilon){\bf1}_{M=1}$ at defect one, and when
this is nonzero the defect-two formula gives zero.
The remaining nonhooks have no single-cut term.

For a hook write $M=e-H$. The two $c=H$ targets already have
their entire kernel accounted for by $d=H$. Their image consists
of every no-cut line except the point $(0,0)$, which occurs
only at $M=0$. If $H=0$ this finishes the calculation.
Otherwise the $d=H-1$ terms eliminate all interior $c=H-1$
coordinates. This leaves $f_{M+1}$ axis coordinates. When $M=0$
one dimension must map onto the missing no-cut line, by the
terminal theorem since $0<H<L$. For $H=1$ this gives the first
line of the table. For $H\ge2$ the $d=H-2$ terms have rank
$f_{M+1}-{\bf1}_{M=0}$ on those axes and hence exhaust the
remaining kernel. This proves the formula and disjointness.
\end{proof}

\begin{example}[A hook at defect two]\label{ex:twoends}
Let $n=5$ and $b=s_1^3s_2s_3s_4^3$.
The label $\lambda=(3,1,1)$ is self-transpose, and $H=2$.
At $e=4$ the only pair in $I_{e-H+2}$ with both coordinates
at least two is $(2,2)$. Thus one copy occurs at
$h=8-4-2=2$. By Corollary~\ref{va:singleweight} this is
the whole weight. The ordinary bidegrees are $(10,8)$ in
the split gallery and $(23,18)$ after the unitary half twist,
since $d_\lambda=13$ and $k_\lambda=10$.
\end{example}

\section{One end and an arbitrary second position}
\label{va:outer}

\begin{theorem}\leavevmode\label{va:outerthm}
In a Coxeter word on $n$ strands in any order, raise one end
generator and any other generator to arbitrary positive powers.
For every label the split table of this word and the unitary
table after appending $\Delta$ have their common generic normalized
values at every prime power.
\end{theorem}

We give a counting rule for the proof. By reversing the numbering
of the strands we may suppose the two positions are $1,B+1$.
The successive blocks have sizes $1,B,C$ with $B,C\ge1$ and
$n=1+B+C$. Denote the powers by $k,l$ and the corresponding
column indices in Lemma~\ref{va:face} by $r,s$. It suffices to
treat $n\ge5$, $k,l\ge2$ by Theorems~\ref{half:four}
and~\ref{va:endthm}. As before, use transposed labels $\nu$.
Write
\[
 I_m=\{(r,s):1\le r<k,\ 1\le s<l,\ r+s=m\},
 \quad J_m=\{(r,s)\in I_m:r\ge2\}.
\]
Use $[\rho,\sigma]_\nu$ for the Littlewood--Richardson coefficient
and write $\theta_b=(B-b,2,1^{b-1})$ for $1\le b\le B-2$.
Form the number
\begin{align*}
 N={}&\sum_{b=1}^{B-2}\sum_{c=0}^{C-1}
       [\theta_b,\tau_C(c)]_\nu\,|I_{e-b-c}|\\
    &+\sum_{b=0}^{B-2}\sum_{c=0}^{C-1}
       [\tau_{B+1}(b+1),\tau_C(c)]_\nu\,|J_{e-b-c}|.
\end{align*}
The defect-two multiplicity is $N-R$ where $R$ is as follows.
For hooks and for the shapes $(a,2,1^{H-1})$ below we may apply
reciprocity as in Section~\ref{va:ends} before computing $N,R$.
\begin{enumerate}
\item For $B=1$ both numbers vanish.
\item For $B\ge2$ and $\nu=\tau_n(H)$ arrange $H\le n-3$ and put
$M=e-H$. Then
\[
 R={\bf1}_{H\ge1}|J_{M+1}|+
           {\bf1}_{H\ge2}{\bf1}_{2\le M+1<k}.
\]
\item For $\nu=(a,2,1^{H-1})$, $H\ge1$, arrange $a\ge3$ and
put $M=e-H$. If $B\ge3$, then
\[
 R= |I_M|+{\bf1}_{1\le M<k}{\bf1}_{H\ge2\ {\rm or}\ M\ge2}.
\]
For $B=2$ put $u=3$ if $H=1$ and $u=1$ otherwise. Then
\[
 R={\bf1}_{k\ge3}
     \bigl(|J_M|+{\bf1}_{2\le M<k}+{\bf1}_{u\le M\le l}\bigr).
\]
\item For all other shapes $R=0$.
\end{enumerate}
The argument will use both of the coordinate axes of the one-cut
faces. In particular the formula at $B=2$ needs a calculation
that cannot be inferred just from the maps preserving $r,s$.

\subsection{The component lowering a column at an interior cut}

Write $y=t^{-1}$. The compatible Hecke automorphisms
$T_i\mapsto y-1-T_i$ implement the transposed convention.
For clarity the reflection model used below starts with the
permutation module on $u_1,\ldots,u_m$, with
\[
 T_i u_i=(y-1)u_i+y u_{i+1},\quad T_i u_{i+1}=u_i,\quad
 T_i u_j=y u_j\quad(j\ne i,i+1).
\]
The kernel $V_m$ of $u_j\mapsto y^{m-j}$ has basis
$u_i-yu_{i+1}$. On its $d$th exterior power use
$y^{1-d}\bigwedge^d T_i$, giving $\tau_m(d)$.
Indeed the quadratic relation follows from the one-dimensional
$-1$-eigenspace on $V_m$, and the label follows from $y=1$ by
semisimple deformation. These formulas hold also at negative
$y$ of infinite order, since the matrices and the central
idempotents specialize there with unchanged ranks.
We can test a projection between two branching summands
in either direction, also for negative $y$. Indeed the
anti-involution fixing each $T_i$ preserves simple labels
under duality by the parabolic idempotent ranks. Thus every
simple has a nondegenerate contravariant form and parabolic
central idempotents are self-adjoint. Taking adjoints reverses
a product of the projections. No positivity is needed.
For consecutive blocks of sizes $p,q$ the restriction is
\[
 V_{p+q}=V_p\oplus V_q\oplus K\omega_{p,q},
\]
where the last line is constant on each block. Both constants are
nonzero and they differ, since the sums $1+y+\cdots+y^{j-1}$
are nonzero for all $j>0$. For three consecutive blocks the
subspace constant on each block in the reflection representation
has dimension two.

\begin{lemma}\leavevmode\label{va:outerlocal}
Let a cut between blocks of sizes $p,q$ be removed. Write $a,b$
for the hook indices on the blocks. The merged hook can have
index $a+b$ or $a+b+1$. The former keeps all columns fixed,
the latter drops a single column by one. The former component
and the component dropping the removed cut's own column from
one to zero are nonzero. In the direction from the two small
hook factors into the restriction of the large hook, the two
corresponding branching maps are, up to scalars, exterior
multiplication and exterior multiplication with $\omega_{p,q}$
adjoined, respectively.
\end{lemma}
\begin{proof}
The branching spaces and column conditions follow from the
displayed decomposition and Lemma~\ref{va:face}. As in
Lemma~\ref{va:local}, freeze the unchanged columns by taking
associated graded and keep just columns one and zero at the
tested site. We may work on the merged block alone, with a
square at that position. Write $m=p+q$ and $d=a+b$.
At internal degree $d+1$ the terminal theorem forces surjectivity
onto each of the two no-cut targets. In particular for each
target some split of the $d$ marks has nonzero map. This proves
both assertions for $d=m-2$ where the split is unique.

For the components keeping the columns fixed we supply the
connectivity argument. Induct on $m$, the case $m=2$ being
settled. For $d\le m-3$ place $d$ marks among the $m-1$ simple
positions. Any unmarked position can be a cut, with the numbers
on its sides giving the two hook indices. Any two such cuts
can be tested together, putting squares at the two sites
and keeping both column indices equal to one. In the two
paths of the equation $\partial^2=0$ the first local maps
are nonzero by induction. The exterior inclusions compose to
the same nonzero inclusion. Thus the two final components
vanish simultaneously. Moving one mark to an adjacent empty
position leaves a common unmarked cut outside the two positions,
with the same numbers on its two sides. Such moves connect all
mark placements. The surjectivity above now proves nonvanishing
for every split.

For the component dropping the cut's column, again induct on
$m$. If $d<m-2$ one of the two blocks has room for an extra
cut avoiding the marks. Suppose it is the first, and write the
three resulting blocks as $U,V,W$ in order. Denote the new
cut by $j$ and the original cut by $i$. Starting with both
columns one, end with column zero at $i$ and one at $j$.
First removing $j$ can only use the ordinary component,
since the column at $i$ must stay positive until $i$ is
removed. The second step then uses the component under test.
In the opposite order there are two possibilities. Dropping
the column at $i$ immediately uses the inductive component
on $V,W$, followed by an ordinary merge. Keeping the column
at $i$ until the second step adjoins the normal of the split
$U,VW$ at that step. All these descriptions hold on the
branching spaces by naturality for the appropriate parabolics.

In the two-dimensional space of block constants modulo the
single line for $U,VW$, the normal for $V,W$ is nonzero,
since its constants on $V,W$ differ. The normal for $UV,W$
is likewise nonzero. Exterior multiplication with the specified
block vectors preserves this independence from the line, by
the direct-sum decomposition of the reflection space. Project
$\partial^2=0$ modulo that line. The inductive component and
the ordinary merges are nonzero, so the component under test is
nonzero. Splitting the second block instead uses the same
argument with the two ends interchanged.
\end{proof}

\subsection{Eliminating the merge at the end}

Call the merges of $1,B$ and $B,C$ left and right respectively.
We work on multiplicity spaces, keeping the projection convention
of Lemma~\ref{va:local}. At the two-cut face write $b,c$ for
the hook indices on $B,C$. Thus $r+s+b+c=e$. First restrict
through the algebra on the first $B+1$ strands. There is a
possible intermediate nonhook $\theta_b$, or a hook of index
$b$ or $b+1$. All vectors through $\theta_b$ are in the kernel
of the left merge, giving the first sum of $N$.

Fix a hook of index $a$ on $B+1$ and the label on $C$. On
the branch $b=a$ the left merge is an isomorphism at every
coordinate with $r,s\ge1$ onto the corresponding left target.
On the branch $b=a-1$ it can only lower $r$ or $s$ by one.
A source on this latter branch with $r=1$ is detected by
the nonzero coordinate $(0,s)$, which no other source on these
branches can reach. Consequently for $1\le a\le B-1$ we have
the following free parameters in the left kernel. Take the
branch $b=a-1$ at any $r\ge2$, $s\ge1$, and add the unique
correction on the branch $b=a$ at $(r-1,s)$ and $(r,s-1)$,
omitting unavailable coordinates. The correction cancels
the entire left image. In particular the parameter and its
correction use the same ambient multiplicity space through
$a,c$, and all correction maps on this space are scalars.
This follows by working inside the parabolic before restricting
the ambient module, as in Lemma~\ref{va:face}.

For $a=0$ there is only the injective ordinary branch. For
$a=B$ there is only $b=B-1$. At each $r$ the component to
$r-1$ keeping $s$ fixed is nonzero. Indeed with $s$ frozen
the single powered end on $B+1$ strands has this as its only
possible source for the corresponding no-cut line of label
$\tau_{B+1}(B)$. Its internal degree is $B+r-1$, strictly
between zero and the length $B-1+k$. Apply the terminal
theorem. The entire map on this branch is therefore injective
by triangularity in $s$. This proves the formula for $N$.

We must compute the rank $R$ of the right merge on this left
kernel. Its target has $1\le r<k$, $0\le s<l$ and a hook
of index $f$ on $B+C$, with $r+s=e-f$. At each such point
the multiplicity is one when the hook occurs. If $\nu$ is
neither a hook nor a hook with the box $(2,2)$ adjoined,
there are no such targets. We may also assume $B\ge2$ since
otherwise $N=0$.

\subsection{Hook targets and the branch at the extra box}

For $\nu=\tau_n(H)$ use $H\le n-3$. There are targets at
$f=H$ and, when $H\ge1$, at $f=H-1$. Projection of the
right image of the left kernel to $f=H-1$ is injective on
that image, interpreting a missing target as zero. Indeed
the image is killed by the next differential, which on
$f=H$ alone is injective, by the ordinary component of
Lemma~\ref{va:local}. Moreover the $f=H-1$ coordinates at
$r=1$ vanish on the image, since the next map to $r=0$
detects each of them and no other coordinate.

Only the second sum of $N$ occurs for hooks. Its parameters
have $b+c=H-1$ or $H-2$, by exterior restriction. For
$b+c=H-1$ the projection to $f=H-1$ is ordinary and nonzero.
To check the branching projection, the extra exterior factor
in the source is the normal of $1,B$, while the corresponding
factor for the target is the normal of $1,BC$. In the
decomposition into the normal of $1,BC$ and the normal of
$B,C$ the coefficient of the former is nonzero by the value
on the singleton. The correction has index sum $H$ and
does not contribute. Such a choice of $b,c$ exists for every
$H\ge1$ in our range, since $0\le b\le B-2$ and
$0\le c\le C-1$. This gives all of $J_{M+1}$.

To reach $s=0$ one must use $s=1$ and $b+c=H-2$ in the
free parameter. Its correction cannot reach that axis.
The branching space has the top exterior power of the two
normal directions and is one-dimensional. Thus the map
is nonzero by Lemma~\ref{va:outerlocal}. The indicated
$b,c$ exist if $H\ge2$. This proves the hook formula.

Now let $\nu=(a,2,1^{H-1})$, $a\ge3$. The only possible right
hook is $\psi=\tau_{B+C}(H)$. We record two projection facts.
\begin{lemma}\leavevmode\label{va:paths}
\begin{enumerate}
\item Suppose $1\le b\le B-2$ and $b+c=H$ or $H-1$.
The projection through $\theta_b$ to the branch through
$\psi$ at $\tau_B(b),\tau_C(c)$ is nonzero.
\item For $b=0$ and $c=H$ or $H-1$ in $[0,C-1]$, the
projection through $\tau_{B+1}(1)$ to the branch through
$\psi$ is nonzero.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion start the branching paths at
$\eta=\tau_B(b)$. The skew shape $\nu/\eta$ consists of
the isolated box $(2,2)$, a horizontal strip extending the
first row and a vertical strip extending the first column.
Indeed the lengths of the last two strips are $C-H+b$
and $H-b$. The two branches put the isolated box first
and last, respectively. In both cases the hook on the
$C$ remaining boxes occurs once by Pieri, including when
one strip is empty. The possible marks are the length of
the vertical strip or one less, restricted to $[0,C-1]$.

We detail the change of branching order. Transport the
standard algebra on the first $B$ strands to strands
$2,\ldots,B+1$ by $T_1\cdots T_B$ in the first order,
and by $T_1\cdots T_{B+C}$ in the second, as in
Lemma~\ref{va:two}. The difference of the transports is
the block braid moving a singleton across $C$ positions.
After transport the projection from one path space to the
other is therefore a product of $C$ consecutive generators
or their inverses followed by projection. To move $(2,2)$
to the required end one must interchange at every step.
Each interchange is standard. Both off-diagonal entries
for a standard interchange are nonzero by the two-path
argument of Lemma~\ref{va:two} applied at the corresponding
intermediate rank, and the same holds for inverse generators.
Thus every path goes to a distinct path with nonzero
coefficient after projection. This is an isomorphism on
the path spaces, intertwining the $C$-strand action by the
block braid identity. In particular it is nonzero on the
specified $C$ hook.

For the second assertion work dually in the restriction
of $S^\nu$. The subspace through $\psi$ with trivial
$B$ factor is given inside the exterior model by the
$C$ hook itself for $c=H$, or by adjoining the normal of
$B,C$ for $c=H-1$. On omitting the first strand of $B$
it has nonzero projection to the hook $\tau_{n-2}(H)$
on the last $n-2$ strands. For the normal this follows
since both remaining blocks are nonempty and its constants
on them differ. In passing to the smaller reflection space,
subtracting a common constant preserves that difference.
The two removed boxes are $(1,a)$ and $(2,2)$, and there
are two paths. The generator $T_1$ interchanges their
lines with nonzero off-diagonal coefficients. Thus the
specified subspace cannot be contained in the trivial
representation on $B+1$ strands. The only other branch
over the trivial $B$ factor is $\tau_{B+1}(1)$, as desired.
\end{proof}

If $B\ge3$ take $1\le b\le B-2$, $0\le c<C$ with
$b+c=H$. This is possible since $1\le H\le n-4$.
The first sum of $N$ and Lemma~\ref{va:paths} give all
of $I_M$ by ordinary projections. For $H\ge2$ take
$b+c=H-1$ in the same ranges. The component from $s=1$
to $s=0$ is nonzero, giving the remaining axis whenever
present. For $H=1$ this last sum requires $b=c=0$.
The only available free parameter is then on the hook
branch with $r\ge2$. Its projection to the axis is nonzero
by the second part of Lemma~\ref{va:paths}, and the
correction cannot reach the axis. This proves the formula
for $B\ge3$.

\subsection{A middle block of two strands}

It remains to take $B=2$, still with
$\nu=(a,2,1^{H-1})$ and $a\ge3$. All free parameters
in the left kernel have $b=0$, intermediate label $(2,1)$
and $r\ge2$. We can assume $k\ge3$. We get all of $J_M$
from $c=H$ and the axis $s=0$, $r\ge2$ from $c=H-1$
by Lemma~\ref{va:paths}. For $c=H$ the correction cannot
contribute to the right hook. It remains to account for the
coordinate $r=1$, $s=M-1$ when $1\le M\le l$.

We will use that a computation on an order ideal of columns
is unchanged on increasing the powers, up to common shifts
and signs. This follows from the actual column model in
Section~\ref{va:ends}, including for the left-kernel
corrections computed above. A component keeping a column
unchanged can instead be computed on the associated graded
at that column. In particular all components keeping $s$
fixed at a positive index and using $r=2,1$ are independent
of the value of $s$ up to isomorphisms of the relevant
diagram. Only the directions with unchanged $s$ are needed
for this last assertion.

Suppose first $H\ge2$. At $M=1$ we claim that the axis
$(1,0)$ is reached. It suffices to take $k=3,l=2$ since
one can use the order ideal $r\le2,s\le1$. The only free
parameters are at $(2,1)$ with $c=H-2$. Their dimension
is one. Indeed the coefficient of $(2,1)$ in
$\nu/\tau_C(H-2)$ is one by Pieri, since the three boxes
are $(2,2),(H,1),(H+1,1)$. For the transpose write
$H^*=a-1$. Then $H+H^*=n-2$ and reciprocity gives
\[
         M^*=k+l-1-M=3.
\]
Here the only free parameters are at $(2,1)$ with $c=H^*$,
of dimension one by the transposed strip calculation.
They are detected by the ordinary component to $(2,1)$.
Thus the transpose has zero two-cut kernel. The same holds
in the original calculation, proving the claim. In
particular the correction from $r=2$ to $r=1$ on the
left, keeping $s$ unchanged, has nonzero scalar. Indeed
the free parameter at $c=H-2$ can reach $(1,0)$ only
by that correction followed by the right merge.

For $M\ge2$ take the free parameters at $(2,M-1)$ with
$c=H-1$. Their multiplicity space through $(2,1)$ has
dimension two. For $i=0,1$ let $\pi_i$ be the projection
to the right hook on the branch with $B$ index $i$ inside
$(2,1)$. These are two independent linear forms on the
multiplicity space. To see this, branch from the last
$C$ strands, using the reversed numbering for paths. The
three boxes of $\nu/\tau_C(H-1)$ are
\[
                 (1,a),\quad(2,2),\quad(H+1,1).
\]
They occupy distinct rows and columns, giving all six
orders. Any one of the six path lines generates the full
six-dimensional space under the algebra on the remaining
three strands, since all interchanges are standard with
nonzero off-diagonal coefficients. By Pieri this space has
one trivial, one sign and two standard constituents.
The two paths through the right hook put $(2,2)$ last.
They give the two $B$ eigenspaces on this right-hook
plane. Dually these two path functionals also generate
the full dual under the three-strand algebra, by the same
interchanges. On the standard isotypic part their restrictions
are supported on the two different $B$ eigenlines in the
standard factor. Their two coefficient forms in the
multiplicity factor must span its dual, since the action
on the standard factor alone cannot enlarge this span.
These are $\pi_0,\pi_1$ up to nonzero scalars.

The map to $(1,M-1)$ on these parameters is a multiple of
$\pi_0$ plus a nonzero multiple of $\pi_1$. The latter
comes from the left correction keeping $s$ fixed, followed
by the ordinary right component. The former includes the
possible direct drop of $r$ in the right merge.
For $M=2$ the coordinate $(2,0)$ is a nonzero multiple
of $\pi_0$ alone, so both coordinates are reached independently.
For $M>2$ the other possible coordinates are already
covered by the ordinary projections in $J_M$. This proves
the contribution at $r=1$ for $H\ge2$.

Finally take $H=1$. At $M=1$ there is no free parameter.
At $M=2$ the only one is at $(2,1)$ with $c=0$, of
multiplicity one by Pieri. It is already detected by the
axis $(2,0)$. For $3\le M\le l$ we show that the parameter
at $(2,M-1)$ with $c=0$ has nonzero projection to
$(1,M-1)$. Its other possible contributions have $r=2$
and positive $s$, already covered by $J_M$.
Freeze $s$ throughout this last projection.

First consider four strands with label $(2,2)$, $k=l=3$
and $e=4$. The arguments computing $N$ apply verbatim.
On the two-cut face the branch $b=0$ has a single line
at $(2,2)$, and $b=1$ has lines at $(1,2),(2,1)$.
The left and the right kernels each lift the first line
uniquely by corrections on the other two. They are distinct.
Indeed reciprocity sends $e=4$ to $e=3$. At $e=3$ the
only left-kernel parameter has $b=0$ at $(2,1)$, detected
by the right axis $(2,0)$. Here the two intermediate
three-strand labels are necessarily $(2,1)$, so the
projection is nonzero by Lemma~\ref{va:outerlocal}.
Thus there is no common kernel at $e=4$ either.

The two corrections, taken as maps from the common
$b=0$ line, must differ at both points. In fact reversal
of the strand numbering exchanges the two kernels and
the two points. This symmetry acts on the filtered
calculation. One can use $x_i\mapsto-x_{5-i}$ on
polynomials, preserving the simple roots with reversed
indices. Rotate to put the middle generator first by
Lemma~\ref{half:trace}, and commute the two distant
powers, which preserves their column models. All the
maps used have degree zero with the indicated shifts.
The two corrections differing at one point consequently
forces them to differ at the other. Since $b=1$ maps
by the ordinary isomorphism at both points on the right,
the desired projection at $(1,2)$ is nonzero. The
observation on frozen columns proves this with any
fixed positive $s$ in place of two.

To pass to $C>1$, introduce one more square at the cut
splitting $C$ into $1,C-1$, and keep its column equal
to one on both faces. Thus the new merge uses an ordinary
open letter in that column. Work on the associated graded
also for the fixed positive $s$. Use the preceding left
kernel on the first four strands with $(2,2)$, and the
row on the remaining $C-1$ strands, in the ambient
$\nu=(n-2,2)$. This branching line has multiplicity one.
The three-cut differential still squares to zero, and
the two merges other than the left merge carry the left
kernel into the corresponding left kernels, by the
individual squares.

Remove the original right cut first. The nonzero component
just obtained has $r=1$ and the hook $(2,1)$ on strands
$2,3,4$. It is the only possible component, since with
$s$ fixed the four-strand right target has only that hook
and $r=1$. The new merge then has nonzero projection to
the hook $(n-2,1)$ on strands $2,\ldots,n$. Indeed this
is precisely the path interchange in the first part of
Lemma~\ref{va:paths} with middle size three, middle
index one and a horizontal tail. The local ordinary
component is nonzero. In the other order, removing the
new cut first preserves the left kernel, with $r\le2$.
At fixed $s$ its only possible free parameter is now
$r=2$, $c=0$, by the internal degree and the description
of the left kernel. The square forces its original
right merge to have nonzero projection at $r=1$.
This proves the last missing rank.

We have computed the kernel at two cuts in every case.
Lemma~\ref{va:face}, the terminal theorem and the weighted
Euler character now give Theorem~\ref{va:outerthm}.

\begin{example}[The two coordinate corrections]\label{ex:outer}
On six strands take $b=s_1^4s_2s_3^3s_4s_5$. The data of
Theorem~\ref{va:outerthm} are $B=2$, $C=3$, $k=4$, $l=3$.
Take the self-transpose shape $\nu=(3,2,1)$ at $e=5$,
so $H=2$ and $M=3$. In the second sum defining $N$ one
needs the coefficients through $(2,1)$. The three boxes of
$\nu/(2,1)$ occupy different rows and columns, so their skew
Schur function is $s_{(1)}^3$. We obtain
\[
\begin{array}{c|ccc}
 c&0&1&2\\ \hline
 [\, (2,1),\tau_3(c)\,]_\nu&1&2&1\\
 |J_{5-c}|&1&2&1\\
 \text{contribution}&1&4&1
\end{array}
\]
The first sum is empty. Thus $N=6$ and
$R=|J_3|+1+1=3$. Both indicators contribute. The defect-two
part consists of three copies at $(h,e)=(3,5)$, hence three
in bidegree $(13,10)$ for the split group and three in
$(32,25)$ for the unitary comparison.
\end{example}

\section{Two arbitrary powers and every hook}
\label{va:twohooks}

\begin{theorem}\leavevmode\label{va:twohookthm}
In a Coxeter word of any order on $n$ strands replace any two
distinct simple generators by positive powers. For every hook
the normalized split and crossed unitary tables are independent
of the prime power and agree. If the two positions are adjacent
in the Dynkin diagram, only defects zero and one occur on hooks.
\end{theorem}

Here we no longer require either power to be at an end. We first
strengthen Lemma~\ref{va:outerlocal}. The statement concerns a
single edge of the face differential with all unchanged columns
frozen. In particular it imposes no assumption on the components
that decrease a column at a different site.

\begin{lemma}\leavevmode\label{va:everydrop}
When removing a cut, the component decreasing its own positive
column index from $r$ to $r-1$ is nonzero on every allowed
branch raising the merged hook index by one.
\end{lemma}
\begin{proof}
Freeze all other columns by taking associated graded. Work on
the two blocks being merged and rotate the tested position to
the front. The remaining word $b$ is open and has distinct
letters. Keep only two successive columns at the front,
taking the quotient of the corresponding order ideals.
After shifts each column has the fibre
\[
  F^h=C^h\oplus U^{h-1},\qquad
  d_F(x,z)=(\partial x,mx-\partial z)
\]
as its open subcomplex and $U$ as its cut quotient.
Here we use the notation of Lemma~\ref{va:factor}. When column zero
occurs the cut quotient there is absent. The additional
term from the cut quotient into the fibre is the inclusion
in the second component up to sign. Use the column sign of
Section~\ref{va:ends} for the whole column differential.

For odd $r$ the horizontal map is $(D,0)$ on the fibre
and zero on the quotient. This gives the map for $r=1$
since an unused cut quotient at the lower column can be
omitted. For even $r$ it is $(E,\alpha)$ on the fibre
and $\alpha$ on the quotient. Subtract $\xi$ times the
odd horizontal map, with $\xi$ calculated on $b$.
The resulting map on the column is null-homotopic by
\[
            (H_C,-H_U)\quad\text{on }F,\qquad
            H_U\quad\text{on the cut quotient}.
\]
Indeed the equations before Lemma~\ref{va:factor} give
$E-\xi D$ and $\alpha$ on the diagonal. The off-diagonal
terms cancel by $mH_C=H_Um$ and by the opposite signs
on the two occurrences of $H_U$. This homotopy preserves
the open subcomplex.

Replacing the horizontal map by the homotopic one gives a
filtered isomorphism of the two-column total complexes,
with identity diagonal and the homotopy as off-diagonal
entry up to the totalization sign. On each face it induces
the identity in the column identifications of
Lemma~\ref{va:face}. Indeed it is triangular, natural in the
coefficient module of that face and the nonzero columns
for fixed labels form an antichain. Rescaling the lower
column now reduces the claim to the odd case since
$\xi\ne0$. Apply Lemma~\ref{va:outerlocal}.
\end{proof}

\subsection{Ranks of the two outgoing maps}

Write $A,B,C$ for the three block sizes in order, $k,l$ for
the powers and $r,s$ for the columns. By reversing the numbering
and using reciprocity as necessary we may suppose
\[
      A\le C,\qquad \nu=\tau_n(H),\qquad 2H\le n-1.
\]
Take $k,l\ge2$ since a single power is already treated.
Write $M=e-H$, $D=A+B-2$, and retain $I_m$ from
Section~\ref{va:outer}. Put $p_d=\max(0,\min(A,d+1))$ and
\[
 F_d=\{(a,b,c):0\le a<A,\ 0\le b<B,\ 0\le c<C,\
                     a+b+c=d\}.
\]
Here $a,b,c$ are the block hook indices. The multiplicity
space at the two-cut face has dimension
\[
            S=\sum_{j=0}^2\binom2j |F_{H-j}|\,|I_{M+j}|.
\]
Indeed the reflection representation on restriction has
two independent block-constant directions in addition to
the three reflection summands. The $j$th exterior power of
these directions is the multiplicity at each indicated triple.

We will compute the rank $L_0$ of the left merge, then the
rank $R_0$ of the right merge on its kernel. Thus the
defect-two answer is $S-L_0-R_0$. The remaining answers
follow from the terminal theorem and the Euler character.

A left target has hook index $f$ on $A+B$ and index $c$
on $C$. Write $d=f+c$. There are two possibilities $d=H$
and $H-1$, called the upper and lower targets respectively.
Each has multiplicity one at every available coordinate
$0\le r<k$, $1\le s<l$, $r+s=e-d$. Right targets likewise
have indices $a,g$ on $A,B+C$ with $d=a+g$ and coordinates
$1\le r<k$, $0\le s<l$. We call $r,s\ge1$ interior coordinates.
On either side the terms with no column decrease will
be called ordinary components.

To compute $L_0$, sum the ranks in the table over $d=H,H-1$
and $0\le c<C$ with $0\le f=d-c\le D+1$, writing $m=e-d$.
\[
 \begin{array}{c|c}
      f&\text{rank}\\ \hline
      0&|I_m|\\
      1\le f\le D&|I_m|+{\bf1}_{1\le m<l}\\
      D+1&|I_{m+1}|.
 \end{array}
\]
In fact on the branching summand through $f,c$, the
sources with $a+b=f$ give all interior coordinates by
Lemma~\ref{va:outerlocal} when $f\le D$. The sources with
$a+b=f-1$ supply the axis $r=0$ from $r=1$ when $f>0$.
If $f=D+1$, only the latter sources occur, with a unique
split $a=A-1$, $b=B-1$. The component dropping $r$ is
nonzero at each coordinate by Lemma~\ref{va:everydrop}.
Since any other term keeps $r$ and lowers $s$, this is
injective by taking the largest $s$ first. This proves the
left rank rule.

We make explicit the constraints on a vector in the left
kernel. For fixed $f,c$ and fixed interior coordinates, the
ordinary components give one linear form with all coefficients
nonzero on the $a+b=f$ branches. The branches with $a+b=f-1$
can be used freely when $r\ge2$ and $f\le D$, by correcting
their images with ordinary branches at the reduced coordinates.
For $r=1$ first impose the one linear equation on these
branches that kills the axis image. Its coefficients are
all nonzero. The branch with $f=D+1$ is excluded entirely.
We take such corrections inside the same $f,c$ summand,
so they increase $a+b$ by one.

For a triple in $F_{H-1}$ let $u,v$ be its two coordinates
in this left branching decomposition. The $u$ coordinate
uses $f=a+b$ and the $v$ coordinate $f=a+b+1$. Similarly
let $u',v'$ be the right coordinates through $g=b+c$
and $g=b+c+1$. The change of coordinates is invertible
with every entry nonzero. Indeed the left lines of block
constants are the normals for $(AB,C)$ and $(A,B)$,
and the right lines those for $(A,BC)$ and $(B,C)$.
Every left line differs from both right lines, by the
equalities and zeroes among the three block constants.
This proves the assertion, also on the dual spaces.
For $F_H$ there is just the ordinary branch on either side.
For $F_{H-2}$ there is just the branch raising the index
on either side, using the top exterior power of the two
normal directions.

\subsection{Adjacent positions}

When $B=1$ we have $b=0$. Each equation on ordinary
branches has only one variable, since $c,f$ fix $a$.
Hence the free parameters in the left kernel have $r\ge2$,
$a\le A-2$ and use $f=a+1$, with $a+c=H-1$ or $H-2$.
Each correction increases $a$ by one. At the smallest $a$
having a nonzero free parameter, the right merge keeping
this $a$ sees only the original parameters there.
Its upper component detects all parameters with $a+c=H-1$,
since the projection from $v$ to $v'$ is nonzero and the drop
of $s$ is nonzero by Lemma~\ref{va:everydrop}. This part
is injective by taking the largest $r$ first, since the other
possible drop lowers $r$. The same argument then detects
all parameters with $a+c=H-2$ in the lower component.
There cannot be any nonzero common kernel, as asserted.

\subsection{Separated positions}

Suppose $B\ge2$. Then $H\le B+C-2$. The right rank
$R_0$ is the sum of the four ranks in the table below.
\[
\begin{array}{c|l}
 \text{lower, interior}
    &p_{H-1}|I_{M+1}|-{\bf1}_{H\ge1}{\bf1}_{1\le M<l}\\
 \text{lower, }s=0
    &p_{H-2}{\bf1}_{1\le M+1<k}-{\bf1}_{H\ge2}{\bf1}_{M=0}\\
 \text{upper, interior}
    &(p_H-1)|I_M|\\
 \text{upper, }s=0
    &\max(0,p_{H-1}-1){\bf1}_{1\le M<k}.
\end{array}
\]
We give the dimension bounds and their attainment. At each
interior coordinate, the right target with index sum $d$
has $p_d$ lines indexed by $a$, because $d\le B+C-2$.
At $s=0$ its accessible lines have $g\ge1$ and thus
number $p_{d-1}$. Only the drop from $s=1$ can reach that
axis.

When computing the right image on the left kernel, the next
differential kills the image by the two-cut square. On lower
targets with $r=1$ this forces one relation with nonzero
coefficients at each coordinate, if there is at least one
accessible line. Indeed the no-cut component at $(0,s)$ is
reached only from there by the drop of $r$ and every coefficient
is nonzero. After projection to all lower targets has been
accounted for, a vector with those components zero has one
similar relation at every upper coordinate having accessible
lines. This time the map to the no-cut term is ordinary.
These give the four upper bounds displayed above.

We use a simple connectivity observation. For
$0\le d\le H$ form a bipartite graph with vertices $a,c$
and edges the triples of $F_d$. All $p_d$ values of $a$
belong to one component. In fact their neighbour intervals
\[
       [\max(0,d-a-B+1),\,\min(C-1,d-a)]
\]
are nonempty and intersect for consecutive values of $a$.
For $d\le H-1$ one can discard the edges with $a+b=D$
without changing this conclusion. Such an edge can only
be at a $c$ with a unique neighbour, and every $a$ has
an edge with $b\le B-2$. Thus, if a system of equations
with one equation per $c$ has all its coefficients on
these edges nonzero, differences supported on two edges
at the same $c$ can join all the values of $a$. Whenever
these differences project nontrivially at both ends, they
give at least $p_d-1$ independent vectors by using a
spanning tree on the $a$ vertices. We omit any argument
involving $F_d$ when $d<0$.

For the lower interior directions take triples in $F_{H-1}$.
If $r\ge2$, choose for each $a$ an edge with $b\le B-2$.
A free $v$ there projects nontrivially to $u'$ and gives
that single lower coordinate. The ordinary left corrections
have total index $H$ and do not affect the lower projection.
If $r=1$, use differences in $u$ at the same $c$, setting
$v=0$. The projection to $u'$ is again nonzero, giving
all $p_{H-1}-1$ dimensions allowed by the relation. These
constructions do not affect the lower axis.

For the lower axis use $F_{H-2}$ at $s=1$. If $r\ge2$
take one edge with $b\le B-2$ for each $a$. These are
free parameters, and any ordinary left correction is
in $F_{H-1}$, which cannot reach the lower axis. The
original parameters reach the specified lines by
Lemma~\ref{va:outerlocal}. At $r=1$ take instead the
differences for the axis equations of the left kernel at
each $c$. The connectivity argument gives the full allowed
dimension again. This proves both lower ranks.

For the upper interior directions use ordinary differences
in $F_H$ at the same $c$. They reach $p_H-1$ dimensions,
and have no image on the lower targets or on the upper axis.

It remains to realize the differences at an upper axis
coordinate $(r,0)$. Work on $F_{H-1}$ at $(r,1)$, discarding
$a+b=D$. At each $c$ choose differences in $u$ solving
the ordinary left equation there. On every edge choose
$v$ so that $u'=0$. Then $v'$ is a nonzero multiple of
$u$. For $r\ge2$ the $v$ are free, with corrections in
$F_H$ which do not affect either the lower targets or
the upper axis. Thus the right projection to this axis
is nonzero on both ends of each chosen difference.

For $r=1$ we must check that the chosen $v$ solve the
additional left axis equation. Fix $c$ with at least two
edges and write
\[
         u'_a=\lambda_a u_a+\mu_a v_a,\qquad
         \sum_a P_a u_a=0,\qquad \sum_a Q_a v_a=0
\]
for the coordinate change and the two left equations.
All coefficients are nonzero. For a vector satisfying both
equations no correction is needed since $r=s=1$. The
right lower relation coming from the no-cut component at
$(0,1)$ reads
\[
                    \sum_a z_a u'_a=0
\]
with $z_a\ne0$, incorporating the ordinary right projections.
Applying this first to $u$ alone and then to $v$ alone
shows that $(z_a\lambda_a)_a$ is a nonzero multiple of
$(P_a)_a$ and $(z_a\mu_a)_a$ a nonzero multiple of
$(Q_a)_a$. Therefore $v_a=-\lambda_a u_a/\mu_a$
satisfies the second equation whenever $u$ satisfies the
first. This proves the compatibility at the corner of the
two axes. The connectivity argument now gives the full
upper axis rank and finishes the proof of
Theorem~\ref{va:twohookthm}.

\begin{example}[Two separated interior positions]\label{ex:threeblocks}
Take $A=C=2,\ B=3$ and $k=l=3$, so $L=10$. The hook
$\nu=(4,1,1,1)$ is self-transpose and $H=3$. At $e=5$
the counts $|F_3|,|F_2|,|F_1|$ are $3,4,3$, respectively,
and $|I_2|,|I_3|,|I_4|$ are $1,2,1$. The two-cut dimension
is $3+16+3=22$. The left rank is eight, four for each
index sum. The four right ranks on the kernel are
$3,0,1,1$, in the order of the table.
Thus nine copies have defect two. Each one-cut face has
dimension eight, and the no-cut face has dimension three
from the pairs $(0,2),(1,1),(2,0)$. The latter term has
zero homology by the terminal formula. Since
$16-(8+5)-3=0$, these nine copies exhaust the weight.
\end{example}

\section{The two outgoing ranks for longer second rows}
\label{va:broad}

We retain the two positions with blocks $A,B,C$, powers $k,l$
and columns $r,s$. Here the two outgoing maps will have
independent images in the following sense. The rank of the
map to the sum of their targets is the sum of their ranks,
with one explicit loss. This assertion fails in general for
hooks, as the relations in Section~\ref{va:twohooks} show.

\begin{theorem}\leavevmode\label{va:broadthm}
Suppose $B\ge2$, $k,l\ge2$ and $\nu_2\ge3$.
The two normalized tables agree at every prime power and
have their generic values. The same holds if $\nu'_2\ge3$,
using reciprocity, which reverses the word and replaces
$e$ by $L-e$. Let $S$ be the dimension at two cuts
and $L_0,R_0$ the separate ranks of the left and right
merges. In the convention $\nu_2\ge3$ the defect-two
multiplicity is
\[
           S-L_0-R_0+
   {\bf1}_{B=2,\ \nu=(X,Y),\ \min(A,C)\ge Y-1,\ e=2}.
\]
\end{theorem}

Here and below $S$ is given by ordinary restriction, summing
the branching multiplicity of the three hooks of indices
$a,b,c$ times $|I_{e-a-b-c}|$. To compute $R_0$, for each
$a,g$ take the multiplicity of $\tau_A(a),\tau_{B+C}(g)$
in $\nu$ times the entry of the table for $m=e-a-g$ and
$N=B+C$, and sum.
\[
\begin{array}{c|c}
g&\text{rank per copy}\\ \hline
0& |I_m|\\
1\le g\le N-2& |I_m|+{\bf1}_{1\le m<k}\\
N-1& |I_{m+1}|.
\end{array}
\]
For $L_0$ interchange the ends and the powers. These separate
rank rules follow as in Section~\ref{va:twohooks}. For each
target the ordinary components cover the interior when
$g<N-1$, and the drop of $s$ from one to zero covers the
axis when $g>0$. At $g=N-1$ there is just the source
$b=B-1,c=C-1$ on the corresponding branching summand.
The drop of $s$ is injective on this collection by
Lemma~\ref{va:everydrop} and triangularity in $r$.

The no-cut term is absent. If either one-cut term is absent,
the two ranks certainly add. We can thus suppose that
$\nu_3\le2$ and $A,C\ge\nu_2-1\ge2$. Indeed whenever
$\nu/\eta$ contains a hook as a constituent of its skew
character, it must be obtainable by adding a horizontal
strip followed by a vertical strip, by Pieri. In particular
it contains no square of four boxes. Taking $\eta$ to be
the hook of size $A$ or $C$ gives the restrictions just
stated.

\subsection{A test on branching paths}

Fix $\eta=\tau_A(a)$ and put
\[
 W=\operatorname{Hom}_{\mathcal H_A}(S^\eta,S^\nu),
 \qquad U_i=\bigwedge^i V_N .
\]
Thus $W$ is the skew module on the remaining $N$ strands.
We interpret exterior powers outside their natural range
as zero, and use $\star$ for parabolic induction.
Use the usual branching paths, starting at $\eta$.
Every path vector generates $W$ under $\mathcal H_N$.
Indeed a standard interchange gives a nonzero off-diagonal
entry, by the two-path argument of Lemma~\ref{va:two}.
All standard fillings of the skew shape are connected
by such interchanges, as they are linear extensions of the
order of its boxes. The same assertion holds in the dual.
We only need to consider $\eta$ for which some $U_i$ occurs
in $W$. Thus $\eta_1\ge\nu_2-1\ge2$.

Let $O$ be the box $(2,2)$. The paths with $O$ among
their first $B$ steps give precisely the summands through
a nonhook on the first $A+B$ strands. They lie in the
left kernel, in every pair of columns. On them consider
the following simultaneous projections for fixed $g$,
$0\le g\le N-2$.
\begin{itemize}
\item the ordinary right component to $U_g$,
\item the component dropping $s$ by one to $U_{g+1}$.
\end{itemize}
Use all source indices $b+c=g$. These projections include
the multiplicity spaces of the respective hooks in $W$.
By Lemmas~\ref{va:outerlocal} and~\ref{va:everydrop}
each uses, on such a pair $b,c$, a nonzero scalar times
the corresponding branching projection, with the same
scalar throughout the ambient multiplicity. We allow
arbitrary nonzero scalars in the test below.

\begin{lemma}\leavevmode\label{va:prefix}
The two projections together are onto if $B\ge3$ or
if $\eta$ is not a row.
\end{lemma}
\begin{proof}
Prescribe the initial steps through $O$ as follows.
When $\eta$ is not a row add $O$ first, putting $p=1$.
For a row add $(2,1),O$ first, putting $p=2$.
Let $E\subset W$ be the subspace of paths with this prefix.
The algebra on the first $p$ positions acts trivially there
and the algebra on the last $L=N-p$ positions preserves it.
In both cases $B>p$. Also, if $p=2$ the skew shape has a
second row of length at least three, so $U_i$ cannot occur
for $i>N-3$ by Pieri. Consequently it suffices to consider
$0\le g\le L-1$.

Take a relation on the two target multiplicities. By
adjunction and the contravariant forms of
Section~\ref{va:outer} it gives intertwiners
\[
                   F:W\to U_g,\qquad G:W\to U_{g+1}.
\]
For $x\in E$ the projection of $F(x)$ to each summand
$\bigwedge^b V_B\otimes\bigwedge^c V_C$ cancels a fixed
nonzero multiple of the corresponding projection of $G(x)$
after removing the factor $\omega_{B,C}$. Indeed $E$ is in
the nonhook summand for the first $A+B$ strands, and that
summand is stable under $\mathcal H_B\otimes\mathcal H_C$.
Thus testing on the indicated hooks tests those components
on every vector in $E$. The multiplicative constants can
absorb the norms and the signs of the exterior decompositions.

Write $w=\omega_{p,L}$. On $E$ the two maps take values in
\[
 \begin{split}
       &\bigwedge^g V_L\ \oplus\
                            w\wedge\bigwedge^{g-1}V_L,\\
       &\bigwedge^{g+1}V_L\ \oplus\
                            w\wedge\bigwedge^g V_L ,
 \end{split}
\]
respectively, since the first $p$ positions are trivial.
The summands with indices $g-1$ and $g+1$ cannot occur
in the image. For the first, if present, its entire simple
space occurs independently of $G$. But the projection of
$w$ to $V_B$ is nonzero since $B>p$. Wedging with $g-1$
independent vectors in $V_{B-p}\oplus V_C$ gives nonzero
ordinary projection, a contradiction. For the second,
wedge the normal for $B-p,C$ with $g$ such vectors.
Its component along the normal of $B,C$ is nonzero, giving
a contradiction as well. The required numbers of vectors
are available whenever the tested summands exist.

On the common simple of index $g$ the ordinary projection
is injective. Indeed $V_L$ meets the normal line of $B,C$
trivially, since its vectors vanish at the first position.
For $g=L-1$ the other module $U_{g+1}$ is absent from
$W$, since the skew shape has at least $p+1$ boxes in
the second row. Indeed $U_{g+1}=U_L$ would occur in a
product of a row of length $p-1$ and a column of length
$L+1$, which can account for at most $p$ of those boxes.
This settles that case. For $g\le L-2$
the other projection on $w\wedge\bigwedge^g V_L$ is
nonzero too, by wedging $w$ with $g$ vectors from
$V_{B-p}\oplus V_C$. The component of $w$ along the normal
of $B,C$ is nonzero since $w$ is a nonzero constant on
$C$, while its complementary part in $V_B\oplus V_C$ is
in $V_B$. Therefore neither component
of the combined image on $E$ can contain a copy of this
simple by itself. By semisimplicity a nonzero combined image
must be the graph
\begin{equation}\label{va:normalgraph}
                (u,\lambda w\wedge u),\qquad
                u\in\bigwedge^g V_L,\quad \lambda\ne0 .
\end{equation}

If $\eta_1\ge3$, take a path continuing immediately with
$(2,3)$. Its vector has eigenvalue $y$ under $T_p$.
Its two images must have the same eigenvalue. For the
normalized permutation action, however,
$y^{-1}T_p w=w+\gamma g_p$ with $\gamma\ne0$, where
$g_p=u_p-yu_{p+1}$ is the simple root across the cut.
Since $g_p\notin V_L$, the two eigenvector conditions
in \eqref{va:normalgraph} force $u=0$.

If $\eta_1=2$, choose the path continuing with $(1,3)$
then $(2,3)$. The three boxes starting with $O$ form
a skew shape with two paths, giving the standard module
of the three-strand algebra on these positions. Indeed
the shape has two boxes in a common row and two in a common
column, so neither the trivial nor the sign module occurs.
Both images in \eqref{va:normalgraph} must be in its
standard isotypic component. For this restriction decompose
$V_N=V_3\oplus Z$ with $Z$ constant on the triple.
The standard isotypic component of an exterior power
has exactly one factor from $V_3$. Now
\[
 V_L\cap V_3=K g_{p+1},\qquad
 V_L\cap Z=V_{L-2}
\]
where the last space uses the positions beyond the triple,
with the zero space if no position remains. The projection
$V_L\to Z$ has kernel $K g_{p+1}$. Thus $u$, having no
term with zero factors from $V_3$, must be divisible by
$g_{p+1}$. Having no term with two such factors then gives
\[
                  u\in g_{p+1}\wedge\bigwedge^{g-1}V_{L-2}.
\]
Indeed modulo $g_{p+1}$ and $V_{L-2}$ there is at most
one remaining direction in $V_L$, and its projection to
$V_3$ is independent of $g_{p+1}$. But the projection of
$w$ to $V_3$ is also independent of $g_{p+1}$, since $w$
is constant on the last two positions of the triple and
has a different value on the first. Thus $w\wedge u$
would have a nonzero two-factor term unless $u=0$.

In either case the chosen path generates $W$, so both
intertwiners vanish. This proves the lemma.
\end{proof}

\subsection{Two middle strands and a row}

Take $B=2$, $\eta=(A)$. The skew shape has no square
of four boxes, so $\nu=(X,Y,1^w)$ with $Y\ge3$ and
$A\ge Y-1$. The paths through a nonhook at $A+2$ now
have exactly the prefix $(2,1),(2,2)$ in box coordinates.
Write $\rho=(A,2)$ for this intermediate shape.

We recall the path observation for Pieri maps. On the
paths of a horizontal strip the trivial line has nonzero
coefficients at every admissible order, and likewise
for the sign line on a vertical strip. A zero coordinate
would propagate to every standard interchange by its
eigenvalue equation. This applies also to projection to
the line by duality. In particular the assertion is valid
for our negative parameters as well. For a horizontal
strip followed by a vertical one, use the intermediate
shape as the index of the two-strip lines. Specifying
an admissible initial part of the horizontal strip projects
nontrivially onto the corresponding residual line by the
same argument.

Suppose $w>0$. We prove joint surjectivity as in
Lemma~\ref{va:prefix}. It suffices to use $0\le g\le C-1$,
since $U_i$ is absent for $i>N-3$. Consider
\[
       P_{N-g-1}\star E_{g+1}
                 = U_g\oplus U_{g+1}
\]
as a type $A$ module, using $P$ for trivial and $E$
for sign representations. On its multiplicity in $W$,
project the first two horizontal steps to $\rho$.
Both boxes are forced horizontal in every two-strip
description of $\nu/(A)$, since the second row has at
least three boxes. Also $(3,1)$ is forced vertical.
Thus the projection gives independent nonzero lines
of type $P_{C-g-1}\star E_{g+1}$ on the remaining
positions, indexed by the same intermediate shapes.

In the remaining positions project further to the
multiplicity of $P_{C-g}\star E_g$ by transferring
one box from the vertical strip to the end of the
horizontal one. Equivalently split a singleton from
the sign line and project with the preceding trivial
factor to the longer trivial line. This factors through
$\tau_C(g)$, the only common constituent of the two
Pieri modules. The component transferring $(3,1)$ is
nonzero on each of the preceding lines, by taking it
first on the vertical strip and last on the enlarged
horizontal strip. After the two prescribed boxes are
removed that column is available. No other input line
contributes to the same intermediate shape, since every
input has $(3,1)$ vertical. This proves injectivity on
the entire multiplicity of $U_g\oplus U_{g+1}$. At the
two middle strands the test used only the trivial
representation. Both hook projections there with
$\tau_C(g)$ have multiplicity one on restriction.
Therefore the tested map is a scalar multiple on each
summand of the dual of the required joint projection.
Its injectivity proves the assertion for any nonzero
choices of the component scalars.

For $w=0$ we need a different consequence of the same
test. The ordinary right projections with $b=0$, $c=g$
from the paths through $\rho$ are onto for $g=0,1$.
Indeed use $P_{N-g}\star E_g$. Deleting the forced two
initial horizontal boxes gives a bijection of the strip
descriptions with those for $P_{C-g}\star E_g$ on
$\nu/\rho$, since there is no box below them. The
projection to the prefix is thus an isomorphism on the
two-strip multiplicities. For $g=0$ this is the desired
assertion. For $g=1$ project further to $\tau_C(1)$.
Only $U_1$ can contribute there since $U_0$ restricts
trivially. The two-strip multiplicities for $g=0,1$
give equality of the two $U_1$ and $\tau_C(1)$
multiplicities by subtraction, proving the claim.

\subsection{Combining the projections}

In all cases of joint surjectivity the right rank is
attained already on the left kernel. Indeed use only
the nonhook summands on the first $A+B$ strands.
For fixed $r,s$ and $b+c=g$ the two projections give
the right targets of index $g$ at $(r,s)$ and $g+1$
at $(r,s-1)$ independently. Any remaining component
lowers $r$. Taking the largest $r$ first proves
surjectivity onto the indicated coordinates, omitting
the other coordinates. Precisely the number of these
distinct coordinates with their multiplicities is the
right rank rule. In particular at $g=N-1$ in that rule
we count just the coordinates after lowering $s$.
This proves additivity of the ranks in these cases.

It remains to combine the projections for $B=2$ and
$\nu=(X,Y)$, $Y\ge3$, $A,C\ge Y-1$. Let
$\epsilon_A={\bf1}_{A\ge Y}$, $\epsilon_C={\bf1}_{C\ge Y}$.
On the right the only possible $A$ indices are zero and one.
For index one the joint-surjectivity argument applies,
so its entire right rank is available with no left image.
The same holds on the left for $C$ index one. For $A$
index zero on the right the only hooks on $B+C$ are
$U_1$ once and $U_0$ with multiplicity $\epsilon_A$.
This follows by the two-strip rule or by Pieri. All
interior coordinates of $U_1$ are supplied independently
by the ordinary projections through $\rho$ at $b=0,c=1$
just proved. There is no higher right hook for this $A$
index. The analogous assertion applies on the left.

The remaining target coordinates are the interior
$U_0$ lines and the $U_1$ lines on the axes on the two
sides. Only $a=b=c=0$ can reach them. At a point
$(r,s)\in I_e$ this source has dimension
$1+\epsilon_A+\epsilon_C$. In fact through the first
$A+2$ strands the possibilities are the row of size
$A+2$ if $\epsilon_C=1$, the hook $(A+1,1)$ always,
and $\rho$ if $\epsilon_A=1$. Each occurs once by
Pieri. The ordinary left row and, if $r=1$, the left
axis use the first and second projections, when
available. Similarly the ordinary right row and,
if $s=1$, the right axis use the opposite projections.
When present, the ordinary right row is nonzero on
the line through $\rho$ by the $g=0$ test. The ordinary
left row has the symmetric property.

Consequently the ordinary rows are independent, and
with an axis from just one side all available projections
are still independent. For example the left projections
are distinct coordinates and the right row, if present,
is nonzero on their common kernel through $\rho$.
When $r=s=1$ the left projections together with the
right row already have full source rank, so there is
exactly one dependence after adding the right axis.
These calculations are separate at each point, since
an axis requires the unit drop of its own coordinate.
This proves the displayed correction and hence
Theorem~\ref{va:broadthm}.

\begin{example}[The loss in a two-row diagram]\label{ex:broad}
Let $A=C=3$, $B=2$, $k=l=3$ and $\nu=(5,3)$.
At $e=2$ the only two-cut coordinate is $(1,1)$ with
all three hook indices zero. The three paths through
$(5),(4,1),(3,2)$ give $S=3$. Each separate rank
is two. The loss of one gives joint rank three. At $e=3$
there are two copies of the same three-dimensional source.
There are also five paths with sum of indices one, with
counts $2,1,2$ according to which of the three blocks
carries that index. Indeed Pieri gives these numbers in
$h_3h_2s_{(2,1)}$, $h_3^2s_{(1,1)}$ and
$s_{(2,1)}h_2h_3$. The two separate ranks are now five
each and add. One copy remains at defect two.
\end{example}

\section{A hook with the box at \texorpdfstring{$(2,2)$}{(2,2)} adjoined}
\label{va:near}

Keep the notation $A,B,C,k,l,r,s,\nu$ of
Section~\ref{va:broad}.  Here all three sizes are at least two.
Write $S$ for the two-cut dimension and $L_0,R_0$ for the
separate ranks in that section.

\begin{theorem}\leavevmode\label{va:nearthm}
Suppose $k,l\ge2$ and
\[
           \nu=(X,2,1^{H-1}),\qquad X\ge2,\quad H\ge1.
\]
If necessary transpose $\nu$, reverse the word and replace
$e$ by $L-e$ to arrange $X\ge3$ by reciprocity.
The defect-two multiplicity is
\[
 S-L_0-R_0+
 {\bf1}_{H=1}\left({\bf1}_{e=2}+{\bf1}_{B=2,\ e=3}\right).
\]
The split and crossed unitary normalized tables have their common
generic values at every prime power, for every order of the letters.
\end{theorem}

For later dimension counts, let $m=2$ or $3$, take blocks of sizes
$n_i\ge2$ with hook indices $a_i$, and put
\[
 j=H-\sum_i a_i,\qquad
 u=\#\{i:a_i<n_i-1\},\qquad v=\#\{i:a_i>0\}.
\]
The restriction multiplicity of these hooks in $\nu$ is
\begin{equation}\label{va:nearLR}
 (u-1)\binom{m-1}{j}+(v-1)\binom{m-1}{j+1}.
\end{equation}
Binomial coefficients outside the natural range are zero.
Indeed inducing $\tau_{n-1}(H)$ by one strand gives $\nu$
and the two hooks of indices $H,H+1$.  In the restriction
of the induced module the distinguished strand can be in any
block, by the ordinary symmetric group induction formula.
Removing it can preserve $a_i$ in $u$ ways or decrease it in
$v$ ways.  The exterior restriction on the smaller blocks
has $m-1$ normal directions.  Subtracting the two hooks
gives~\eqref{va:nearLR}.  These multiplicities also hold in
the semisimple Hecke algebra by deformation.

\subsection{Coherence of the two branching maps}

We need the relative scalar between the two maps of
Lemma~\ref{va:outerlocal} when a unit column can drop to zero.
For adjacent intervals $U,V$ write $UV$ for their union and
use the same letters for their lengths in subscripts.
Choose the normals $\omega_{U,V}$ once for each ordered pair
of lengths.  We use the dual face maps, so that on passing
from a large hook to the smaller blocks the maps are given
by precomposing with the following embeddings of the small
hook factors into the large hook.
\[
    x\otimes z\longmapsto x\wedge z,\qquad
    x\otimes z\longmapsto \omega_{U,V}\wedge x\wedge z .
\]
We allow a scalar on each displayed embedding.
For precision, on a coefficient module
$M$, a summand labelled by a simple $D$ for the face algebra
$\mathcal H$ is the chosen line tensored with
$\operatorname{Hom}_{\mathcal H}(D,M)$.  Pair this space of
maps with $\operatorname{Hom}_{\mathcal H}(M,D)$ by composition
on $D$.  A dual boundary is natural in $M$, so on one
branch it postcomposes with the map from the large hook to
the small factors obtained by testing on the identity of the
large hook.  Taking adjoints for contravariant forms changes
this to precomposition with the adjoint embedding.  Taking
tensor product forms on separate blocks makes this convention
compatible with further restriction.  In particular a further
ambient multiplicity is unchanged by the local scalar.

\begin{lemma}\leavevmode\label{va:coherent}
There are simultaneous choices of bases of the distinct-letter
cohomology lines for which the ratio of the second scalar to
the first is independent of the two hook indices.  The assertion
applies to the ordinary map and the map dropping the removed
column from one to zero, with other columns frozen.
\end{lemma}
\begin{proof}
Embed the given order of letters in an order on arbitrarily
long intervals extending it on both sides.  One can append all
additional letters in a fixed order and use the induced order
on each finite interval.  Only operations on finite intervals
will be used.  Sort disconnected factors into strand order,
using the tensor product sign rule.  In a column place its
cochain shift first.  These conventions are compatible with
restriction to a smaller interval by the parabolic tensor
product in Lemma~\ref{va:face}.  In particular a frozen shift
can be moved to the front of the whole calculation.  Both
maps under consideration can be computed with a square at
the tested position.

For an interval $U$ of mark $a$ put $h_U=|U|-1-a$, the
cochain degree of its distinct-letter line.  Write the ordinary
scalar as $(-1)^{h_U+1}m_{U,V}(a,b)$ for marks $a,b$.
The ordinary square on three intervals gives
\begin{equation}\label{va:nearassoc}
 m_{U,V}(a,b)m_{UV,W}(a+b,c)
 =m_{V,W}(b,c)m_{U,VW}(a,b+c).
\end{equation}
Indeed the second order of merging starts on $V,W$ and
has sign $(-1)^{h_U}$ from passing the first factor.
The merged ordinary degree is $h_U+h_V+1$.
The two exterior inclusions coincide and are nonzero.

We show explicitly that all the $m$ can be made one.
They are nonzero by Lemma~\ref{va:outerlocal}.  Multiplying
the chosen bases by factors $\lambda_{U,a}$ multiplies
$m_{U,V}(a,b)$ by
$\lambda_{U,a}\lambda_{V,b}/\lambda_{UV,a+b}$.
For each start
and mark $a$ choose a basis on the shortest interval of length
$a+1$.  Extend that basis to the right one strand at a time
by making $m_{U,1}(a,0)=1$, where $1$ denotes the adjacent
singleton.  Equation~\eqref{va:nearassoc} now gives
$m_{U,V}(a,0)=1$ for every $V$, by induction on its length.
It also shows that $m_{1,V}(0,b)$ is independent of the
right endpoint of $V$.  Rescale the bases with fixed start
and fixed $b>0$ by a common factor, successively along the
line of possible starts in both directions, to make these
last scalars one.  This preserves the preceding normalization.
By associativity all $m_{U,V}(0,b)$ are now one.
Inserting an unmarked singleton at the beginning, at the
end or between $U,V$ in~\eqref{va:nearassoc} shows that
one may extend either outer endpoint or move the common
endpoint whenever both splits are admissible.  Any two
splits of given marks can be compared in a common larger
interval.  Thus $m$ depends only on $a,b$.  Rescaling by
the mark alone, starting with marks zero and one unchanged,
makes $m(a,1)=1$ successively for $a\ge1$.
Taking $c=1$ in~\eqref{va:nearassoc} then gives $m(a,b)=1$
for all $a,b$.

Let $\rho_{U,V}$ denote the ratio of the two scalars in this
normalization.  In the square on $U,V,W$ with both starting
columns equal to one, drop only the right column.  Reduce
the equation modulo exterior products containing the normal
$\omega_{U,VW}$ in the plane of block constants.
The term dropping that column at the other merge disappears.
Write
\[
  \omega_{V,W}\equiv d\,\omega_{UV,W}
       \pmod {K\omega_{U,VW}},\qquad
  \omega_{U,V}\equiv d'\,\omega_{U,VW}
       \pmod {K\omega_{UV,W}}.
\]
Both constants are nonzero since the two values of a normal
differ.  Doing the same for the left drop gives
\begin{align}
 \rho_{UV,W}(a+b,c)&=(-1)^{|U|}d\,\rho_{V,W}(b,c),
 \label{va:nearextend}\\
 \rho_{U,VW}(a,b+c)&=d'\,\rho_{U,V}(a,b).
 \label{va:nearextendright}
\end{align}
Here are the signs in detail.  Write $o_{U,V}=(-1)^{h_U+1}$
and $p_{U,V}=o_{U,V}\rho_{U,V}$, evaluated at the incoming
marks.  A right drop performed first has sign $(-1)^{h_U}$
from the differential and the same sign from moving its
degree-one shift past $U$.  The next ordinary operation has
a minus sign from this shift.  Moving the adjoined normal past
the $a$ exterior factors of $U$ gives $(-1)^a$.  Thus
\[
 o_{U,V}p_{UV,W}=(-1)^a d\,p_{V,W}o_{U,VW}.
\]
A left drop performed first also puts a degree-one shift
before the next ordinary operation.  In the other order the
right ordinary operation has sign $(-1)^{h_U}$.  Hence
\[
 (-1)^{h_U}o_{V,W}p_{U,VW}=d'\,p_{U,V}o_{UV,W},
\]
where the final ordinary operation on the right uses merged
mark $a+b+1$.  Substitution gives the two formulas above.
The shift signs follow directly by writing column zero of
a square as the degree-one cochain line tensored with the
open letter, as in Section~\ref{va:ends}.

Finally prepend an interval $U$ long enough to carry any
mark of $V$.  In~\eqref{va:nearextend} compare putting a
given total mark on $V$ and putting it on $U$.  This
makes $\rho_{V,W}$ independent of the first mark.
Appending an interval in~\eqref{va:nearextendright} proves
independence of the second.  In both comparisons the auxiliary
intervals are discarded after the equality has been obtained.
\end{proof}

\subsection{Support of a common functional}

The loss from $L_0+R_0$ in the joint rank is the dimension
of the intersection of the two dual images in the dual of
the two-cut term.  Write $z$ for a functional in this
intersection.  Use $a,b,c$ for the three hook indices and
put $D=n-3$.  We examine the largest $d=a+b+c$ on which
$z$ is nonzero.  Fix columns $(r,s)\in I_{e-d}$ where this
happens.  All computations in this subsection take place at
these columns.

At a fixed $a$ put $N=B+C$, $g=d-a$ and $U_i=\bigwedge^i V_N$.
Take
\[
 W=\operatorname{Hom}_{\mathcal H_A}(S^{\tau_A(a)},S^\nu).
\]
For $0\le g\le N-2$, the right expression of $z$ at all
$b+c=g$ is given, up to a nonzero scalar on each pair, by
\begin{equation}\label{va:nearvertex}
 x\otimes v\longmapsto
       P(x\wedge v)+Q(\omega_{B,C}\wedge x\wedge v),
 \quad P:U_g\longrightarrow W,\quad Q:U_{g+1}\longrightarrow W ,
\end{equation}
where $P,Q$ are $\mathcal H_N$-maps.
Indeed for $g+1\le N-2$ every interior coefficient of
index $g+1$ at a reduced pair of columns is already zero.
Its ordinary projection at total $d+1$ would be detected
on any split of $g+1$, since the ordinary and raising terms
there belong to different intermediate simple summands.
Thus the only possible raising coefficient is on the axis
$s=0$, requiring $s=1$ at the source.  Apply
Lemma~\ref{va:coherent}, absorbing its common ratio into $Q$.
If $g=N-2$ there is just one pair $b,c$, so even arbitrary
contributions to $Q$ combine into a single map.  The left
expression has the same description with the roles reversed.

If $P$ or $Q$ is nonzero, every pair $b+c=g$ has a nonzero
component in~\eqref{va:nearvertex}.  This follows from
simplicity and the distinction of the two summands.
The bipartite graph with vertices the possible $a$ and $c$
and edges the triples of sum $d$ is connected.  In fact the
neighbours of $a$ are the integers in
\[
 [\max(0,d-a-B+1),\ \min(C-1,d-a)],
\]
and the nonempty intervals for consecutive $a$ overlap since
$B\ge2$.  Consequently $z$ is nonzero on every triple of
that sum.  In particular it suffices to exclude any one
vertex.

We will also transpose this local test, independently of
the global reciprocity theorem.  Use the contravariant
form on the permutation model of Section~\ref{va:outer}
with diagonal entries $y^{m-i}$ on $m$ strands, and its
exterior forms.  The determinant pairing with complementary
exterior powers identifies the twist by $T_i\mapsto y-1-T_i$
with complementary degree on $V_m$.  Indeed the two
eigenspaces of a generator are orthogonal and taking the
exterior complement interchanges the presence and absence
of its $-1$-eigenline.  On $V_B\oplus V_C\oplus
K\omega_{B,C}$ this operation exchanges the two embeddings
in~\eqref{va:nearvertex}.  Their relative factor changes
by a scalar independent of $b,c$ at fixed $g$.  To see
this use volume in the order normal, $B$, $C$.  Moving
the normal past the $g$ factors gives $(-1)^g$, and the
additional norm is just the squared norm of the normal.
The factors from the block forms occur in both embeddings.
Thus existence of a common vector as in~\eqref{va:nearvertex},
allowing both terms, is preserved by replacing
\[
   (a,b,c,d,H)\longmapsto
   (A-1-a,B-1-b,C-1-c,D-d,X-1)
\]
and transposing $\nu$.

\begin{lemma}\leavevmode\label{va:nearinterior}
At a vertex with $1\le g\le N-3$ a common functional
must vanish if $0<a<A-1$ or if $B\ge3$.
The analogous assertion holds at the opposite end.
\end{lemma}
\begin{proof}
By the local transposition just described it suffices to
treat a mixed hook $0<a<A-1$ and a row $a=0$.
If the initial hook is absent from $\nu$ there is nothing
to prove.  As in Lemma~\ref{va:prefix}, prescribe the prefix
$O=(2,2)$ in the mixed case and $(2,1),O$ in the row case.
Write $p=1,2$ respectively, $L=N-p$, and denote the path
space with this prefix by $E$.  We have $B>p$.
A path vector generates $W$, by the standard interchange
argument in Section~\ref{va:broad}.  Since these paths
pass through a nonhook at $A+B$, the adjoints
$F=P^*,G=Q^*$ satisfy on $E$
\[
 \operatorname{pr}_{\wedge^g(V_B\oplus V_C)} F
   +\iota_{\omega_{B,C}}G=0 .
\]
Here $\iota$ is contraction by the contravariant form,
with its output in $\bigwedge^g(V_B\oplus V_C)$.
Indeed one can test on all $b+c=g$ since the nonhook
part is stable under the two block algebras.  Common
nonzero pair scalars cancel before taking adjoints.

Put $w=\omega_{p,L}$ and $z_0=\omega_{B-p,C}$.
In the two-dimensional plane of normals for $p,B-p,C$
write
\[
 w=\alpha v+\beta u,\qquad z_0=\gamma v+\delta u,\qquad
 v=\omega_{p,B-p},\quad u=\omega_{B,C}.
\]
All four coefficients are nonzero.  For $w$ use the
difference of the first two constants and its nonzero
value on $C$.  For $z_0$ use the same difference and the
same value test.  The determinant is nonzero because
$w,z_0$ form a basis.

The restriction of $(F,G)$ to $E$ takes values in
\[
 \left(\bigwedge^gV_L\oplus w\wedge\bigwedge^{g-1}V_L\right)
 \oplus
 \left(\bigwedge^{g+1}V_L\oplus w\wedge\bigwedge^gV_L\right).
\]
On the last $L$ strands the simple indices $g-1,g+1$
occur on just one side each.  Neither can occur in the
image.  For $g-1$ wedge $w$ with $g-1$ independent
vectors of $Z=V_{B-p}\oplus V_C$ and use $\alpha\ne0$.
For $g+1$ wedge $z_0$ with $g$ such vectors and use
$\delta\ne0$.  These choices are available whenever
the corresponding simple occurs.  On the common index
$g$ the ordinary projection of $\bigwedge^g V_L$ is
injective since $V_L$ misses the line $Ku$.  Contraction
on $w\wedge\bigwedge^g V_L$ is nonzero by $\beta\ne0$
if $g\le L-2$.  For $g=L-1$ take the wedge of $w,z_0$
and a basis of $Z$, and use the nonzero determinant.
Semisimplicity therefore forces any nonzero image on
$E$ to be a graph
\[
       (\xi,\lambda w\wedge\xi),\qquad
       \xi\in\bigwedge^gV_L,\quad\lambda\ne0 .
\]

For $p=1$ we have $1\le g\le L-2$.  First take
$\xi$ to be a wedge of $g$ vectors of $Z$, then take
$\xi=z_0\wedge\xi'$ with $\xi'$ a wedge of $g-1$
vectors of $Z$.  The ratios of contraction to ordinary
projection, with the common norm and $\lambda$ suppressed,
are
\[
                \beta,\qquad
                \beta-\alpha\delta/\gamma .
\]
They differ, contrary to the graph equation.

For $p=2$ the only hooks in $W$ have indices $H-1,H$
by~\eqref{va:nearLR}.  If $H=1$ and $g\ge1$ the
second map is absent.  Otherwise take the path starting
with $(2,1),O,(3,1)$.  The first three boxes give the
standard simple on those three strands.  In the exterior
model the standard isotypic part has exactly one factor
from $V_3$ in the decomposition $V_N=V_3\oplus Z'$
with $Z'$ constant on these three positions.
But $V_L$ meets $V_3$ trivially since it vanishes at
the first two positions.  Its projection to $Z'$ and
hence every exterior power of this projection is injective.
Thus the first component $\xi$ of the graph must vanish on
the chosen path.  The second then vanishes too.  The path
generates $W$, which proves the assertion.
\end{proof}

When $B\ge3$, every $1\le d\le D-1$ admits an $a$ with
$1\le d-a\le B+C-3$, so these sums are excluded.
When $B=2$ and $2\le d\le D-2$, either $A\ge3$ and one
can take $1\le a\le A-2$, $1\le d-a\le C-1$, or one
can use the other end.  If $A=C=2$ this range is empty.
We give the separate arguments for the two lowest sums.
Local transposition will handle the two highest sums.

\subsection{The first two sums}

For $d=0$ the only possibilities are $H=1,2$, by
\eqref{va:nearLR}.  At $d=1$ and $B=2$ they are $H=1,2,3$.
Consider $d=H-2$ first, with $a=0$.  Only the raising map
to $U_{H-1}$ is available.  If $B\ge3$ and $d=0$,
the preceding prefix argument still applies.  In fact
contraction is nonzero on each of the two distinct
last-$L$ types $V_L$ and $Kw$, by $\delta,\beta\ne0$.
If $B=2$, take a path beginning with
\[
                  (2,1),O,(3,1),\ldots,(H+1,1).
\]
If the row of length $A$ is absent the vertex is already
zero.  Otherwise the indicated initial shape on $H+1$
strands is $(2,1^{H-1})$.  The image of the path under a
nonzero intertwiner to $U_{H-1}$ is nonzero by cyclicity.
It belongs to $\bigwedge^{H-1}V_{H+1}$ by this shape, and
the first two positions are trivial.  Consequently it is
a nonzero multiple of the wedge of $\omega_{2,H-1}$ and
a basis of $V_{H-1}$ on positions $3,\ldots,H+1$.
Contraction with $\omega_{2,C}$ is nonzero since the
projection of $\omega_{2,H-1}$ to this normal is nonzero,
as seen on the first two positions.  This contradicts
vanishing on the nonhook prefix.

\begin{lemma}\leavevmode\label{va:nearone}
For $B=2$, $H=2$ and $d=1$ there is no nonzero common
vector satisfying~\eqref{va:nearvertex} on both sides.
\end{lemma}
\begin{proof}
Write $[j]=(1-y^j)/(1-y)$ for integers $j$.
Here $\nu=(A+C-1,2,1)$.  Identify the multiplicity
for the triple $(0,1,0)$ with the subspace $M$ of
$S^\nu$ on which the outside blocks are trivial and
the middle block is sign.  Equation~\eqref{va:nearLR}
gives $\dim M=2$.  The intermediate hooks on $A+2$
have indices one and two, each once.  Denote the former
line in $M$ by $E_L$.  Use $E_R$ for its counterpart
on $C+2$.  Orthogonal projections throughout the proof
refer to contravariant forms, with no positivity assumption.
All the simple path projections and the block projections
used here are self-adjoint.  In particular the path lines
form an orthogonal decomposition into nondegenerate lines,
so the form is symmetric.

Let $z\in M$ be the value of the common functional on
this triple.  It is nonzero if any triple of sum one
occurs.  We first explain how to obtain its other two
values.  In the permutation module $P$ on $A+2$ letters
put $\epsilon_B=u_{A+1}+u_{A+2}$.  The exterior square
of $P$, with the same action convention as for the
reflection module, is the sum of the two hooks of
indices one and two.  The vector $\epsilon_B$ has
nonzero components on the constant line of $P$ and
the normal of $A,B$.  Hence the two terms in the
left expression~\eqref{va:nearvertex} can be written
together as
\[
           x\longmapsto J(\epsilon_B\wedge x),
       \qquad x\in V_A\oplus V_B ,
\]
for a single intertwiner $J$ from $\bigwedge^2 P$ into
the $C$-trivial part of $S^\nu$, up to separate nonzero
scalars on the two inputs.  This uses the common ratio
in Lemma~\ref{va:coherent}.  At $V_B$ the argument of
$J$ spans $K(u_{A+1}\wedge u_{A+2})$.
Applying $T_A$ and projecting to the $A$-standard,
$B$-trivial part gives a nonzero vector in
$\epsilon_B\wedge V_A$, since $T_A$ sends this wedge
of basis vectors to $u_A\wedge u_{A+2}$.
Thus the projection of $T_A z$ to this part is a value
of the common vector at $(1,0,0)$ up to a scalar.
Its projection to the nonhook $(C,2)$ on $B+C$ is zero.
The same statement holds for $T_{A+2}z$ and $(A,2)$.
Indeed the action on the middle wedge now gives
$(y-1)u_{A+1}\wedge u_{A+2}+y u_{A+1}\wedge u_{A+3}$,
whose second term has nonzero projection to the required
middle-trivial, $C$-standard part.

To evaluate these two conditions, let $p_M$ be projection
onto $M$.  On $B+C$ take the shape $\theta=(C,2)$ with
the two blocks trivial, and on the remaining $A$ positions
take the last $A-1$ positions in the branching order
trivial.  Here branching starts at the right end, first
taking $C$, then the two middle strands and finally $A$.
The remaining skew diagram $\nu/\theta$ is a row of
length $A-1$ and a singleton $T=(3,1)$.  The indicated
space has two lines, $r_0$ and $r_1$, of trivial and
standard $A$-type respectively.  We use the same
notation for nonzero vectors on these lines.  Put
\[
        e_L=p_M T_A r_0,\qquad u_L=p_M T_A r_1 .
\]
The condition just obtained says $z\perp u_L$.
Also $e_L\in E_L$.  Indeed on $A+2$ a pair of rows
and a row paired with the sign of the two middle
positions have only the hook of index one in common,
by Pieri.  Reflecting all the choices gives $e_R\in E_R$
and $u_R$ with $z\perp u_R$.  We prove that $u_L,u_R$
are independent.

We include the path coefficients needed in this calculation.
For a nonisotropic vector and an orthogonal path projection
the term \emph{weight} will mean the squared norm of the
projected vector divided by the squared norm of the vector.
It is an algebraic scalar.  For two successive boxes with
content difference $j$ (second minus first), the diagonal
entry of the generator is
\[
        \frac{y-1}{1-y^{-j}} .
\]
Indeed $J_{i+1}=y^{-1}T_iJ_iT_i$ as in
Lemma~\ref{va:two}, and using $T_i^{-1}=y^{-1}(T_i+1-y)$
gives this entry on the path.  For a standard interchange
the squared norm multiplier of its off-diagonal component
is therefore
\[
       \Gamma_j=\frac{y[j-1][j+1]}{[j]^2}
\]
by the quadratic relation and self-adjointness.
In particular $\Gamma_{-j}=\Gamma_j$.

For disjoint horizontal runs of lengths $l_i$ and
initial contents $t_i$, with every interleaving allowed,
the weight on the trivial line of having the first box
from run $i$ is
\begin{equation}\label{va:nearPieri}
 \frac{[l_i]}{[\sum_j l_j]}
     \prod_{j\ne i}\frac{[t_j+l_j-t_i]}{[t_j-t_i]} .
\end{equation}
Here only configurations with separated content intervals
are used.  For completeness, the displayed numbers sum
to one.  Set $x_i=y^{t_i}$ and expand
$\prod_j (X-y^{l_j}x_j)/(X-x_j)$ in simple fractions
at $x_i$, evaluating at $X=0$.  Apply the formula
successively to the remaining runs.  The resulting
products for two paths differing by a standard interchange
of content difference $j$ have ratio
$[j+1]/(y[j-1])$ in the order original to interchanged.
This is exactly the ratio from the two diagonal entries
of the trivial projector $(T_i+1)/(y+1)$ on the two
paths.  The trivial line is unique by Pieri, all its
coordinates are nonzero, and the path graph is connected.
The product rule thus gives its actual weights.

In $\nu/\theta$ the first row extension has initial
content $C$ and $T$ has content $-2$.  The two weights
of $r_0$, according as a row box or $T$ comes first, are
\begin{equation}\label{va:nearweights}
     p_A=\frac{y[A-1][C+1]}{[A][C+2]},\qquad
     1-p_A=\frac{[A+C+1]}{[A][C+2]}.
\end{equation}
Up to that point the two middle steps added $(2,1),O$
to the row of length $C$.  The action of $T_A$ interchanges
$O$ and the first box of $\nu/\theta$.  Its diagonal
component is killed by $p_M$ since the middle strands
were trivial.  The two interchange components lead to
the right hooks of indices one and two, respectively.
Their squared norm multipliers, including the projections
back to $M$, are as follows.
\[
\begin{array}{c|c|c|c}
 \text{first box}&\text{interchange}
       &\text{middle sign}&\text{outside row on }A\\ \hline
 \text{row}&\Gamma_C&
       \dfrac{y[C]}{[2][C+1]}&
       \dfrac{y[A+C-1]}{[A][2][C+1]}\\[5pt]
 T&\Gamma_2&1&\dfrac{[A+C-1]}{[A][C]}
\end{array}
\]
For the middle sign use $(y-T_i)/(y+1)$ on the two
steps with difference $C+1$ in the first case.  In
the second case the steps are in one column.
For the outside row the first box after the interchange
is $O$ of content zero.  In the first case the other
runs have lengths $A-2,1$ and initial contents $C+1,-2$.
In the second case there is just one other run of length
$A-1$ starting at $C$.  Thus the last column follows
from~\eqref{va:nearPieri}, omitting an empty run.
The actions on these two sets of positions commute.
The path spaces with the prescribed first box and the
remaining $A-1$ positions trivial have multiplicity one,
so these multipliers apply to their whole lines.

All entries are nonzero.  The ratio of the squared norms
of the components of $e_L$ on $E_R$ and $E_R^\perp$ in
$M$ is, by multiplying the rows by the two weights
in~\eqref{va:nearweights},
\[
          \frac{y^3[A-1][C-1]}{[A+C+1][3]} .
\]
Thus $e_L$ spans $E_L$ and its weight on $E_R$ is
\begin{equation}\label{va:nearoverlap}
       \sigma=\frac{y^3[A-1][C-1]}{[A+2][C+2]},
\end{equation}
using $[3][A+C+1]+y^3[A-1][C-1]=[A+2][C+2]$.
In particular $e_L,e_R$ are independent and
$\sigma\ne0,1$.

Let $\pi_L,\pi_R$ denote the respective line projections
in $M$.  By orthogonality of $r_0,r_1$, if the first
components of the two vectors in the row-first and
$T$-first decomposition are matched, the second
components differ by the factor $-p_A/(1-p_A)$.
The two channels just computed preserve these ratios.
Consequently
\[
 K u_L=K(\pi_R e_L-p_A e_L),\qquad
 K u_R=K(\pi_L e_R-p_C e_R),
\]
where $p_C$ interchanges $A,C$ in~\eqref{va:nearweights}.
The product of the coefficients of $\pi_R e_L$ on $e_R$
and $\pi_L e_R$ on $e_L$ is $\sigma$ by self-adjointness.
Dependence would therefore require $\sigma=p_Ap_C$.
After cancellation this would give
$y[A][C]=[A+1][C+1]$, contrary to
$[A+1][C+1]-y[A][C]=[A+C+1]\ne0$.
This proves the lemma.
\end{proof}

\subsection{Counting the losses}

\begin{proof}[Proof of Theorem~\ref{va:nearthm}]
By the preceding tests the largest sum of a nonzero common
functional has been excluded for $H\ge2$.  Indeed the top
sum $D$, and also $D-1$ for $B=2$, use the same tests after
local transposition with $X-1\ge2$.  These arguments use
only the form~\eqref{va:nearvertex}, with both terms allowed
regardless of the available axes.  They also exclude all
sums above zero for $H=1$, except possibly sum one when
$B=2$.  Thus only $H=1$ remains.

Use $L_{fc}$ and $R_{ag}$ for the target multiplicities
with the indicated hook indices, specifying the columns
when necessary.  We first discuss sum zero.  At a point
of $I_e$ the triple $(0,0,0)$ has dimension three by
\eqref{va:nearLR}.  Its two ordinary targets are
$L_{00},R_{00}$, one line each.  A left axis $L_{10}$
is present if $r=1$, a right axis $R_{01}$ if $s=1$.
The ordinary lines are independent, and either one
axis together with them still gives independent forms.
Indeed the left forms are distinct branching coordinates.
In their common kernel the branch through $(A+B-2,2)$
has nonzero ordinary right projection.  Take the path
starting at the row of length $A$ with $(2,1),O$ first,
then extend the first row.  The remaining diagram after
the initial $A$ positions is a horizontal strip, so the
right trivial line is nonzero on this path by the Pieri
line argument of Section~\ref{va:broad}.  Projecting
to the three trivial factors preserves this nonzero
projection and the left intermediate shape.  The
opposite assertion follows on interchanging the ends.
Thus if all interior coefficients of positive index
sum have vanished, the loss is precisely one at
$r=s=1$, giving $e=2$.

Take now $B=2$.  All interior coefficients of sum two
vanish since their ordinary branches are detected at
that sum.  In particular these include $R_{11}$ and
$L_{11}$.  At sum one the triple $(0,1,0)$ has dimension
one and equates nonzero multiples of the interior
coefficients $L_{10},R_{01}$.  Neither raising target
at this triple is present, by~\eqref{va:nearLR}.

At $(1,0,0)$ the left expression uses only $L_{10}$.
On the right one has $R_{10}$ if $A\ge3$ and $R_{11}$
on the axis if $s=1$.  For $A\ge3$ the forms $L_{10}$
and $R_{10}$ are independent.  Indeed the path starting
at $\tau_A(1)$ and adding $O$ first passes through a
nonhook on $A+2$, and projects nontrivially to the right
row by the horizontal strip rule.  As above one can
project it to the prescribed block factors.
The triple has dimension two in this case and the two
right branches are distinct coordinates.  If $A=2$
the triple has dimension one and the right raising branch
alone is nonzero.  It follows that a nonzero $L_{10}$
requires $s=1$, and then the available right coefficients
are uniquely determined by it.  The triple $(0,0,1)$
similarly requires $r=1$ for a nonzero $R_{01}$.
Thus there is at most one additional parameter, at
$(r,s)=(1,1)$ and $e=3$, and its sum-one equations
are solvable.

For this parameter the sum-zero equations at $e=3$
can occur only at $(1,2),(2,1)$ when available.
At each point the already determined interior
coefficients may contribute fixed terms.  There are
three further independent forms there, the two
ordinary lines and the single available axis, by
the sum-zero calculation.  Their coefficients are
free at that point alone.  Hence there is a unique
solution for any fixed terms, including any contributions
from drops at the other site.  This proves that the
additional parameter contributes exactly one loss.

There is no no-cut term for $\nu$.  The dimension of
the kernel at two cuts is therefore the stated formula.
By Lemma~\ref{va:face}, the terminal theorem and the
weighted Euler character determine the remaining entries.
All arguments use only semisimplicity and nonvanishing
of the indicated quantum integers at the two parameters
and at the generic point.
\end{proof}

\begin{example}\label{va:nearsix}
Power the second and fourth generators on six strands, both
to exponent two.  Then $A=B=C=2$ and only $(r,s)=(1,1)$
occurs at two cuts.  Formula~\eqref{va:nearLR} and the
separate rank table give
\[
\begin{array}{c|c|c|c|c|c}
 \nu&e&S&L_0=R_0&\text{joint rank}&\text{defect two}\\ \hline
 (4,2)&2,3&3&2&3&0\\
 (4,2)&4&3&1&2&1\\
 (3,2,1)&2,5&2&1&2&0\\
 (3,2,1)&3,4&6&3&6&0
\end{array}
\]
Each entry applies separately to every listed degree.
For $(4,2)$ the two losses occur at consecutive degrees.
For $(3,2,1)$ the map at $e=3$ is an isomorphism,
using the independence in Lemma~\ref{va:nearone}.
\end{example}

\section{Two adjacent powered positions}\label{adj:section}

Let $B=1$ in the notation for the three blocks, and let
$A,C,k,l\ge2$. We treat the nonhook labels. The one-cut
terms are induced from two hooks. If $\nu_3\ge3$, the square
with northwest box $(2,2)$ survives removal of any hook,
so both one-cut terms vanish by the strip argument in
Section~\ref{va:broad}. Only defect two is possible.
We may therefore take $\nu_3\le2$, setting an absent part
equal to zero. When using transposition we also replace $e$
by $L-e$ and reverse the word, by
Theorem~\ref{half:reciprocity}.

\subsection{Adjacent powers with two long rows and two long columns}
\label{adj:subsection}

Consider a Coxeter word in any order, with powers $k,l\ge2$
at two adjacent vertices of the Dynkin diagram.  Use the notation
of Section~\ref{va:twohooks}, so that the three block sizes are
$A,1,C$.  The parameter $y=t^{-1}$ can have either sign.

\begin{proposition}\leavevmode\label{adj:both}
For every transposed label
\[
          \nu=(x,b,2^z,1^w),\qquad x\ge b\ge3,\quad z\ge1,
\]
only defect two can occur.  The weighted Euler coefficient therefore
gives the normalized multiplicity up to the cochain sign.
\end{proposition}

Here is the branching calculation used in the proof.  Fix the two
outer labels $\tau_A(a),\tau_C(c)$ in a two-cut source and consider
the multiplicity space in $S^\nu$.  Let $N_L$ and $N_R$ be the
subspaces through a nonhook on the first $A+1$ and the last $C+1$
strands, respectively.  For $N_L$ this means the intermediate shape
\[
               \rho_a=(A-a,2,1^{a-1}).
\]
An invalid shape gives the zero space.  Denote the two right hook
spaces by $U_R,W_R$, through $\tau_{C+1}(c)$ and
$\tau_{C+1}(c+1)$, respectively.

\begin{lemma}\leavevmode\label{adj:projection}
Under the hypotheses of Proposition~\ref{adj:both}, the projection
of $N_L$ along $N_R$ to $U_R\oplus W_R$ is an isomorphism.
\end{lemma}
\begin{proof}
The singleton between the blocks has the two Murphy operators
\[
 J_L=y^{-A}T_A\cdots T_1 T_1\cdots T_A,\qquad
 J_R=y^{-C}T_{A+1}\cdots T_{n-1}T_{n-1}\cdots T_{A+1}.
\]
The eigenvalue for adjoining $(2,2)$ is one in either direction by
Lemma~\ref{va:two}, using reversal of the numbering for the second
operator.  The product $J_RJ_L$ is conjugate to the last Murphy
operator $J_n$.  Indeed conjugate $J_n$ by $T_{A+1}\cdots T_{n-1}$.
The eigenvalues of $J_n$ on $S^\nu$ are $y$ to the contents of
the removable boxes, none of which has content zero.  Since $y$
has infinite order this proves $N_L\cap N_R=0$.

We verify equality of dimensions by two applications of Pieri.
For a skew shape $\sigma$ of size $d>0$ set
\[
     R_\sigma(u)=
       \sum_{i=0}^{d-1}
       \langle s_\sigma,s_{\tau_d(i)}\rangle u^i.
\]
The polynomial $(1+u)R_\sigma(u)$ counts fillings of $\sigma$
by a horizontal strip followed by a vertical strip, with $u$
counting boxes in the latter.  Indeed the product of a row of
size $d-i$ and a column of size $i$ gives precisely the two
hooks of indices $i$ and $i-1$, discarding invalid indices.
In such a filling every box with a box to its right must be
horizontal and every box with a box above it must be vertical.
These conditions suffice, since they make the horizontal boxes
an initial subdiagram and impose both strip conditions.

Take $\sigma=\nu/\tau_A(a)$, using zero for a missing inclusion.
If $a=0$ or $A-a=1$, a two-by-two square in $\sigma$ rules out
any filling.  In all other cases of inclusion the box $(2,2)$
is present, with a box to its right and one below it.  Thus
$(2,2)$ is horizontal and $(3,2)$ is vertical.  Deleting
$(2,2)$ gives $\sigma'=\nu/\rho_a$.  The box $(3,2)$ can
now be either horizontal or vertical, with all other conditions
unchanged, since $(3,3)$ is absent.  Consequently
\[
               R_{\sigma'}(u)=(1+u^{-1})R_\sigma(u).
\]
Comparing coefficients of $u^c$ gives
$\dim N_L=\dim U_R+\dim W_R$.  This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{adj:both}]
There is no no-cut term.  A right target through
$\tau_A(a),\tau_{C+1}(g)$ can occur only for $1\le g<C$.
Indeed the full row and full column are both excluded by the
forced boxes in the preceding Pieri calculation.  For every
interior coordinate take $c=g$ in the lemma and prescribe the
$U_R$ projection arbitrarily, setting the $W_R$ projection
to zero.  This gives the whole interior target by the ordinary
map, with zero left image.  For the axis $s=0$ take $c=g-1$
at $s=1$ and prescribe the $W_R$ projection.  The component
to $s=0$ is nonzero by Lemma~\ref{va:outerlocal}.  On each
multiplicity space these local maps act by nonzero scalars.
All other possible right contributions are interior and can
already be canceled.  The projection to the whole right target
from the left kernel is therefore surjective.  Interchanging
the two ends shows that the left merge itself is surjective.
Together they give surjectivity at defect one, proving the claim.
\end{proof}

\subsection{A component lowering the other column}
\label{adj:other}

Continue with block sizes $A,1,C$, powers $k,l\ge2$ and columns
$r,s$.  In calculating ranks we may arrange the simple generators
in increasing order, keeping the copies at each vertex together.
Indeed the orientation of an edge of the path records the order
of its two letters.  All orders giving the same orientation differ
by commuting moves, by the adjacent swaps of linear extensions.
Reversing all arrows incident to a source or a sink is a cyclic
shift of a whole group of letters.  These operations connect all
orientations of a tree.  To see this, delete a leaf and use
induction, reversing the leaf edge whenever needed to permit a
move at its neighbour, and finally setting that edge as desired.
Cyclic rotation of the filtered factors is natural at both
parameters since their shifted differential maps have internal
degree zero. Reversing the numbering takes $T_i$ to $T_{n-i}$
by conjugation with the longest Hecke lift. It fixes the simple
labels and exchanges $(A,k,r)$ with $(C,l,s)$.

\begin{lemma}\leavevmode\label{adj:cross}
At adjacent positions, on a branch raising the merged hook index
by one, the component that decreases the \emph{other} column from
two to one is nonzero.  The index of the column at the removed
cut can be any positive index.
\end{lemma}
\begin{proof}
Use increasing order and keep the column of the cut being removed
fixed.  First remove the right cut.  At the left cut the two
successive quotient columns have horizontal map given by the
polynomial $\beta=x_A-x_{A+1}$.  Rotate the open letters on the
first block to the end.  The polynomial acts immediately before
the tested letter $s_{A+1}$.  For removal of the left cut use
$\beta=x_{A+1}-x_{A+2}$, acting immediately after $s_A$ instead.
In both cases call the tested root $\alpha$ and let $b$ be the
remaining open word with the two cuts omitted.  Its permutation
$w$ fixes the singleton $A+1$ and preserves the two outer blocks.
Place the shift of the quotient column first, using the tensor
sign when it passes the tested letter.  Thus the horizontal
map is multiplication by $\beta$ with a common sign on all
terms of the column.

Use the complexes and sliding homotopies preceding
Lemma~\ref{va:factor}, now with $x=(1-tw^{-1})^{-1}\beta$.
On the unit factor the boundary of the homotopy is multiplication
by $\beta$.  On the $B$ factor it is
\[
 R_x-tL_{w^{-1}x}
   =L_\beta-\langle x,\alpha\rangle D
   =R_\beta-t\langle w^{-1}x,\alpha\rangle D .
\]
For the first position of the polynomial the indicated coefficient
of $D$ in the subtraction is $-1/(1-t)$, and for the second it is
$-t/(1-t)$.  This follows by taking the singleton coordinate,
since the other coordinate of $\alpha$ belongs to a block on which
$x$ vanishes.

As in Lemma~\ref{va:everydrop}, use the compatible homotopies
$(H_C,-H_U)$ on the open fibre and $H_U$ on the cut quotient.
They remove the unit maps and leave a nonzero multiple of the
horizontal map $(D,0)$ on the fibre.  The triangular change of
complexes preserves both faces and induces the identity on their
column summands by the antichain argument of
Lemma~\ref{va:face}.  After the common shifts this is the two-column
calculation of the odd drop at the tested site.  Indeed the lower
cut quotient now receives zero horizontal map and may be omitted
when computing the upper quotient's boundary.  The nonvanishing
therefore follows from Lemma~\ref{va:outerlocal}.
\end{proof}

\subsection{Adjacent positions and a second row of length at least three}
\label{adj:rows}

We treat the shapes
\[
             \nu=(x,b,1^w),\qquad x\ge b\ge3,\quad w\ge0 .
\]
Since there is no no-cut term, only the rank of the combined map
from the two-cut term to the two one-cut terms is needed.  Denote
its components by $L,R$, for removal of the left and right cut
respectively, and put
\[
              h=\dim(\operatorname{im} L^*
                       \cap\operatorname{im} R^*).
\]
Thus the rank in question is $\operatorname{rank}L+
\operatorname{rank}R-h$.  The individual ranks are immediate.
For example, writing $[\ ,\ ]_\nu$ for a Littlewood--Richardson
coefficient, the left rank is
\[
 \sum_{0\le f<A,\ 0\le c<C}
 [\tau_{A+1}(f),\tau_C(c)]_\nu
 \bigl(|I_{e-f-c}|+
       {\bf1}_{f>0}{\bf1}_{1\le e-f-c<l}\bigr).
\]
Indeed the ordinary components supply the interior and the drop
from $r=1$ supplies the accessible axis.  An index $f=A$ would
require adding a vertical strip to a hook, impossible with
$b\ge3$.  The right rank has the reflected formula.

Here is the rule for the intersection.  Use pairs
$0\le a<A$, $0\le c<C$, and set
\[
 P=A-a,\quad Q=C-c,\quad m=e-w,\qquad
 B(d)={\bf1}_{b\le d\le x}.
\]
Call the levels $a+c=w+1,w,w-1$ upper, middle and lower,
respectively.  On the three levels define
\[
 d_{a,c}=
 \begin{cases}
 B(P+1)B(Q+1)&\text{upper},\\
 B(P)+B(Q)&\text{middle},\\
 B(P)B(Q)&\text{lower},
 \end{cases}
\]
and take $d_{a,c}=0$ elsewhere.  Let $D_+,D_0,D_-$ be the
respective sums on these levels.  In the following rules a
coordinate consists of $a,c$ and $(r,s)\in I_{e-a-c}$.

\begin{proposition}\leavevmode\label{adj:rowrule}
For $w>0$ and $k,l\ge3$ the intersection dimension is
\[
 \begin{array}{c|cccc}
       m&1&2&3&\text{all other values}\\ \hline
       h&D_-&D_0&D_++{\bf1}_{w=1}D_-&0 .
 \end{array}
\]
For $k=2$ sum over all coordinates, counting $d_{a,c}$ if
$s=1$, and counting $\dim U_R$ if $s\ge2$ and $a=0$,
zero otherwise.  Here $U_R$ is the ordinary right branch at
$(a,c)$, of dimension $[\tau_A(a),\tau_{C+1}(c)]_\nu$.
For $l=2$ interchange the sides.

When $w=0$ one can instead use the following rule for all powers.
Count an upper coordinate with multiplicity $d_{a,c}$ if
$(a=0,\ r=1)$ or $(c=0,\ s=1)$.  At the middle pair $(0,0)$
count each coordinate with multiplicity
$B(A){\bf1}_{r=1}+B(C){\bf1}_{s=1}$.
These are all the contributions.
\end{proposition}

We prove the rule on the actual multiplicity spaces.
Write
\[
 E_{a,c}=\operatorname{Hom}_{H_A\otimes H_C}
    \bigl(\tau_A(a)\boxtimes\tau_C(c),S^\nu\bigr),
\]
using a label also for its module.  The notation for the
branching summands is
\[
 E_{a,c}=U_L\oplus W_L\oplus N_L
        =U_R\oplus W_R\oplus N_R.
\]
The first decomposition adjoins the singleton to the left hook
to give index $a$, index $a+1$, or the nonhook
$(A-a,2,1^{a-1})$.  The other decomposition interchanges the
sides.  Invalid labels give zero.  Write
\[
       D_{a,c}=(U_L\oplus W_L)\cap(U_R\oplus W_R).
\]
We use the same letters for summands and the corresponding
projections when applied to a vector.  Use contravariant forms
as in Section~\ref{va:outer}.  The two decompositions are
orthogonal separately.  By the Murphy product argument in
Lemma~\ref{adj:projection} we have $N_L\cap N_R=0$, since the
box $(2,2)$ is not removable.

\begin{lemma}\leavevmode\label{adj:contraction}
The space $D_{a,c}$ has dimension $d_{a,c}$.  Its projection to
$W_L$ is onto and is an isomorphism for $c>0$.  For $c=0$ the
kernel is $U_L$.  The analogous assertions hold on the right.

There is also a compatibility across consecutive indices.
Identify $U_L$ at $(a,c)$ with $W_L$ at $(a-1,c)$ by their
common intermediate hook, using any fixed nonzero branching
embeddings.  If $a>0$ and $v\in D_{a,c}$, the transported
$U_L(v)$, taken purely in this $W_L$ summand, belongs to
$D_{a-1,c}$.  The same holds on the right.
\end{lemma}
\begin{proof}
Suppose first $c>0$.  Read the strands from the right and use
the skew multiplicity module of shape
$\sigma=\nu/\tau_C(c)$ on the remaining $A+1$ strands, starting
with the singleton.  In the standard tableau decomposition,
$N_R$ selects a first box $O=(2,2)$.  The hook polynomial in
Lemma~\ref{adj:projection} gives
\[
                        \dim N_R=\dim U_L .
\]
Indeed $O$ is forced horizontal by the box to its right, and
there is no box below it.  Deleting $O$ does not change any
other condition on the fillings.  If $Q=1$, the skew shape
contains a square, and both sides are zero.  Missing inclusions
are interpreted in the same way.

We prove that $U_L\to N_R$ by projection is an isomorphism and
also prove the compatibility.  It suffices to consider
$b-1\le Q\le x$, $c\le w+1$, since otherwise there is a
square or a missing inclusion and both left hook spaces vanish.
Let $M$ be the skew module.  Choose a standard tableau vector
$z$ starting with $O,(2,3)$ whenever possible.  It generates
$M$, and generates the submodule with first box $O$ under the
algebra on the remaining strands.  Indeed the tableaux are
connected by swaps of consecutive incomparable boxes, and the
corresponding two-path matrix has both off-diagonal entries
nonzero by the argument in Lemma~\ref{va:two}.

Use the exterior model on these $A+1$ strands, with orthogonal
coordinate vectors of squared lengths $y^{A+1-j}$ in position
$j$.  This form makes the generators self-adjoint.  Put
$\alpha_i=u_i-yu_{i+1}$, and let $\omega$ be a nonzero vector
normal to $V_A$ in $V_{A+1}$, with the singleton first.
For every hook map
$F:M\to\bigwedge^j V_{A+1}$ there is a fixed vector $\beta$
independent of $F,j$, such that
\[
            \iota_\beta F(z)=0,\qquad
            (\beta,\omega)\ne0 ,
\]
where $\iota_\beta$ denotes contraction using the form.
In the indicated order of the first two boxes use
$\beta=\alpha_1$, since $T_1 z=yz$ and the $y$-eigenspace
is the exterior power of $\alpha_1^\perp$.

The only exception to this order is $b=3,Q=2$.  Use instead
$O,(1,3),(2,3)$ as the first three boxes.  The two orders of
the first two boxes span the standard simple of $H_3$, and
$T_2 z=-z$.  Indeed the $T_2$ eigenvalues in these two orders
are $-1,y$, and $T_1$ mixes the two lines.  On decomposing
$V_{A+1}=V_3\oplus V_3^\perp$, the standard part of the
exterior power uses exactly one factor of $V_3$.  Therefore
$F(z)$ belongs to
$\alpha_2\wedge\bigwedge^{j-1}V_3^\perp$ (zero if $j=0$).
Use for $\beta$ the orthogonal projection of $\alpha_1$
to the complement of $\alpha_2$ in $V_3$.  In both cases
$(\beta,\omega)=(\alpha_1,\omega)\ne0$, since $\omega$ has
different constants on the two blocks.

Write $F(z)=p+\omega\wedge q$ with $p,q$ in the exterior
algebra of $V_A$.  We have
\[
                   q=-(\beta,\omega)^{-1}\iota_\beta p .
\]
By taking adjoints, the two evaluations on the first-box
submodule are the projections to $N_R$ of the two branches
of the hook of index $j$, up to the nonzero normalizations
of their embeddings.  More explicitly, restriction of $F$ to
that submodule followed by projection off the normal gives the
ordinary branch, and taking the coefficient of $\omega$ gives
the raising branch.  If the ordinary projection vanishes, then
$p=0$, hence $F(z)=0$ and $F=0$.  This proves the isomorphism
by equality of dimensions.

For $v\in D_{a,c}$ take the two maps $F,G$ of indices $a,a+1$
corresponding by adjunction to $U_L(v),W_L(v)$.  The equation
$N_R(v)=0$ says that $p_F$ is a nonzero scalar multiple of
$q_G$, with the equality interpreted also when both vanish.
Thus $q_F=0$ by $\iota_\beta^2=0$.  As $z$ generates the
first-box submodule, this gives the required vanishing of the
$N_R$ projection on the transported branch.  The claim is
automatic for $c=0$, since $N_R=0$.  The projection statements
follow as well, by solving $N_R(v)=0$ for $U_L(v)$ at $c>0$.

For the dimensions let $t_0=w+1-c$.  In the range just used
the skew shape consists of a top row of length $x-Q$, a
second row of length $b-1$, and a column of length $t_0$
below them.  The rows overlap in one column precisely when
$Q=b-1$.  Put $\delta={\bf1}_{Q=b-1}$ and
$\lambda={\bf1}_{Q<x}$.  The strip rule gives
\[
 R_\sigma(u)=
 u^{\max(0,t_0-1)+\delta}
 (1+u)^{{\bf1}_{t_0>0}+\lambda-\delta}.
\]
Indeed the last box of each nonempty row is free except for
the forced vertical box at an overlap.  The tail, when present,
has just its first box free.  For $c>0$ take the coefficient
of $u^{a+1}$ to obtain $\dim W_L=d_{a,c}$.  For $a>0,c=0$
interchange the sides.  At $(0,0)$ the whole space is allowed.
Here $\dim U_L={\bf1}_{w=0}B(C)$, and $\dim W_L$ follows by
adding a horizontal strip to $(A,1)$.  It is $B(A)$ for
$w=0$, $B(A)B(C)$ for $w=1$, and zero otherwise.
This gives the stated dimensions.
\end{proof}

For $a>0$ denote transport of the ordinary left projection to
the raising branch at $(a-1,c)$ by $\partial_L$.  Define
$\partial_R$ similarly for $c>0$.  These symbols refer to
branching maps, with no differential signs.  Fix the embedding
of each hook in the restriction of the larger one independently
of the label of the opposite block.  In the notation of
Lemma~\ref{adj:contraction}, $\partial_L^2=\partial_R^2=0$
whenever defined.

\begin{lemma}\leavevmode\label{adj:mixed}
For $a+c=w+1$ with $a,c>0$ the maps to $D_{a-1,c-1}$ satisfy
\[
                      \partial_L\partial_R
                        =\partial_R\partial_L
                  \quad\text{on }D_{a,c}.
\]
\end{lemma}
\begin{proof}
We may suppose $d_{a,c}=1$.  Then $P,Q\ge b-1$ and the
lower space $E_{a-1,c-1}$ is a line consisting entirely of
the raising branch on each side, by the strip calculation.
Work in the larger multiplicity space
\[
 \mathcal E=\operatorname{Hom}_{H_{A-1}\otimes H_{C-1}}
    \bigl(\tau_{A-1}(a-1)\boxtimes\tau_{C-1}(c-1),S^\nu\bigr).
\]
Embed the four spaces with indices in
$\{a-1,a\}\times\{c-1,c\}$ into $\mathcal E$ by restriction.
On each side use the same branching embeddings throughout,
adding a horizontal box for the smaller index, a vertical
box for the larger.  The two operators $X=T_A$, $Y=T_{A+1}$
act on $\mathcal E$.  Let
\[
        S=1+X+Y+XY+YX+XYX
          =(X+1)(Y+1)(X+1)-y(X+1).
\]
It projects up to a nonzero scalar onto the trivial type of
the three central strands.

On a vector $v\in D_{a,j}$, $j=c,c-1$, the summand $W_L(v)$
uses two vertical boxes and is killed by $X+1$.  The ordinary
summand and its transport are the two paths to the same hook
of index $a$ on $A+1$ strands.  Projection with $X+1$ identifies
the two path vectors up to a nonzero factor, by the two-path
argument.  Thus
\[
                   Sv=p_A S\partial_L v
\]
with the same nonzero $p_A$ for both $j$.  Indeed the path
matrix acts on the hook alone.  There is the corresponding
identity with $p_C$ for $\partial_R$.  Lemma~\ref{adj:contraction}
allows us to use the identities successively in either order.
Both compositions, after applying $S$, give $(p_Ap_C)^{-1}Sv$.

We verify that $S$ does not kill the lower line.  Let $\xi$
span it.  Both $(X+1)\xi$ and $(Y+1)\xi$ are two-path
expansions with nonzero coefficients.  Write
\[
  (X+1)\xi=h\xi+h'\xi_L,\qquad
  (Y+1)\xi=j\xi+j'\xi_R ,
\]
where $\xi_L$ is in $U_L$ at $(a,c-1)$ and $\xi_R$ is in
$U_R$ at $(a-1,c)$.  The coefficients on $\xi$ are nonzero
as well, since each two-path projection has rank one and
both off-diagonal entries are nonzero.

If $a\ge2$, project $S\xi$ onto the type
$(P+1,2,1^{a-2})$ on $A+1$ strands.  In the product expression
for $S$ the only contribution is
\[
                  h j' (X+1)N_L(\xi_R).
\]
In fact $Y$ preserves the $A$-strand type, and the hook of
index $a$ on $A$ strands cannot occur in this nonhook.
Also $\xi$ branches through a hook on $A+1$ strands.  The
projection $N_L(\xi_R)$ is nonzero by the reflected isomorphism
$U_R\to N_L$ in Lemma~\ref{adj:contraction}.  Its last two
boxes are $(1,P+1)$ and $(2,2)$, so $X+1$ does not kill it.
The case $c\ge2$ follows by reflection.

Suppose $a=c=1$.  If $Q\ge b$, use the same argument projecting
onto the trivial type of $A+1$ strands.  The projection of
$\xi_R$ to that type is nonzero.  In fact the skew module
for $\nu/\tau_C(1)$ has disjoint rows and a single tail box.
Its trivial constituent has multiplicity one, and a nonzero
map to the trivial module cannot vanish on a generating
tableau starting with the first box of the top row.  Such a
tableau exists since $Q\le x-1$, and its first box selects
the ordinary right branch.  On the trivial type $X+1$
acts by $y+1$.  The case $P\ge b$ is symmetric.

It remains that $P=Q=b-1$, so $A=C=x=b$ and $\nu=(b,b,1)$.
There is a nonzero trivial vector for the central three strands
in $\mathcal E$.  Indeed the product of the two rows of length
$b-1$ contains $(b,b-2)$, and the remaining three boxes form
a horizontal strip.  If $S\xi=0$, self-adjointness of $S$
forces every such vector to have zero projection to the lower
line.  The only possible outer indices are now zero and one.
The spaces at $(1,0)$ and $(0,1)$ are the single ordinary
branches paired with the lower line by $X$ and $Y$, respectively,
by Pieri.  Their components must vanish by the two-path matrices.
At $(1,1)$ the ordinary components must likewise vanish, and
the raising components are excluded by the two vertical boxes.
This leaves only $N_L\cap N_R=0$, a contradiction.  This finishes
the nonvanishing and the proof of the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{adj:rowrule}]
We describe the intersection by its vectors $v_{a,c;r,s}$
in the spaces $E_{a,c}$.  These are the multiplicity spaces
for the dual maps.  More explicitly, dualizing a parabolic
multiplicity $\operatorname{Hom}_H(M,S^\nu)$ by the trace
pairing gives $\operatorname{Hom}_H(S^\nu,M)$.  Taking
adjoints for the contravariant forms gives the embeddings
into $S^\nu$ used here.  Use tensor product forms on separate
blocks, so all scalar normalizations in a branching step
are local to the merged block.  Each entry of an intersection
vector lies in $D_{a,c}$.
Its ordinary left projection is freely specified by the
left interior target, since the ordinary coefficient is
nonzero.  Its raising projection is arbitrary for $r=1$,
using the axis, and for $r\ge2$ it must be
\begin{equation}\label{adj:array}
 W_L(v_{a,c;r,s})=
   \gamma_L\partial_L v_{a+1,c;r-1,s}
   +\eta_L\partial_L v_{a+1,c;r,s-1}.
\end{equation}
Omit terms outside the ranges.  There is the reflected
condition on $W_R$ for $s\ge2$, with own drop first.
All coefficients here may depend on the indices.  The
$\gamma$ coefficients are nonzero by Lemma~\ref{va:everydrop},
and the $\eta$ coefficients are nonzero for a decrease of
the other index from two to one by Lemma~\ref{adj:cross}.
There is no condition on the remaining axis projections.
Indeed a term coming from an interior target to $r=1$ can
always be compensated by the independent axis variable.
These equations are sufficient as well, since they reconstruct
the dual preimages one ordinary projection and one axis
projection at a time.  Full-column intermediate hooks are
absent as observed above.

For the use of Lemma~\ref{adj:mixed} we specify the relative
scalars.  At a decrease $r=2$ to $1$, the ratio $\gamma_L$
of raising to ordinary coefficients with the same target
depends only on the left data, including the left hook indices.
The analogous statement holds for $\gamma_R$ at $s=2$.
To see this, take the increasing word and freeze the other
column by taking associated graded.  With the other cut still
present the complex is a tensor product of the complexes on
the two sides.  Choose the column identifications by this
tensor product in the order of the word.  The left component
acts on the first factor alone.  For the right component both
terms of the ratio have the same first factor, with the same
cochain degree, so its tensor sign cancels.  Fixed branching
embeddings are used on each side.  Consequently the product
of the two own-drop ratios from $(1,1)$ to $(2,2)$ in the
dual equations is identical in the two orders.

If $k=2$, only the right equations are imposed.  In increasing
order of $s$, the prescribed projection is always attainable
by Lemma~\ref{adj:contraction}.  This gives the stated count,
and likewise for $l=2$.  For $w=0$, at the two possible upper
pairs the raising projection on one side is an isomorphism
and the other is zero, giving precisely the stated upper
coordinates.  At $(0,0)$ the map to $W_L\oplus W_R$ is an
isomorphism.  Indeed its kernel would be trivial on both
overlapping parabolics and hence on all strands, and equality
of dimensions follows from Pieri, with $\dim W_L=B(A)$ and
$\dim W_R=B(C)$.  Thus every prescribed pair of projections
is attainable, including all contributions from upper
coordinates, and the unused projections give the formula.

Assume henceforth $w>0$ and $k,l\ge3$.  At a lower pair
both raising projections are isomorphisms onto the whole
space, with both ordinary projections zero.  For $m=1$
the only entries are lower ones at $(1,1)$.  For $m=2$
all middle entries at $(1,1)$ are free, and each lower entry
has just one prescribed projection.  For $m<1$ there are no
entries.

For $m=3$ the upper entries are free at $(1,1)$.  At $(2,1)$
only $W_L$ is prescribed, and at $(1,2)$ only $W_R$ is
prescribed.  Take the particular solutions of these equations
purely on their raising branches, which is possible by
Lemma~\ref{adj:contraction}.  The only joint equation remaining
is at $(2,2)$ on the lower level.  On the particular solutions
the two cross terms are zero, and the two own-drop terms
coincide by Lemma~\ref{adj:mixed} and the equality of the
products of ratios.  All other lower coordinates have only
one prescribed projection.

The possible extra middle vectors are $U_L$ at $(w,0;2,1)$
and $U_R$ at $(0,w;1,2)$.  Each maps by a nonzero cross
coefficient to its corresponding lower line at $(2,2)$,
with outer indices $(w-1,0)$ and $(0,w-1)$ respectively.
The indicated ordinary space and lower line are identified by
branching, so they are present or absent together.  If $w>1$
the two constraints are independent.  If $w=1$ the two lines
coincide and give one equation on two scalars whenever present.
This leaves exactly $\mathbf{1}_{w=1}D_-$ extra dimensions.

Finally take $m\ge4$.  Upper entries have no inputs.  By
Lemma~\ref{adj:contraction} the only possible ones are
$(0,w+1;1,m-2)$ and its reflection.  The first lies entirely
on the ordinary right branch since the right raising branch
would have too many rows.  At $(0,w;2,m-2)$ the left raising
projection is zero, since every upper input to it has both
outer indices positive.  Hence the middle entry there is
zero, as $w>0$.  Its right equation detects the first upper
entry by the cross drop from two to one.  The coordinate
exists whenever that upper entry exists, since $k\ge3$, and
the other right input is zero.  This kills both upper
possibilities by reflection.

The only remaining possible middle entries are
$(0,w;1,m-1)$ on the ordinary right branch and its reflection.
At $(0,w-1;2,m-1)$ the left equation has zero inputs, since
the reflected middle entry has second column one whereas
$m-2\ge2$.  The right equation again detects the first
possibility by its cross drop, and reflection deals with
the other.  All lower entries now have at least one prescribed
zero projection.  This proves the formula in every case.
\end{proof}

\begin{example}[Two different sources of a relation]\label{ex:adjacent}
On seven strands take $A=C=3$, $k=3$, $l=4$ and
$\nu=(3,3,1)$. Here $w=1$ and the upper level has
just the pair $(1,1)$ of nonzero dimension. The lower
level consists of $(0,0)$. At $e=4$ the intersection
has dimension two by Proposition~\ref{adj:rowrule},
one from each of these levels. The two-cut dimension is
nine, and the separate ranks are six and five. Indeed
for the three possible sums $a+c=0,1,2$ the sums of
source multiplicities are $1,2,3$, with respectively
$2,2,1$ column choices. Thus the two-cut kernel is zero.
On eight strands with $A=3$, $C=4$ and the same powers,
take $\nu=(3,3,2)$. At $e=6$ the two-cut dimension is ten
and the separate ranks are four and two. In this case
Lemma~\ref{adj:projection} gives independent projections.
The four remaining copies are in cochain degree four.
\end{example}

\subsection{Adjacent positions for a hook with one additional box}
\label{adj:nearshort}

Let $A,C\ge2$, with the intervening block a singleton, and
let $\nu=(X,2,1^{H-1})$ with $X\ge2$, $H\ge1$.
Use the multiplicity spaces and the projections $U_L,W_L,N_L$
and their right counterparts from Section~\ref{adj:rows}.
Put
\[
 K_{a,c}=(U_L\oplus W_L)\cap(U_R\oplus W_R),
 \qquad d=a+c,\qquad M=e-H .
\]
In this subsection $[P]$ denotes the indicator of a condition.
The following table also defines the sums in its last column,
taken over $0\le a<A$, $0\le c<C$ at the displayed level.
\begin{equation}\label{adj:nearshortdims}
\begin{array}{c|c|c|c}
 d&\dim K_{a,c}&\dim W_R&\text{sum of }\dim K_{a,c}\\ \hline
 H+1&[a>0][c>0]&0&D_+\\
 H&[a>0]+[c>0]&[a>0]&D\\
 H-1&[a<A-1]+[c<C-1]&[0<a<A-1]+[c<C-1]&D\\
 H-2&[a<A-1][c<C-1]&[a<A-1][c<C-1]&D_-
\end{array}
\end{equation}
All other levels vanish.  The two middle sums agree by
incrementing the indicated nonfull index.

\begin{lemma}\leavevmode\label{adj:nearsurj}
The dimensions are given by~\eqref{adj:nearshortdims}.
Each of the four projections from $K_{a,c}$ to
$U_L,W_L,U_R,W_R$ is onto.
\end{lemma}
\begin{proof}
The two-block formula~\eqref{va:nearLR} gives the column for
$W_R$ by using the indices $a,c+1$ on blocks of size $A,C+1$.
For $U_R$ use $a,c$ instead.  We prove that if $N_L$
is nonzero it is a line projecting nontrivially to each
of $U_R,W_R$.

Indeed $N_L$ requires $0<a<A-1$.  Assume the hook
$\tau_A(a)$ occurs in $\nu$ and start the paths there.
In the skew shape on the remaining $C+1$ strands the box
$O=(2,2)$ is isolated.  There are also a row of length
$u=X-A+a$ and a column of length $v=H-a$ with $u+v=C$.
Let $F$ be the path space with $O$ first.  As a module on
the last $C$ strands it is the induction of a row of size
$u$ and a column of size $v$, by the skew branching rule.
Its hook of index $c$ occurs once if $c=v,v-1$ within
range, and is absent otherwise.  This computes $N_L$,
giving dimension $[0<a<A-1]$ at $d=H,H-1$ and zero
elsewhere.  At either indicated level the nonnegative
lengths $u,v$ are automatic.

Induce $F$ by the singleton into the algebra on $C+1$
strands.  The map to the whole skew module induced by
the inclusion of $F$ is onto by cyclicity of a path.
It is an isomorphism by dimension since $O$ can be inserted
at all $C+1$ positions.  The induction of its hook of
index $c$ contains both hooks of indices $c,c+1$ by
Pieri.  Projection to either simple is nonzero on the
generating copy of the smaller hook, hence is nonzero
on $N_L$ in the indicated multiplicity space.

Inside $U_R\oplus W_R$ we impose orthogonality to $N_L$.
If this is a nontrivial equation its two coefficient
forms are both nonzero by the preceding calculation.
This proves surjectivity to either summand, and
$\dim K_{a,c}=\dim U_R+\dim W_R-\dim N_L$ gives the
table.  The other two projections follow by reflection.
\end{proof}

\begin{proposition}\leavevmode\label{adj:nearshortcount}
Let $h=\dim(\operatorname{im}L^*\cap\operatorname{im}R^*)$.
For $k=2$ one has
\[
 h=D_-[M=0]+D[1\le M\le l]+D_+[M=l+1]+[2\le M<l].
\]
For $l=2$ interchange the powers.  When $H=1$ a formula
valid for any $k,l\ge2$ is
\[
             h=|I_{M-1}|+f_{M-1}+f_M,\qquad
 f_i=[1\le i<k]+[1\le i<l].
\]
\end{proposition}

\begin{proof}
Use the dual equations~\eqref{adj:array} with the following
convention for full columns.  At $c=C-1$ the right raising
branch has intermediate index $C$ and there is no ordinary
source for that intermediate hook.  Its projections can
be prescribed independently at every source coordinate.
Indeed the drop of $s$ is nonzero by Lemma~\ref{va:everydrop},
and the other drop lowers $r$, so the primal map on that
collection is injective by triangularity.  The same convention
applies to $a=A-1$ on the left.

For $k=2$ every left coordinate has $r=1$, so it imposes
no equation.  For $s=1$ the whole $K_{a,c}$ is free.
For $s\ge2$ and $c<C-1$ the projection to $W_R$ is
prescribed by the coordinate $(a,c+1;1,s-1)$, with
no contribution from a drop of $r$.  In increasing order
of $s$ this equation is always solvable by
Lemma~\ref{adj:nearsurj}.  The free dimension at $s\ge2$
is therefore
\[
              \dim K_{a,c}-[c<C-1]\dim W_R.
\]
Its sums at the four levels in decreasing order are
$D_+,D-D_+,1,0$.  At level $H$ the subtracted count
is $D_+$ by incrementing $c$.  At level $H-1$ the free
count is $[a=0]+[c=C-1][0<a<A-1]$.  Exactly the first
term contributes if $H\le C$, and exactly the second
if $H>C$, since $H\le A+C-2$.
At level $H+j$ the column is $s=M-1-j$.
Including the free contributions at $s=1$ and retaining
only $1\le s<l$ gives the first formula.

For $H=1$ the only pair at level two is $(1,1)$ and
both raising spaces vanish, so there is one free parameter
at each point of $I_{M-1}$.  At $(1,0)$ the only
nonzero raising projection is $W_R$, an isomorphism
from the line $K_{1,0}$.  Thus for $s\ge2$ the vector
is determined by the preceding level, while $s=1$ gives
one free parameter when $1\le M-1<k$.  The pair $(0,1)$
gives its reflection.  At $(0,0)$ the map to
$W_L\oplus W_R$ is an isomorphism.  Both dimensions are
two and a vector in its kernel would be trivial on the two
overlapping parabolics and hence trivial on all strands.
Consequently every prescribed pair of projections can be
realized, including any contributions from drops of the
other column.  The projections free at $r=1$ or $s=1$
give $f_M$, proving the second formula.
\end{proof}

\begin{lemma}\leavevmode\label{adj:nearpairs}
At $d=H$ projection identifies $K_{a,c}$ with
$W_L\oplus W_R$.  At $d=H-1$ it identifies $K_{a,c}$
with $U_L\oplus U_R$.
\end{lemma}
\begin{proof}
The dimensions agree by~\eqref{adj:nearshortdims} and
the two-block formula~\eqref{va:nearLR}.
Use the Murphy operators $J_L,J_R$ of
Lemma~\ref{adj:projection}.  Their product $J_RJ_L$
is conjugate to the last Murphy operator, so its
eigenvalues are powers of $y$ with exponents the contents
of removable boxes of $\nu$.  These lie in $[-H,X-1]$.
At $d=H$ a vector in the kernel of the first pair of
projections would be ordinary on both sides.  The two
contents are $A-a,C-c$, of sum $A+C-H=X$.  At $d=H-1$
a vector in the second kernel would be on both raising
branches, with contents $-a-1,-c-1$ of sum $-H-1$.
Neither sum is allowed since $y$ has infinite order.
\end{proof}

\begin{lemma}\leavevmode\label{adj:nearreciprocity}
The intersection dimension $h$ is unchanged by simultaneous
replacement of $H,M$ by
\[
              H'=n-2-H,\qquad M'=k+l-1-M.
\]
\end{lemma}
\begin{proof}
Transpose $\nu$ and replace $e$ by $n-3+k+l-e$.
The two-cut dimension is unchanged.  Indeed one takes
the complementary indices $A-1-a,C-1-c$ and replaces
$(r,s)$ by $(k-r,l-s)$, preserving the multiplicities
by the compatible sign twist.  The separate ranks are
also unchanged.  For the left rank put $m=e-f-c$,
where $f$ is the intermediate hook index on $A+1$.
The contributions per copy for $f=0$, $0<f<A$, $f=A$
are respectively
\[
             |I_m|,\qquad
             |I_m|+[1\le m<l],\qquad
             |I_{m+1}|.
\]
The last case uses the injectivity for a full column,
as in Proposition~\ref{adj:nearshortcount}.
The new indices are $A-f,C-1-c$ and the new sum is
$k+l-1-m$.  Thus the first and last counts interchange
by reflecting both positive columns.  The middle count
uses $0\le r<k$, $1\le s<l$ and is preserved by
$(r,s)\mapsto(k-1-r,l-s)$.  The right rank is treated
by reflection.

Finally the defect-two multiplicity equals the two-cut
dimension minus both separate ranks plus $h$.
It is preserved by Theorem~\ref{half:reciprocity} on
reversing the word, and the order of the powered letters
can be restored by the rotations of Section~\ref{adj:other}.
The assertion follows.
\end{proof}

\begin{proposition}\leavevmode\label{adj:nearlow}
Suppose $k,l\ge3$ and $H,H'\ge2$.  For $M<0$ one has
$h=0$.  For the next three values the count is
\[
\begin{array}{c|ccc}
 M&0&1&2\\ \hline
 h&D_-&D&D+2-D_-
\end{array}
\]
with the reflected counts given by
Lemma~\ref{adj:nearreciprocity}.
\end{proposition}
\begin{proof}
Use~\eqref{adj:array} and the full-column convention of
Proposition~\ref{adj:nearshortcount}.  At $M=0$ only
$d=H-2$ at $(1,1)$ occurs, and smaller $M$ give nothing.
For $M=1$ the level $H-1$ at $(1,1)$ is free.
Every nonzero space at level $H-2$ is a line with both
raising projections isomorphisms, since both ordinary
branches vanish.  At $(2,1)$ or $(1,2)$ precisely one
projection of each such line is prescribed, so these
coordinates give no further condition or freedom.

At $M=2$ level $H$ at $(1,1)$ gives $D$ free parameters.
The next level at $(2,1)$ has its left raising projections
prescribed except at $a=A-1$.  These equations are
solvable with one free scalar in total by the level
$H-1$ calculation in Proposition~\ref{adj:nearshortcount},
with the ends interchanged.  Similarly $(1,2)$ gives
one free scalar.  At level $H-2$ only $(2,2)$ can give
conditions, one for each of the $D_-$ lines.  We prove
independence by ordering the pairs $(a,c)$ with
$a+c=H-2$, $a<A-1$, $c<C-1$ by decreasing $a$.

In the equation at $(a,c;2,2)$ consider the contribution
to the left projection from the ordinary left branch
at $(a+1,c;2,1)$.  Its coefficient is nonzero by
Lemma~\ref{adj:cross}.  If $a=A-2$ the latter coordinate
has no left equation.  If $c=0$ its ordinary left
branch is free even with that equation, since $N_R=0$
there.  In either case one can vary this ordinary value
arbitrarily, and it affects no equation with larger $a$.
Indeed a contribution to the right projection from the
same coordinate would require a lower pair with second
index $c-1$.  This is impossible when $c=0$, and when
$a=A-2$ the resulting first index $A-1$ is full, so
the lower space vanishes.

Otherwise $a<A-2$ and $c>0$.  At $(a+1,c)$ the left
raising projection is an isomorphism by
Lemma~\ref{adj:nearsurj} and the table, since $0<c<C-1$.
Its prescribed value comes from the ordinary left
projection at $(a+2,c;1,1)$, with nonzero coefficient.
That projection is onto by the same lemma.  Consequently
the vector at $(a+1,c;2,1)$ can range over its entire
space, and its ordinary left projection can attain the
required scalar.  The parameter at $(a+2,c;1,1)$ can
also affect equations with first index $a+1$ or $a+2$,
but no equation with smaller first index.  In the
equation with first index $a$ its only path is the one
just described, because both index changes must be on
the left and the first step from $(1,1)$ must increase
$r$ for the left equation.  Free components of other
coordinates are held fixed, using a fixed linear
section for each prescribed projection.

Equivalently, in each row of the matrix of conditions
one has a nonzero coefficient on a parameter occurring
in no row with smaller first index.  In the boundary
cases above the free parameters also occur in just
their indicated row.  Thus in a dependence, the row
with largest first index and nonzero coefficient is
impossible.  The $D_-$ equations are independent.
All other coordinates at the bottom level have a single
prescribed projection, which determines them.  This gives
$D+2-D_-$.
\end{proof}

\subsection{The two column operators for adjacent positions}
\label{adj:operators}

Keep the increasing order of the letters and put $R=k-1$,
$S=l-1$.  Thus the two-cut coordinates lie in the rectangle
$1\le r\le R$, $1\le s\le S$.  Use the exterior branching
embeddings on the two sides, placing the normal last in the
left raising embedding and first in the right one.  Ordinary
embeddings use the corresponding inclusions of the reflection
spaces.  Identify $W_L$ at $(a,c)$ with $U_L$ at $(a+1,c)$
by the common intermediate hook, and likewise on the right.
Write $F_{a,c}$ for the array of vectors in $K_{a,c}$ supported
on $r+s=e-a-c$ in the rectangle.

For the operator formulas one may use arrays on a whole
integer line $r+s=m$, with values in any fixed vector space.
Let $\epsilon_i$ be one for even $i$ and zero for odd $i$.
Define
\[
 \xi_j=\frac{1-t^{j+1}}{(1-t^j)(1-t)},\qquad
 b=-\frac{t}{1-t},\qquad d=-\frac{1}{1-t},
 \qquad
 u_i=\xi_A^{\epsilon_i},\quad v_i=\xi_C^{\epsilon_i}.
\]
Each of the following operators goes to the next integer line.
\begin{align*}
 (D_L f)(r,s)&=u_r f(r-1,s)+(-1)^r b\epsilon_s f(r,s-1),\\
 (D_R f)(r,s)&=d\epsilon_r f(r-1,s)+(-1)^r v_s f(r,s-1).
\end{align*}
If $Z_L f(r,s)=f(r-2,s)$ and $Z_R f(r,s)=f(r,s-2)$, then
\begin{equation}\label{adj:operatorsquares}
 D_L^2=\xi_A Z_L,\qquad D_R^2=\xi_C Z_R,\qquad
 D_LD_R+D_RD_L=d Z_L+b Z_R .
\end{equation}
Indeed the mixed shifts cancel by the change of sign in
$(-1)^r$, and $\epsilon_i\epsilon_{i-1}=0$.

\begin{lemma}\leavevmode\label{adj:operatorsign}
In simultaneous coordinates the equations for the dual
intersection are
\begin{align}
 W_L F_{a,c}&=\sigma_L(a,c)D_L U_L F_{a+1,c}
       &&(a<A-1,\ r\ge2),\label{adj:operatorleft}\\
 W_R F_{a,c}&=\sigma_R(a,c)D_R U_R F_{a,c+1}
       &&(c<C-1,\ s\ge2).\label{adj:operatorright}
\end{align}
We may take $\sigma_L(a,c)=1$, $\sigma_R(a,c)=(-1)^a$.
In particular
\[
 \sigma_L(a,c)\sigma_R(a+1,c)
     =-\sigma_R(a,c)\sigma_L(a,c+1).
\]
Only the indicated equations within the rectangle are imposed.
Their entries are independent of how the arrays are extended
outside the rectangle.
\end{lemma}
\begin{proof}
Use the column model in Section~\ref{va:ends}.  Put the two
cochain shifts $p=R-r$, $q=S-s$ first, in that order, using
the tensor signs to pass the intervening factors.  The vertical
differential then has sign $\varepsilon=(-1)^{p+q}$, and the
two horizontal differentials have signs $1,(-1)^p$.
Changing each column on every face by the sign $(-1)^{Rq}$
changes the latter two signs to $1,(-1)^r$.

To compute a component decreasing one index, retain the two
corresponding columns as a subquotient, with the other index
frozen.  At the site being removed write $\mathcal D$ for the
horizontal map $(D,0)$ on the open fibre, zero on the cut
quotient, in the notation of Lemma~\ref{va:everydrop}.
Before the horizontal signs just specified, each map can be
replaced by the multiple of $\mathcal D$ in the corresponding
entry of this table.
\[
 \begin{array}{c|cc}
   & r\text{ decreases}& s\text{ decreases}\\ \hline
 \text{left removal}&u_r& b\epsilon_s\\
 \text{right removal}&d\epsilon_r& v_s
 \end{array}
\]
For the own index this is the homotopy in
Lemma~\ref{va:everydrop} with cycle lengths $A,1$ or $1,C$
in~\eqref{va:scalar}.  For the other index the map is zero
in odd columns of the cut quotient.  In even columns the
polynomial is on the right of the tested factor for left
removal, and on its left for right removal.  The two identities
in Lemma~\ref{adj:cross} give $b,d$ in this order, since one
subtracts the boundary of the homotopy from the polynomial.
The same identities apply to every even column.  Rotating the
open prefix in this calculation commutes with the unshifted
maps of degree zero, and the shifts have already been put
first.  The changes by homotopy induce the identity on the
column identifications on both faces.

We compare the raising scalar to the ordinary one with the
same target, as in~\eqref{adj:array}.  Write $j$ for the
unshifted boundary from the extra unit to the open fibre,
and $\partial$ for the unshifted differential of the fibre.
For the raising component let $z$ lift a quotient cocycle
$x$ by the equation
\[
                         \partial z=-jx .
\]
Such a lift exists on the selected intermediate hook, since
its open cohomology at the upper column is zero in this
internal degree.  The two terms of this equation originally
have the same sign $\varepsilon$.  The boundary in the lower
column is represented by $\mathcal D z$ times the indicated
horizontal coefficient and sign, since the horizontal map on
the quotient has been made zero.  There is no further
$\varepsilon$ in this representative.  The ordinary component
at the lower column uses $j$ with sign $-\varepsilon$.

Choose the vertical cohomology lines by tensor products in
strand order.  In a left removal the preceding comparison
takes place on the left block and the singleton, with the
identity on the last block.  Its remaining scalar depends
only on $a$.  In a right removal the first block has cochain
degree $A-1-a$.  Both $\partial$ on the tested factor and
$j$ in the lifting equation have the sign $(-1)^{A-1-a}$
when tensored after a cocycle in this block.  The lift thus
uses the same sign convention as on the tested factor alone.
The ordinary $j$ retains the sign $(-1)^{A-1-a}$.
With tensor product contravariant forms as in
Section~\ref{adj:rows}, the dual branching embeddings introduce
only scalars on the tested block.  We have therefore obtained
the two equations with factors
\[
       \delta_{a+c}\lambda_a,\qquad
       \delta_{a+c}(-1)^a\mu_c,\qquad
       \delta_j=(-1)^{R+S-e+j+1},
\]
where $\lambda_a,\mu_c$ are nonzero by the ordinary and
own-drop nonvanishing.  Here $\delta_{a+c}=-\varepsilon$
at the upper column.

Multiply the entire array at $(a,c)$ by
\[
  \left(\prod_{i=0}^{a-1}\lambda_i\right)
  \left(\prod_{i=0}^{c-1}\mu_i\right)
  \left(\prod_{j=0}^{a+c-1}\delta_j\right).
\]
This gives the claimed signs simultaneously.  As in the proof
of Proposition~\ref{adj:nearshortcount}, an axis variable or
a full-column intermediate hook makes the corresponding
projection free.  At $s=1$ in the left equation the coefficient
of the exterior entry vanishes since $\epsilon_1=0$, and the
same holds at $r=1$ in the right equation.  This proves the
assertion about restriction from integer lines.
\end{proof}

\subsection{Two families of solutions on the integer lines}
\label{adj:nearbi}

Suppose $H,H'\ge2$, $k,l\ge3$ and $M,M'\ge3$.
We use the operators and signs of Section~\ref{adj:operators}.
A solution on the integer lines means arrays defined at every
integer pair $r+s=e-a-c$, with the two equations imposed there
whenever the next hook index on the indicated side exists.
Their restrictions to the rectangle solve the required
equations by Lemma~\ref{adj:operatorsign}.

\begin{proposition}\leavevmode\label{adj:nearfour}
For each $\zeta=1,y^2$ there is a family of solutions on
the integer lines parametrized linearly by the scalar
arrays $T$ on $r+s=M-1$ satisfying
\begin{equation}\label{adj:nearmode}
                        Z_R T=\zeta Z_L T .
\end{equation}
Their sum is four-dimensional even on restriction to
the rectangle.  In particular $h\ge4$.
\end{proposition}

\begin{proof}
We construct two copies of the same induced module, one
for each value of $\zeta$.  Both will use the two global
hooks together with $\nu$.

\smallskip
\noindent\emph{The normal plane.}
Put $[j]=(1-y^j)/(1-y)$ and write $*=A+1$ for the
intervening strand.  Decompose the reflection space as
\[
           V_n=V_A\oplus V_C\oplus \mathcal N,
\]
where $\mathcal N$ consists of the block constants with
values $z_A,z_*,z_C$.  The two coordinate differences
$\ell_L(z)=z_A-z_*$ and $\ell_R(z)=z_*-z_C$ identify
$\mathcal N$ with the coordinate plane, since a global
constant in $V_n$ is zero.  Let $\theta_L,\theta_R$ be
the dual basis in $\mathcal N$, so $\theta_R$ is constant
on the first $A+1$ positions and $\theta_L$ on the last
$C+1$.  Choose the two local normals as
\begin{align*}
 w_L&=\frac{(1,-y[A],0)}{[A+1]}
      =\theta_L+\frac{d}{\xi_A}\theta_R,\\
 w_R&=\frac{(0,[C],-y^C)}{[C+1]}
      =\theta_R+\frac{b}{\xi_C}\theta_L .
\end{align*}
Here triples denote block constants, and $b,d,\xi_A,\xi_C$
are the scalars of Section~\ref{adj:operators}.
This normalization is permitted in Lemma~\ref{adj:operatorsign}.
Define
\[
       B_0=d Z_L-D_LD_R=D_RD_L-b Z_R
\]
by~\eqref{adj:operatorsquares}.
For $j=H,H+1$ take a scalar array $Y_j$ on the line
$r+s=e-j$.  For $x=x_A\wedge x_C$ with
$x_A\in\bigwedge^a V_A$ and $x_C\in\bigwedge^c V_C$
define an array with values in $U_j=\bigwedge^j V_n$ by
\begin{equation}\label{adj:nearomega}
 \Omega_j(x)=
 \begin{cases}
   x Y_j & j-a-c=0,\\
   \theta_L\wedge x\,D_LY_j+
   \theta_R\wedge x\,D_RY_j & j-a-c=1,\\
   \theta_L\wedge\theta_R\wedge x\,B_0Y_j & j-a-c=2,\\
   0 &\text{otherwise}.
 \end{cases}
\end{equation}

We record the left branching rule for this expression.
At $j-a-c=1$ it is
\[
 w_L\wedge x\,D_LY_j+
 \theta_R\wedge x\,(D_R-(d/\xi_A)D_L)Y_j .
\]
The first term is the raising component and the second is
ordinary, because $\theta_R$ is fixed under the normalized
permutation action on the left merged block.  At
$j-a-c=2$ the expression is
\[
 \theta_R\wedge w_L\wedge x\,
                   D_L(D_R-(d/\xi_A)D_L)Y_j .
\]
This follows from $D_L^2=\xi_A Z_L$.  Thus the raising
part is obtained from the ordinary part at $a+1$ by
applying $D_L$ and inserting $w_L$ before $x$.
For the right rule use $\theta_L$ as the invariant normal
and $D_R(D_L-(b/\xi_C)D_R)=B_0$.  Multiplying the arrays
by $(-1)^{\binom a2}$ gives exactly the signs in
\eqref{adj:operatorleft} and~\eqref{adj:operatorright}.
In fact the prescribed left insertion is $x_A\wedge w_L$
and moving $w_L$ past $x_A$ contributes $(-1)^a$,
absorbed by the change from $a+1$ to $a$.  On the right
the insertion $w_R\wedge x_C$ gives the same sign when
moved past $x_A$, now with no change of $a$.
The left rule remains true after applying any map
equivariant for the left merged parabolic, and the
right rule has the corresponding property.

\smallskip
\noindent\emph{The distinguished position.}
Induce the hook $\tau_{n-1}(H)$ from $n-1$ consecutive
strands, leaving a distinguished singleton last in the
first construction and first in the second.  Write
$\mathcal M$ for the induced module in either case.
Branching gives
\[
                   \mathcal M\simeq U_H\oplus U_{H+1}
                                      \oplus S^\nu .
\]
For each possible position $i$ of the distinguished
singleton let $w_i$ be the shortest permutation carrying
it there.  Write $\pi_i$ for projection to the summand
$T_{w_i}\otimes\tau_{n-1}(H)$, identified in coefficient
form with $\tau_{n-1}(H)$.  Write $\pi_A,\pi_C$ for
the projections onto the sums over the indicated blocks.
The projection
$\pi_C$ commutes with the left merged parabolic
$\mathcal H_{A+1}\otimes\mathcal H_C$, since its
generators preserve the distinction between positions
in $C$ and those outside.  Likewise $\pi_A$ commutes
with the right merged parabolic.

For clarity we give the two hook embeddings into
$\mathcal M$.  On $V_n$ use the normalized permutation
action of $w_i^{-1}$, replacing each $T_j$ by $y^{-1}T_j$.
After that action let $\lambda_i$ be the distinguished
endpoint coordinate and $p_i$ projection of the remaining
coordinates to the reflection space on those $n-1$ positions
along their constant line.  With $\iota_\lambda$ denoting
exterior contraction by a covector, define
\begin{equation}\label{adj:nearind}
 \pi_i I_H=\bigwedge^H p_i,\qquad
 \pi_i I_{H+1}=(\bigwedge^H p_i)\iota_{\lambda_i}.
\end{equation}
These formulas give intertwiners.  Indeed at the identity
coset the two maps are the parabolic projections to the
hook of index $H$.  At another coset the formulas precompose
these projections with $y^{-\ell(w_i)}T_{w_i^{-1}}$ on
the appropriate hook.  This is the induced embedding rule.
To check it, a simple generator leaving $i$ fixed moves
past $T_{w_i}$ as the corresponding generator on the
remaining positions.  On a pair of cosets of lengths
$m,m+1$ related by $T_j$, the longer coefficient is
the shorter coefficient precomposed with $y^{-1}T_j$.
The two intertwining equations follow from
$T_j^2=(y-1)T_j+y$.  Both maps are nonzero already on
the identity coset.

Only $i=*$ is needed for the compatibility calculation.
Write $\lambda=\lambda_*$ and $p=p_*$.  In both constructions
$\lambda$ vanishes on $V_A\oplus V_C$, and
$p(\theta_R)=g p(\theta_L)$ with the following values.
\[
\begin{array}{c|c|c|c|c}
 \text{distinguished end}&\lambda(z),\ z\in\mathcal N
          &g&\lambda(w_L)\xi_A&\lambda(w_R)\xi_C\\ \hline
 \text{last}& z_* &t&d&-b\\
 \text{first}& z_A+t^A(z_*-z_A)&1&t^{A+1}d&-t^A b
\end{array}
\]
In fact the normalized generator takes a coordinate pair
$(u,v)$ to $((1-t)u+tv,u)$.  On moving the singleton
to the last position the remaining block constants are
$z_A,(1-t)z_*+tz_C$.  On moving it to the first they
are $z_A,z_C$.  Their difference is unchanged by projection
along the constant line.  In the second case the endpoint
coordinate on general vectors is
$(1-t)\sum_{j=1}^{A}t^{j-1}z_j+t^A z_*$,
which vanishes on the two reflection summands.  The
last two columns now follow by substitution.

\smallskip
\noindent\emph{Equality of the two expressions.}
Put $\alpha=\lambda(\theta_L)$, $\beta=\lambda(\theta_R)$,
and take
\[
  Y_{H+1}=T,\qquad Y_H=-(\alpha D_L+\beta D_R)T,\qquad
  \Omega=I_H\Omega_H+I_{H+1}\Omega_{H+1}.
\]
Then $\pi_*\Omega$ vanishes at $a+c=H+1$ by
$\lambda|_{V_A\oplus V_C}=0$, and at $a+c=H$ by the choice of $Y_H$.
At $a+c=H-2$ it vanishes since $p(\theta_L),p(\theta_R)$
are proportional.  At $a+c=H-1$ the coefficient of
$p(\theta_L)\wedge(\bigwedge^{H-1}p)x$ is
\begin{align*}
 &(D_L+gD_R)Y_H+(g\alpha-\beta)B_0 T\\
 &\hspace{1cm}=-\bigl(\lambda(w_L)\xi_A Z_L
                        +g\lambda(w_R)\xi_C Z_R\bigr)T ,
\end{align*}
by~\eqref{adj:operatorsquares}.  Since $b=td$, the
vanishing condition is~\eqref{adj:nearmode} with
$\zeta=y^2$ for the last end and $\zeta=1$ for the first.

Let $q_\nu:\mathcal M\to S^\nu$ be a projection with
kernel the two global hooks.  For these choices we have
\[
 F_{a,c}(x_A\otimes x_C)
 =(-1)^{\binom a2}q_\nu\pi_C\Omega(x)
 =-(-1)^{\binom a2}q_\nu\pi_A\Omega(x),
\]
since $q_\nu\Omega=0$ and $\pi_*\Omega=0$.  The first
expression satisfies the left branching rule above and
the second satisfies the right one.  The values therefore
belong to $K_{a,c}$ and solve the equations on the integer
lines.

\smallskip
\noindent\emph{Independence inside the rectangle.}
At each pair $a,c>0$ of sum $H+1$ the top component
is a fixed nonzero multiple of $T$ on the line $K_{a,c}$.
To check nonvanishing, the indicated small hook pair
occurs in $U_{H+1}$ once and in $U_H$ zero times by
exterior restriction.  Its copy in $I_{H+1}U_{H+1}$
has nonzero projections to the distinguished positions
in both outside blocks.  Indeed take the first position
of each block in~\eqref{adj:nearind}.  In the last-end
model $\lambda_i$ is the $i$th coordinate.  In the
first-end model it is
\[
       (1-t)\sum_{j<i}t^{j-1}z_j+t^{i-1}z_i .
\]
On the two reflection summands the sum vanishes for the
specified $i$.  Contraction by the remaining coordinate
is nonzero since the corresponding exterior degree is
positive.  The map $p_i$ is injective on $\ker\lambda_i$
by invertibility of the normalized action and the
reflection equation on the remaining coordinates.
Thus the contraction survives~\eqref{adj:nearind}.
If $q_\nu\pi_C$ killed this small hook pair, $\pi_C$
would act on its copy by a scalar since there is only one
copy in the two global hooks.  This scalar would be zero
or one, contradicting the two nonzero projections.

Suppose a sum of the two families vanishes inside the
rectangle.  Fix a positive top pair as above, and write
$f$ for its scalar array in a basis of $K_{a,c}$.
It is a sum of nonzero constant multiples of the two
input arrays, with the constants depending on the pair.
The left and right raising equations at the two adjacent
pairs of sum $H$ give
\[
              D_L f=D_R f=0
\]
at all rectangle points of $r+s=M$, since both ordinary
branches at the top are nonzero.  The coefficient matrix
at each point is invertible.  Apart from the sign its
determinant is $u_r v_s-bd\epsilon_r\epsilon_s$.
When both indices are even use
\[
 \xi_A\xi_C-bd
     =\frac{1-t^n}{(1-t)(1-t^A)(1-t^C)}\ne0 .
\]
Thus $f(r-1,s)=f(r,s-1)=0$ for every such point.

The line $r+s=M$ meets the rectangle in at least two
consecutive points since $3\le M\le R+S-2$ and
$R,S\ge2$.  Three or more points give at least four
consecutive zeros of $f$.  If there are just two points,
they are $(1,M-1),(2,M-2)$ with $(1,M)$ in the rectangle,
or the reflected configuration.  Indeed this happens
only if $M=3$ or one side has length two, and $R+S\ge5$.

In the first configuration choose the top pair in the
form $(a,c+1)$ with $a>0$ and $0\le c<C-1$.
This is possible since $2\le H\le A+C-3$.
We already have zeros of $f$ at first indices $0,1,2$.
Use the left equation at $(a-1,c;1,M)$ on the integer
lines.  Since the vectors at $(a-1,c;1,M)$ and
$(a,c;1,M-1)$ vanish, we obtain
\[
                    U_L F_{a,c}(0,M)=0 .
\]
On $K_{a,c}$ the projection $U_L$ is an isomorphism,
by Lemma~\ref{adj:nearsurj} and the dimensions for
$c<C-1$ at level $H$.  Thus the whole vector there
vanishes.  Its right raising equation has coefficient
$d\ne0$ on $f(-1,M)$ and its other input is zero.
This gives the fourth consecutive zero.  In the reflected
configuration use the pair $(a+1,c)$ with $a<A-1$,
$c>0$, then the right equation at $(a,c-1;M,1)$,
the isomorphism $U_R$ at $(a,c)$, and the left equation
at $(a,c;M,0)$ with coefficient $(-1)^M b\ne0$.

Finally, on each parity of the first index,
\eqref{adj:nearmode} says that increasing this index
by two multiplies the value by $\zeta$.  Two consecutive
zeros on each parity separate the two families since
$1\ne y^2$.  Both input arrays must vanish.  Each family
has two free initial values, one per parity, proving
the proposition.
\end{proof}

\subsection{Determination by two rows}
\label{adj:determine}

\begin{theorem}\leavevmode\label{adj:four}
For $H,H'\ge2$, $k,l\ge3$ and $M,M'\ge3$, one has $h=4$.
\end{theorem}

We prove the upper bound. By Lemma~\ref{adj:nearreciprocity}
we can take $M\le M'$. By numbering the strands from the other
end if needed, we can also take $R\le S$. In these conventions
\[
               3\le M\le S,\qquad R\ge2.
\]
We refer to a fixed first coordinate $r$ as a row. At a fixed
level the other coordinate is then determined. We will first
bound the number of parameters in the top two levels on rows
one and two. The two lower levels supply the necessary equations.

Put
\[
       I=[m,n_0],\qquad m=\max(1,H+1-C),\qquad n_0=\min(A,H).
\]
This interval has at least two elements, since $2\le H\le A+C-3$.
For $i\in I$ put $j=H+1-i$. Call $i$ ordinary in this indexing
if $i<A$ and $j<C$. The exceptions can only be $m$ with $j=C$
and $n_0$ with $i=A$. At an ordinary index the top space
$K_{i,j}$ is a line. Denote its scalar array in a chosen basis
by $f_i$. The notation for the remaining levels is
\[
 \begin{array}{c|c|c|c}
   \text{space}&\text{array}&r+s&\text{indices}\\ \hline
   P_i=K_{i,H-i}&p_i&M&
        0\le i<A,\ 0\le H-i<C\\
   Q_i=K_{i-1,H-i}&q_i&M+1&i\in I\\
   B_i=K_{i-1,H-i-1}&b_i&M+2&m\le i<n_0 .
 \end{array}
\]
For $m\le i<n_0$, $P_i$ has dimension two and $B_i$ is a
line. There is also a line $P_{m-1}$ if $m$ is ordinary,
and a line $P_{n_0}$ if $n_0$ is ordinary. These are all
the nonzero spaces at the indicated levels, by
\eqref{adj:nearshortdims}.

On $P_i$ use coordinates $X_i=W_L$, $Y_i=W_R$,
omitting a zero summand. The pair gives coordinates by
Lemma~\ref{adj:nearpairs}. For an ordinary $i$ use the
ordinary projections of the chosen basis of $K_{i,j}$ as
the bases for $X_{i-1}$ and $Y_i$, respectively. At a missing
top line choose the basis of the single remaining coordinate
arbitrarily. When applied to $p_i$ we denote the resulting
scalar arrays by the same letters $X_i,Y_i$.

Here are several consequences of the dimension table and
Lemma~\ref{adj:nearsurj} used below.
\begin{itemize}
\item $U_L$ on $P_i$ is an isomorphism for $H-i<C-1$.
The same holds for $U_R$ if $i<A-1$.
\item On $Q_i$ the right equation applies for $s\ge2$
if $j<C$. It determines $q_i$ for $i>m$, since $W_R$
is an isomorphism in that case. At $i=m$ it leaves
one scalar, measured by $U_R$, whether the equation applies
or $j=C$. Indeed, for $i=1$ one has $N_L=0$ and the
remaining summand $U_R$ is a line. For $j=C$ the space
$Q_m$ itself is a line with $U_R$ an isomorphism.
\item On $Q_i$ the left equation applies for $r\ge2$
if $i<A$. For $i<n_0$ it determines $q_i$ by $W_L$.
At $i=n_0$ it leaves one scalar measured by $U_L$.
This follows by interchanging the two ends in the preceding
argument. On $B_i$ both raising projections are isomorphisms.
\end{itemize}

We need a nonvanishing statement for two successive steps in
the same direction. The statements on the spaces alone do not
give this composition.

\begin{lemma}\leavevmode\label{adj:pivot}
Let $m<i<n_0$ and take $p\in P_{i-1}$ nonzero with
$X_{i-1}(p)=0$. Let $q\in Q_i$ be defined by
$W_R(q)=U_R(p)$. Then $U_R(q)\ne0$.
\end{lemma}
\begin{proof}
Write $a=i-1$, $g=H+1-i$. We have
$0<a<A-1$ and $1<g<C$. In the skew module
$W$ of shape $\nu/\tau_A(a)$ the three parts are a row
of length $C-g$, the isolated box $O$, and the bottom
column of length $g$, as in Lemma~\ref{adj:nearsurj}.
On the $C+1$ positions write
\[
         V_{C+1}=K w\oplus V_C,\qquad w=w_R .
\]
Here $K$ is the coefficient field. Use the contravariant
pairings to express $p$ by two intertwiners
$F:W\to\bigwedge^g V_{C+1}$ and
$G:W\to\bigwedge^{g+1}V_{C+1}$. More precisely the
adjoint of the small-hook map for $p$ is
\[
             \operatorname{pr}_0 F+\operatorname{pr}_1 G,
\]
where $\operatorname{pr}_0$ takes the part without $w$ and
$\operatorname{pr}_1$ removes a leading $w$ from the part
containing it. This is just the decomposition through
$U_R,W_R$, absorbing the two nonzero normalizing scalars
in the intertwiners. The same $F$, up to a nonzero scalar,
gives the part $\operatorname{pr}_1 F$ for the transported
branch $W_R(q)$, since both use the hook of index $g$.

Choose a path vector $z$ beginning with $O$ and then the
first box of the bottom column. If $U_R(q)=0$, the condition
$N_L(q)=0$ gives $\operatorname{pr}_1 F(z)=0$.
Since $N_L(p)=0$ as well, we obtain
\[
                F(z)=x,\qquad G(z)=-w\wedge x,
                   \qquad x\in\bigwedge^g V_C .
\]
Indeed the space with $O$ first is stable under the last
$C$ letters, so vanishing of the indicated projection tests
its entire image. The part of $G(z)$ without $w$ is zero
because the submodule with $O$ first is induced from a row
of size $C-g$ and a column of size $g$, so its only hook
indices are $g-1,g$. Also $x\ne0$, since $z$ generates
$W$ and $U_R$ is injective on $P_{i-1}$ as $a<A-1$,
giving $F\ne0$.

The normalized first generator on $V_{C+1}$ is
$D=y^{-1}T_1=1+v\otimes\varphi$, where $v$ is the first
simple root. Write $v=\gamma w+v_0$ with $v_0\in V_C$.
Then $\gamma\ne0$ by the first coordinate and
$\varphi(w)\ne0$ since the two constants of $w$ differ.
On each hook the normalized generator acts by the
corresponding exterior power of $D$. Applying the small-hook
map above to $y^{-1}T_1z$ gives
\[
 \operatorname{pr}_0\bigl(\textstyle\bigwedge^gD\bigr)x-
 \operatorname{pr}_1\bigl(\textstyle\bigwedge^{g+1}D\bigr)
                                      (w\wedge x)
                =-\gamma\varphi(w)x\ne0.
\]
Indeed the terms $x+v_0\wedge\iota_\varphi x$ cancel.
But $T_1z$ is supported on paths adding $O$ or a bottom
box first, and $p$ uses only the horizontal left branch,
since $X_{i-1}(p)=0$. This contradiction proves the lemma.
\end{proof}

\subsubsection*{The first two rows}

For an ordinary $i$ extend $f_i$ to the axes on its line
$r+s=M-1$ by requiring
\begin{equation}\label{adj:extendaxes}
       X_{i-1}=D_L f_i,\qquad Y_i=(-1)^iD_R f_i
\end{equation}
throughout the rectangle at level $H$. This determines an
extra value at $r=0$ if that axis is needed, by $u_1=1$,
and at $s=0$ if needed, by $v_1=1$. The two prescriptions
are independent since $M\ge3$. Off the axes they are exactly
the equations of Lemma~\ref{adj:operatorsign}.
In particular $f_i$ is defined at first indices $0,1,2$.
Call the three values $\alpha_i,\beta_i,\gamma_i$ in this
order. They determine all values at the first two rows of
$X_{i-1},Y_i$. We use a row number as argument when the
second index is fixed by the level.

At an exceptional left endpoint $i=m$ with $j=C$ only
$Y_m$ remains. Define $\beta_m,\gamma_m$ from its two
values by the second equation of \eqref{adj:extendaxes}.
These are free coordinates since the diagonal coefficients
are nonzero. At an exceptional right endpoint $n_0=A$ only
$X_{n_0-1}$ remains. Use the first equation with
$\gamma_{n_0}=0$ to define $\alpha_{n_0},\beta_{n_0}$.
Thus the two values of each unpaired array are also covered.

Consider the equations on $Q_i$ at $(2,M-1)$ for ordinary
$i$. By \eqref{adj:operatorleft}--\eqref{adj:operatorright}
they mean that the two vectors
\[
        x=(D_Lp_i)(2,M-1),\qquad
        z=(-1)^{i-1}(D_Rp_{i-1})(2,M-1)
\]
in $P_i,P_{i-1}$ belong as a pair to the space
\[
 \mathcal D_i=\{(x,z):\ \exists q\in Q_i,\
                  W_L q=U_L x,\ W_R q=U_R z\}.
\]
Set $x_1=X_i(x),x_2=Y_i(x),z_1=X_{i-1}(z),z_2=Y_{i-1}(z)$,
omitting $x_1$ for $j=1$ and $z_2$ for $i=1$.
On $Q_i$ the displayed equations use the projections
calculated above. Hence at an interior index $\mathcal D_i$
is the graph of an isomorphism between two planes.
At $i=1$ it is the graph of a surjection from the $x$-plane
to the $z$-line, and at $j=1$ of a surjection in the other
direction.

In these coordinates the equations imply
\begin{align}
 x_1&=\xi_A\alpha_{i+1},&
 z_2&=\xi_C\gamma_{i-1},&
 x_2-z_1&=(-1)^i(d\alpha_i+b\gamma_i).
 \label{adj:topstep}
\end{align}
Use only the entries that exist. These identities follow
by applying \eqref{adj:operatorsquares} to
\eqref{adj:extendaxes}. Moreover $\mathcal D_i$ contains the
direction $x_1=z_2=0,\ x_2=z_1$.
Indeed take the solution of Proposition~\ref{adj:nearfour}
at $\zeta=1$ whose input is one at odd first indices and
zero at even first indices. Its top entry at each ordinary
index is a nonzero multiple of this input. At an exceptional
end the whole-line equations also have the required zero
for $x_1$ or $z_2$, as we now verify.

For the last point, in the construction of
Proposition~\ref{adj:nearfour}, at level $H$ the expression
for $p_i$ is a fixed vector times $D_LT$ plus a fixed vector
times $D_RT$. When $i=A-1$ its $X_i$ is a multiple of
$D_LT$. Indeed take the expression using $\pi_C$, which
commutes with the left merged parabolic. The copy using
$I_H$ is ordinary there, and in $\Omega_{H+1}$ only the
$w_L$ term raises the left index. Similarly $Y_m$ at an
exceptional left end is a multiple of $D_RT$, using
$\pi_A$. Thus the two pure squares are zero at the required
point in every case. The common coordinate $x_2=z_1$ is
nonzero because
\[
 (D_LD_R f_i)(2,M-1)=
 \bigl(-\xi_A v_{M-1}+bd\epsilon_{M-1}\bigr)\beta_i
\]
for this input, and $\xi_A\xi_C-bd\ne0$.

Consequently, at every interior $i$, the equations of
$\mathcal D_i$ have the form
\[
             x_1=\kappa_i z_2,\qquad
             x_2-z_1=\eta_i z_2,\qquad\kappa_i\ne0.
\]
At an ordinary left endpoint the sole equation expresses
$x_2-z_1$ as a multiple of $x_1$, and at an ordinary right
endpoint as a multiple of $z_2$. No equation is needed at
an exceptional endpoint. By \eqref{adj:topstep} all the
$\alpha,\gamma$ that occur are therefore determined by
$\gamma_m,\alpha_{m+1}$. In fact the first endpoint equation,
when present, gives $\alpha_m$. In increasing order the
interior equations give $\alpha_{i+1},\gamma_i$ from
$\gamma_{i-1},\alpha_i$. The last endpoint equation,
when present, gives $\gamma_{n_0}$. This uses $b,d\ne0$
and works also for $|I|=2$.

Pass to the kernel of these two scalar parameters. We now
have $\alpha=\gamma=0$ on the first two rows. In particular
\[
 \begin{array}{c|cc}
     &r=1&r=2\\ \hline
 X_{i-1}&-b\epsilon_{M-1}\beta_i&\xi_A\beta_i\\
 Y_i&(-1)^{i+1}v_{M-1}\beta_i&(-1)^i d\beta_i
 \end{array}
\]
with the same conventions at the ends. The vector $q_i(2)$
is uniquely determined and depends only on $\beta_i$.
Indeed for $i<n_0$ use the left equation, in which
$D_L X_i$ vanishes at the point. For $i=n_0$ use the
right equation, in which $D_R Y_{i-1}$ vanishes.
For $i>m$ the right equation determines $q_i(1)$ from
$p_{i-1}(1)$, hence from $\beta_{i-1},\beta_i$. For
$m<i<n_0$ its $U_R$ projection has nonzero coefficient
on $\beta_{i-1}$ by Lemma~\ref{adj:pivot}, since varying
this parameter alone changes just $Y_{i-1}$ in
$p_{i-1}(1)$. The scalar from the right operator at row one
is $-v_M$ up to sign. The vector $q_m(1)$ has just one
remaining free scalar, its $U_R$ projection.

The two prescriptions on each $B_i$ at $(2,M)$ must agree
in the common line. They use precisely
\[
 \begin{aligned}
  &\xi_A U_L q_{i+1}(1)+b\epsilon_M U_L q_{i+1}(2),\\
  &(-1)^{i-1}\bigl(d\, U_R q_i(1)+v_M U_R q_i(2)\bigr)
 \end{aligned}
\]
after identifying the two targets with $B_i$.
Read these equations in decreasing order of $i$, beginning
with $i=n_0-1$. For $i>m$ they solve for $\beta_{i-1}$
from $\beta_i,\beta_{i+1}$ by the nonzero coefficient just
proved. At $i=m$ the equation solves for $U_R q_m(1)$.
Thus only $\beta_{n_0-1},\beta_{n_0}$ are needed in this
kernel. This bounds the number of parameters used so far
by four.

\subsubsection*{Propagation to the other rows}

We show that if the four scalar parameters just used vanish,
the solution is zero. The argument so far kills the top and
the two middle levels on rows one and two. It kills the
bottom as well, since every bottom coordinate has at least
one prescribed projection.

Suppose now that all previous rows vanish and fix $r\ge3$,
$r\le R$. Put $s=M+1-r$, the second coordinate at level
$H-1$. First take $s\ge2$. In this row the only remaining
inputs in a left equation come from the term with
$b\epsilon_{s'}$ at the second coordinate $s'$ of its
output, and the only remaining inputs in a right equation
come from the term with $v_{s'}$. In particular the latter
has nonzero coefficient. We may use the bottom equations
at $(r,s+1)$, since $s+1\le M-1\le S$.

If $s$ is even then $X_{i-1}(r)=0$ at every ordinary $i$,
since $s-1$ is odd. At the bottom the left prescription
is zero since $s+1$ is odd. Thus $U_R q_i(r)=0$ for
$m\le i<n_0$. The right prescription at $Q_m$, when
present, uses only the zero vector in $P_{m-1}$.
Consequently $q_m(r)=0$, since the only freedom there
was measured by $U_R$. Its left prescription now gives
$U_L p_m(r)=0$. This implies $p_m(r)=0$ if $H-m<C-1$.
If $H-m=C-1$, then $m+1$ is ordinary, since
$H\le A+C-3$. Hence $X_m(r)=0$, so $p_m(r)$ is already
entirely in $U_L$, giving the same conclusion.
Continue in increasing order. For $i>m$ the right
projection determines $q_i(r)$ from $p_{i-1}(r)$,
and whenever $P_i$ exists its $U_L$ projection is
prescribed by $q_i(r)$ and is an isomorphism. This proves
vanishing throughout these two levels.

If $s$ is odd then $q_i(r)=0$ for $i<n_0$, since the left
prescription is zero and determines these vectors. At the
bottom the last equation therefore gives
$U_L q_{n_0}(r)=0$, using $b\ne0$ and $\epsilon_{s+1}=1$.
It follows that $q_{n_0}(r)=0$ as well. For each existing $P_i$ with $i<n_0$ the right
equation now gives $U_R p_i(r)=0$. Thus all these vectors
vanish except possibly the one at $i=A-1$. Taking into
account also a possible $P_{n_0}$, the only remaining index
is $i_*=\min(H,A-1)$. This is an ordinary top index since
$H\le A+C-3$. The space $P_{i_*-1}$ exists and its entry
is already zero. Since $s-1$ is even, its coordinate
$X_{i_*-1}(r)$ detects $f_{i_*}(r)$ by the nonzero cross
coefficient. This gives $Y_{i_*}(r)=0$. If $i_*=H$ this is
the only coordinate of $P_{i_*}$. Otherwise $i_*=A-1<n_0$
and the remaining vector is entirely in $U_R$, where its
projection has already been shown to vanish.

In both cases any top value in this row is detected by its
right equation on the next level. Both bottom projections
are zero. If $s=1$, no top or $P$ value occurs. The zero
left prescriptions determine $q_i(r)$ for $i<n_0$ and the
last bottom equation at $(r,2)$ again gives
$U_L q_{n_0}(r)=0$. At $s=0$ only the bottom can occur
and its left prescription vanishes. For $s<0$ the row
is empty. This completes the induction. We have proved
$h\le4$, and Proposition~\ref{adj:nearfour} supplies the
opposite inequality, proving Theorem~\ref{adj:four}.

\begin{example}[Two cohomological degrees at the same weight]
\label{ex:adjfour}
Let $A=C=3$, $k=4$, $l=5$ and $\nu=(4,2,1)$.
The word in increasing order is
$s_1s_2s_3^4s_4^5s_5s_6$. Here $H=2$, $H'=3$
and $M=e-2$. At $e=5,6,7$ both $M$ and $M'$ are
at least three. To display the two defects, denote
their multiplicities by $b_1,b_2$. The face dimensions
and ranks are
\[
 \begin{array}{c|rrrr|r|rr}
 e&\text{two cuts}&L_0&R_0&h&\text{one cut}&b_2&b_1\\ \hline
 5&35&20&19&4&40&0&5\\
 6&42&24&21&4&45&1&4\\
 7&37&21&19&4&40&1&4
 \end{array}
\]
Here $h$ denotes the intersection dimension. For example,
the sums of the two-cut branching multiplicities at
$a+c=0,1,2,3$ are $1,6,6,2$. At $e=6$ they give
$2+18+18+4=42$. The cochain indices at that weight
are five and six. In the original label $(3,2,1,1)$
the split bidegrees are $(17,12)$ and $(18,12)$,
with multiplicities one and four, respectively.
Since $d_\lambda=25$ and $k_\lambda=18$, the unitary
bidegrees are $(42,30)$ and $(43,30)$.
\end{example}

\begin{corollary}\leavevmode\label{adj:all}
For a Coxeter word with at most two distinct generators
raised to independent positive powers, every normalized
multiplicity is the same in the two forms at every prime
power and has its generic value.
\end{corollary}
\begin{proof}
The small ranks, the single power and the case of an end
are covered by Theorems~\ref{half:four}, \ref{va:endthm}
and~\ref{va:outerthm}. For the other cases use
Theorem~\ref{va:twohookthm} for hooks. Among the remaining
shapes, up to transposition, either the second row has
length at least three or the shape is $(X,2,1^{H-1})$.
For separated positions apply Theorems~\ref{va:broadthm}
and~\ref{va:nearthm}. For adjacent positions the initial
square test of this section, Proposition~\ref{adj:both}
and Proposition~\ref{adj:rowrule} settle the first case.
In the second, the separate ranks are given in
Lemma~\ref{adj:nearreciprocity}. The intersection dimension
is given by Propositions~\ref{adj:nearshortcount}
and~\ref{adj:nearlow}, their reflected cases and
Theorem~\ref{adj:four}. Hence the two-cut kernel has
constant dimension. The absence of a no-cut term gives
the remaining multiplicities by subtraction. All orders
are covered by the rotation and commutation argument
of Section~\ref{adj:other}. Equality with the generic
table follows also by specializing at infinitely many
prime powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{summaryV}]
The common free complex and the two substitutions are those
of Theorem~\ref{half:complex}. Corollary~\ref{half:generic}
gives the assertion at a fixed word. For the whole family of
exponents apply Theorem~\ref{runs:uniform}, taking the union
of the exceptional prime powers for the two substitutions.
Corollary~\ref{runs:rankfree} gives the assertion uniform
in the number of strands. The two specified labels and the
four-strand bound follow from Theorems~\ref{half:hook}
and~\ref{half:four}. For Coxeter words use
Corollary~\ref{adj:all}. The assertion about one degree per
weight is Corollary~\ref{va:singleweight}. The split
trace formula and the simultaneous unitary shift are
Corollary~\ref{two:DMR}, with $T$ recording half the weight
on the split side.
\end{proof}

\end{document}